\PassOptionsToPackage{unicode}{hyperref}
\PassOptionsToPackage{hyphens}{url}
\PassOptionsToPackage{dvipsnames,svgnames,x11names}{xcolor}
\documentclass[
  11pt,
]{article}
\usepackage{xcolor}
\usepackage[a4paper,top=26mm,bottom=24mm,left=25mm,right=25mm]{geometry}
\usepackage{amsmath,amssymb}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{textcomp}
\usepackage{lmodern}
\IfFileExists{upquote.sty}{\usepackage{upquote}}{}
\IfFileExists{microtype.sty}{
  \usepackage[]{microtype}
  \UseMicrotypeSet[protrusion]{basicmath} 
}{}
\usepackage{setspace}
\makeatletter
\@ifundefined{KOMAClassName}{
  \IfFileExists{parskip.sty}{%
    \usepackage{parskip}
  }{
    \setlength{\parindent}{0pt}
    \setlength{\parskip}{6pt plus 2pt minus 1pt}}
}{
  \KOMAoptions{parskip=half}}
\makeatother
\usepackage{longtable,booktabs,array}
\usepackage{calc} 
\usepackage{etoolbox}
\makeatletter
\patchcmd\longtable{\par}{\if@noskipsec\mbox{}\fi\par}{}{}
\makeatother
\IfFileExists{footnotehyper.sty}{\usepackage{footnotehyper}}{\usepackage{footnote}}
\makesavenoteenv{longtable}
\providecommand{\tightlist}{%
  \setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}}
\newcommand{\seriesname}{The Mathematics of Relational Organisation}
\newcommand{\bookpart}{Volume II}
\newcommand{\serieslabel}{The Mathematics of Relational Organisation}
\newcommand{\bookauthor}{Serdar Yaman}
\newcommand{\bookdate}{Review edition   /   December 2026}
\newcommand{\bookorcid}{0009-0005-8060-5126}
\newcommand{\bookdoi}{10.5281/zenodo.25186545}
\newcommand{\bookshort}{Distinctions in Relation}
\newcommand{\bookdisplay}{Distinctions in Relation}
\newcommand{\booksubtitle}{Reference Cost, Correlations, and Intrinsic Flows in Finite-Dimensional Operator Algebras}
\newcommand{\bookfocus}{4}
\usepackage{amsmath,amssymb,amsthm,fancyhdr,tikz,etoolbox}
\usetikzlibrary{calc}
\definecolor{ink}{HTML}{142F46}
\definecolor{accent}{HTML}{00685D}
\definecolor{brick}{HTML}{A04626}
\definecolor{blueink}{HTML}{245D91}
\definecolor{ruleink}{HTML}{98B6B4}
\definecolor{mid}{HTML}{ACD9CD}
\definecolor{light}{HTML}{E9F4F2}
\usetikzlibrary{arrows.meta}
\tikzset{
  disc/.style={circle,draw=accent,fill=white,text=accent,inner sep=0pt,minimum size=10mm,font=\bfseries},
  wire/.style={color=ink,line width=.55pt,>={Stealth[length=2mm]}},
  gridline/.style={color=ruleink,line width=.37pt},
  curve/.style={color=accent,line width=1.25pt,line cap=round,line join=round},
  lead/.style={text=ink,font=\sffamily\bfseries\small},
  platecap/.style={text=accent,font=\sffamily\bfseries\scriptsize},
  note/.style={text=ink,font=\sffamily\small},
  state/.style={fill=white,line width=.8pt,rounded corners=1mm,font=\sffamily\bfseries\small,minimum width=16mm,minimum height=9mm}
}

\renewcommand{\headrule}{\hbox to\headwidth{\color{ruleink}\leaders\hrule height .4pt\hfill}}
\allowdisplaybreaks
\AtBeginEnvironment{longtable}{\small}
\makeatletter
\renewcommand{\section}{\@startsection{section}{1}{0pt}{-17pt plus -2pt minus -1pt}
  {6pt}{\normalfont\Large\sffamily\bfseries\color{ink}}}
\renewcommand{\subsection}{\@startsection{subsection}{2}{0pt}{-13pt}
  {4pt}{\normalfont\large\sffamily\bfseries\color{accent}}}
\renewcommand{\subsubsection}{\@startsection{subsubsection}{3}{0pt}{-11pt}
  {3pt}{\normalfont\normalsize\sffamily\bfseries\color{ink}}}
\let\bookcontents\tableofcontents
\renewcommand{\tableofcontents}{{\small\setlength{\parskip}{0pt}%
  \ifdefstring{\bookpart}{Volume II}{\setstretch{0.93}}{\setstretch{0.96}}%
  \bookcontents}\clearpage}
\makeatother
\newcommand{\roomfor}[1]{\par\penalty0\vskip0pt\relax
  \ifdim\dimexpr\pagegoal-\pagetotal\relax<#1\relax\newpage\fi}
\newcommand{\bookfigure}[2]{\par\addvspace{6pt}\noindent
  \begin{minipage}{\linewidth}
    \centering
    \begin{tikzpicture}[x=1mm,y=1mm]
      \path[use as bounding box] (0,0) rectangle (160,68);
      #1
    \end{tikzpicture}\par
    \vspace{3pt}\raggedright\small\color{ink}#2
    \vspace{5pt}\par{\color{ruleink}\hrule height .4pt}
  \end{minipage}\par\addvspace{6pt}}
\providecommand{\Needspace}[1]{\roomfor{#1}}
\usepackage{bookmark}
\IfFileExists{xurl.sty}{\usepackage{xurl}}{} 
\hypersetup{
  pdftitle={Distinctions in Relation},
  pdfauthor={Serdar Yaman},
  colorlinks=true,
  linkcolor={accent},
  filecolor={Maroon},
  citecolor={accent},
  urlcolor={accent},
  pdfcreator={LaTeX via pandoc}}

\ifXeTeX

\fi
\ifPDFTeX
\pdftrailerid{}
\pdftrailer{/ID [ <63837d215023adbccb974b664dbd3349> <63837d215023adbccb974b664dbd3349> ]}
\fi
\ifLuaTeX
\pdfvariable trailerid {[ <63837d215023adbccb974b664dbd3349> <63837d215023adbccb974b664dbd3349> ]}
\fi

\author{}
\date{}

\begin{document}

\thispagestyle{empty}
\begin{tikzpicture}[remember picture,overlay]
\begin{scope}[shift={(current page.south west)},x=1mm,y=1mm]
\fill[ink] (0,0) rectangle (210,297);
\fill[mid] (25,264) rectangle (185,264.4);
\fill[white] (25,25) rectangle (185,25.2);
\clip (0,52) rectangle (210,159);
\foreach \k in {0,...,22} {
  \pgfmathsetmacro{\h}{(\k-11)*3.3}
  \draw[line width=.35pt,color=mid!70!ink]
     (-5,101+\h) .. controls (40,102+\h*1.45) and (46,103-\h) .. (85,101-\h*.46)
     .. controls (126,99+\h*.22) and (145,96+\h*1.55) .. (215,104+\h*.47);
}
\foreach \a in {0,...,9}{
  \pgfmathsetmacro{\b}{62+\a*8.8}
  \draw[color=white!52!ink,line width=.35pt] (85,101) -- (155,\b);
  \draw[fill=ink,draw=mid] (155,\b) circle (.9);
}
\draw[mid,line width=.4pt] (85,56) -- (85,146);
\draw[white,line width=.65pt] (85,101) circle (7);
\fill[white] (85,101) circle (1.85);
\fill[orange!75!white] (155,62+\bookfocus*8.8) circle (2);
\end{scope}
\end{tikzpicture}
\vspace*{2mm}
{\color{mid}\sffamily\bfseries\small\serieslabel\hfill\MakeUppercase{\bookpart}\par}
\vspace*{20mm}
{\raggedright\color{white}\fontsize{34}{39}\selectfont\bfseries\bookdisplay\par}
\vspace*{6mm}
{\raggedright\color{mid}\fontsize{17}{22}\selectfont\itshape\booksubtitle\par}
\vfill
{\color{white}\sffamily\large\bfseries\bookauthor\hfill
\normalsize\mdseries\bookdate\par}
\vspace*{1mm}
{\sffamily\footnotesize
\href{https://orcid.org/\bookorcid}{\textcolor{mid}{ORCID \bookorcid}}%
\ifdefempty{\bookdoi}{}{\hfill\href{https://doi.org/\bookdoi}{\textcolor{mid}{DOI \bookdoi}}}\par}
\vspace*{1mm}
{\color{white}\sffamily\footnotesize © 2026 Serdar Yaman. All rights reserved.\par}
\vspace*{7mm}
\clearpage

{
\setcounter{tocdepth}{2}
\tableofcontents
}
\setstretch{1.10}
\roomfor{146pt}
\section{Abstract}\label{abstract}

Which features of a finite system can be inferred from a restricted set of tests? We represent the tests by projections in a finite-dimensional complex matrix algebra. We give each minimal projection trace one and define cost as relative entropy to the resulting uniform reference. For prescribed readings on a subalgebra, the trace-preserving conditional expectation yields the unique least-cost extension.

For three nested algebras we characterise exactly when the excess costs above the least-cost extensions add for every state. The trace of an intermediate minimal projection in the largest algebra must be constant on each connected component of the lower inclusion graph. A related criterion determines when a unitary can raise the cost seen at an interface from an initially least-cost extension.

For two commuting families of tests we identify the least pair of subalgebras whose trace-preserving projections preserve every joint reading. The round-trip operator is monotone in the KMS order under enlargement of the receiving algebra. The logarithmic flow of a selected family has a unique global solution on every finite stage, including for singular states.

A change of state can leave a fixed set of tests unchanged. We characterise which conditional probabilities those tests determine at a given record and which they determine for every record. For a pure state on a full matrix stage, we also characterise when the full commutant can identify each of \(N\ge2\) cyclic counter values with certainty given that one of them occurs. This requires at least \(2N-1\) distinct positive eigenvalues in one block, and the bound is sharp. Each receiver label also occurs with positive probability outside the list. We give sharp bounds on the probability of the value given its label and on the probability that any listed value occurs. A Lean 4 companion verifies the results specified in the formal verification section.

\textbf{Keywords:} finite-dimensional \(^*\)-algebras, conditional expectation, relative entropy, Bratteli diagrams, noncommutative correlations, modular flows, finite counters.

\textbf{MSC 2020:} 46L05, 46L51, 46L53, 15A60, 15B48, 94A17, 62B10.

\roomfor{146pt}
\section{1. Introduction}\label{introduction}

\roomfor{100pt}
\subsection{1.1 Which questions do two bits answer?}\label{which-questions-do-two-bits-answer}

Two observers each report a fair bit. How often do their bits agree? The answer depends on a reading that neither report supplies.

Binary distinctions specify which alternatives can be tested. Their algebra specifies how tests can be combined. A state assigns expectations to those combinations. Three questions guide the construction.

\begin{enumerate}
\tightlist
\item
  Given the statistics on a specified interface, which global descriptions are compatible with them, and which has the least reference cost?
\item
  Given two commuting families and their joint state, which correlations survive passage from one family to the other and back?
\item
  When a local generator changes that joint state, which readings can register the change?
\end{enumerate}

An elementary instance starts with a finite nonempty set \(X\) of admitted configurations, Boolean predicates \(b:X\to\{0,1\}\), and weights \(p_x\ge0\) with \(\sum_{x\in X}p_x=1\). The algebra \(\mathbb C^X\) of functions on \(X\) is represented by diagonal matrices. A predicate becomes the orthogonal projection \(P_b=\operatorname{diag}(b(x))\), and the state reads it as \(\omega(P_b)=\sum_x p_x b(x)\). It is a nontrivial test when both Boolean values occur somewhere in \(X\), even if one alternative has zero state weight.

A family of predicates groups configurations that give the same answers into partition cells; its algebra consists of functions constant on those cells, and restriction retains their total probabilities. The intrinsic own trace counts each partition cell once, independently of how many configurations lie in it. Theorem 5.3 identifies the resulting restrictions, reference costs, reconstruction, conditional maps and correlations with their finite-probability counterparts.

For example, admit all four two-bit configurations \(X=\{00,01,10,11\}\) and give each listed record equal empirical weight. The records \(00,00,11,11\) assign probability \(1/2\) to each of \(00\) and \(11\), while both individual bits are uniform. Their joint entropy is \(\log 2\), their joint reference cost is \(\log 4-\log 2=\log 2\), and their mutual information is \(\log 2\): one bit of correlation. The records \(00,01,10,11\) instead give the uniform joint state, with zero joint cost and zero mutual information. In this commutative example one bit corresponds to \(\log 2\) in the manuscript's natural-logarithmic units. Restricting the first example's entire stage to \(\{00,11\}\) would reduce its reference capacity to \(\log 2\) and its joint cost to zero. Missing observations do not establish impossible configurations.

\bookfigure{%
\foreach \off/\title in {0/Matching words,81/All four words}{
 \begin{scope}[xshift=\off mm]
 \node[lead] at (39,60) {\title};
 \node[platecap] at (37,52) {SECOND BIT};
 \node[platecap,rotate=90] at (6,27) {FIRST BIT};
 \foreach \a in {0,1}{
  \node[note] at (26+22*\a,45) {\a};
  \node[note] at (12,34-15*\a) {\a};
  \node[note] at (66,34-15*\a) {$1/2$};
  \node[note] at (26+22*\a,6) {$1/2$};
  \foreach \b in {0,1}{
    \ifnum\off>0 \def\bg{mid}\def\fg{ink}\def\val{1/4}
    \else \ifnum\a=\b \def\bg{accent}\def\fg{white}\def\val{1/2}
    \else \def\bg{light}\def\fg{ink}\def\val{0}\fi\fi
    \fill[\bg] (16+22*\a,27.2-15*\b) rectangle (36+22*\a,40.8-15*\b);
    \node[text=\fg] at (26+22*\a,34-15*\b) {$\val$};
  }
 }
 \end{scope}
}
}{\emph{Figure II.1. Each bit separately is uniform. The probability of a match is one in the first table and one half in the second. Each cell shows the probability of its word.}}

The two datasets agree on the expected number of ones per word, which is one. They disagree on the probability that the bits match. Thus a pair of marginal tables can determine one prediction exactly while leaving another open. Proposition 6.27 gives a general test for this distinction, including predictions conditioned on an event of positive probability.

\textbf{From histories to states.} In Volume I, two histories can end in the same present and give different answers to the question ``Was this a return?'' Here two states can agree on every available test and disagree on a joint event. In both settings the test for determination is to compare all possibilities consistent with the record. This volume starts independently with an algebra and a state. It also asks when a second family inside the system can register the distinction for itself.

This elementary sector already has nontrivial conditional and reconstruction maps, although every intrinsic conjugation flow on its commutative stage is stationary (Theorem 5.3(g)). Those maps must not be identified with intrinsic evolution. Ordinary binary records alone determine neither noncommuting operators nor an actual evolution law. General projection tests have binary outcomes, but their matrix entries need not be binary; the diagonal Boolean construction is a special case of the broader matrix setting. Binary data do not impose mathematical purity on the state.

Part I develops the reference and correlation calculus for general states. Part II constructs native flows, activity tests and local joint dynamics on every finite stage, then studies the full-matrix and pure-state specialisations used for receiving-side duality and exclusion. A boundary is fixed when two admissible conditions are compared. These conditions can arise by conditioning on two internal events of nonzero probability.

The criterion for reading uses only the two induced boundary distributions. A probability difference permits statistical discrimination. Perfect registration requires certain discrimination among the specified alternatives. For a counter, these alternatives are the states conditioned on its listed values.

For example, on two cells (\(M_2(\mathbb{C}) \otimes M_2(\mathbb{C})\)), the maximally correlated pure state \(\lvert\Phi^+\rangle\langle\Phi^+\rvert\) with \(\lvert\Phi^+\rangle = \frac{1}{\sqrt{2}}(\lvert 00\rangle + \lvert 11\rangle)\) and the uniform state \(I_4/4\) on their product have the same first-cell restriction \(I_2/2\). The uniform product state is the unique least-cost lift of that restriction, whereas the pure state \(\lvert\Phi^+\rangle\langle\Phi^+\rvert\) has cost \(\log 4\). The reconstruction describes only the information supplied to the minimisation. A further constraint or a domain-specific state-selection rule is needed to identify the actual global state within the compatible set. Interpreting the flow parameter as a duration likewise requires a separate argument (§8.4).

\roomfor{100pt}
\subsection{1.2 What follows from each assumption?}\label{what-follows-from-each-assumption}

\begin{itemize}
\tightlist
\item
  \textbf{Reconstruction and loss of detail (§§2--3).} We assign trace one to each minimal projection. Theorem 2.6 gives a signed cost version of entropy grouping under binary continuity. Theorem 3.3 identifies the least-cost extension of a restriction and the exact excess cost of any competitor. When a description is simplified twice, one intermediate alternative can represent more underlying alternatives than another. We call this multiplicity its \emph{room}. Theorem 3.4 shows that the two excess costs add for every state exactly when intermediate rooms agree within each component of the lower inclusion graph. Theorem 3.6 gives a separate component test for whether the interface cost can increase under a unitary starting from zero excess cost. Examples 3.5 and 3.7 show how these conditions differ.
\item
  \textbf{Joint readings (§4).} For two commuting algebras, Corollary 4.3 identifies the least pair of subalgebras whose trace-preserving projections retain every joint reading. The inherited traces matter. The normalised maps in Definition 4.5 compare the two families in both directions. With the first family fixed, enlarging the other cannot decrease the round-trip quadratic form on any input or any ordered eigenvalue (Theorem 4.8). The trace of the round trip minus one is a known correlation measure. It is smooth at fixed marginal ranks but can jump when rank drops. Theorem 4.9 bounds the effect of replacing the receiving weights by a uniform distribution on their support.
\item
  \textbf{Displacement (§5).} Finite cost decompositions include singular reference densities. Relative entropy splits into a divergence of registered spectral weights and a finite residual divergence, with the state and spectral-weight divergences infinite together on support violation. At a faithful local density, a path differentiable there has second-order coefficient equal to half the BKM metric. The commutative specialisation yields conditional kernels, a reversible round trip, and Pearson's \(\chi^2\). Conjugation by a unitary in a commutative stage fixes each element. The stage can still register differences between admissible states.
\item
  \textbf{Change and registration (§6).} What singles out a logarithmic generator on a matrix factor (Theorem 6.4)? Once a rule is fixed, which trajectory follows (Theorem 6.5)? The family's own readings stay fixed even when the stage changes. For a counter a receiver may correctly identify each listed value and still report that label when no listed value occurred. Proposition 6.23 explains why. Corollary 6.24 and Proposition 6.25 give sharp bounds on the required spectrum and the two directions of inference.
\item
  \textbf{Prediction (§6.5).} Proposition 6.27 distinguishes a single record from all records. At a given record, support alone may fix an answer. Across all records a nonconstant conditional probability requires recovery of both linear readings. Propositions 6.28 and 6.29 bound the remaining uncertainty and the capacity needed to decode a history.
\item
  \textbf{Composition and limits (§§7--8).} For commuting families, the number of joint alternatives can be smaller than the product of the individual sizes. Theorem 7.2 retains the resulting correction. Theorem 7.4 gives local joint dynamics when the participating densities are faithful. Theorems 8.1 and 8.2 specify two limits of selection by symmetry. A covariantly chosen self-adjoint generator depending on the state alone fixes that state. A pure state and one composite factor alone admit no covariant choice of a tensor cut of prescribed nontrivial sizes.
\end{itemize}

Each numbered result has a written argument. The formal verification section identifies the statements also checked in Lean, the hypotheses used there and the steps that remain analytical.

\roomfor{100pt}
\subsection{1.3 Relation to earlier work}\label{relation-to-earlier-work}

Section 2 treats the double commutant property~\textcolor{accent}{\mbox{\cite{bib-1}}} and the finite-dimensional structure theorem~\textcolor{accent}{\mbox{\cite[Theorem C.163]{bib-2}}}. We use Umegaki's tracial conditional expectation~\textcolor{accent}{\mbox{\cite{bib-3}}} and relative entropy~\textcolor{accent}{\mbox{\cite{bib-4}}}. Takesaki~\textcolor{accent}{\mbox{\cite{bib-5}}} treats expectations preserving a given faithful normal state. Bratteli's inclusion matrices~\textcolor{accent}{\mbox{\cite{bib-6}}} record the multiplicities needed in §3.

Shannon~\textcolor{accent}{\mbox{\cite[Theorem 2]{bib-7}}} characterises entropy through successive choices. Faddeev~\textcolor{accent}{\mbox{\cite[§1]{bib-8}}} requires continuity only on the binary simplex. Baez, Fritz and Leinster~\textcolor{accent}{\mbox{\cite{bib-9}}} give a related characterisation in terms of information loss. After (2.9) we reduce our splitting law to Faddeev's grouping law. The direct proof of Theorem 2.6 treats arbitrary real scales, including zero, and is formalised in Lean. Spencer-Brown~\textcolor{accent}{\mbox{\cite{bib-10}}} motivates the terminology of distinctions. Here a binary distinction is represented by a self-adjoint involution in the chosen algebra.

The proofs use Lieb's concavity theorem~\textcolor{accent}{\mbox{\cite{bib-11}}}, strong subadditivity~\textcolor{accent}{\mbox{\cite{bib-12}}}, relative-entropy data processing \mbox{\cite{bib-13,bib-14}} and the Araki--Lieb inequality~\textcolor{accent}{\mbox{\cite{bib-15}}}. For equality in strong subadditivity, we use Ruskai's logarithmic criterion~\textcolor{accent}{\mbox{\cite{bib-16}}} for faithful densities and the decomposition of Hayden, Jozsa, Petz and Winter~\textcolor{accent}{\mbox{\cite{bib-17}}} for arbitrary densities. The entropy-of-mixing bound~\textcolor{accent}{\mbox{\cite[Theorem 11.10]{bib-18}}} limits the entropy increase of an ensemble. Holevo~\textcolor{accent}{\mbox{\cite{bib-19}}} bounds the information accessible by decoding that ensemble. For distinguishability we use classical Pinsker bounds~\textcolor{accent}{\mbox{\cite{bib-20}}}, their matrix counterpart~\textcolor{accent}{\mbox{\cite[Theorem 5.38]{bib-21}}} and Audenaert's continuity estimate~\textcolor{accent}{\mbox{\cite{bib-22}}}. We express entropy bounds in natural logarithms throughout. For separated spectral intervals we use the Davis--Kahan theorem~\textcolor{accent}{\mbox{\cite{bib-23}}}.

The Schwarz inequalities of Kadison~\textcolor{accent}{\mbox{\cite{bib-24}}} and Choi~\textcolor{accent}{\mbox{\cite{bib-25}}} provide context for (4.10), which uses multiplication in the opposite algebra. Related constructions include generalised conditional expectations~\textcolor{accent}{\mbox{\cite{bib-26}}}, sufficiency of channels~\textcolor{accent}{\mbox{\cite{bib-27}}} and the conditional states of Leifer and Spekkens~\textcolor{accent}{\mbox{\cite{bib-28}}}. For commuting families the multiplication map \(A\otimes B\mapsto AB\) induces a joint density \(\widehat\rho\) on the abstract tensor product.

With \(\sigma=h_S\otimes h_U\), (4.16) identifies \(\log(1+\eta)\) with the order-two sandwiched Rényi divergence~\textcolor{accent}{\mbox{\cite{bib-29}}} and \(\eta\) with the \(\alpha=1/2\) member of the quantum \(\chi^2\) family of Temme et al.~\textcolor{accent}{\mbox{\cite[Eq. (7)]{bib-30}}}. Temme et al.~prove contraction of the associated metric under channels~\textcolor{accent}{\mbox{\cite[Theorem 4]{bib-30}}}.

Theorem 4.8 compares the entire round trip under inclusion of receiving algebras. Delgosha and Beigi~\textcolor{accent}{\mbox{\cite[Eq. (17), Lemma 9 and Eq. (32)]{bib-31}}} use the same normalised joint operator at \(p=q=2\). Their channel contraction also gives a route to the order comparison, as explained after (4.16).

In the classical case the largest singular value on centred functions gives the maximal correlation of Hirschfeld, Gebelein and Rényi \mbox{\cite{bib-32,bib-33,bib-34}}. The fixed algebra consists of functions of the Gács--Körner common variable~\textcolor{accent}{\mbox{\cite{bib-35}}}. The squared singular values on the centred spaces give the principal inertia components~\textcolor{accent}{\mbox{\cite{bib-36}}}.

Csiszár gives a projection inequality and a sufficient condition for equality in the classical setting~\textcolor{accent}{\mbox{\cite[Theorem 2.2]{bib-37}}}. The projection identity in §3 is the tracial case of the conditional-expectation formula in Petz~\textcolor{accent}{\mbox{\cite[§9.2, Eq. (9.11)]{bib-38}}}. The Fisher metric belongs to classical information geometry \mbox{\cite{bib-39,bib-40}}. Morozova and Chentsov~\textcolor{accent}{\mbox{\cite{bib-41}}} and Petz~\textcolor{accent}{\mbox{\cite{bib-42}}} study monotone metrics on matrix spaces. The quadratic coefficient in §5 is half the Bogoliubov--Kubo--Mori metric~\textcolor{accent}{\mbox{\cite[Example 1]{bib-43}}}. Theorem 5.2 derives this factor by Taylor expansion.

On the support of a density the operator action is the modular automorphism group~\textcolor{accent}{\mbox{\cite{bib-44}}}. Connes and Rovelli~\textcolor{accent}{\mbox{\cite{bib-45}}} discuss its interpretation in terms of time, and Page and Wootters~\textcolor{accent}{\mbox{\cite{bib-46}}} study dynamics conditioned on internal readings. For pure states on tensor factors, the state update of Definition 6.1 agrees with the instantaneous modular flow of Li, Lin, McGreevy and Shi~\textcolor{accent}{\mbox{\cite[§4]{bib-47}}}. They recompute the reduced density at each step and establish the complementary-side identity and commutation for nested regions. Here we formulate the update for included algebras on finite stages, prove uniqueness for the specified equation of readings, and determine which fixed interfaces detect change.

The overlap rate in Theorem 7.7 is the modular commutator of Kim, Shi, Kato and Albert~\textcolor{accent}{\mbox{\cite{bib-48}}}, who prove its vanishing at zero conditional mutual information. The compression and recovery arguments in Theorems 7.10 and 7.12 are related to quantum error correction \mbox{\cite{bib-49,bib-50}} and the information--disturbance tradeoff~\textcolor{accent}{\mbox{\cite{bib-51}}}.

In swap coordinates the first information bound in Theorem 7.13 is the two-particle case of Carlen, Lieb and Reuvers~\textcolor{accent}{\mbox{\cite[Theorem 2.2]{bib-52}}}. We give a binary-test proof for normalised exchanges and compute the exact gap by conditioning the product density on the antisymmetric sector. The equality calculation concerns the pair density. Theorems 7.14, 7.16 and 7.17 concern the occupation bound~\textcolor{accent}{\mbox{\cite{bib-53}}}, the no-cloning argument~\textcolor{accent}{\mbox{\cite{bib-54}}} and the skew-symmetric normal form~\textcolor{accent}{\mbox{\cite{bib-55}}}.

Theorem 8.1 uses the distribution of induced states~\textcolor{accent}{\mbox{\cite{bib-56}}}. Theorem 8.2 gives a symmetry obstruction related to the dependence of tensor factorisations on accessible operators \mbox{\cite{bib-57,bib-58}}.

\roomfor{100pt}
\subsection{1.4 Stage, state and reference conventions}\label{stage-state-and-reference-conventions}

The two assumptions below specify the mathematical setting and state notion. Reference normalisation and cost are then defined within that setting. Their characterisation is a separate theorem with explicit hypotheses; the stage and state assumptions alone do not select every convention used in the calculus. The labels A1--A2 do not assert a minimal independent axiom basis.

\textcolor{accent}{\textbf{Axiom A1 (Finite stage).}} A stage is a unital complex matrix algebra of finite matrix size, closed under conjugate transpose.

Thus \(\mathcal M\subseteq M_d(\mathbb C)\) for some finite \(d\ge1\): it contains the identity and is closed under complex linear combinations, multiplication and adjoints. It may be a proper subalgebra. By the finite-dimensional structure theorem~\textcolor{accent}{\mbox{\cite[Theorem C.163]{bib-2}}}, every finite-dimensional unital complex \(C^*\)-algebra has such a faithful representation; conversely, such a matrix subalgebra is a \(C^*\)-algebra with the inherited operator norm, since finite dimensionality makes it norm closed. This concrete presentation preserves the abstract mathematical class. It does not derive complex or noncommutative operator structure from binary data. Binary tests, their signed versions and family generation are defined in Definition 2.1. The reference trace in Definition 2.3 is intrinsic to the family algebra, independently of representation multiplicities.

\textcolor{accent}{\textbf{Axiom A2 (State).}} A state is a positive, normalised complex-linear functional on the stage.

Explicitly, \(\omega:\mathcal M\to\mathbb C\) obeys \(\omega(aA+bB)=a\omega(A)+b\omega(B)\) for complex \(a,b\), \(\omega(A^*A)\ge0\) for every \(A\in\mathcal M\), and \(\omega(1)=1\). Here \(\omega(A^*A)\) is required to be real and nonnegative. On the diagonal stage \(\mathbb C^X\), this is exactly an assignment of nonnegative weights \(p_x\) summing to one, with \(\omega(f)=\sum_xp_xf(x)\). The general condition retains linear readings of the whole algebra; it is not replaced by unconstrained probabilities for separate binary tests.

The structural inputs of a calculation are the stage, its state and the relevant included algebras. Generating tests are presentations of those algebras, retained when a statement concerns a particular test or sequence. Once the reference trace and these inputs are fixed, own densities, renderings, room factors and attention algebras are determined constructions, with their properties proved below; they are not separately selected data.

\textbf{Reference and cost conventions.} Definition 2.3 gives every minimal projection in the abstract family algebra trace one, including across different simple summands. This fixes \(n_S=\operatorname{tr}_S(1)\) and \(\beta_S=1/n_S\), and defines \(c_S=D_S(h_S\Vert\beta_S)=\log n_S-H_S\). Nonnegativity, symmetry, continuity and grouping are proved properties of this defined cost.

Theorem 2.6 separately characterises arbitrary symmetric splitting rules with continuity required only on the binary simplex as real scalar multiples of this cost; continuity in all larger dimensions follows. The calibration \(\widetilde c_2(1,0)=\log 2\) fixes the scale and derives nonnegativity. These conditions are hypotheses of that characterisation, not additional stage or state axioms.

The reference normalisation is an adopted convention; Remark 2.4 explains why invariance alone does not force it. Its role is nevertheless sector-specific: Corollary 4.7 proves that the normalised KMS comparison maps and their round trips do not depend on faithful trace reweighting when the state functional and family algebras are held fixed. Raw-slice attention, the reference blank and cost, and ambient native acts can still depend on that choice.

\begingroup\clubpenalty=10000

\textbf{Full-matrix representation of a state.} On \(M_d(\mathbb C)\), positivity and normalisation of the complex-linear functional imply the existence of a unique positive matrix \(\Omega\) with \(\operatorname{Tr}\Omega=1\) and \(\omega(A)=\operatorname{Tr}(\Omega A)\) for every \(A\).

To prove this, let \(E_{ij}\) be the matrix units and put \(\Omega_{ij}=\omega(E_{ji})\). Expanding \(A\) in matrix units gives \(\operatorname{Tr}(\Omega A)=\omega(A)\). For every vector \(v\), the quadratic form \(v^*\Omega v=\omega(vv^*)\) is real and nonnegative, so \(\Omega\) is positive semidefinite. Also \(\operatorname{Tr}\Omega=\omega(I)=1\). Testing the pairing against each \(E_{ji}\) proves uniqueness.

Conversely, a positive trace-one matrix defines a normalised positive functional: \(\operatorname{Tr}(\Omega A^*A)=\operatorname{Tr}((A\sqrt\Omega)^*(A\sqrt\Omega))\ge0\). Thus the density is a representation of the given functional, not additional state data. Positivity and normalisation remain separate requirements: twice the scalar trace is positive but has value \(2\) at the identity, whereas \(A\mapsto2A_{00}-A_{11}\) on \(M_2\) is normalised but negative on the second coordinate projection.

\par\endgroup

On a proper subalgebra a positive ambient representative always exists, although it need not be unique. Section 2.2 constructs one using the block frame of Theorem 2.2. Purity means extremality in the state space of the specified algebra. On a full matrix stage with its usual trace this is equivalent to \(\Omega=|\psi\rangle\langle\psi|\) for a unit vector \(\psi\). Theorem 6.11 characterises purity on a full matrix stage by asking what happens in every extension. General states, including mixed states and arbitrary finite probability distributions, remain admissible.

\roomfor{100pt}
\subsection{1.5 Notation and standing conventions}\label{notation-and-standing-conventions}

Every relative commutant uses its stated ambient algebra. A commutant within a proper stage need not equal the commutant within its containing full matrix algebra. Unitary frame decompositions and the ambient double-commutant theorem use the full matrix ambient algebra specified in Theorem 2.2; receiving-side results in Part II retain their explicit full-matrix and state hypotheses.

Throughout this manuscript, \(\log\) denotes the natural logarithm, with the standard continuous convention \(0 \log 0 = 0\). For a positive semidefinite operator \(H\) with spectral decomposition \(H = \sum_{\lambda > 0} \lambda \Pi_\lambda\), its support projection is \(p = \operatorname{supp}(H) = \sum_{\lambda > 0} \Pi_\lambda\); its functional calculus on support includes the pseudo-inverse \(H^+ = \sum_{\lambda > 0} \lambda^{-1} \Pi_\lambda\), pseudo-inverse square root \(H^{-1/2} = \sum_{\lambda > 0} \lambda^{-1/2} \Pi_\lambda\), quarter-root \(H^{-1/4} = \sum_{\lambda > 0} \lambda^{-1/4} \Pi_\lambda\), and support logarithm \(\log_+ H = \sum_{\lambda > 0} (\log \lambda) \Pi_\lambda\) (abbreviated \(\log H\) whenever paired against operators supported under \(p\), or explicitly written with support restriction where ambiguity could arise).

For an algebra \(\mathcal{A}\), \(U(\mathcal{A})\) denotes its unitary group, \(\mathcal{A}_+\) its cone of positive semidefinite elements, \(Z(\mathcal{A})\) its centre, and \(\mathcal{A}' = \{X \in \mathcal{M} : XA = AX \text{ for all } A \in \mathcal{A}\}\) its commutant in \(\mathcal{M}\).

We write \(\|X\| = \|X\|_{\mathrm{op}}\) for the operator norm, \(\|X\|_1 = \operatorname{Tr}\lvert X\rvert\) for the trace norm, \(T(\rho, \sigma) = \frac{1}{2}\|\rho - \sigma\|_1\) for trace distance, and \(H_{\mathrm{bin}}(x) = -x\log x - (1-x)\log(1-x)\) for the binary entropy on \([0,1]\). A consolidated glossary of all symbols appears in Appendix A.

\clearpage

\roomfor{146pt}
\section{Part I --- Universal Relational Calculus}\label{part-i-universal-relational-calculus}

Part I develops the complete structural calculus of finite distinction systems valid for \textbf{every} stage \(\mathcal{M}\) of A1---commutative or noncommutative---and \textbf{every} state \(\Omega\) on that stage.

\roomfor{146pt}
\section{2. Tests, local reference states and cost}\label{tests-local-reference-states-and-cost}

A yes-or-no test on a two-dimensional space can be repeated in two identical copies. The ambient rank then doubles. Has the observer gained another answer? The block decomposition separates the number of alternatives the tests distinguish from the number of copies on which they act. This distinction fixes which trace enters the cost.

\roomfor{100pt}
\subsection{2.1 From binary tests to matrix blocks}\label{from-binary-tests-to-matrix-blocks}

\roomfor{62pt}

\textcolor{accent}{\textbf{Definition 2.1 (Tests, families and cells).}} Let \(\mathcal{M} = M_d(\mathbb{C})\) (or a unital \(^*\)-subalgebra thereof).

\begin{enumerate}
\tightlist
\item
  A \textbf{binary test} is a nontrivial orthogonal projection \(P\in\mathcal M\), meaning \(P=P^*=P^2\) and \(P\notin\{0,1\}\), with alternatives \(P\) and \(1-P\). Its signed \textbf{distinction} is \(g=2P-1\): equivalently, a self-adjoint involution \(g\in\mathcal M\) with \(g=g^*\), \(g^2=1\), and \(g\ne\pm1\). The inverse is \(P=(1+g)/2\), and the two spectral projections \(P_\pm=(1\pm g)/2\) are nonzero complementary orthogonal projections. General projection tests need not have zero/one matrix entries.
\item
  A \textbf{family} \(S\) is a set of distinctions in \(\mathcal{M}\). Its \textbf{inside} \(\mathcal{A}_S \subseteq \mathcal{M}\) is the unital \(^*\)-subalgebra generated by \(S\) (linear combinations of finite products of elements of \(S\), together with \(1\)). Its \textbf{outside} is the commutant \(\mathcal{A}_S' = \{X \in \mathcal{M} : XA = AX \text{ for all } A \in \mathcal{A}_S\}\).
\item
  Two families \(S\) and \(U\) are \textbf{outside one another} (or \textbf{commuting}) if \(\mathcal{A}_U \subseteq \mathcal{A}_S'\) (equivalently \(\mathcal{A}_S \subseteq \mathcal{A}_U'\)). Family \(U\) is \textbf{within} \(S\) (or \textbf{coarser} than \(S\)) if \(\mathcal{A}_U \subseteq \mathcal{A}_S\). Two families \textbf{stand across} one another if neither is outside nor within the other.
\item
  A \textbf{cell} is a unital \(^*\)-subalgebra isomorphic to \(M_2(\mathbb{C})\).
\end{enumerate}

The projection and signed conventions are exactly equivalent. If \(P=P^*=P^2\), then \(g=2P-1\) is self-adjoint and \(g^2=4P^2-4P+1=1\). Conversely, if \(g=g^*\) and \(g^2=1\), then \(P=(1+g)/2\) is self-adjoint and \(P^2=P\). The two affine formulas are inverse, and \(P=0,1\) corresponds exactly to \(g=-1,1\), respectively. Moreover, each of \(P\) and \(g\) belongs to a given unital complex \(^*\)-subalgebra if and only if the other does. Thus a family of binary tests and its signed distinctions generate the same inside. We retain signed notation in the existing formulas. For Boolean predicates on a common finite configuration set, products of the event projections or their complements give the indicators of joint answer cells; their linear span is exactly the algebra of functions constant on the induced partition.

Every unital \(^*\)-subalgebra \(\mathcal{A} \subseteq M_d(\mathbb{C})\) is generated as a \(^*\)-algebra by its distinctions: every element splits into self-adjoint and skew-adjoint parts, every self-adjoint element is a linear combination of its spectral projections, and every projection \(P \notin \{0,1\}\) satisfies \(P = \frac{1}{2}(1 + g)\) for the distinction \(g = 2P - 1\). Consequently, \(S\mapsto\mathcal A_S\) is surjective. It becomes a bijection after identifying families that generate the same algebra. For example, \(\{g\}\) and \(\{-g\}\) have the same inside.

\roomfor{62pt}

\textcolor{accent}{\textbf{Theorem 2.2 (Matrix blocks, commutants and cells).}} \emph{Let \(\mathcal{A} \subseteq M_d(\mathbb{C})\) be a unital \(^*\)-subalgebra. Throughout this theorem the commutant is taken in \(M_d(\mathbb C)\). The identification of this commutant with the outside of a family applies on a full matrix stage.}

\emph{(a) (Wedderburn--Artin unitary frame.) Let \(z_1, \dots, z_r\) be the minimal nonzero projections of the centre \(Z(\mathcal{A})\) (the \textbf{blocks} of \(\mathcal{A}\)). Then \(\sum_{c=1}^r z_c = 1\), and there exist positive integers \(k_c, m_c\) with \(\sum_{c=1}^r k_c m_c = d\) and a unitary \(W \in U(M_d(\mathbb{C}))\) such that}

\[
W \mathcal{A} W^* = \bigoplus_{c=1}^r \big(M_{k_c}(\mathbb{C}) \otimes I_{m_c}\big), \qquad W \mathcal{A}' W^* = \bigoplus_{c=1}^r \big(I_{k_c} \otimes M_{m_c}(\mathbb{C})\big). \tag{2.1}
\]

\emph{(b) (Double commutant.) \((\mathcal{A}')' = \mathcal{A}\). In particular, a matrix \(X \in M_d(\mathbb{C})\) is fixed by conjugation \(gXg = X\) for every \(g \in S\) if and only if \(X \in \mathcal{A}_S'\), and the outside of the outside of \(S\) equals the inside \(\mathcal{A}_S\).}

\emph{(c) (Anticommuting distinctions generate a cell.) If \(g, h \in M_d(\mathbb{C})\) are distinctions satisfying \(gh = -hg\), then \(\operatorname{alg}(g, h) = \operatorname{span}\{1, g, h, gh\}\) is a one-block cell isomorphic to \(M_2(\mathbb{C})\), \(d\) is even, and there is a unitary \(W\) such that \(W \operatorname{alg}(g, h) W^* = M_2(\mathbb{C}) \otimes I_{d/2}\) and \(W \operatorname{alg}(g, h)' W^* = I_2 \otimes M_{d/2}(\mathbb{C})\).}

\emph{Proof.} \textbf{Finding the blocks (a).} Because \(\mathcal{A}\) is finite-dimensional and closed under adjoints, its centre \(Z(\mathcal{A})\) is a finite-dimensional commutative \(^*\)-algebra, hence spanned by its minimal nonzero orthogonal projections \(z_1, \dots, z_r\), which sum to \(1\). Fixing a block \(c\), the algebra \(\mathcal{A}_c = z_c \mathcal{A}\) is a finite-dimensional \(^*\)-algebra with trivial centre \(\mathbb{C} z_c\). Pick a maximal orthogonal family of minimal nonzero projections \(e_1, \dots, e_{k_c} \in \mathcal{A}_c\); their sum must equal \(z_c\) (otherwise \(z_c - \sum_i e_i\) would contain a further minimal projection).

\textbf{The ideal inside a block.} Every nonzero two-sided \(^*\)-ideal \(\mathcal{J}\) of a \(^*\)-subalgebra \(\mathcal{C} \subseteq M_d(\mathbb{C})\) has a unit \(f\), and \(f\) is a nonzero central projection of \(\mathcal{C}\). Indeed, for \(y \in \mathcal{J}\) the support projection of \(y^* y\) is a polynomial without constant term in \(y^* y\) and therefore lies in \(\mathcal{J}\); in particular \(\mathcal{J}\) contains a nonzero projection.

Let \(f \in \mathcal{J}\) be a projection of maximal rank. For \(x \in \mathcal{J}\) put \(y = x - xf \in \mathcal{J}\). Then \(y^* y = (1 - f) x^* x (1 - f)\), so its support projection \(q \in \mathcal{J}\) satisfies \(qf = 0\), and \(f + q \in \mathcal{J}\) is a projection of rank \(\operatorname{Tr}(f) + \operatorname{Tr}(q)\). Maximality gives \(q = 0\), hence \(x = xf\); applying this to \(x^* \in \mathcal{J}\) gives \(x = fx\). For \(a \in \mathcal{C}\) both \(af\) and \(fa\) lie in \(\mathcal{J}\), so \(af = f(af) = (fa)f = fa\).

\textbf{Constructing matrix units.} For any \(i, j\), the two-sided ideal \(\mathcal{A}_c e_j \mathcal{A}_c\) (the span of all products \(a e_j b\)) is a nonzero \(^*\)-ideal of \(\mathcal{A}_c\); its unit is a nonzero central projection of \(\mathcal{A}_c\), hence equals \(z_c\), so \(e_i = e_i z_c \in e_i \mathcal{A}_c e_j \mathcal{A}_c\) and therefore \(e_i \mathcal{A}_c e_j \ne \{0\}\).

Choose \(a \in \mathcal{A}_c\) with \(x = e_i a e_j \ne 0\). Then \(x^* x \in e_j \mathcal{A}_c e_j = \mathbb{C} e_j\) (by minimality of \(e_j\)), so \(x^* x = \alpha e_j\) with \(\alpha > 0\). Setting \(u_{ij} = \alpha^{-1/2} x\) gives partial isometries \(u_{ij} \in \mathcal{A}_c\) with \(u_{ij}^* u_{ij} = e_j\) and \(u_{ij} u_{ij}^* = e_i\).

Choosing \(e_{ij} = u_{i1} u_{j1}^*\) yields a full system of \(k_c \times k_c\) matrix units in \(\mathcal{A}_c\) satisfying \(e_{ij} e_{lp} = \delta_{jl} e_{ip}\), \(e_{ij}^* = e_{ji}\), and \(\sum_i e_{ii} = z_c\). Every \(A \in \mathcal{A}_c\) decomposes as \(A = \sum_{i,j} \lambda_{ij} e_{ij}\) where \(e_{1i} A e_{j1} = \lambda_{ij} e_{11}\), proving \(\mathcal{A}_c \cong M_{k_c}(\mathbb{C})\).

\textbf{Counting the copies.} Since \(e_{i1}\) maps \(\operatorname{ran}(e_{11})\) isometrically onto \(\operatorname{ran}(e_{ii})\), all minimal projections \(e_{ii}\) have the same ambient rank \(m_c = \operatorname{Tr}(e_{11})\). Choosing an orthonormal basis \(\{v_1, \dots, v_{m_c}\}\) of \(\operatorname{ran}(e_{11})\), the vectors \(\{e_{i1} v_\alpha : 1 \le i \le k_c,\, 1 \le \alpha \le m_c\}\) form an orthonormal basis of \(\operatorname{ran}(z_c)\) in which \(\mathcal{A}_c = M_{k_c}(\mathbb{C}) \otimes I_{m_c}\). Collecting these bases across \(c = 1, \dots, r\) yields the unitary \(W\) implementing the first identity of (2.1).

\textbf{The commutant.} An operator \(Y \in M_d(\mathbb{C})\) commutes with \(W \mathcal{A} W^*\) if and only if it preserves each block \(\operatorname{ran}(z_c)\) and commutes with all \(e_{ij} \otimes I_{m_c}\), which holds if and only if \(Y = \bigoplus_c (I_{k_c} \otimes Y_c)\) with \(Y_c \in M_{m_c}(\mathbb{C})\), giving the second identity of (2.1).

\textbf{Taking the commutant twice (b).} Applying the commutant computation of (a) to \(W \mathcal{A}' W^*\) immediately returns \(\bigoplus_c (M_{k_c}(\mathbb{C}) \otimes I_{m_c}) = W \mathcal{A} W^*\), so \((\mathcal{A}')' = \mathcal{A}\). For any distinction \(g\), \(gXg = X \iff gX = Xg\) since \(g^2 = 1\), and commuting with every \(g \in S\) is equivalent to commuting with the generated \(^*\)-subalgebra \(\mathcal{A}_S\).

\textbf{The two-level factor (c).} Since \(g^2 = h^2 = 1\) and \(gh = -hg\), every product of \(g\) and \(h\) reduces up to sign to one of \(1, g, h, gh\). Let \(P_\pm = \frac{1}{2}(1 \pm g)\). Since \(hg = -gh\), \(h P_+ = P_- h\), so \(h\) maps \(\operatorname{ran}(P_+)\) unitarily onto \(\operatorname{ran}(P_-)\). Thus both eigenspaces have equal dimension \(m\), giving \(d = 2m\). For any orthonormal basis \(\{e_1, \dots, e_m\}\) of \(\operatorname{ran}(P_+)\), the basis \(\{e_1, \dots, e_m, he_1, \dots, he_m\}\) puts \(g = \sigma_z \otimes I_m\) and \(h = \sigma_x \otimes I_m\), where \(\sigma_z = \operatorname{diag}(1,-1)\) and \(\sigma_x = \begin{pmatrix}0&1\\1&0\end{pmatrix}\). Their generated algebra is \(M_2(\mathbb{C}) \otimes I_m\) with commutant \(I_2 \otimes M_m(\mathbb{C})\). \(\square\)

On a general stage \(\mathcal M\subseteq M_d(\mathbb C)\), the relative commutant is \(\mathcal A^{\prime}\cap\mathcal M\), with the prime here denoting the full matrix commutant. Relative double commutation can enlarge \(\mathcal A\). For example, on \(\mathcal M=\mathbb C^2\) the outside of \(\mathbb C1\) and its second outside are both \(\mathbb C^2\).

\roomfor{100pt}
\subsection{2.2 Own trace, density and cost}\label{own-trace-density-and-cost}

\textbf{Representing a state on a proper stage.} Apply (2.1) to the stage \(\mathcal M\) itself. Every positive element has its positive square root in the stage, block by block. Hence A2 gives a nonnegative value on every positive element. Restrict \(\omega\) in this frame to the \(c\)th summand, with all other blocks zero. The matrix-unit argument of §1.4 gives a positive matrix \(d_c\) for this functional, now with \(\operatorname{Tr}d_c=\omega(z_c)\), possibly zero. The sum of these traces is one. Set

\[
W\Omega W^*=\bigoplus_c d_c\otimes\frac{I_{m_c}}{m_c}.
\]

This is positive of trace one. For \(WAW^*=\bigoplus_c A_c\otimes I_{m_c}\) the multiplicities cancel, giving \(\operatorname{Tr}(\Omega A)=\sum_c\operatorname{Tr}(d_c A_c)=\omega(A)\). Any positive extension gives the same pairings on each included family. This is all that (2.3) uses.

We use the intrinsic trace that assigns one to every minimal projection of a family algebra \(\mathcal{A}_S\). This convention ignores the multiplicities \(m_c\) with which that algebra is represented in a larger stage. Independence from those multiplicities alone does not determine the relative trace weights of different simple blocks, as Remark 2.4 explains.

In the frame (2.1), a minimal projection in block \(c\) has the form \(|\theta\rangle\langle\theta|\otimes I_{m_c}\) for a unit vector \(\theta\in\mathbb C^{k_c}\), extended by zero on other blocks. Its rank in the simple matrix factor is one, its rank on the ambient space is \(m_c\), and its own trace is one. We use \emph{minimal} for this intrinsic notion throughout.

\roomfor{62pt}

\textcolor{accent}{\textbf{Definition 2.3 (Own trace, own blank, own density, and own cost).}} Let \(S\) be a family with inside \(\mathcal{A}_S\) and unitary frame (2.1), with block sizes \(k_1, \dots, k_r\) and ambient multiplicities \(m_1, \dots, m_r\).

\begin{enumerate}
\tightlist
\item
  The \textbf{size} of \(S\) is \(n_S = \sum_{c=1}^r k_c\).
\item
  The \textbf{own trace} \(\operatorname{tr}_S : \mathcal{A}_S \to \mathbb{C}\) is the unique linear trace on \(\mathcal{A}_S\) assigning \(1\) to every minimal projection of \(\mathcal{A}_S\). In the frame (2.1), for \(A = \bigoplus_c (A_c \otimes I_{m_c}) \in \mathcal{A}_S\),
\end{enumerate}

\[
\operatorname{tr}_S(A) = \sum_{c=1}^r \operatorname{Tr}_{k_c}(A_c) = \sum_{c=1}^r \frac{1}{m_c} \operatorname{Tr}(z_c A). \tag{2.2}
\]

\begin{enumerate}
\setcounter{enumi}{2}
\tightlist
\item
  The \textbf{own blank} of \(S\) is the uniform internal density \(\beta_S = \frac{1}{n_S} 1 \in \mathcal{A}_S\), which satisfies \(\operatorname{tr}_S(\beta_S) = 1\) and assigns equal weight \(1/n_S\) to every minimal projection of \(\mathcal{A}_S\).
\item
  For any state \(\Omega\) on \(\mathcal{M}\), the \textbf{own density} of \(S\) in \(\Omega\) is the unique element \(h_S = h_S(\Omega) \in \mathcal{A}_S\) satisfying
\end{enumerate}

\[
\operatorname{tr}_S(h_S A) = \operatorname{Tr}(\Omega A) \qquad \text{for all } A \in \mathcal{A}_S. \tag{2.3}
\]

In the frame (2.1), writing \(\rho_c = \operatorname{Tr}_{m_c}(z_c \Omega z_c) \in M_{k_c}(\mathbb{C})_+\) for the partial trace over the multiplicity factor, \(h_S = \bigoplus_c (\rho_c \otimes I_{m_c})\). The eigenvalues of \(\bigoplus_c \rho_c\) (counted with multiplicity in \(\operatorname{tr}_S\), totaling \(n_S\) nonnegative numbers summing to \(1\)) are the \textbf{own weights} of \(S\). 5. For two densities \(h, k \in (\mathcal{A}_S)_+\) with \(\operatorname{tr}_S(h) = \operatorname{tr}_S(k) = 1\) and \(\operatorname{supp}(h) \le \operatorname{supp}(k)\), we evaluate Umegaki's relative entropy~\textcolor{accent}{\mbox{\cite{bib-4}}} with the own trace to obtain the \textbf{own relative entropy}

\[
D_S(h \Vert k) = \operatorname{tr}_S\big(h (\log h - \log k)\big). \tag{2.4}
\]

\vbox\bgroup

The \textbf{own entropy} of \(S\) is \(H_S(\Omega) = -\operatorname{tr}_S(h_S \log h_S)\), and the \textbf{own cost} (or \textbf{local reference cost}) of \(S\) is

\[
c_S(\Omega) = D_S(h_S \Vert \beta_S) = \log n_S - H_S(\Omega). \tag{2.5}
\]

\par\egroup

\roomfor{62pt}

\textcolor{accent}{\textbf{Remark 2.4 (Multi-block normalisation convention).}} On a one-block family \(\mathcal{A}_S \cong M_k(\mathbb{C}) \otimes I_m\), the trace is unique up to scale and \(\operatorname{tr}_S\) is the standard matrix trace on \(M_k(\mathbb{C})\). On a multi-block family \(\mathcal{A}_S \cong \bigoplus_{c=1}^r (M_{k_c}(\mathbb{C}) \otimes I_{m_c})\), there is an \(r\)-parameter family of faithful traces \(\sum_c w_c \operatorname{Tr}_{k_c}(A_c)\) (\(w_c > 0\)). Assigning \(1\) to every minimal projection fixes every \(w_c=1\). This is the convention in Definition 2.3. Embedding independence and invariance under all \(^*\)-automorphisms allow other traces.

For example, on \(\mathbb C\oplus M_2(\mathbb C)\) the rule \(a\oplus B\mapsto a+2\operatorname{Tr}(B)\) is the trace of the left regular representation. Its normalised sector masses are \((1/5,4/5)\), whereas the own blank gives \((1/3,2/3)\). Section 3 tracks the exact discrepancy whenever \(\operatorname{tr}_S\) differs from an ambient trace via the room operator \(\mu\).

\roomfor{62pt}

\textcolor{accent}{\textbf{Proposition 2.5 (Existence, support, extrema, and covariance of local reference states).}} \emph{Let \(S\) be a family on \(\mathcal{M}\) and \(\Omega\) any state on \(\mathcal{M}\).}

\emph{(a) (Existence and uniqueness.) The own density \(h_S \in \mathcal{A}_S\) exists uniquely, satisfies \(h_S \ge 0\) and \(\operatorname{tr}_S(h_S) = 1\), and depends on \(S\) and \(\Omega\) solely through \(\mathcal{A}_S\) and the restriction \(\omega|_{\mathcal{A}_S}\).}

\emph{(b) (Support faithfulness.) Let \(\{\Pi_j\}\) be the spectral projections of \(h_S\) with distinct eigenvalues \(\lambda_j\) (\(\Pi_0\) for \(\lambda_0 = 0\) if present). Then \(\operatorname{Tr}(\Omega \Pi_j) = \lambda_j \operatorname{tr}_S(\Pi_j)\) for every \(j\). In particular, \(\Pi_0 \Omega = \Omega \Pi_0 = 0\), and for every \(A \in \mathcal{A}_S\) with \(\Pi_j A \Pi_j = A\), \(\operatorname{Tr}(\Omega A) = \lambda_j \operatorname{tr}_S(A)\).}

\emph{(c) (Extremal bounds.) \(0 \le c_S(\Omega) \le \log n_S\). Equality \(c_S(\Omega) = 0\) holds if and only if \(h_S = \beta_S\) (the \textbf{blank end}), and equality \(c_S(\Omega) = \log n_S\) holds if and only if \(h_S\) is a minimal projection of \(\mathcal{A}_S\) (the \textbf{sharp end}).}

\emph{(d) (Unitary covariance.) For every \(u \in U(\mathcal{M})\), the moved family \(uSu^*\) has inside \(u \mathcal{A}_S u^*\), own trace \(\operatorname{tr}_{uSu^*}(uAu^*) = \operatorname{tr}_S(A)\), own density \(h_{uSu^*}(u\Omega u^*) = u h_S(\Omega) u^*\), identical own weights, and \(c_{uSu^*}(u\Omega u^*) = c_S(\Omega)\). In particular, for any \(u \in U(\mathcal{A}_S)\), \(h_S(u\Omega u^*) = u h_S(\Omega) u^*\) and \(c_S(u\Omega u^*) = c_S(\Omega)\).}

\emph{Proof.} (a) In the frame (2.1), \(h_S = \bigoplus_c (\rho_c \otimes I_{m_c})\) with \(\rho_c = \operatorname{Tr}_{m_c}(z_c \Omega z_c) \ge 0\) satisfies \(\operatorname{tr}_S(h_S A) = \sum_c \operatorname{Tr}_{k_c}(\rho_c A_c) = \sum_c \operatorname{Tr}(z_c \Omega z_c (A_c \otimes I_{m_c})) = \operatorname{Tr}(\Omega A)\) for every \(A \in \mathcal{A}_S\), and \(\operatorname{tr}_S(h_S) = \operatorname{Tr}(\Omega) = 1\). If \(X \in \mathcal{A}_S\) satisfies \(\operatorname{tr}_S(XA) = 0\) for all \(A \in \mathcal{A}_S\), taking \(A = X^*\) gives \(\operatorname{tr}_S(X X^*) = 0\), hence \(X = 0\) by faithfulness of \(\operatorname{tr}_S\).

(b) Since \(\Pi_j \in \mathcal{A}_S\), \(\operatorname{Tr}(\Omega \Pi_j) = \operatorname{tr}_S(h_S \Pi_j) = \lambda_j \operatorname{tr}_S(\Pi_j)\). For \(\lambda_0 = 0\), \(\operatorname{Tr}(\Pi_0 \Omega \Pi_0) = \operatorname{Tr}(\Omega \Pi_0) = 0\); since \(\Pi_0 \Omega \Pi_0 \ge 0\), \(\Pi_0 \Omega^{1/2} = 0\), hence \(\Pi_0 \Omega = \Omega \Pi_0 = 0\). For \(\Pi_j A \Pi_j = A\), \(\operatorname{Tr}(\Omega A) = \operatorname{tr}_S(h_S \Pi_j A \Pi_j) = \lambda_j \operatorname{tr}_S(A)\).

(c) Representing \(\mathcal{A}_S\) faithfully via \(\bigoplus_c M_{k_c}(\mathbb{C})\) on \(\mathbb{C}^{n_S}\), \(h_S\) has \(n_S\) nonnegative eigenvalues summing to \(1\). By concavity of \(-x\log x\) on \([0,1]\) (or Klein's inequality for \(D_S(h_S \Vert \beta_S)\)), \(0 \le H_S \le \log n_S\), with \(H_S = \log n_S\) iff all \(n_S\) eigenvalues equal \(1/n_S\) (i.e., \(h_S = \beta_S\)) and \(H_S = 0\) iff one eigenvalue equals \(1\) and the remaining \(n_S - 1\) equal \(0\) (i.e., \(h_S\) is a minimal projection of \(\mathcal{A}_S\)).

(d) Conjugation \(A \mapsto uAu^*\) is a \(^*\)-isomorphism from \(\mathcal{A}_S\) onto \(u\mathcal{A}_S u^*\), preserving minimal projections and hence intertwining \(\operatorname{tr}_S\) with \(\operatorname{tr}_{uSu^*}\). Then \(\operatorname{tr}_{uSu^*}(u h_S u^* \cdot u A u^*) = \operatorname{tr}_S(h_S A) = \operatorname{Tr}(\Omega A) = \operatorname{Tr}(u \Omega u^* \cdot u A u^*)\) for all \(A \in \mathcal{A}_S\). Uniqueness yields \(h_{uSu^*}(u\Omega u^*) = u h_S(\Omega) u^*\), preserving spectrum and cost. When \(u \in U(\mathcal{A}_S)\), \(u\mathcal{A}_S u^* = \mathcal{A}_S\). \(\square\)

\roomfor{100pt}
\subsection{2.3 What fixes the scale of cost?}\label{what-fixes-the-scale-of-cost}

The cost in Definition 2.3 is already a specified function. The following finite-simplex theorem characterises it among arbitrary competing rules on complete lists of own weights. Symmetry permits every permutation, including between inequivalent central blocks; splitting requires consistent accounting under every grouping of alternatives. Continuity of the binary restriction alone then determines the logarithmic function up to a real scale and forces continuity in every dimension. Prescribing the binary value fixes the scale. Requiring a positive value fixes only its sign. Neither the characterisation hypotheses nor the reference convention follow from A1--A2. Theorem 3.3 proves the corresponding least-cost reconstruction for actual matrix subalgebras.

For \(n\ge1\), let \(\Delta_n=\{p\in\mathbb R_{\ge0}^n:\sum_i p_i=1\}\). For a partition into nonempty groups \(G_1,\ldots,G_m\) of sizes \(g_j\), write \(\bar p_j=\sum_{i\in G_j}p_i\), let \((p^E)_i=\bar p_j/g_j\) for \(i\in G_j\), and, when \(\bar p_j>0\), let \(p_{\mid j}=(p_i/\bar p_j)_{i\in G_j}\).

\roomfor{62pt}

\textcolor{accent}{\textbf{Theorem 2.6 (Uniqueness of local reference cost from splitting).}} \emph{Let \(\{\widetilde c_n:\Delta_n\to\mathbb R\}_{n\ge1}\) satisfy:}

\emph{(i) (Symmetry.) Each \(\widetilde c_n\) is invariant under every permutation of its entries.}

\emph{(ii) (Binary continuity.) The function \(t\mapsto \widetilde c_2(t,1-t)\) is continuous on \([0,1]\). No continuity, measurability, boundedness or sign condition is assumed in higher dimensions.}

\emph{(iii) (Coarse-graining splitting.) For every partition into nonempty groups,}

\[
\widetilde c_n(p)=\widetilde c_n(p^E)+\sum_{j:\bar p_j>0}\bar p_j\,\widetilde c_{g_j}(p_{\mid j}). \tag{2.6}
\]

\emph{Then, with \(\kappa=\widetilde c_2(1,0)/\log2\in\mathbb R\),}

\[
\widetilde c_n(p)=\kappa(\log n-H(p))
=\kappa\left(\log n+\sum_i p_i\log p_i\right)
\quad(n\ge1,\ p\in\Delta_n). \tag{2.7}
\]

\emph{Consequently every \(\widetilde c_n\) is continuous on its whole closed simplex. Conversely, (2.7) satisfies (i)--(iii) for every real \(\kappa\). The rule is nonnegative on all simplices if and only if \(\widetilde c_2(1,0)\ge0\). The calibration \(\widetilde c_2(1,0)=\log2\) gives \(\kappa=1\) and therefore implies both nonnegativity and nontriviality. The weaker requirement \(\widetilde c_2(1,0)>0\) permits every \(\kappa>0\), since \(\widetilde c_2(1,0)=\kappa\log2\). No separate nonnegativity hypothesis is needed in the calibrated characterisation.}

\emph{Proof.} The classical identities

\[
H(p)=H(\bar p)+\sum_{j:\bar p_j>0}\bar p_j H(p_{\mid j}),\qquad
H(p^E)=H(\bar p)+\sum_{j:\bar p_j>0}\bar p_j\log g_j
\]

prove splitting for \(\log n-H(p)\) and all its real multiples. Symmetry and continuity are immediate. We prove the forward direction without any sign assumption.

\textbf{Step 1. Padding and multiplicativity.} The singleton partition gives \(\widetilde c_1(1)=0\); the single-group partition gives \(\widetilde c_n(u_n)=0\), where \(u_n=(1/n,\ldots,1/n)\). Let \(a(n)=\widetilde c_n(1,0,\ldots,0)\) and let \(b(n,g)\) be the common value at a vector with \(g\) entries \(1/g\) and \(n-g\) zeros. Splitting a padded vector into its first \(g\) entries and its zero tail gives

\[
\widetilde c_n(q,0,\ldots,0)=b(n,g)+\widetilde c_g(q),\qquad q\in\Delta_g. \tag{2.8}
\]

Taking \(q\) sharp yields \(b(n,g)=a(n)-a(g)\), without asserting monotonicity. In dimension \(mk\), partition into \(m\) groups of size \(k\) and put weight \(1/m\) on one entry in each group. Averaging gives \(u_{mk}\), so splitting gives \(b(mk,m)=a(k)\) and hence \(a(mk)=a(m)+a(k)\).

\textbf{Step 2. Rational lists.} For a strictly positive rational list \(p_i=g_i/N\), with positive integers \(g_i\) summing to \(N\), partition \(N\) positions into groups of sizes \(g_i\). Put mass \(p_i\) on one position in each group and zero on the others, obtaining \(P\in\Delta_N\). Its averaging is uniform, so splitting gives \(\widetilde c_N(P)=\sum_i p_i a(g_i)\). It is also a permutation of \(p\) padded by zeros, so (2.8) gives \(\widetilde c_N(P)=a(N)-a(n)+\widetilde c_n(p)\). Thus

\[
\widetilde c_n(p)=a(n)+\sum_i p_i a(g_i)-a(N).
\]

\textbf{Step 3. Continuity controls consecutive differences.} Put \(f(t)=a(2)-\widetilde c_2(t,1-t)\). Symmetry gives \(f(0)=0\), so continuity and Step 2 give

\[
\eta_n=f(1/n)=a(n)-\frac{n-1}{n}a(n-1)\longrightarrow0
\qquad(n\ge2).
\]

Telescoping gives \(n a(n)=\sum_{k=2}^n k\eta_k\), hence \(|a(n)/n|\le n^{-1}\sum_{k=2}^n|\eta_k|\to0\) by averaging a sequence tending to zero. Consequently \(a(n)-a(n-1)=\eta_n-a(n-1)/n\to0\).

\textbf{Step 4. Logarithmic arithmetic without a sign assumption.} Write \(s(n)=a(n)/\log n\) for \(n\ge2\) and \(\kappa=s(2)\). Suppose \(s(g)=c_0>\kappa\) for some \(g\), and set \(\delta=c_0\log2-a(2)>0\). For every fixed real \(c\), the adjusted differences

\[
D_c(n)=a(n)-a(n-1)-c\log\frac n{n-1}
\]

tend to zero. Choose \(B\ge\max(2,g)\) so \(D_{c_0}(n)<\delta\) for all \(n>B\), and let \(C=\max_{2\le k\le B}s(k)\ge c_0\).

We claim \(a(n)\le C\log n\) for every positive integer. If \(n>B\) is the first violation, even \(n=2k\) is impossible, since \(a(n)=a(2)+a(k)<C\log2+C\log k\). Thus \(n-1=2k\), and the bound at \(k\) gives

\[
D_C(n)\ge C\log2-a(2)\ge\delta.
\]

Since \(C\ge c_0\) and \(\log(n/(n-1))\ge0\), this implies \(D_{c_0}(n)\ge\delta\), contradicting the cutoff. The global bound follows. The finite maximum is attained at some \(m\ge2\); it cannot be even by the same multiplicativity bound. Multiplicativity gives \(a(m^r)=C\log(m^r)\) for every \(r\). The same parity argument and bound at smaller integers now give \(D_C(m^r)\ge C\log2-a(2)>0\) for arbitrarily large \(r\), contradicting \(D_C(n)\to0\). Therefore no slope exceeds \(\kappa\). Apply this conclusion to \(-a\) for the reverse inequality: \(a(n)=\kappa\log n\) for all \(n\ge1\).

\textbf{Step 5. Binary probabilities and exact recursion.} Substituting into Step 2 gives (2.7) on strictly positive rational lists. Binary continuity extends it to every \((t,1-t)\), including \(t=0,1\). No higher-dimensional dense-set extension is needed. Put \(J_n(p)=a(n)-\widetilde c_n(p)\). For \(n\ge2\), let \(t=\sum_{i<n}p_i\). If \(t=0\), the vector is sharp and \(J_n(p)=0\). If \(t>0\), set \(r=(p_1/t,\ldots,p_{n-1}/t)\) and \(q=(t,0,\ldots,0,1-t)\). Group the first \(n-1\) entries and the last entry. The averaged vectors of \(p\) and \(q\) coincide, while the singleton group contributes zero. Splitting gives

\[
\widetilde c_n(p)=\widetilde c_n(p^E)+t \widetilde c_{n-1}(r),\qquad
\widetilde c_n(q)=\widetilde c_n(p^E)+t a(n-1).
\]

By symmetry and padding, \(\widetilde c_n(q)=a(n)-a(2)+\widetilde c_2(t,1-t)\). Subtraction yields the exact recursion

\[
J_n(p)=J_2(t,1-t)+tJ_{n-1}(r). \tag{2.9}
\]

For \(t=1\), the final zero-mass group is omitted and \(J_2(1,0)=0\); zeros inside \(r\) are permitted. Dimension one has \(J_1(1)=0\). The binary formula and the entropy grouping identity therefore prove \(J_n(p)=\kappa H(p)\) by induction on \(n\), including every zero-weight case. This proves (2.7) on all real probability lists. Continuity of \(x\log x\) with \(0\log0=0\) now proves continuity of every \(\widetilde c_n\). Finally, \(\log n-H(p)\) is nonnegative and has sharp binary value \(\log2>0\), so the competing rule is nonnegative exactly when its sharp binary value is nonnegative. Calibration fixes \(\kappa=1\). \(\square\)

\textbf{Relation to Faddeev's grouping law.} For a partition into \(m\) groups, form \(q\) by concentrating each group mass \(\bar p_j\) at its first position. Then \(p^E=q^E\). By (2.8) and symmetry, \(\widetilde c_n(q)=a(n)-a(m)+\widetilde c_m(\bar p)\). Subtracting (2.6) for \(p\) from the same equality for \(q\) gives

\[
J_n(p)=J_m(\bar p)+\sum_{j:\bar p_j>0}\bar p_j J_{g_j}(p_{\mid j}).
\]

This is the entropy grouping law. If \(J_2\) vanishes identically, (2.9) gives \(J_n=0\) in every dimension. Otherwise choose the sign of \(J\) so that its continuous binary restriction is positive somewhere. Faddeev's theorem~\textcolor{accent}{\mbox{\cite[§1]{bib-8}}} then gives a positive multiple of entropy for that sign. Since \(a(n)=J_n(u_n)\), undoing the sign gives (2.7). This also explains the role of binary continuity in the direct argument.

\roomfor{62pt}

\textcolor{accent}{\textbf{Remark 2.7 (Why binary continuity matters).}} Let \(d : \mathbb{R} \to \mathbb{R}\) be a nonzero derivation, that is, an additive map satisfying \(d(xy)=x d(y)+y d(x)\). Prescribe value \(1\) at one element of a transcendence basis of \(\mathbb R/\mathbb Q\) and \(0\) at the others. Kuczma's extension theorem~\textcolor{accent}{\mbox{\cite[Theorem 14.2.1]{bib-59}}} gives a unique derivation on \(\mathbb R\) with these values extending the zero derivation on \(\mathbb Q\). The cost \(\widetilde c_n(p)=\sum_{i:p_i>0}d(p_i)^2/p_i\) is symmetric, nonnegative, satisfies splitting, and is discontinuous everywhere on each \(\Delta_n\) for \(n\ge2\). For \(n=2\) its value at \((x,1-x)\) is \(d(x)^2/[x(1-x)]\) for \(0<x<1\), the perturbation in the Daróczy--Maksa nonnegative information function reproduced in~\textcolor{accent}{\mbox{\cite[p.~32, Eq. (1.3)]{bib-60}}}.

For the general splitting identity, write \(p_i=tq_i\) within a group of mass \(t>0\). Expanding \(d(tq_i)=q_i d(t)+t d(q_i)\) gives

\[
\sum_{i:q_i>0}\frac{d(tq_i)^2}{tq_i}
=\frac{d(t)^2}{t}+t\sum_{i:q_i>0}\frac{d(q_i)^2}{q_i},
\]

because \(\sum_i d(q_i)=d(1)=0\). The first term is the contribution of that group after averaging since \(d(t/g)=d(t)/g\).

To verify discontinuity, choose \(u\) with \(d(u)\ne0\). Near any \(p\in\Delta_n\) for \(n\ge2\), choose positive rational probability vectors \(r^{(m)}\to p\). Choose \(q_m\in\mathbb Q\) so that \(v_m=mu-q_m\) satisfies \(|v_m|<\min(1/m,r^{(m)}_1,r^{(m)}_2)\). The vectors \(r^{(m)}+v_m(e_1-e_2)\) converge to \(p\). Their first coordinates have derivative \(m d(u)\) and are at most \(1\), so their costs are at least \(m^2d(u)^2\).

Adding this derivation cost to \(\log n-H(p)\) gives a nonnegative symmetric splitting rule with the exact calibration \(\widetilde c_2(1,0)=\log2\), since a derivation vanishes at \(0\) and \(1\). It is still nowhere continuous: continuity of the sum would imply continuity of the perturbation after subtracting the continuous standard cost. Thus continuity cannot be dropped even with calibration retained. No minimal independent characterisation package is claimed.

We have fixed the cost of a state on one algebra. What happens to that cost when we keep only some of the tests? A smaller algebra comes with its own count of alternatives.

\roomfor{146pt}
\section{3. Coarse-graining, rooms and interfaces}\label{coarse-graining-rooms-and-interfaces}

A six-outcome test is reported first as three groups and then as two. One intermediate group contains a single outcome, another contains two and the third contains three. If we discard the detail in two steps, do the two losses add to the loss in one step? Example 3.5 will give a numerical answer. To see what controls it we first count the room each coarse alternative occupies in the finer algebra~\textcolor{accent}{\mbox{\cite{bib-6}}}.

\roomfor{100pt}
\subsection{3.1 How an inclusion changes the trace}\label{how-an-inclusion-changes-the-trace}

\roomfor{62pt}

\textcolor{accent}{\textbf{Definition 3.1 (Structured interfaces, Bratteli inclusion graph, rooms, and renderings).}} Let \(S\) be a family with inside \(\mathcal{A}_S\) and blocks \(\{z_c\}_{c \in V_S}\), and let \(I\) be a coarser family generating a unital \(^*\)-subalgebra \(\mathcal{I}_S = \mathcal{A}_I \subseteq \mathcal{A}_S\) (a \textbf{structured interface} of \(S\)) with blocks \(\{e_a\}_{a \in V_I}\) and block sizes \(k_a = \operatorname{tr}_I(e_a)\).

\begin{enumerate}
\tightlist
\item
  For each block \(a \in V_I\) and \(c \in V_S\), pick any minimal projection \(e_a^{\min} \in \mathcal{I}_S\) with \(e_a^{\min} \le e_a\). The \textbf{Bratteli inclusion matrix} \(\Lambda = (\Lambda_{ac})_{a \in V_I,\, c \in V_S}\) has nonnegative integer entries \(\Lambda_{ac} = \operatorname{tr}_S(e_a^{\min} z_c)\). The \textbf{Bratteli inclusion graph} \(G(\mathcal{I}_S \hookrightarrow \mathcal{A}_S)\) is the bipartite graph on \(V_I \sqcup V_S\) having an edge between \(a \in V_I\) and \(c \in V_S\) whenever \(\Lambda_{ac} > 0\) (equivalently \(e_a z_c \ne 0\)).
\item
  The \textbf{room} of block \(a \in V_I\) in \(S\) is the positive integer
\end{enumerate}

\[
\mu_a = \mu_a^{(S|I)} = \operatorname{tr}_S(e_a^{\min}) = \sum_{c \in V_S} \Lambda_{ac} \ge 1, \tag{3.1}
\]

and the \textbf{room operator} is the positive invertible central element \(\mu_{S|I} = \sum_{a \in V_I} \mu_a e_a \in Z(\mathcal{I}_S)\). We say \(I\) has \textbf{equal room} in \(S\) if \(\mu_a\) takes a single value across all \(a \in V_I\). 3. The \textbf{trace-orthogonal rendering} (Umegaki conditional expectation~\textcolor{accent}{\mbox{\cite{bib-3}}}) \(E_I : \mathcal{A}_S \to \mathcal{I}_S\) is the unique orthogonal projection onto \(\mathcal{I}_S\) for the Hilbert--Schmidt inner product \(\langle X, Y \rangle = \operatorname{tr}_S(X^* Y)\), characterised by

\[
\operatorname{tr}_S(E_I(X) A) = \operatorname{tr}_S(X A) \qquad \text{for all } X \in \mathcal{A}_S,\; A \in \mathcal{I}_S. \tag{3.2}
\]

\begin{enumerate}
\setcounter{enumi}{3}
\tightlist
\item
  For any state \(\Omega\) with block probabilities \(p_a = \operatorname{Tr}(\Omega e_a)\), define:

  \begin{itemize}
  \tightlist
  \item
    the \textbf{rendered cost} \(C_S(I; \Omega) = D_S(E_I(h_S) \Vert \beta_S)\),
  \item
    the \textbf{room discrepancy} \(r_{S|I}(\Omega) = \log(n_S / n_I) - \sum_{a \in V_I} p_a \log \mu_a\), and
  \item
    the \textbf{interface retention} (what \(S\) holds beyond its rendering on \(I\)) \(\delta_S(I; \Omega) = D_S(h_S \Vert E_I(h_S))\).
  \end{itemize}
\end{enumerate}

\roomfor{62pt}

\textcolor{accent}{\textbf{Proposition 3.2 (Rooms, trace conversion, and rendering identity).}} \emph{Let \(\mathcal{I}_S \subseteq \mathcal{A}_S\).}

\emph{(a) \(\Lambda_{ac}\) and \(\mu_a\) are independent of the choice of minimal projection \(e_a^{\min} \le e_a\), and \(\sum_{a \in V_I} k_a \mu_a = n_S\).}

\emph{(b) For every \(A \in \mathcal{I}_S\), \(\operatorname{tr}_S(A) = \operatorname{tr}_I(\mu_{S|I} A)\). Consequently, the own blank \(\beta_S\) restricted to \(\mathcal{I}_S\) has \(\operatorname{tr}_I\)-density \(\mu_{S|I} / n_S\), and}

\[
D_I(\beta_I \Vert \mu_{S|I}/n_S) = \sum_{a \in V_I} \frac{k_a}{n_I} \log\frac{n_S}{n_I \mu_a} \ge 0,
\]

\emph{vanishing if and only if \(I\) has equal room in \(S\).}

\emph{(c) \(E_I\) is unital, positive, completely positive, \(\operatorname{tr}_S\)-preserving, and satisfies the bimodule property \(E_I(A X B) = A E_I(X) B\) for all \(A, B \in \mathcal{I}_S\) and \(X \in \mathcal{A}_S\). Moreover, for every state \(\Omega\),}

\[
h_I = \mu_{S|I} E_I(h_S), \qquad \text{equivalently} \qquad E_I(h_S) = \mu_{S|I}^{-1} h_I. \tag{3.3}
\]

\emph{Proof.} (a) Any two minimal projections under one block \(e_a\) of \(\mathcal{I}_S\) are conjugate by a unitary \(u \in U(\mathcal{I}_S) \subseteq U(\mathcal{A}_S)\), which commutes with \(z_c \in Z(\mathcal{A}_S)\) and preserves \(\operatorname{tr}_S\). Since \(e_a\) is a sum of \(k_a\) orthogonal minimal projections of \(\mathcal{I}_S\) and \(\sum_a e_a = 1\), \(n_S = \operatorname{tr}_S(1) = \sum_a k_a \mu_a\).

(b) Both \(A \mapsto \operatorname{tr}_S(A)\) and \(A \mapsto \operatorname{tr}_I(\mu_{S|I} A)\) are traces on \(\mathcal{I}_S\) taking the value \(\mu_a\) on every minimal projection under \(e_a\); because a trace on a finite direct sum of matrix algebras is uniquely determined by its values on minimal projections, they coincide. For \(A \in \mathcal{I}_S\), \(\operatorname{tr}_S(\beta_S A) = \operatorname{tr}_I((\mu_{S|I}/n_S) A)\). Relative entropy \(D_I(\beta_I \Vert \mu_{S|I}/n_S)\) vanishes iff \(\mu_{S|I}/n_S = 1/n_I\), iff \(\mu_a = n_S / n_I\) for all \(a\).

(c) Unitality and \(\operatorname{tr}_S\)-preservation follow from (3.2) with \(X = 1\) or \(A = 1\). For bimodularity, \(\operatorname{tr}_S(E_I(AXB) C) = \operatorname{tr}_S(AXBC) = \operatorname{tr}_S(X BCA) = \operatorname{tr}_S(E_I(X) BCA) = \operatorname{tr}_S(A E_I(X) B C)\) for all \(C \in \mathcal{I}_S\).

To see complete positivity, embed \(\mathcal{A}_S \cong \bigoplus_{c \in V_S} M_{k_c}(\mathbb{C})\) faithfully into \(M_{n_S}(\mathbb{C})\) so \(\operatorname{tr}_S = \operatorname{Tr}_{n_S}|_{\mathcal{A}_S}\). Inside \(M_{n_S}(\mathbb{C})\), the commutant \(\mathcal{I}_S'\) is a direct sum of full matrix algebras, and averaging \(V X V^*\) over the compact unitary group \(U(\mathcal{I}_S' \cap M_{n_S}(\mathbb{C}))\) yields a completely positive projection onto \(\mathcal{I}_S\) satisfying (3.2), hence coinciding with \(E_I\) on \(\mathcal{A}_S\). Finally, for all \(A \in \mathcal{I}_S\),

\[
\operatorname{tr}_I(\mu_{S|I} E_I(h_S) A) = \operatorname{tr}_S(E_I(h_S) A) = \operatorname{tr}_S(h_S A) = \operatorname{Tr}(\Omega A) = \operatorname{tr}_I(h_I A),
\]

so faithfulness of \(\operatorname{tr}_I\) yields \(h_I = \mu_{S|I} E_I(h_S)\). \(\square\)

\roomfor{100pt}
\subsection{3.2 Least cost and successive restrictions}\label{least-cost-and-successive-restrictions}

\roomfor{62pt}

\textcolor{accent}{\textbf{Theorem 3.3 (Interface cost decomposition and least-cost rendering).}} \emph{Let \(\mathcal{I}_S \subseteq \mathcal{A}_S\) be a structured interface of \(S\), and let \(\Omega\) be any state.}

\emph{(a) (Support and exact decomposition.) \(\operatorname{supp}(h_S) \le \operatorname{supp}(E_I(h_S))\), so \(\delta_S(I; \Omega)\) is finite and nonnegative, and}

\[
c_S(\Omega) = C_S(I; \Omega) + \delta_S(I; \Omega) = c_I(\Omega) + r_{S|I}(\Omega) + \delta_S(I; \Omega). \tag{3.4}
\]

\emph{Moreover, \(\delta_S(I; \Omega) = 0\) if and only if \(h_S = E_I(h_S) = \mu_{S|I}^{-1} h_I \in \mathcal{I}_S\). If \(I\) has equal room in \(S\), then \(r_{S|I}(\Omega) = 0\) and \(C_S(I; \Omega) = c_I(\Omega)\) identically.}

\emph{(b) (Least-cost characterisation of rendering.) Among all densities \(k \in (\mathcal{A}_S)_+\) with \(\operatorname{tr}_S(k) = 1\) that reproduce \(\Omega\) on \(\mathcal{I}_S\) (i.e., \(\operatorname{tr}_S(k A) = \operatorname{Tr}(\Omega A)\) for all \(A \in \mathcal{I}_S\)), \(k_0 = E_I(h_S)\) is the unique minimiser of \(D_S(k \Vert \beta_S)\), with excess \(D_S(k \Vert \beta_S) - D_S(k_0 \Vert \beta_S) = D_S(k \Vert k_0) \ge 0\).}

\emph{(c) (Spectral coarse-graining.) Let \(B_S = \operatorname{span}\{\Pi_a\}\) be the commutative subalgebra generated by the \(r\) distinct spectral projections \(\Pi_a\) of \(h_S\), with rooms \(g_a = \operatorname{tr}_S(\Pi_a)\) and probabilities \(p_a = \operatorname{Tr}(\Omega \Pi_a)\). Then \(\delta_S(B_S; \Omega) = 0\) and \(c_S(\Omega) = c_{B_S}(\Omega) + \log(n_S / r) - \sum_a p_a \log g_a\).}

\emph{Proof.} (a)--(b) Let \(k \in (\mathcal{A}_S)_+\) satisfy \(\operatorname{tr}_S(k) = 1\) and \(\operatorname{tr}_S(kA) = \operatorname{Tr}(\Omega A)\) for all \(A \in \mathcal{I}_S\); equivalently \(E_I(k) = E_I(h_S) =: k_0\). Let \(q = 1 - \operatorname{supp}(k_0) \in \mathcal{I}_S\). Then \(\operatorname{tr}_S(k q) = \operatorname{tr}_S(k_0 q) = 0\), so \(\operatorname{supp}(k) \le \operatorname{supp}(k_0)\) and \(D_S(k \Vert k_0)\) is finite. Since \(\log_+ k_0 \in \mathcal{I}_S\) vanishes off \(\operatorname{supp}(k_0)\) and \(k\) is supported under \(\operatorname{supp}(k_0)\), (3.2) yields \(\operatorname{tr}_S(k \log_+ k_0) = \operatorname{tr}_S(E_I(k) \log_+ k_0) = \operatorname{tr}_S(k_0 \log_+ k_0)\). Therefore

\[
D_S(k \Vert \beta_S) - D_S(k_0 \Vert \beta_S) = \operatorname{tr}_S(k \log k) - \operatorname{tr}_S(k_0 \log k_0) = \operatorname{tr}_S\big(k (\log k - \log k_0)\big) = D_S(k \Vert k_0) \ge 0,
\]

with equality if and only if \(k=k_0\) by Klein's inequality (also immediate from~\textcolor{accent}{\mbox{\cite[Theorem 5.38]{bib-21}}}). This is the tracial case of the projection identity in~\textcolor{accent}{\mbox{\cite[§9.2, Eqs. (9.11)--(9.12)]{bib-38}}}, with support containment verified above. This proves (b), and setting \(k = h_S\) gives \(c_S(\Omega) = C_S(I; \Omega) + \delta_S(I; \Omega)\). Using (3.3), \(k_0 = \mu_{S|I}^{-1} h_I\) and \(\operatorname{tr}_S(k_0 \log k_0) = \operatorname{tr}_I(h_I (\log h_I - \log \mu_{S|I})) = \operatorname{tr}_I(h_I \log h_I) - \sum_a p_a \log \mu_a\), whence

\[
\begin{aligned}
C_S(I; \Omega) &= \log n_S + \operatorname{tr}_S(k_0 \log k_0) \\
&= \big(\log n_I + \operatorname{tr}_I(h_I \log h_I)\big) + \log\frac{n_S}{n_I} - \sum_a p_a \log \mu_a = c_I(\Omega) + r_{S|I}(\Omega).
\end{aligned}
\]

Under equal room, \(\mu_a = n_S / n_I\) for all \(a\) by Proposition 3.2(a), so \(r_{S|I}(\Omega) = 0\).

(c) Since \(h_S \in B_S\), \(E_{B_S}(h_S) = h_S\) and \(\delta_S(B_S; \Omega) = 0\); each \(\Pi_a\) is a minimal projection of \(B_S\) with room \(g_a = \operatorname{tr}_S(\Pi_a)\) and size \(n_{B_S} = r\), so (3.4) yields the identity. \(\square\)

When a system is coarse-grained in stages through a nested tower of interfaces \(\mathcal{I} \subseteq \mathcal{J} \subseteq \mathcal{A}_S\), the room discrepancies and interface retentions obey a sharp algebraic chain rule whose additivity depends on how the intermediate rooms vary across the inclusion graph.

\roomfor{62pt}

\textcolor{accent}{\textbf{Theorem 3.4 (Three-level nested interface chain rule).}} \emph{Let \(\mathcal{I} \subseteq \mathcal{J} \subseteq \mathcal{A}_S\) be nested unital \(^*\)-subalgebras, with blocks \(\{e_a\}_{a \in V_I}\) of \(\mathcal{I}\) and \(\{f_b\}_{b \in V_J}\) of \(\mathcal{J}\), Bratteli inclusion matrix \(\Lambda^{(J|I)}_{ab} = \operatorname{tr}_J(e_a^{\min} f_b)\), and rooms \(\mu^{(S|I)}_a = \operatorname{tr}_S(e_a^{\min})\) and \(\mu^{(S|J)}_b = \operatorname{tr}_S(f_b^{\min})\).}

\emph{(a) (Bratteli room composition.) For every \(a \in V_I\),}

\[
\mu^{(S|I)}_a = \sum_{b \in V_J} \Lambda^{(J|I)}_{ab} \, \mu^{(S|J)}_b. \tag{3.5}
\]

\emph{(b) (Exact three-level balance.) In every state \(\Omega\),}

\[
\big(r_{S|I}(\Omega) - r_{J|I}(\Omega) - r_{S|J}(\Omega)\big) + \big(\delta_S(I; \Omega) - \delta_S(J; \Omega) - \delta_J(I; \Omega)\big) = 0. \tag{3.6}
\]

\emph{(c) (Equal-room additivity of retention.) If \(\mathcal{J}\) has equal room \(\mu\) in \(\mathcal{A}_S\) (i.e., \(\mu^{(S|J)}_b = \mu\) for all \(b \in V_J\)), then \(r_{S|J}(\Omega) = 0\), \(r_{S|I}(\Omega) = r_{J|I}(\Omega)\), \(E_I^{(S)} = E_I^{(J)} \circ E_J^{(S)}\), and interface retention is strictly additive in every state \(\Omega\):}

\[
\delta_S(I; \Omega) = \delta_S(J; \Omega) + \delta_J(I; \Omega). \tag{3.7}
\]

\emph{More generally, (3.7) holds for every state if and only if the intermediate rooms \(\mu_b^{(S|J)}\) are constant on each connected component of the bipartite graph of \(\mathcal I\subseteq\mathcal J\).}

\emph{Proof.} (a) Under each block \(f_b\) of \(\mathcal{J}\), the projection \(e_a^{\min} f_b \in \mathcal{J}\) decomposes into \(\Lambda^{(J|I)}_{ab}\) orthogonal minimal projections of \(\mathcal{J}\), each having \(\operatorname{tr}_S\)-value \(\mu^{(S|J)}_b\). Summing over \(b \in V_J\) gives \(\operatorname{tr}_S(e_a^{\min}) = \sum_b \Lambda^{(J|I)}_{ab} \mu^{(S|J)}_b\).

(b) Applying Theorem 3.3(a) to the three inclusions \(\mathcal{I} \subseteq \mathcal{A}_S\), \(\mathcal{J} \subseteq \mathcal{A}_S\), and \(\mathcal{I} \subseteq \mathcal{J}\) gives

\[
c_S - c_I = r_{S|I} + \delta_S(I), \qquad c_S - c_J = r_{S|J} + \delta_S(J), \qquad c_J - c_I = r_{J|I} + \delta_J(I).
\]

Subtracting the sum of the last two equations from the first yields (3.6).

(c) If \(\mu^{(S|J)}_b = \mu\) for every \(b \in V_J\), then \(n_S = \mu n_J\) and \(r_{S|J}(\Omega) = 0\). By (3.5), \(\mu^{(S|I)}_a = \mu \sum_b \Lambda^{(J|I)}_{ab} = \mu \cdot \mu^{(J|I)}_a\) for every \(a \in V_I\), so

\[
r_{S|I}(\Omega) = \log\frac{\mu n_J}{n_I} - \sum_{a \in V_I} p_a \log\big(\mu \cdot \mu^{(J|I)}_a\big) = \log\frac{n_J}{n_I} - \sum_{a \in V_I} p_a \log \mu^{(J|I)}_a = r_{J|I}(\Omega).
\]

Substituting \(r_{S|J} = 0\) and \(r_{S|I} = r_{J|I}\) into (3.6) immediately gives (3.7). Moreover, since \(\operatorname{tr}_S|_{\mathcal{J}} = \mu \operatorname{tr}_J\), the \(\operatorname{tr}_S\)-orthogonal projection from \(\mathcal{J}\) onto \(\mathcal{I}\) coincides with \(E_I^{(J)}\), whence \(E_I^{(S)} = E_I^{(J)} \circ E_J^{(S)}\). For the converse criterion, let \(d_a=\mu_a^{(S|I)}/\mu_a^{(J|I)}\) and \(\mu_b=\mu_b^{(S|J)}\). The projections \(e_a f_b\) are mutually orthogonal and sum to the identity, and \(e_a f_b\ne0\) exactly on the edges of the graph of \(\mathcal I\subseteq\mathcal J\). Writing \(p_{ab}=\operatorname{Tr}(\Omega e_a f_b)\), the definitions in (3.6) give

\[
\delta_S(I)-\delta_S(J)-\delta_J(I)
=\sum_{a,b}p_{ab}\log(d_a/\mu_b).
\]

A state supported on any given nonzero \(e_a f_b\) realises the point mass on that edge. Thus additivity for every state forces \(d_a=\mu_b\) on every edge. Conversely, if \(\mu_b\) is constant on every component, (3.5) and \(\mu_a^{(J|I)}=\sum_b\Lambda_{ab}^{(J|I)}\) give \(d_a=\mu_b\) on each edge, proving additivity. For example, take \(S=M_6\), take \(J=\mathbb C^4\) with multiplicities \((1,1,2,2)\), and let \(I=\mathbb C^2\) join the first two and the last two \(J\)-blocks. Additivity holds for every state even though the two components have different rooms. Example 3.5 shows failure when rooms vary within one component. \(\square\)

\roomfor{62pt}

\textcolor{accent}{\textbf{Example 3.5 (A failure of additivity).}} Take \(\mathcal{A}_S = M_6(\mathbb{C})\) with diagonal projections \(P_0, \dots, P_5\). Let \(\mathcal{J} = \mathbb{C} P_0 \oplus \mathbb{C}(P_1 + P_2) \oplus \mathbb{C}(P_3 + P_4 + P_5)\) (size \(3\), rooms \(\mu^{(S|J)} = (1, 2, 3)\) in \(S\)) and \(\mathcal{I} = \mathbb{C}(P_0 + P_1 + P_2) \oplus \mathbb{C}(P_3 + P_4 + P_5)\) (size \(2\), Bratteli matrix \(\Lambda^{(J|I)} = \begin{pmatrix}1&1&0\\0&0&1\end{pmatrix}\), rooms \(\mu^{(S|I)} = (3, 3)\) in \(S\) and \(\mu^{(J|I)} = (2, 1)\) in \(J\)).

In the diagonal state \(\Omega = \operatorname{diag}(0.40, 0.05, 0.05, 0.20, 0.15, 0.15)\), the \(\mathcal{J}\)-block weights are \((0.4, 0.1, 0.5)\) while the \(\mathcal{I}\)-block weights are \((0.5, 0.5)\). Because \(\operatorname{tr}_S\) weights the two \(\mathcal{J}\)-blocks inside the first \(\mathcal{I}\)-block as \(1:2\) whereas \(\operatorname{tr}_J\) weights them equally as \(1:1\), direct evaluation gives

\[
\delta_S(I) - \big(\delta_S(J) + \delta_J(I)\big) = 0.4 \log\frac{3}{2} + 0.1 \log\frac{3}{4} = \frac{1}{2}\log 3 - \frac{3}{5}\log 2 = \frac{1}{10}\log\frac{243}{64} \approx +0.133418 > 0,
\]

compensated exactly by \(r_{S|I} - r_{J|I} - r_{S|J} = -(0.4 \log\frac{3}{2} + 0.1 \log\frac{3}{4})\) in (3.6).

\roomfor{100pt}
\subsection{3.3 When can a unitary raise interface cost?}\label{when-can-a-unitary-raise-interface-cost}

When an internal unitary \(w \in U(\mathcal{A}_S)\) acts on \(\Omega\), the total cost \(c_S\) is invariant, so Theorem 3.3(a) yields the conservation identity \(\Delta c_I + \Delta r_{S|I} + \Delta \delta_S(I) = 0\). One might expect that starting from a zero-retention state (\(\delta_S(I; \Omega) = 0\)), an internal unitary cannot raise the coarser interface cost \(c_I\). That expectation holds globally under equal room, yet fails in general when rooms vary---and the exact necessary and sufficient condition is governed by the connected components of the Bratteli inclusion graph.

\roomfor{62pt}

\textcolor{accent}{\textbf{Theorem 3.6 (Bratteli criterion for unitary interface-cost monotonicity).}} \emph{Let \(\mathcal{I}_S \subseteq \mathcal{A}_S\) be a structured interface of \(S\) with rooms \(\mu_a = \operatorname{tr}_S(e_a^{\min})\) (\(a \in V_I\)) and Bratteli inclusion graph \(G(\mathcal{I}_S \hookrightarrow \mathcal{A}_S)\).}

\emph{(a) For every unitary \(w \in U(\mathcal{A}_S)\) and every state \(\Omega\), setting \(\Omega' = w \Omega w^*\),}

\[
\Delta c_I + \Delta r_{S|I} + \Delta \delta_S(I) = 0, \tag{3.8}
\]

\emph{where \(\Delta f = f(\Omega') - f(\Omega)\).}

\emph{(b) The following three conditions are equivalent:}

\emph{(i) \(\Delta r_{S|I} = 0\) for every state \(\Omega\) and every unitary \(w \in U(\mathcal{A}_S)\).}

\emph{(ii) For every state \(\Omega\) with \(\delta_S(I; \Omega) = 0\) and every unitary \(w \in U(\mathcal{A}_S)\), \(c_I(w \Omega w^*) \le c_I(\Omega)\).}

\emph{(iii) The room \(\mu_a\) is constant on every connected component of the Bratteli inclusion graph \(G(\mathcal{I}_S \hookrightarrow \mathcal{A}_S)\).}

\emph{When these conditions hold, the inequality in (ii) is the identity \(c_I(\Omega) - c_I(w \Omega w^*) = \delta_S(I; w \Omega w^*) \ge 0\), by (3.8) and (i).}

\emph{In particular, when \(\mathcal{A}_S\) has a single block, (i)--(iii) hold if and only if \(I\) has equal room in \(S\).}

\emph{Proof.} (a) By Proposition 2.5(d), \(c_S(w \Omega w^*) = c_S(\Omega)\) for every \(w \in U(\mathcal{A}_S)\). Subtracting (3.4) at \(\Omega\) from (3.4) at \(\Omega' = w \Omega w^*\) yields (3.8).

(b) \emph{(iii) \(\implies\) (i):} Partition the vertices \(V_I \sqcup V_S\) into the connected components \(\{\Gamma\}\) of \(G(\mathcal{I}_S \hookrightarrow \mathcal{A}_S)\), and let \(\mu_\Gamma\) be the common value of \(\mu_a\) for all \(a \in V_I \cap \Gamma\). Because no edge connects \(\Gamma\) to its complement, \(e_a z_c = 0\) whenever \(a\) and \(c\) lie in different components. Hence the projections \(Z_\Gamma := \sum_{c \in V_S \cap \Gamma} z_c\) and \(\sum_{a \in V_I \cap \Gamma} e_a\) coincide:

\[
\sum_{a \in V_I \cap \Gamma} e_a = \sum_{a \in V_I \cap \Gamma} \sum_{c \in V_S} e_a z_c = \sum_{a \in V_I \cap \Gamma} \sum_{c \in V_S \cap \Gamma} e_a z_c = \sum_{c \in V_S \cap \Gamma} \sum_{a \in V_I} e_a z_c = \sum_{c \in V_S \cap \Gamma} z_c = Z_\Gamma.
\]

Since \(Z_\Gamma \in Z(\mathcal{A}_S)\), every unitary \(w \in U(\mathcal{A}_S)\) commutes with \(Z_\Gamma\), leaving the component weight \(P_\Gamma(\Omega) = \operatorname{Tr}(\Omega Z_\Gamma) = \sum_{a \in V_I \cap \Gamma} \operatorname{Tr}(\Omega e_a)\) invariant. Consequently,

\[
r_{S|I}(\Omega) = \log\frac{n_S}{n_I} - \sum_{\Gamma} P_\Gamma(\Omega) \log \mu_\Gamma
\]

is invariant under every \(w \in U(\mathcal{A}_S)\), giving \(\Delta r_{S|I} = 0\).

\emph{(i) \(\implies\) (ii):} Under (i), (3.8) reduces to \(c_I(w \Omega w^*) - c_I(\Omega) = \delta_S(I; \Omega) - \delta_S(I; w \Omega w^*)\). If \(\delta_S(I; \Omega) = 0\), then \(c_I(\Omega) - c_I(w \Omega w^*) = \delta_S(I; w \Omega w^*) \ge 0\).

\textbf{From (ii) to (iii).} We prove the contrapositive. Suppose some connected component \(\Gamma\) of \(G(\mathcal{I}_S \hookrightarrow \mathcal{A}_S)\) contains vertices of \(V_I\) with distinct rooms. Along a shortest path in \(\Gamma\) joining two vertices of \(V_I\) with unequal rooms, there must be two blocks \(a_1, a_2 \in V_I\) with \(\mu_{a_1} < \mu_{a_2}\) adjacent to a common block \(c \in V_S\) (so \(e_{a_1} z_c \ne 0\) and \(e_{a_2} z_c \ne 0\)). Construct the blank-lift density

\[
h_S^{(0)} = \mu_{S|I}^{-1} \beta_I = \sum_{a \in V_I} \frac{1}{n_I \mu_a} e_a \in \mathcal{I}_S \subseteq \mathcal{A}_S.
\]

Clearly \(h_S^{(0)} \ge 0\) and \(\operatorname{tr}_S(h_S^{(0)}) = \sum_a \frac{k_a \mu_a}{n_I \mu_a} = 1\), so \(h_S^{(0)}\) is the own density of a state \(\Omega_0\) on \(\mathcal{M}\) (for example \(\Omega_0 = \bigoplus_{c'} (\rho_{c'}^{(0)} \otimes I_{m_{c'}} / m_{c'})\) in the frame (2.1)). Because \(h_S^{(0)} \in \mathcal{I}_S\), \(E_I(h_S^{(0)}) = h_S^{(0)}\), giving \(\delta_S(I; \Omega_0) = 0\), and \(h_I(\Omega_0) = \mu_{S|I} h_S^{(0)} = \beta_I\), giving \(c_I(\Omega_0) = 0\).

Because \(e_{a_1} z_c\) and \(e_{a_2} z_c\) are nonzero orthogonal projections in the single simple factor \(z_c \mathcal{A}_S \cong M_{d_c}(\mathbb{C})\), choose minimal projections \(p_1 \le e_{a_1} z_c\) and \(p_2 \le e_{a_2} z_c\) of \(\mathcal{A}_S\) and a unitary \(w \in U(\mathcal{A}_S)\) acting as a transposition swapping \(\operatorname{ran}(p_1)\) and \(\operatorname{ran}(p_2)\) inside \(z_c \mathcal{A}_S\) and as the identity on \((1 - p_1 - p_2)\). In \(\Omega_1 = w \Omega_0 w^*\), \(h_S(\Omega_1) = w h_S^{(0)} w^*\) replaces the eigenvalue \(\frac{1}{n_I \mu_{a_1}}\) on \(p_1\) by the strictly smaller eigenvalue \(\frac{1}{n_I \mu_{a_2}}\), while leaving all other orthogonal summands under \(e_{a_1}\) fixed. Hence

\[
\operatorname{Tr}(\Omega_1 e_{a_1}) = \operatorname{Tr}(\Omega_0 e_{a_1}) - \frac{1}{n_I}\Big(\frac{1}{\mu_{a_1}} - \frac{1}{\mu_{a_2}}\Big) < \frac{k_{a_1}}{n_I} = \operatorname{tr}_I(\beta_I e_{a_1}).
\]

Thus \(h_I(\Omega_1) \ne \beta_I\), so \(c_I(\Omega_1) = D_I(h_I(\Omega_1) \Vert \beta_I) > 0 = c_I(\Omega_0)\), violating (ii). When \(\mathcal{A}_S\) has a single block, \(G(\mathcal{I}_S \hookrightarrow \mathcal{A}_S)\) is connected, so (iii) reduces to global equal room. \(\square\)

\roomfor{62pt}

\textcolor{accent}{\textbf{Example 3.7 (Room differences within and between components).}}

\begin{enumerate}
\tightlist
\item
  \emph{(Strict cost rise on \(M_3(\mathbb{C})\).)} Take \(\mathcal{A}_S = M_3(\mathbb{C})\) and \(\mathcal{I}_S = \mathbb{C} e_{00} \oplus \mathbb{C}(e_{11} + e_{22})\) (size \(2\), rooms \(1\) and \(2\) in the single connected component). For the blank lift \(\Omega_0 = \operatorname{diag}(\frac{1}{2}, \frac{1}{4}, \frac{1}{4})\), we have \(\delta_S(I; \Omega_0) = 0\), \(c_I(\Omega_0) = 0\), and \(r_{S|I}(\Omega_0) = \log 3 - \frac{3}{2}\log 2 > 0\). Swapping coordinates \(0\) and \(1\) yields \(\Omega_1 = \operatorname{diag}(\frac{1}{4}, \frac{1}{2}, \frac{1}{4})\), for which \(c_I(\Omega_1) = \log 2 - H_{\mathrm{bin}}(\frac{1}{4}) \approx 0.1308 > 0 = c_I(\Omega_0)\) while \(r_{S|I}\) drops strictly by \(\frac{1}{4}\log 2\): its state-dependent term changes from \(-\frac{1}{2}\log 2\) to \(-\frac{3}{4}\log 2\).
\item
  \emph{(Globally unequal yet component-constant rooms.)} Take \(\mathcal{A}_S = M_2(\mathbb{C}) \oplus M_4(\mathbb{C})\) and \(\mathcal{I}_S = (\mathbb{C} \oplus \mathbb{C}) \oplus (M_2(\mathbb{C}) \otimes I_2)\). The rooms are \((1, 1)\) on the \(M_2\) component and \(2\) on the \(M_4\) component---globally unequal, yet constant on each connected component of \(G(\mathcal{I}_S \hookrightarrow \mathcal{A}_S)\). The embedding sends \((x,y,A)\) to \(\operatorname{diag}(x,y)\oplus(A\otimes I_2)\) with ambient trace \(x+y+2\operatorname{Tr}_2(A)\). Writing \(p_4\) for the mass of the \(M_4\) summand gives \(r_{S|I}=\log(6/4)-p_4\log 2\). Every internal unitary preserves \(p_4\). Thus \(\Delta r_{S|I}=0\), and Theorem 3.6 gives \(c_I(w\Omega w^*) \le c_I(\Omega)\) for every zero-retention state and every \(w \in U(\mathcal{A}_S)\).
\end{enumerate}

\bookfigure{%
\draw[gridline] (80,4)--(80,64);
\node[platecap] at (40,62) {SUCCESSIVE RESTRICTIONS};
\node[platecap] at (120,62) {ONE RESTRICTION};
\node[note] at (40,55) {$\mathcal I\ \subseteq\ \mathcal J$ \quad Rooms in $S$};
\node[note] at (120,55) {$\mathcal I_S\ \subseteq\ \mathcal A_S$ \quad Rooms in $S$};
\foreach \x/\y/\u/\v in {21/40/54/46,21/40/54/30,21/16/54/14,100/46/138/39,100/30/138/39}
  \draw[wire] (\x,\y)--(\u,\v);
\draw[wire,double=white,double distance=1.05pt] (100,14)--(138,14);
\foreach \x/\y/\lab in {21/40/e_1,21/16/e_2,54/46/f_1,54/30/f_2,54/14/f_3,100/46/x,100/30/y,100/14/A,138/39/M_2,138/14/M_4}
  \node[disc,minimum size=9mm] at (\x,\y) {$\lab$};
\foreach \y/\n in {46/1,30/2,14/3}
  \node[lead,text=brick] at (63,\y) {\n};
\foreach \y/\n in {46/1,30/1,14/2}
  \node[lead,text=accent] at (91,\y) {\n};
\node[note] at (40,4) {$f_1$ and $f_2$ share a neighbour.};
\node[note] at (120,4) {$A$ lies in a separate component.};
}{\emph{Figure II.2. Follow the edges within each panel. On the left the lower graph of Example 3.5 compares intermediate rooms in the largest algebra. On the right the graph of Example 3.7(2) compares interface rooms. A double edge denotes multiplicity two. The left panel fails the component test of Theorem 3.4. The right panel passes the test of Theorem 3.6.}}

\roomfor{100pt}
\subsection{3.4 Several families and a bound on distinguishability}\label{several-families-and-a-bound-on-distinguishability}

When a larger family \(P\) factors into commuting one-block families, interface accounting combines directly with total correlation, while cost changes across arbitrary states are bounded by the maximal distinguishability achieved by single distinctions inside \(\mathcal{A}_S\).

\roomfor{62pt}

\textcolor{accent}{\textbf{Proposition 3.8 (Multi-term interface accounting and distinguishability bound).}}

\emph{(a) (Three-part and two-interface unitary accounting.) Let \(P\) have a tensor factorisation into commuting one-block families \(X, S, Y\) (so \(\mathcal{A}_P = \mathcal{A}_X \otimes \mathcal{A}_S \otimes \mathcal{A}_Y\)) with total correlation \(M(X:S:Y) = H_X + H_S + H_Y - H_P \ge 0\), and let \(\mathcal{I}_S \subseteq \mathcal{A}_S\) be an interface. For every unitary \(w \in U(\mathcal{A}_P)\) and \(\Omega' = w \Omega w^*\),}

\[
-\Delta c_X = \Delta c_I + \big(\Delta \delta_S(I) + \Delta r_{S|I}\big) + \big(\Delta c_Y + \Delta M(X:S:Y)\big). \tag{3.9}
\]

\emph{Similarly, if \(\mathcal{A}_P = \mathcal{A}_{S_1} \otimes \mathcal{A}_{S_2}\) with interfaces \(\mathcal{I}_1 \subseteq \mathcal{A}_{S_1}\) and \(\mathcal{I}_2 \subseteq \mathcal{A}_{S_2}\), then}

\[
\Delta c_{I_1} + \Delta c_{I_2} + (\Delta \delta_1 + \Delta r_1) + (\Delta \delta_2 + \Delta r_2) + \Delta I(S_1 : S_2) = 0, \tag{3.10}
\]

\emph{and \(I(I_1 : I_2) \le I(S_1 : S_2)\) in every state, where \(I(F:G) = D_{F \cup G}(h_{F \cup G} \Vert h_F \otimes h_G)\).}

\emph{(b) (Distinguishability bound on cost change.) Let \(\Omega, \Omega'\) be any two states on \(\mathcal{M}\), \(S\) a family with \(n_S \ge 2\), \(h = h_S(\Omega)\), \(h' = h_S(\Omega')\), and \(\tau = \frac{1}{2}\operatorname{tr}_S\lvert h' - h\rvert\). Then}

\[
\tau = \max\Big\{\frac{1}{2}\big\lvert \operatorname{Tr}\big((\Omega' - \Omega) g\big)\big\rvert : g \in \mathcal{A}_S,\; g = g^*,\; g^2 = 1\Big\}, \tag{3.11}
\]

\emph{attained at a distinction whenever \(h' \ne h\); \(\tau = 0\) if and only if \(h' = h\) (in particular whenever \(\Omega' = w \Omega w^*\) for \(w \in U(\mathcal{A}_S')\)); and}

\[
\big\lvert c_S(\Omega') - c_S(\Omega) \big\rvert \le \tau \log(n_S - 1) + H_{\mathrm{bin}}(\tau). \tag{3.12}
\]

\emph{Proof.} (a) Since \(n_P = n_X n_S n_Y\), \(c_P = \log n_P - H_P = c_X + c_S + c_Y + M(X:S:Y)\), and \(c_P(w\Omega w^*) = c_P(\Omega)\) by Proposition 2.5(d). Substituting (3.4) for \(c_S\) yields (3.9). The binary cut \(c_P = c_{S_1} + c_{S_2} + I(S_1:S_2)\) with (3.4) on both factors gives (3.10).

\textbf{Restriction of the product.} For the information bound, realise the two factors on their minimal matrix spaces and let \(E_i\) be the ordinary trace-preserving conditional expectation onto \(\mathcal I_i\). Its tensor product maps the joint density \(\rho\) to \(\widetilde\rho=(E_1\otimes E_2)\rho\) and maps its product of marginals to \(E_1(\rho_1)\otimes E_2(\rho_2)\). These are the ambient densities of the two restricted functionals.

Equivalently, the intrinsic density \(k\) of either functional on \(\mathcal I_1\otimes\mathcal I_2\) is represented by \(W^{-1}k\), where the central \(W\) acts on each product block as the product of the two representation multiplicities. For supported \(k,\ell\), the \(-\log W\) terms cancel in the logarithmic difference on the support tested by \(k\), and \(\operatorname{Tr}(W^{-1}kA)=\operatorname{tr}_{I_1\cup I_2}(kA)\). The restricted product functional has intrinsic density \(h_{I_1}\otimes h_{I_2}\) because the intrinsic trace factors on simple tensors. A joint state is supported in the tensor product of its marginal supports, including after restriction. Relative-entropy data processing \mbox{\cite{bib-13,bib-14}} applied to \(E_1\otimes E_2\) therefore gives \(I(I_1:I_2)\le I(S_1:S_2)\).

(b) Put \(X = h' - h \in \mathcal{A}_S\); then \(X = X^*\) and \(\operatorname{tr}_S(X) = 0\). For any self-adjoint \(g \in \mathcal{A}_S\) with \(g^2 = 1\), \(-1 \le g \le 1\), so \(\lvert \operatorname{Tr}((\Omega' - \Omega)g)\rvert = \lvert \operatorname{tr}_S(Xg)\rvert \le \operatorname{tr}_S\lvert X\rvert = 2\tau\). Let \(Q_+, Q_-, Q_0 \in \mathcal{A}_S\) be the positive, negative, and zero spectral projections of \(X\); then \(g = Q_+ + Q_0 - Q_- \in \mathcal{A}_S\) satisfies \(g = g^*\), \(g^2 = 1\), and \(\operatorname{tr}_S(Xg) = \operatorname{tr}_S\lvert X\rvert\). If \(X \ne 0\), \(\operatorname{tr}_S(X) = 0\) forces \(Q_+ \ne 0\) and \(Q_- \ne 0\), so \(g \ne \pm 1\) is a distinction.

Representing \(\mathcal{A}_S\) faithfully as block-diagonal matrices on \(\mathbb{C}^{n_S}\) with trace \(\operatorname{tr}_S\), \(h\) and \(h'\) are density matrices on \(\mathbb{C}^{n_S}\) at trace distance \(\tau\), so Audenaert's sharp continuity estimate~\textcolor{accent}{\mbox{\cite[Theorem 1]{bib-22}}}, converted to natural logarithms, yields \(\lvert H_S(\Omega') - H_S(\Omega) \rvert \le \tau \log(n_S - 1) + H_{\mathrm{bin}}(\tau)\), which is (3.12). \(\square\)

\roomfor{146pt}
\section{4. Joint readings and pairwise maps}\label{joint-readings-and-pairwise-maps}

Return to the two tables in Figure II.1 and ask which table generated the reports. The second bit alone is fair in both. A test for a match distinguishes the two distributions. How much of each algebra must be retained to preserve \emph{every} such joint reading?

For commuting families \(S,U\), the joint state defines the bilinear functional \((A,B)\mapsto\omega(AB)\). Its slices determine the attention algebra and the pairwise transition maps. Their normalisations use the marginal densities. On two cells (\(M_2(\mathbb{C}) \otimes M_2(\mathbb{C})\)), the maximally correlated pure state \(\lvert\Phi^+\rangle\langle\Phi^+\rvert\) and the uniform product state \(I_2/2 \otimes I_2/2\) have identical marginal densities and blanks, while their transition maps are respectively transposition and \(A\mapsto\operatorname{Tr}(A)I/2\).

\roomfor{100pt}
\subsection{4.1 Which tests preserve the joint readings?}\label{which-tests-preserve-the-joint-readings}

\roomfor{62pt}

\textcolor{accent}{\textbf{Definition 4.1 (Slices, attention, far, nearness degree, and registration table).}} Let \(S\) and \(U\) be commuting families (\(\mathcal{A}_U \subseteq \mathcal{A}_S'\)) in any state \(\Omega\).

\begin{enumerate}
\tightlist
\item
  For each \(B \in \mathcal{A}_U\), the \textbf{slice} of \(S\) by \(B\) is the unique element \(s_B \in \mathcal{A}_S\) satisfying
\end{enumerate}

\[
\operatorname{tr}_S(s_B A) = \operatorname{Tr}(\Omega A B) \qquad \text{for all } A \in \mathcal{A}_S. \tag{4.1}
\]

Symmetrically, for \(A \in \mathcal{A}_S\), the slice of \(U\) by \(A\) is the unique \(s'_A \in \mathcal{A}_U\) satisfying \(\operatorname{tr}_U(s'_A B) = \operatorname{Tr}(\Omega A B)\) for all \(B \in \mathcal{A}_U\). 2. The \textbf{attention} of \(U\) on \(S\), denoted \(\mathcal{A}(S \mid U) \subseteq \mathcal{A}_S\), is the unital \(^*\)-subalgebra of \(\mathcal{A}_S\) generated by \(1\) and all slices \(\{s_B : B \in \mathcal{A}_U\}\). 3. Family \(U\) is \textbf{far} from \(S\) if \(\mathcal{A}(S \mid U) = \operatorname{alg}(h_S)\) (the commutative \(^*\)-subalgebra generated by \(1\) and \(h_S\)). Families \(S\) and \(U\) are \textbf{mutually far} if each is far from the other. A \textbf{division} of the stage is a finite set of pairwise commuting families whose insides generate \(\mathcal{M}\) and every pair of which is mutually far. 4. When \(S\) and \(U\) are commuting one-block families with spectral projections \(\{\Pi_a\}\) of \(h_S\) (\(g_a = \operatorname{tr}_S(\Pi_a)\), \(p_a = \operatorname{Tr}(\Omega \Pi_a)\)) and \(\{\Pi'_b\}\) of \(h_U\), let \(B_S = \operatorname{span}\{\Pi_a\}\) be the spectral-value algebra of \(S\) and \(E_0(A) = \sum_a \frac{\operatorname{tr}_S(\Pi_a A)}{g_a}\Pi_a\) its rendering. Define: - the \textbf{spectral-value information} \(m(S \mid U) = I(B_S : U) = H_{B_S} + H_U - H_{B_S \cup U}\), - the \textbf{degree of nearness} \(\nu(S \mid U) = I(S : U) - I(B_S : U)\), and - the \textbf{spectral-table mutual information} \(J(S : U)\) of the joint probability table \(p(a, b) = \operatorname{Tr}(\Omega \Pi_a \Pi'_b)\).

\roomfor{62pt}

\textcolor{accent}{\textbf{Proposition 4.2 (Attention minimality, far factorisation, and screen monotonicity).}} \emph{Let \(S\) and \(U\) be commuting families in any state \(\Omega\).}

\emph{(a) (Algebraic floor and growth.) For every \(B \in \mathcal{A}_U\), \(s_B\) exists uniquely, \((s_B)^* = s_{B^*}\), and \(s_1 = h_S\), so \(\operatorname{alg}(h_S) \subseteq \mathcal{A}(S \mid U)\). If \(\mathcal{A}_U \subseteq \mathcal{A}_{U'} \subseteq \mathcal{A}_S'\), then \(\mathcal{A}(S \mid U) \subseteq \mathcal{A}(S \mid U')\). If \(S\) and \(U\) are uncorrelated (\(\operatorname{Tr}(\Omega A B) = \operatorname{Tr}(\Omega A)\operatorname{Tr}(\Omega B)\) for all \(A \in \mathcal{A}_S, B \in \mathcal{A}_U\)), then \(s_B = \operatorname{Tr}(\Omega B) h_S\) and \(U\) is far from \(S\).}

\emph{(b) (Minimality of attention.) Let \(E : \mathcal{A}_S \to \mathcal{A}(S \mid U)\) be the \(\operatorname{tr}_S\)-orthogonal rendering. Then \(\operatorname{Tr}(\Omega A B) = \operatorname{Tr}(\Omega E(A) B)\) for all \(A \in \mathcal{A}_S\) and \(B \in \mathcal{A}_U\). Conversely, if \(\mathcal{N} \subseteq \mathcal{A}_S\) is any unital \(^*\)-subalgebra whose \(\operatorname{tr}_S\)-orthogonal rendering \(E_{\mathcal{N}}\) satisfies \(\operatorname{Tr}(\Omega A B) = \operatorname{Tr}(\Omega E_{\mathcal{N}}(A) B)\) for all \(A \in \mathcal{A}_S, B \in \mathcal{A}_U\), then \(\mathcal{A}(S \mid U) \subseteq \mathcal{N}\).}

\emph{(c) (Far factorisation and asymmetry.) If \(U\) is far from \(S\), then for all \(A \in \mathcal{A}_S\) and \(B \in \mathcal{A}_U\),}

\[
\operatorname{Tr}(\Omega A B) = \sum_a \frac{\operatorname{tr}_S(\Pi_a A)}{g_a} \operatorname{Tr}(\Omega \Pi_a B). \tag{4.2}
\]

\emph{Far is not symmetric: on three cells in the pure state \(\lvert\psi\rangle = \sqrt{0.6}\,\lvert 000\rangle + \sqrt{0.4}\,\lvert 1{+}1\rangle\) (where \(\lvert +\rangle = (\lvert 0\rangle + \lvert 1\rangle)/\sqrt{2}\)), cell \(1\) is far from cell \(0\), whereas cell \(0\) is not far from cell \(1\).}

\emph{(d) (Nearness degree, Holevo bound, and screen monotonicity.) Suppose \(S\) and \(U\) have one block each, with joint own density \(\rho = h_{S \cup U}\), rendered density \(E\rho = (E_0 \otimes \operatorname{id})(\rho)\), and doubly rendered density \(E_2\rho = (E_0 \otimes E'_0)(\rho)\). Write \(h_U^{(a)} = s'_{\Pi_a}/p_a\) for \(p_a > 0\). Then:}

\begin{enumerate}
\tightlist
\item
  \emph{\(\nu(S \mid U) = D_{S \cup U}(\rho \Vert E\rho) \ge 0\), vanishing if and only if \(U\) is far from \(S\), and \(m(S \mid U) + \nu(S \mid U) = I(S : U)\).}
\item
  \emph{\(m(S \mid U) = H_U - \sum_{a : p_a > 0} p_a H(h_U^{(a)}) \in [0, \min(H(p), H_U)]\), vanishing iff all \(h_U^{(a)}\) (\(p_a > 0\)) coincide, and attaining \(H(p)\) iff \(h_U^{(a)} h_U^{(a')} = 0\) for every pair of distinct labels \(a,a'\) of positive weight (\(p_a>0\) and \(p_{a'}>0\)).}
\item
  \emph{For all \(A \in \mathcal{A}_S\) and \(B \in \mathcal{A}_U\),}
\end{enumerate}

\[
\Big\lvert \operatorname{Tr}(\Omega A B) - \sum_a \frac{\operatorname{tr}_S(\Pi_a A)}{g_a} \operatorname{Tr}(\Omega \Pi_a B) \Big\rvert \le \sqrt{2 \nu(S \mid U)}\, \|A\|\,\|B\|. \tag{4.3}
\]

\begin{enumerate}
\setcounter{enumi}{3}
\tightlist
\item
  \emph{\(I(S : U) = J(S : U) + D_{S \cup U}(\rho \Vert E_2\rho)\), so \(J(S : U) \le m(S \mid U) \le I(S : U)\), with \(J(S : U) = I(S : U)\) if and only if \(S\) and \(U\) are mutually far.}
\item
  \emph{If \(\mathcal{A}_U \subseteq \mathcal{A}_{U'} \subseteq \mathcal{A}_S'\) with \(U'\) one-block, then \(\nu(S \mid U) \le \nu(S \mid U')\) and \(m(S \mid U) \le m(S \mid U')\). If a third one-block family \(V\) outside \(S \cup U\) satisfies the Markov screen condition \(I(S : U \cup V) = I(S : U)\), then \(m(S \mid V) \le m(S \mid U)\) and \(I(S : V) \le I(S : U)\).}
\end{enumerate}

\emph{Proof.} (a) Nondegeneracy of \(\operatorname{tr}_S\) gives unique \(s_B\). Since \(A\) and \(B\) commute, \(\operatorname{tr}_S((s_B)^* A) = \overline{\operatorname{tr}_S(s_B A^*)} = \overline{\operatorname{Tr}(\Omega A^* B)} = \operatorname{Tr}(\Omega B^* A) = \operatorname{Tr}(\Omega A B^*) = \operatorname{tr}_S(s_{B^*} A)\), so \((s_B)^* = s_{B^*}\). Setting \(B = 1\) gives \(s_1 = h_S\). Monotonicity in \(U\) and the uncorrelated case are immediate from (4.1).

(b) For any \(A \in \mathcal{A}_S\) and \(B \in \mathcal{A}_U\), since \((s_B)^* = s_{B^*} \in \mathcal{A}(S \mid U)\) and \(E\) is \(\operatorname{tr}_S\)-self-adjoint, \(\operatorname{Tr}(\Omega A B) = \operatorname{tr}_S(s_B A) = \operatorname{tr}_S(E(s_B) A) = \operatorname{tr}_S(s_B E(A)) = \operatorname{Tr}(\Omega E(A) B)\). Conversely, if \(\operatorname{Tr}(\Omega A B) = \operatorname{Tr}(\Omega E_{\mathcal{N}}(A) B)\) for all \(A, B\), then \(\operatorname{tr}_S((s_B - E_{\mathcal{N}}(s_B)) A) = 0\) for all \(A\), forcing \(s_B = E_{\mathcal{N}}(s_B) \in \mathcal{N}\) for every \(B\), hence \(\mathcal{A}(S \mid U) \subseteq \mathcal{N}\).

(c) When \(\mathcal{A}(S \mid U) = \operatorname{alg}(h_S) = \operatorname{span}\{\Pi_a\}\), \(E(A) = E_0(A) = \sum_a \frac{\operatorname{tr}_S(\Pi_a A)}{g_a} \Pi_a\), and (b) gives (4.2).

On three cells with \(\lvert\psi\rangle = \sqrt{0.6}\,\lvert 000\rangle + \sqrt{0.4}\,\lvert 1{+}1\rangle\), the reduced density on cells \(0\) and \(1\) is \(0.6\,\lvert 0\rangle\langle 0\rvert \otimes \lvert 0\rangle\langle 0\rvert + 0.4\,\lvert 1\rangle\langle 1\rvert \otimes \lvert +\rangle\langle +\rvert\). Every slice on cell \(0\) from cell \(1\) lies in \(\operatorname{span}\{\lvert 0\rangle\langle 0\rvert, \lvert 1\rangle\langle 1\rvert\} = \operatorname{alg}(h_0)\), so cell \(1\) is far from cell \(0\); conversely, slices on cell \(1\) by \(\lvert 0\rangle\langle 0\rvert\) and \(\lvert 1\rangle\langle 1\rvert\) of cell \(0\) are \(0.6\,\lvert 0\rangle\langle 0\rvert\) and \(0.4\,\lvert +\rangle\langle +\rvert\), which do not commute and generate all of \(M_2(\mathbb{C}) \ne \operatorname{alg}(h_1)\).

(d) Write \(E = E_0 \otimes \operatorname{id}\). Then \(E\rho = \sum_a (\Pi_a / g_a) \otimes s'_{\Pi_a}\), which has entropy \(H(E\rho) = H_{B_S \cup U} + \sum_a p_a \log g_a\), while \(H_S = H(p) + \sum_a p_a \log g_a\) and \(H_{B_S} = H(p)\). Because \(\log_+ E\rho\) lies in the range of \(E\), \(\operatorname{tr}(\rho \log E\rho) = \operatorname{tr}(E\rho \log E\rho)\), giving

\[
\begin{aligned}
D(\rho \Vert E\rho) &= H(E\rho) - H(\rho) = (H_S - H_{B_S}) + (H_{B_S \cup U} - H_{S \cup U}) \\
&= I(S : U) - I(B_S : U) = \nu(S \mid U) \ge 0,
\end{aligned}
\]

vanishing iff \(\rho = E\rho\), iff every slice \(s_B\) lies in \(\operatorname{span}\{\Pi_a\}\), iff \(U\) is far from \(S\).

\textbf{The mixing bound (2).} The density \(h_{B_S \cup U} = \sum_{a : p_a > 0} \Pi_a \otimes (p_a h_U^{(a)})\) has entropy \(H(p) + \sum_{a : p_a > 0} p_a H(h_U^{(a)})\), yielding \(m(S \mid U) = H_U - \sum_a p_a H(h_U^{(a)})\); nonnegativity and equality follow from strict concavity of entropy, and \(m=\sum_a p_a D(h_U^{(a)}\Vert h_U)\).

For each positive \(p_a\), put \(\tau=h_U^{(a)}\), \(T=p_a\tau\) and \(V=h_U-T\geq0\). Take both inverses on \(Q=\operatorname{supp}h_U\). For \(s>0\) we have \(T+V+sQ\ge T+sQ>0\) on that space, so

\[
(T+sQ)^{-1}-(T+V+sQ)^{-1}\ge0.
\]

Although \(T\) may vanish on part of \(Q\), the trace against \(\tau\) sees only its positive support. There the first resolvent stays bounded as \(s\) decreases to zero. Integrating the trace of the difference gives \(\operatorname{tr}_U[\tau(\log(T+V)-\log T)]\geq0\), with logarithms tested on the support of \(\tau\).

If \(\operatorname{tr}_U(\tau V)>0\), the integrand is strictly positive for all sufficiently large \(s\), since its leading term is \(s^{-2}\operatorname{tr}_U(\tau V)\). If this trace is zero, \(V\) annihilates that support, giving equality. Thus \(D(\tau\Vert h_U)\leq-\log p_a\) with equality precisely when the other positive-weight states have orthogonal supports to \(\tau\). Summing gives the entropy-of-mixing upper bound~\textcolor{accent}{\mbox{\cite[Theorem 11.10]{bib-18}}}. Holevo's accessible-information bound~\textcolor{accent}{\mbox{\cite{bib-19}}} concerns the additional step of decoding the ensemble into classical outcomes.

\textbf{The error in a joint reading (3).} For (4.3), \(\operatorname{Tr}(\Omega A B) - \sum_a \frac{\operatorname{tr}_S(\Pi_a A)}{g_a}\operatorname{Tr}(\Omega \Pi_a B) = \operatorname{tr}((\rho - E\rho)(A \otimes B))\), which is bounded in modulus by \(\|\rho - E\rho\|_1 \|A\|\|B\| \le \sqrt{2 D(\rho \Vert E\rho)}\,\|A\|\|B\|\) by Pinsker's inequality~\textcolor{accent}{\mbox{\cite[Theorem 5.38]{bib-21}}} in natural logarithms. For commuting densities this reduces to the classical bound~\textcolor{accent}{\mbox{\cite[Theorem 5.15]{bib-21}}}.

\textbf{Rendering both sides (4).} Since \(\log(h_S \otimes h_U)\) lies in the range of \(E_2\), \(I(S : U) = D(\rho \Vert h_S \otimes h_U) = D(\rho \Vert E_2\rho) + D(E_2\rho \Vert h_S \otimes h_U) = D(\rho \Vert E_2\rho) + J(S : U)\), and \(\rho = E_2\rho\) iff both \(E_0 \otimes \operatorname{id}\) and \(\operatorname{id} \otimes E'_0\) fix \(\rho\), i.e., \(S\) and \(U\) are mutually far.

\textbf{Enlargement and screening (5).} The partial trace from \(S \cup U'\) to \(S \cup U\) intertwines \(E_0 \otimes \operatorname{id}\), so data processing~\textcolor{accent}{\mbox{\cite{bib-13}}} gives \(\nu(S \mid U) \le \nu(S \mid U')\) and \(m(S \mid U) = D(E\rho_{SU} \Vert h_S \otimes h_U) \le D(E\rho_{SU'} \Vert h_S \otimes h_{U'}) = m(S \mid U')\). Under \(I(S : U \cup V) = I(S : U)\), both \(I(S : V) \le I(S : U \cup V) = I(S : U)\) and \(0 = I(S : U \cup V) - I(S : U) = [\nu(S \mid U \cup V) - \nu(S \mid U)] + [m(S \mid U \cup V) - m(S \mid U)]\) force \(m(S \mid U \cup V) = m(S \mid U)\), whence \(m(S \mid V) \le m(S \mid U \cup V) = m(S \mid U)\). \(\square\)

\roomfor{62pt}

\textcolor{accent}{\textbf{Corollary 4.3 (Least pair of interfaces preserving the joint readings).}} Fix commuting family algebras \(\mathcal A_S,\mathcal A_U\) and a state \(\omega\). Let \(J_S=\mathcal A(S\mid U)\) and \(J_U=\mathcal A(U\mid S)\), and let \(E_S,E_U\) be the renderings onto them for the respective containing traces \(\operatorname{tr}_S,\operatorname{tr}_U\). For every \(A\in\mathcal A_S\) and \(B\in\mathcal A_U\),

\[
\omega(AB)=\omega\!\left(E_S(A)E_U(B)\right),\qquad s_B=s_{E_U(B)},\qquad s'_A=s'_{E_S(A)}.
\]

Among pairs of unital \(^*\)-subalgebras whose renderings preserve every joint reading, \((J_S,J_U)\) is the least under inclusion in each coordinate. With the original trace pairings restricted to the retained algebras, a second application returns exactly \((J_S,J_U)\).

\emph{Proof.} Proposition 4.2(b) allows \(A\) to be replaced by \(E_S(A)\) in every joint reading. Commutation and the same proposition with \(S,U\) exchanged allow \(B\) to be replaced by \(E_U(B)\). Applying both identities proves joint preservation. For all \(A\in\mathcal A_S\) we also have

\[
\operatorname{tr}_S(s_B A)=\omega(AB)=\omega\!\left(AE_U(B)\right)=\operatorname{tr}_S\!\left(s_{E_U(B)} A\right).
\]

Nondegeneracy of the trace pairing gives equality of the slices. Exchanging the families gives the other slice identity. Thus restricting either slicing partner retains the full set of slices on the opposite side. Each slice already lies in its corresponding \(J\), where it satisfies the same defining equation against every retained test. The inherited trace is faithful there, so this representative is unique. Those slices generate the respective retained algebras, proving the one-pass assertion.

For leastness, suppose renderings \(F_S,F_U\) onto another pair satisfy \(\omega(AB)=\omega(F_S(A)F_U(B))\) for all \(A,B\). Substituting \(F_S(A)\) for \(A\) and using \(F_S^2=F_S\) gives \(\omega(F_S(A)B)=\omega(AB)\). Proposition 4.2(b) puts \(J_S\) in the range of \(F_S\). Substitution of \(F_U(B)\) for \(B\) gives the corresponding inclusion for \(J_U\). The displayed joint identity shows that the least pair itself qualifies. \(\square\)

The two attention algebras are the support algebras of the unital algebra generated by the joint density \(\widehat\rho\) on the abstract tensor product~\textcolor{accent}{\mbox{\cite[Lemma 7 and (22)]{bib-63}}}. Indeed, the functionals \(X\mapsto\operatorname{tr}_U(XB)\) exhaust the dual of \(\mathcal A_U\). The slices in (4.1) therefore generate exactly the algebra of coefficients on the first side, and likewise on the second. Orthogonal rendering preserves all joint readings precisely when it fixes \(\widehat\rho\) under the product trace pairing. A related construction for system--environment couplings is Zanardi's interaction algebra~\textcolor{accent}{\mbox{\cite{bib-62}}}.

The inherited trace matters even for independent families. Take \(\mathcal A_S=M_3(\mathbb C)\) with density \(h_S=\operatorname{diag}(1/2,1/4,1/4)\) and a commuting tensor partner in a product state. Every source-side slice is a multiple of \(h_S\), and \(s_1=h_S\), so \(J_S=\{\operatorname{diag}(a,b,b):a,b\in\mathbb C\}\). Its two minimal projections have original trace weights \(1,2\) and state probabilities \(1/2,1/2\). With the inherited trace the density is still \(h_S\). Giving the same projections their own trace weights \(1,1\) instead makes the restricted density \(I/2\). For the product state the source-side slices then generate only the scalars. Proposition 3.2(b) gives the conversion between these two descriptions.

A collision of positive eigenvalues can change the algebra \(B_S=\operatorname{alg}(h_S)\) and hence \(\nu,m,J\). Product states have \(\nu=m=J=0\) throughout any such collision. The next correlated example exhibits a jump while each family keeps at least two distinct positive own weights.

\roomfor{62pt}

\textcolor{accent}{\textbf{Example 4.4 (Finite discontinuity of \(\nu\), \(m\), and \(J\) at spectral collision).}} On \((\mathbb{C}^3)^{\otimes 3}\) with standard basis \(\{e_0, e_1, e_2\}\) per factor, consider the smooth one-parameter family of pure states (\(\lvert\varepsilon\rvert < \frac{1}{8}\))

\[
\lvert\psi_\varepsilon\rangle = \sqrt{\frac{1}{4} + \varepsilon}\, e_0^{\otimes 3} + \sqrt{\frac{1}{4} - \varepsilon}\, e_1^{\otimes 3} + \sqrt{\frac{1}{2}}\, e_2^{\otimes 3}, \tag{4.4}
\]

and take \(S\) and \(U\) to be the first two factors \(M_3(\mathbb{C}) \otimes I \otimes I\) and \(I \otimes M_3(\mathbb{C}) \otimes I\). Their joint density is the diagonal state \(\rho_\varepsilon = (\frac{1}{4}+\varepsilon) P_{00} + (\frac{1}{4}-\varepsilon) P_{11} + \frac{1}{2} P_{22}\), converging smoothly to \(\rho_0\) at trace distance \(\lvert\varepsilon\rvert\). For every \(\varepsilon \ne 0\), the three eigenvalues of \(h_S\) are distinct, so \(B_S = \operatorname{span}\{P_0, P_1, P_2\}\) contains every slice of \(S\) by \(U\); thus \(\nu(S \mid U) = 0\) and \(m(S \mid U) = J(S : U) = H(\frac{1}{4}+\varepsilon, \frac{1}{4}-\varepsilon, \frac{1}{2})\).

At \(\varepsilon = 0\), the first two eigenvalues merge to \(\frac{1}{4}\), collapsing \(B_S\) to \(\operatorname{span}\{P_0 + P_1, P_2\}\) even though \(h_S\) still has two distinct nonzero weights (\(\frac{1}{4}\) and \(\frac{1}{2}\)). Consequently, at \(\varepsilon = 0\), \(I(S : U) = \frac{3}{2}\log 2\) while \(m(S \mid U) = J(S : U) = \log 2\), so \(\nu(S \mid U)\) jumps discontinuously from \(0\) to \(\frac{1}{2}\log 2\).

For a simple spectrum of \(h_S\), the loss \(\nu(S\mid U)\) is the one-sided diagonal discord measured on \(S\)~\textcolor{accent}{\mbox{\cite[Eq. (1)--(2)]{bib-64}}}, with the same logarithm convention. At a repeated eigenvalue we keep only the eigenvalue label. Diagonal discord allows a rank-one eigenbasis within the repeated eigenspace. At \(\varepsilon=0\) here the displayed basis preserves the entire joint density, so diagonal discord vanishes while \(\nu(S\mid U)=\tfrac12\log 2\).

\roomfor{100pt}
\subsection{4.2 From a joint reading to a round trip}\label{from-a-joint-reading-to-a-round-trip}

The joint slices can be normalised on the supports of the two marginal states without choosing eigenvectors. This construction is smooth along smooth paths of fixed marginal ranks, including at repeated positive eigenvalues.

\roomfor{62pt}

\textcolor{accent}{\textbf{Definition 4.5 (Canonical pairwise transition maps, KMS inner product, round-trip correlation, and pulled blank).}} Let \(S\) and \(U\) be commuting families (\(\mathcal{A}_U \subseteq \mathcal{A}_S'\)) in any state \(\Omega\), with own densities \(h_S, h_U\), support projections \(p_S = \operatorname{supp}(h_S)\), \(p_U = \operatorname{supp}(h_U)\), support ranks \(r_S = \operatorname{tr}_S(p_S)\), \(r_U = \operatorname{tr}_U(p_U)\), and pseudo-inverse square roots \(h_S^{-1/2}, h_U^{-1/2}\) (zero on kernels).

\begin{enumerate}
\tightlist
\item
  The \textbf{KMS form} on \(\mathcal{A}_S\) is the positive semidefinite sesquilinear form
\end{enumerate}

\[
\langle X, Y \rangle_{S, \Omega} = \operatorname{tr}_S\big(h_S^{1/2} X^* h_S^{1/2} Y\big) \qquad (X, Y \in \mathcal{A}_S), \tag{4.5}
\]

which restricts to a nondegenerate Hilbert-space inner product on the compressed algebra \(p_S \mathcal{A}_S p_S\), and similarly \(\langle \cdot, \cdot \rangle_{U, \Omega}\) on \(p_U \mathcal{A}_U p_U\). 2. The \textbf{canonical pairwise transition maps} \(\Phi_{S \leftarrow U} : \mathcal{A}_U \to \mathcal{A}_S\) and \(\Phi_{U \leftarrow S} : \mathcal{A}_S \to \mathcal{A}_U\) are defined by

\[
\Phi_{S \leftarrow U}(B) = h_S^{-1/2} s_B h_S^{-1/2}, \qquad \Phi_{U \leftarrow S}(A) = h_U^{-1/2} s'_A h_U^{-1/2}. \tag{4.6}
\]

\begin{enumerate}
\setcounter{enumi}{2}
\tightlist
\item
  The \textbf{round-trip operator} on \(\mathcal{A}_S\) is \(M_{S|U} = \Phi_{S \leftarrow U} \circ \Phi_{U \leftarrow S} : \mathcal{A}_S \to \mathcal{A}_S\), and its \textbf{faithful-transfer set} is \(\mathcal{F}_{S|U} = \{A \in p_S \mathcal{A}_S p_S : M_{S|U}(A) = A\}\).
\item
  The \textbf{round-trip correlation invariant} of the pair \((S, U)\) is the basis-free operator trace on \(p_S \mathcal{A}_S p_S\):
\end{enumerate}

\[
\eta(S : U) = \operatorname{Tr}_{p_S \mathcal{A}_S p_S}\big(M_{S|U}\big) - 1. \tag{4.7}
\]

\begin{enumerate}
\setcounter{enumi}{4}
\tightlist
\item
  The \textbf{pulled reference state} (or \textbf{pulled support blank}) of \(U\) on \(S\) is
\end{enumerate}

\[
\sigma_{S|U} = \frac{1}{r_U} s_{h_U^+} \in \mathcal{A}_S. \tag{4.8}
\]

We use \emph{map} here because the two directions need not be completely positive. For example, the maximally correlated pure state on two cells gives transposition in Schmidt coordinates (Theorem 6.11(c)). Tensoring transposition with the identity sends \(|\Phi^+\rangle\langle\Phi^+|\) from §1.1 to half the swap, which has a negative eigenvalue. The diagonal mixing channel in Theorem 4.9 is completely positive.

\roomfor{62pt}

\textcolor{accent}{\textbf{Theorem 4.6 (Structure of the pairwise transition maps and round-trip operator).}} \emph{Let \(\mathcal{A}_U \subseteq \mathcal{A}_S'\) in any state \(\Omega\).}

\emph{(a) (Algebraic properties and complete copositivity.) \(\Phi_{S \leftarrow U} : \mathcal{A}_U \to p_S \mathcal{A}_S p_S\) is linear, \(^*\)-preserving, positive, satisfies \(\Phi_{S \leftarrow U}(1) = \Phi_{S \leftarrow U}(p_U) = p_S\), and preserves expectations: \(\operatorname{tr}_S(h_S \Phi_{S \leftarrow U}(B)) = \operatorname{Tr}(\Omega B)\). It is \textbf{completely copositive}: for every \(m \ge 1\) and all \(X_1, \dots, X_m \in \mathcal{A}_U\) and \(B_1, \dots, B_m \in \mathcal{A}_S\),}

\[
\sum_{i,j=1}^m B_i^* \, \Phi_{S \leftarrow U}(X_j^* X_i) \, B_j \ge 0. \tag{4.9}
\]

\emph{Consequently, \(\Phi_{S \leftarrow U}\) satisfies the \textbf{opposite-algebra Kadison--Schwarz inequality}}

\[
\Phi_{S \leftarrow U}(X X^*) \ge \Phi_{S \leftarrow U}(X)^* \Phi_{S \leftarrow U}(X) \qquad (X \in \mathcal{A}_U), \tag{4.10}
\]

\emph{and whenever equality holds in (4.10), \(\Phi_{S \leftarrow U}(Y X^*) = \Phi_{S \leftarrow U}(X)^* \Phi_{S \leftarrow U}(Y)\) for every \(Y \in \mathcal{A}_U\). Complete copositivity cannot be upgraded to complete positivity: on two cells in the maximally correlated pure state \(\lvert\Phi^+\rangle = \frac{1}{\sqrt{2}}(e_0 \otimes e_0 + e_1 \otimes e_1)\), \(\Phi_{U \leftarrow S}(A \otimes I) = I \otimes A^{\mathsf T}\) is the matrix transpose, which is not \(2\)-positive.}

\emph{(b) (KMS duality.) For all \(A \in \mathcal{A}_S\) and \(B \in \mathcal{A}_U\),}

\[
\langle A, \Phi_{S \leftarrow U}(B) \rangle_{S, \Omega} = \operatorname{Tr}(\Omega A^* B) = \langle \Phi_{U \leftarrow S}(A), B \rangle_{U, \Omega}. \tag{4.11}
\]

\emph{For each fixed input, the corresponding pairing identity in (4.11) uniquely determines the output in the supported receiving corner. This is uniqueness after the KMS form has been fixed.}

\emph{(c) (Round-trip operator and faithful-transfer algebra.) \(M_{S|U}\) maps \(\mathcal{A}_S\) into \(p_S \mathcal{A}_S p_S\), fixes \(p_S\), preserves adjoints, positivity, and expectations, and is self-adjoint and positive semidefinite for \(\langle \cdot, \cdot \rangle_{S, \Omega}\) with every eigenvalue on \(p_S \mathcal{A}_S p_S\) lying in \([0, 1]\). The fixed set \(\mathcal{F}_{S|U}\) is a unital \(^*\)-subalgebra of \(p_S \mathcal{A}_S p_S\), and \(\Phi_{U \leftarrow S}\big|_{\mathcal{F}_{S|U}} : \mathcal{F}_{S|U} \to \mathcal{F}_{U|S}\) is a \(^*\)-anti-isomorphism (with inverse \(\Phi_{S \leftarrow U}\big|_{\mathcal{F}_{U|S}}\)). Moreover:}

\begin{enumerate}
\tightlist
\item
  \emph{\(U\) is far from \(S\) if and only if \(\Phi_{S \leftarrow U}(\mathcal{A}_U) \subseteq \operatorname{alg}(h_S)\).}
\item
  \emph{\(S\) and \(U\) are uncorrelated if and only if \(M_{S|U}(A) = \operatorname{Tr}(\Omega A) p_S\) for all \(A \in \mathcal{A}_S\).}
\end{enumerate}

\emph{Proof.} \textbf{Support and normalisation (a).} Linearity and adjoint preservation follow from Proposition 4.2(a). By Proposition 2.5(b), \((1 - p_U)\Omega = 0\), so \(s_{p_U} = s_1 = h_S\) and \(\Phi_{S \leftarrow U}(1) = \Phi_{S \leftarrow U}(p_U) = h_S^{-1/2} h_S h_S^{-1/2} = p_S\). Since \(p_S\Omega=\Omega=\Omega p_S\) and \([p_S,B]=0\), \(\omega(AB)=\omega(p_S A p_S B)\) for all \(A\in\mathcal A_S\). Equation (4.1) and nondegeneracy of the trace pairing give \(p_S s_B p_S=s_B\), and hence \(\operatorname{tr}_S(h_S \Phi_{S \leftarrow U}(B)) = \operatorname{tr}_S(p_S s_B) = \operatorname{tr}_S(s_B) = \operatorname{Tr}(\Omega B)\).

\textbf{Why the order of the factors reverses.} To prove complete copositivity (4.9), set \(M = \sum_{i,j=1}^m B_i^* \Phi_{S \leftarrow U}(X_j^* X_i) B_j \in \mathcal{A}_S\) and test against any \(C \in \mathcal{A}_S\). Define \(Y_i = h_S^{-1/2} B_i C \in \mathcal{A}_S\); then \(Y_j^* = C^* B_j^* h_S^{-1/2}\). Using cyclicity of \(\operatorname{tr}_S\) and commutation of \(\mathcal{A}_S\) with \(\mathcal{A}_U\),

\[
\begin{aligned}
\operatorname{tr}_S(C^* M C) &= \sum_{i,j=1}^m \operatorname{tr}_S\big(s_{X_j^* X_i} \, Y_j Y_i^*\big) = \sum_{i,j=1}^m \operatorname{Tr}\big(\Omega \, Y_j Y_i^* X_j^* X_i\big) \\
&= \operatorname{Tr}\Big(\Omega \, \Big(\sum_{j=1}^m X_j Y_j^*\Big)^* \Big(\sum_{i=1}^m X_i Y_i^*\Big)\Big) \ge 0,
\end{aligned}
\]

where \((X_j Y_j^*)^* (X_i Y_i^*) = Y_j X_j^* X_i Y_i^* = Y_j Y_i^* X_j^* X_i\) because \(X_j^*, X_i \in \mathcal{A}_U\) commute with \(Y_i^* \in \mathcal{A}_S\). Thus \(\operatorname{tr}_S(C^* M C) \ge 0\) for every \(C \in \mathcal{A}_S\), which implies \(M \ge 0\). Taking \(m = 1\) proves positivity. Taking \(m = 2\) with \((X_1, X_2) = (1, X^*)\) and \((B_1, B_2) = (-\Phi_{S \leftarrow U}(X), 1)\) gives

\[
\Phi_{S \leftarrow U}(X)^* p_S \Phi_{S \leftarrow U}(X) - \Phi_{S \leftarrow U}(X)^* \Phi_{S \leftarrow U}(X) - \Phi_{S \leftarrow U}(X)^* \Phi_{S \leftarrow U}(X) + \Phi_{S \leftarrow U}(X X^*) \ge 0,
\]

which simplifies (since \(p_S \Phi_{S \leftarrow U}(X) = \Phi_{S \leftarrow U}(X)\)) to (4.10). This is Choi's Schwarz inequality~\textcolor{accent}{\mbox{\cite[Corollary 2.8]{bib-25}}} applied to the map from the opposite algebra into the supported corner, where \(p_S\) is the identity.

If equality holds in (4.10), then for any \(Y \in \mathcal{A}_U\) and \(\lambda \in \mathbb{C}\), applying (4.9) to \((X_1, X_2, X_3) = (1, X^*, Y^*)\) with \((B_1, B_2, B_3) = (-\Phi(X) - \lambda \Phi(Y), 1, \lambda 1)\) yields a nonnegative operator quadratic in \(\lambda\) whose constant term vanishes by hypothesis; hence its linear term in \(\lambda\) vanishes, forcing \(\Phi_{S \leftarrow U}(Y X^*) = \Phi_{S \leftarrow U}(X)^* \Phi_{S \leftarrow U}(Y)\).

On \(\lvert\Phi^+\rangle = \frac{1}{\sqrt{2}}(e_0 \otimes e_0 + e_1 \otimes e_1)\), \(h_U = \frac{1}{2} I_2\), \(s'_{A \otimes I} = \frac{1}{2}(I \otimes A^{\mathsf T})\), and \(\Phi_{U \leftarrow S}(A \otimes I) = I \otimes A^{\mathsf T}\); the transpose fails \(2\)-positivity since its Choi matrix \(\sum_{i,j} E_{ij} \otimes E_{ji}\) (the swap operator) has eigenvalue \(-1\).

\textbf{Adjunction (b).} Since \(p_S s_B p_S = s_B\), \(\langle A, \Phi_{S \leftarrow U}(B) \rangle_{S, \Omega} = \operatorname{tr}_S(h_S^{1/2} A^* h_S^{1/2} h_S^{-1/2} s_B h_S^{-1/2}) = \operatorname{tr}_S(p_S A^* s_B) = \operatorname{tr}_S(s_B A^*) = \operatorname{Tr}(\Omega A^* B)\). The symmetric computation on \(U\) gives \(\langle \Phi_{U \leftarrow S}(A), B \rangle_{U, \Omega} = \operatorname{Tr}(\Omega B A^*) = \operatorname{Tr}(\Omega A^* B)\). If two supported outputs have the same pairings against every receiving element, test their difference against itself. Its KMS norm is zero; nondegeneracy on the supported corner gives equality. Kernel components would be invisible without this supported-codomain requirement.

\textbf{The spectrum (c).} By (b), \(\langle A_1, M_{S|U}(A_2) \rangle_{S, \Omega} = \langle \Phi_{U \leftarrow S}(A_1), \Phi_{U \leftarrow S}(A_2) \rangle_{U, \Omega}\), so \(M_{S|U}\) is KMS-self-adjoint and positive semidefinite on \(p_S \mathcal{A}_S p_S\). Every eigenvalue is therefore real. Since the map preserves adjoints, the Hermitian parts of \(A\) and \(iA\) for an eigenmatrix \(A\) satisfy the same eigenvalue equation, and at least one is nonzero. If \(H = H^* \in p_S \mathcal{A}_S p_S\) is a nonzero eigenmatrix with \(M_{S|U}(H) = \mu H\), then \(\mu \ge 0\), and \(\|H\| 1 \pm H \ge 0\) implies (by positivity and \(M_{S|U}(1) = p_S\)) \(\|H\| p_S \pm \mu H \ge 0\), whence \(\mu \le 1\).

\textbf{The fixed algebra.} Let \(A \in \mathcal{F}_{S|U}\), so \(M_{S|U}(A) = A\) and \(A = p_S A p_S\). Applying (4.10) first to \(\Phi_{U \leftarrow S}\) (with \(X = A\)), then using positivity of \(\Phi_{S \leftarrow U}\) and applying (4.10) to \(\Phi_{S \leftarrow U}\) with argument \(\Phi_{U \leftarrow S}(A)^*\), we obtain

\[
\begin{aligned}
M_{S|U}(A A^*) &= \Phi_{S \leftarrow U}\big(\Phi_{U \leftarrow S}(A A^*)\big) \\
&\ge \Phi_{S \leftarrow U}\big(\Phi_{U \leftarrow S}(A)^* \Phi_{U \leftarrow S}(A)\big) \ge M_{S|U}(A) M_{S|U}(A)^* = A A^*.
\end{aligned}
\]

Since \(M_{S|U}\) preserves \(h_S\)-expectations, \(\operatorname{tr}_S(h_S [M_{S|U}(A A^*) - A A^*]) = 0\), forcing equality throughout and in particular \(\operatorname{tr}_U(h_U [\Phi_{U \leftarrow S}(A A^*) - \Phi_{U \leftarrow S}(A)^* \Phi_{U \leftarrow S}(A)]) = 0\). Because both operators lie in \(p_U \mathcal{A}_U p_U\) where \(h_U\) is strictly positive, \(\Phi_{U \leftarrow S}(A A^*) = \Phi_{U \leftarrow S}(A)^* \Phi_{U \leftarrow S}(A)\).

By the equality clause of (a), \(\Phi_{U \leftarrow S}(Y A^*) = \Phi_{U \leftarrow S}(A)^* \Phi_{U \leftarrow S}(Y)\) for every \(Y \in \mathcal{A}_S\). Replacing \(A\) by \(A^*\) shows \(\Phi_{U \leftarrow S}(Y A) = \Phi_{U \leftarrow S}(A) \Phi_{U \leftarrow S}(Y)\) for all \(Y \in \mathcal{A}_S\) and \(A \in \mathcal{F}_{S|U}\). Applying the same argument to \(\Phi_{U \leftarrow S}(A) \in \mathcal{F}_{U|S}\) shows that for \(A, B \in \mathcal{F}_{S|U}\), \(M_{S|U}(AB) = \Phi_{S \leftarrow U}(\Phi_{U \leftarrow S}(B) \Phi_{U \leftarrow S}(A)) = M_{S|U}(A) M_{S|U}(B) = AB\), so \(\mathcal{F}_{S|U}\) is a unital \(^*\)-subalgebra of \(p_S \mathcal{A}_S p_S\) and \(\Phi_{U \leftarrow S}\big|_{\mathcal{F}_{S|U}} : \mathcal{F}_{S|U} \to \mathcal{F}_{U|S}\) is a \(^*\)-anti-isomorphism.

\textbf{Factorisation.} Finally, \(s_B = h_S^{1/2} \Phi_{S \leftarrow U}(B) h_S^{1/2}\) implies that all \(s_B \in \operatorname{alg}(h_S)\) iff all \(\Phi_{S \leftarrow U}(B) \in \operatorname{alg}(h_S)\), proving (1). For (2), independence means \(s'_A = \operatorname{Tr}(\Omega A) h_U\) for all \(A \in \mathcal{A}_S\), i.e., \(\Phi_{U \leftarrow S}(A) = \operatorname{Tr}(\Omega A) p_U\), which is equivalent to \(M_{S|U}(A) = \operatorname{Tr}(\Omega A) p_S\) (since \(M_{S|U}(A) = \operatorname{Tr}(\Omega A) p_S\) implies \(\|\Phi_{U \leftarrow S}(A - \operatorname{Tr}(\Omega A) p_S)\|_{U,\Omega}^2 = 0\), so \(\Phi_{U \leftarrow S}(A) = \operatorname{Tr}(\Omega A) p_U\)). \(\square\)

\roomfor{62pt}

\textcolor{accent}{\textbf{Corollary 4.7 (Faithful-trace invariance of normalised KMS comparison).}} \emph{Fix the state functional \(\omega\) and the commuting family algebras \(\mathcal A_S,\mathcal A_U\). In Definition 4.5 replace their own traces by any faithful positive traces, and represent the same marginal functionals and slices using those traces. The marginal supports, KMS forms and normalised pairwise maps are unchanged. Hence the round trips, their fixed algebras and spectra, and \(\eta\) are unchanged. This includes singular marginal states. The trace in \(\eta\) is the ordinary trace of the linear endomorphism of the same supported vector space, not a reference trace being varied.}

\emph{Proof.} On a finite algebra \(\mathcal A=\bigoplus_cM_{k_c}\), any two faithful traces have weights \(w_c>0\) and \(w'_c>0\). Thus \(\tau'(X)=\tau(zX)\) for the positive invertible central element \(z=\bigoplus_c(w'_c/w_c)I_{k_c}\). Nondegeneracy of the trace pairing, with the functional \(\omega\) held fixed, gives

\[
h'=z^{-1}h,\qquad s'_B=z^{-1}s_B.
\]

Centrality and positivity imply that \(h'\) has the same support \(p\) as \(h\). Blockwise functional calculus gives

\[
(h')^{1/2}=z^{-1/2}h^{1/2},\qquad
(h')^{-1/2}=z^{1/2}h^{-1/2},
\]

where both inverse roots vanish on the same kernel. Consequently, for \(X,Y\in\mathcal A\),

\[
\tau'((h')^{1/2}X^*(h')^{1/2}Y)
=\tau(h^{1/2}X^*h^{1/2}Y),
\]

and the normalised slice is

\[
(h')^{-1/2}s'_B(h')^{-1/2}
=h^{-1/2}s_Bh^{-1/2}.
\]

Apply the same argument independently to the other family. Both maps agree on the same supported algebras, so their compositions and all the listed invariants agree. No inverse on an unsupported subspace has been used. \(\square\)

The invariant object here is the normalised comparison for a fixed state functional and fixed KMS construction. This does not select KMS geometry among other possible comparison forms. Nor does it make raw-slice attention, the chosen blank, reference cost or ambient native action trace-independent.

For example, on \(\mathbb C^2\) with \(\omega(x_0,x_1)=(x_0+x_1)/2\), the traces \(x_0+x_1\) and \(x_0+2x_1\) give densities \((1/2,1/2)\) and \((1/2,1/4)\). With an independent partner, the corresponding raw-slice attention algebras are respectively the scalars and all of \(\mathbb C^2\), while the KMS form is the same. Their normalised trace-reference functionals also differ. Embedded as the diagonal family in \(M_2\) with ambient vector \((|0\rangle+|1\rangle)/\sqrt2\), the first logarithmic slope is scalar and the second has gap \(\log2\), so the ambient acts differ. A pulled support blank may likewise change when its chosen input reference functional changes, even though the comparison map stays fixed.

\roomfor{100pt}
\subsection{4.3 Enlarging the receiving algebra}\label{enlarging-the-receiving-algebra}

Keep the source \(S\) fixed. Sending one observable out and back gives an operator on the source, so two different receivers can be compared there. The norm comparison goes in the opposite direction because it holds a \emph{receiver test} fixed.

\bookfigure{%
\foreach \x/\a/\name in {31/S/SOURCE,129/U/RECEIVER}{
  \draw[wire,rounded corners=2mm,draw=accent,fill=light] (\x-26,35) rectangle (\x+26,63);
  \node[platecap] at (\x,57) {\name};
  \node at (\x,49) {$p_{\a}\mathcal A_{\a}p_{\a}$};
  \node[note] at (\x,41) {$\langle\,\cdot\,,\,\cdot\,\rangle_{\a,\Omega}$};
}
\draw[wire,->,draw=accent,line width=.8pt] (57,54)--(103,54);
\draw[wire,->,draw=blueink,line width=.8pt] (103,44)--(57,44);
\node[note,text=accent] at (80,60) {$\Phi_{U\leftarrow S}$};
\node[note,text=blueink] at (80,38) {$\Phi_{S\leftarrow U}$};
\node at (80,26) {$M_{S\mid U}=\Phi_{S\leftarrow U}\circ\Phi_{U\leftarrow S}$};
\draw[gridline] (6,20)--(154,20);
\draw[gridline] (80,2)--(80,17);
\node[lead] at (42,14) {Fixed source, $U\subseteq U'$};
\node[lead] at (118,14) {Fixed test $B\in\mathcal A_U$};
\node at (42,6) {$M_{S\mid U}\le M_{S\mid U'}$};
\node at (118,6) {$\|B\|_{U',\Omega}\le\|B\|_{U,\Omega}$};
}{\emph{Figure II.3. The two arrows are adjoint for the indicated KMS inner products. With a fixed input \(A\) the round-trip quadratic form is the squared norm of the forward image. Enlarging the receiver changes that image. The contraction estimate compares the same \(B\) in the two receiving algebras.}}

The round-trip maps for \(U\) and \(U'\) act on the same \(S\)-side KMS space. Their order follows from a contraction for the inclusion \(\mathcal A_U\subseteq\mathcal A_{U'}\).

\roomfor{62pt}

\textcolor{accent}{\textbf{Theorem 4.8 (KMS contraction, multi-block operator monotonicity, and round-trip correlation).}} \emph{Let \(S, U, U'\) be families on \(\mathcal{M}\) with \(\mathcal{A}_U \subseteq \mathcal{A}_{U'} \subseteq \mathcal{A}_S'\) in any state \(\Omega\).}

\emph{(a) (KMS norm contraction.) For every \(B \in \mathcal{A}_U\),}

\[
\langle B, B \rangle_{U', \Omega} \le \langle B, B \rangle_{U, \Omega}. \tag{4.12}
\]

\emph{(b) (Multi-block operator and eigenvalue monotonicity.) As self-adjoint operators on the Hilbert space \((p_S \mathcal{A}_S p_S, \langle \cdot, \cdot \rangle_{S, \Omega})\),}

\[
0 \le M_{S|U} \le M_{S|U'}. \tag{4.13}
\]

\emph{Consequently, every ordered eigenvalue of \(M_{S|U}\) is dominated by the corresponding eigenvalue of \(M_{S|U'}\), and}

\[
\eta(S : U) \le \eta(S : U'). \tag{4.14}
\]

\emph{(c) (Symmetry, nonnegativity, and zero characterisation.) For every commuting pair \(\mathcal{A}_U \subseteq \mathcal{A}_S'\),}

\[
\eta(S : U) = \|\Phi_{U \leftarrow S}\|_{\mathrm{HS}}^2 - 1 = \eta(U : S) \ge 0, \tag{4.15}
\]

\emph{where \(\|\cdot\|_{\mathrm{HS}}\) is the Hilbert--Schmidt norm between \((p_S \mathcal{A}_S p_S, \langle \cdot, \cdot \rangle_{S, \Omega})\) and \((p_U \mathcal{A}_U p_U, \langle \cdot, \cdot \rangle_{U, \Omega})\). Moreover, \(\eta(S : U) = 0\) if and only if \(S\) and \(U\) are uncorrelated.}

\emph{(d) (Sandwiched Rényi-2 identity and regularity.) For any commuting pair, let \(\widehat{\rho}\) be the density of the state \(A\otimes B\mapsto\omega(AB)\) on the abstract tensor product \(\mathcal A_S\otimes\mathcal A_U\), with respect to \(\operatorname{tr}_S\otimes\operatorname{tr}_U\). Then}

\[
\eta(S : U) = (\operatorname{tr}_S\otimes\operatorname{tr}_U)\Big(\big((h_S^{-1/4} \otimes h_U^{-1/4}) \, \widehat{\rho} \, (h_S^{-1/4} \otimes h_U^{-1/4})\big)^2\Big) - 1. \tag{4.16}
\]

\emph{Equivalently, \(\log(1+\eta)=\widetilde D_2(\widehat{\rho}\Vert h_S\otimes h_U)\). For fixed algebras this expression is smooth along smooth paths on which both marginal ranks are constant. On Example 4.4, \(\eta=2\) throughout. A change of marginal rank can produce a jump.}

\emph{Proof.} (a) For a family \(N\) containing \(B\), consider the least-squares problem

\[
F_N(t)=\min_{Y\in\mathcal A_N}\left\{\omega(YY^*)+\omega\big((B-tY)^*(B-tY)\big)\right\},\qquad t\in\mathbb R .
\]

For all \(t\ne0\), write \(P_a\) for the spectral projections of \(h_N\), \(B_{ab}=P_aBP_b\), and \(\|D\|_{2,N}^2=\operatorname{tr}_N(D^*D)\). Orthogonality of the spectral blocks splits the objective into the sum of \(a\|Y_{ab}\|_{2,N}^2+b\|B_{ab}-tY_{ab}\|_{2,N}^2\). For \(a+t^2 b>0\), completing the square gives the minimiser \(Y_{ab}=tbB_{ab}/(a+t^2b)\) and minimum \(ab\|B_{ab}\|_{2,N}^2/(a+t^2b)\). The remaining blocks have \(a=b=0\) and contribute zero. The sum of the minimising blocks belongs to \(\mathcal A_N\). For \(a,b>0\), substitution \(s=t\sqrt{b/a}\) gives \(\int_{\mathbb R} ab/(a+t^2b)\,dt=\pi\sqrt{ab}\); when either eigenvalue vanishes the integrand is zero almost everywhere. Thus

\[
\frac{1}{\pi}\int_{\mathbb R}F_N(t)\,dt
=\sum_{a,b}\sqrt{ab}\,\|B_{ab}\|_{2,N}^2
=\operatorname{tr}_N(h_N^{1/2} B^* h_N^{1/2} B).
\]

For \(\mathcal A_U\subseteq\mathcal A_{U'}\), every trial matrix in \(\mathcal A_U\) gives the same objective in both algebras. Hence \(F_{U'}(t)\le F_U(t)\), proving (4.12). A second proof uses Lieb's concavity theorem~\textcolor{accent}{\mbox{\cite[Theorem 1]{bib-11}}}. In the minimal faithful matrix representation of \(\mathcal A_{U'}\), average \(h_{U'}\) over the commutant unitaries of \(\mathcal A_U\) to obtain the trace-orthogonal rendering \(E_U(h_{U'})\). The concave function \(Y\mapsto\operatorname{Tr}(Y^{1/2}B^*Y^{1/2}B)\) is constant on this orbit. Its value at the average is \(\langle B,B\rangle_{U,\Omega}\) by \(h_U=\mu_{U'|U}E_U(h_{U'})\) and the room trace identity.

(b) Write \(X=\Phi_{U\leftarrow S}(A)\), \(Y=\Phi_{U'\leftarrow S}(A)\) and \(q_V(A)=\langle A,M_{S|V} A\rangle_{S,\Omega}\). KMS duality gives \(\langle X,Y\rangle_{U',\Omega}=\langle X,X\rangle_{U,\Omega}=q_U(A)\) since \(X\in\mathcal A_U\). Expanding the square yields

\[
q_{U'}(A)-q_U(A)=\|Y-X\|_{U',\Omega}^2+\|X\|_{U,\Omega}^2-\|X\|_{U',\Omega}^2.
\]

The squared seminorm and the difference of squared seminorms on the right are each nonnegative by positivity and (a). This proves (4.13), including at singular states. The min--max principle and the trace give eigenvalue dominance and (4.14).

(c) Let \(L = \Phi_{U \leftarrow S} : (p_S \mathcal{A}_S p_S, \langle \cdot, \cdot \rangle_{S, \Omega}) \to (p_U \mathcal{A}_U p_U, \langle \cdot, \cdot \rangle_{U, \Omega})\). By (4.11), \(L^* = \Phi_{S \leftarrow U}\), so \(M_{S|U} = L^* L\) and \(M_{U|S} = L L^*\). Hence \(\operatorname{Tr}_{p_S \mathcal{A}_S p_S}(M_{S|U}) = \operatorname{Tr}(L^* L) = \|L\|_{\mathrm{HS}}^2 = \operatorname{Tr}(L L^*) = \operatorname{Tr}_{p_U \mathcal{A}_U p_U}(M_{U|S})\), proving \(\eta(S : U) = \eta(U : S)\). Because \(M_{S|U}(p_S) = p_S\) with \(\|p_S\|_{S,\Omega}^2 = \operatorname{tr}_S(h_S) = 1\), \(p_S\) is a unit eigenvector with eigenvalue \(1\), and all remaining eigenvalues on \(\{p_S\}^\perp\) are nonnegative; thus \(\eta(S : U) = \operatorname{Tr}_{\{p_S\}^\perp}(M_{S|U}) \ge 0\), vanishing iff \(M_{S|U} = 0\) on \(\{p_S\}^\perp\), iff \(M_{S|U}(A) = \langle p_S, A \rangle_{S,\Omega} p_S = \operatorname{Tr}(\Omega A) p_S\) for all \(A\), iff \(S\) and \(U\) are uncorrelated by Theorem 4.6(c)(2).

(d) Multiplication \(m(A\otimes B)=AB\) is a surjective \(^*\)-homomorphism onto the generated algebra because the two algebras commute. Thus \(\omega\circ m\) is a positive normalised state with the specified marginals. In minimal block representations its joint density \(\widehat\rho\) is block diagonal in the pairs of central sectors, with zero density on sectors killed by \(m\). Positivity and the marginal support projections give \(\operatorname{supp}\widehat\rho\le p_S\otimes p_U\). On each side and in each central sector let \(\{e_i\}\) and \(\{f_\alpha\}\) be orthonormal eigenbases of \(h_S\) on \(p_S\) (eigenvalues \(\lambda_i > 0\)) and \(h_U\) on \(p_U\) (eigenvalues \(\mu_\alpha > 0\)). The operators \(E_{ij} = (\lambda_i \lambda_j)^{-1/4} \lvert e_i\rangle\langle e_j\rvert\) and \(F_{\alpha\beta} = (\mu_\alpha \mu_\beta)^{-1/4} \lvert f_\alpha\rangle\langle f_\beta\rvert\) with both indices in the same central sector form KMS-orthonormal bases of \(p_S \mathcal{A}_S p_S\) and \(p_U \mathcal{A}_U p_U\). By (4.11),

\[
\langle F_{\alpha\beta}, \Phi_{U \leftarrow S}(E_{ij}) \rangle_{U, \Omega} = (\operatorname{tr}_S\otimes\operatorname{tr}_U)\big(\widehat\rho(E_{ij} \otimes F_{\alpha\beta}^*)\big) = \langle e_j \otimes f_\alpha, W (e_i \otimes f_\beta) \rangle,
\]

where \(W = (h_S^{-1/4} \otimes h_U^{-1/4}) \widehat{\rho} (h_S^{-1/4} \otimes h_U^{-1/4}) \ge 0\). Entries of \(W\) between different central sector pairs vanish. Summing squared moduli within the remaining sector pairs yields \(\|\Phi_{U \leftarrow S}\|_{\mathrm{HS}}^2 = \operatorname{Tr}(W^2)\), proving (4.16). This is the \(p=q=2\) normalisation of Delgosha and Beigi~\textcolor{accent}{\mbox{\cite[Eq. (17)]{bib-31}}}. With \(\sigma=h_S\otimes h_U\), the definitions in~\textcolor{accent}{\mbox{\cite[Definition 2]{bib-29}}} and~\textcolor{accent}{\mbox{\cite[Eq. (7)]{bib-30}}} give

\[
\widetilde D_2(\widehat\rho\Vert\sigma)=\log\operatorname{Tr}(W^2)=\log(1+\eta),
\qquad \chi^2_{1/2}(\widehat\rho,\sigma)=\operatorname{Tr}(W^2)-1=\eta.
\]

Both formulas apply on the support of \(\sigma\), which contains the support of \(\widehat\rho\). For the one-sided inverse-square-root normalisation see Leifer and Spekkens~\textcolor{accent}{\mbox{\cite[Eq. (12)]{bib-28}}}. On fixed marginal rank strata a contour separating the positive spectrum locally from zero gives a smooth inverse fourth root by functional calculus, including when two positive eigenvalues coincide. Formula (4.16) then proves the claimed regularity. On Example 4.4, \(h_S = h_U = \operatorname{diag}(\frac{1}{4}+\varepsilon, \frac{1}{4}-\varepsilon, \frac{1}{2})\) and \(\Omega_{SU} = \sum_{a=0}^2 p_a \lvert a a\rangle\langle a a\rvert\), so \(W = \sum_{a=0}^2 \lvert a a\rangle\langle a a\rvert\) independently of \(\varepsilon\), whence \(\eta(S : U) = \operatorname{Tr}(W^2) - 1 = 3 - 1 = 2\) for all \(\lvert\varepsilon\rvert < \frac{1}{8}\). \(\square\)

\textbf{Rank-change example.} For a binary perfectly correlated table with \(P(0,0)=1-t\) and \(P(1,1)=t\), (4.16) yields \(1+\eta=\sum_{i:p_i>0}p_i^2/p_i^2\). Thus \(\eta=1\) for \(0<t<1\) and \(\eta=0\) at \(t=0\). The pulled blank in (4.8) also changes from \((1/2,1/2)\) to \((1,0)\) at \(t=0\), while \(D(h_S\Vert\sigma_{S|U})=\log 2-H_{\mathrm{bin}}(t)\) tends to \(\log 2\) and equals \(0\) at the endpoint. A jump in \(\eta\) is compatible with two distinct positive marginal weights at the endpoint. Three perfectly correlated flags of probabilities \((2(1-t)/3,(1-t)/3,t)\) give \(\eta=2\) for \(0<t<1/10\) and \(\eta=1\) at zero.

\textbf{Comparison with channel contraction.} Keep \(S\) fixed and write \(J_B(Y)=h_B^{1/4}Yh_B^{1/4}\) on each supported corner. This takes the KMS norm to the Hilbert--Schmidt norm. Put \(L_B=J_B\Phi_{B\leftarrow S}J_S^{-1}\). For \(U\) within \(V\), let \(E_*\) take densities on \(V\) to their restrictions on \(U\), using the two own traces. Restricting the unnormalised slices gives

\[
L_U=C L_V,\qquad C(Z)=h_U^{-1/4} E_*(h_V^{1/4}Zh_V^{1/4})h_U^{-1/4}.
\]

For matrix factors this is the normalised channel in~\textcolor{accent}{\mbox{\cite[Eq. (32) and Lemma 9]{bib-31}}} at \(p=q=2\), up to the fixed source transpose in the channel convention. The bound \(\|C\|_{2\to2}\le1\) gives \(L_U^*L_U\le L_V^*L_V\). For direct sums the trace adjoint of the unital inclusion is completely positive and trace preserving. It extends to full matrices by first removing the off-diagonal blocks in the intrinsic representation. A positive input supported on \(p_V\) is bounded by a multiple of \(h_V\), so its output is supported on \(p_U\). This justifies the same compression for the inverse powers. The variational argument above proves the order directly in the given algebras.

\roomfor{100pt}
\subsection{4.4 Pulling back a uniform reference}\label{pulling-back-a-uniform-reference}

How far does \(S\)'s actual own density \(h_S\) depart from the state induced by placing \(U\) at its own uniform support blank \(p_U / r_U\)? The pulled reference state \(\sigma_{S|U} = \frac{1}{r_U} s_{h_U^+}\) answers this intrinsically and obeys an exact multi-block data-processing bound controlled solely by \(U\)'s own cost.

\roomfor{62pt}

\textcolor{accent}{\textbf{Theorem 4.9 (Pulled reference state and multi-block data-processing bound).}} \emph{Let \(\mathcal{A}_U \subseteq \mathcal{A}_S'\) be arbitrary (possibly multi-block) commuting families in any state \(\Omega\).}

\emph{(a) (Support equivalence and vanishing.) \(\sigma_{S|U} \in (\mathcal{A}_S)_+\) satisfies \(\operatorname{tr}_S(\sigma_{S|U}) = 1\) and \(\operatorname{supp}(\sigma_{S|U}) = p_S = \operatorname{supp}(h_S)\). Hence \(D_S(h_S \Vert \sigma_{S|U})\) is finite and nonnegative, vanishing if and only if \(h_S = \sigma_{S|U}\). In particular, \(D_S(h_S \Vert \sigma_{S|U}) = 0\) whenever \(S\) and \(U\) are uncorrelated or \(h_U = p_U / r_U\). When \(U\) is far from \(S\), \(\sigma_{S|U} \in \operatorname{alg}(h_S)\) with total probability mass \(\frac{1}{r_U}\operatorname{Tr}(\Omega \Pi_a h_U^+)\) on each spectral projection \(\Pi_a\) of \(h_S\).}

\emph{(b) (Multi-block data-processing bound.) In every state \(\Omega\),}

\[
D_S(h_S \Vert \sigma_{S|U}) \le \log r_U - H_U(\Omega) \le c_U(\Omega). \tag{4.17}
\]

\emph{Proof.} (a) Since \(h_U^+ \ge 0\), for every \(A \in (\mathcal{A}_S)_+\) we have \(\operatorname{tr}_S(s_{h_U^+} A) = \operatorname{Tr}(\Omega A h_U^+) = \operatorname{Tr}(\Omega A^{1/2} h_U^+ A^{1/2}) \ge 0\), so \(\sigma_{S|U} \ge 0\). Also \(\operatorname{tr}_S(\sigma_{S|U}) = \frac{1}{r_U}\operatorname{Tr}(\Omega h_U^+) = \frac{1}{r_U}\operatorname{tr}_U(h_U h_U^+) = \frac{1}{r_U}\operatorname{tr}_U(p_U) = 1\). On \(p_U\), \(h_U^+\) satisfies \(\lambda_{\max}^{-1} p_U \le h_U^+ \le \lambda_{\min}^{-1} p_U\) where \(\lambda_{\min}, \lambda_{\max} > 0\) are the extreme positive eigenvalues of \(h_U\); thus for any \(A \in (\mathcal{A}_S)_+\), \(\operatorname{tr}_S(\sigma_{S|U} A) = 0 \iff \operatorname{Tr}(\Omega A h_U^+) = 0 \iff \operatorname{Tr}(\Omega A p_U) = 0 \iff \operatorname{Tr}(\Omega A) = 0 \iff \operatorname{tr}_S(h_S A) = 0\), proving \(\operatorname{supp}(\sigma_{S|U}) = p_S\).

Support equality gives finiteness. Klein's inequality gives nonnegativity and the zero-divergence criterion \(D_S(h_S\Vert\sigma_{S|U})=0\) if and only if \(h_S=\sigma_{S|U}\).

If \(S\) and \(U\) are uncorrelated, \(s_{h_U^+} = \operatorname{Tr}(\Omega h_U^+) h_S = r_U h_S\); if \(h_U = p_U / r_U\), \(h_U^+ = r_U p_U\) and \(\sigma_{S|U} = s_{p_U} = h_S\). The far formula follows from \(\sigma_{S|U} \in \mathcal{A}(S \mid U) = \operatorname{alg}(h_S)\).

(b) Resolve \(p_U\) into pairwise orthogonal minimal projections \(e_j\) diagonalising \(h_U\), so \(h_U=\sum_{j=1}^{r_U}\lambda_j e_j\) with \(\lambda_j>0\) and \(\sum_j\lambda_j=1\). The slice \(s_{e_j}\) is positive and \(\operatorname{tr}_S(s_{e_j})=\lambda_j\). Set \(\tau_j=s_{e_j}/\lambda_j\). Since \(s_{p_U}=h_S\), the two \(S\)-densities are mixtures of the same states,

\[
h_S=\sum_j\lambda_j\tau_j,\qquad \sigma_{S|U}=\frac{1}{r_U}\sum_j\tau_j. \tag{4.18}
\]

The diagonal mixing channel \(q\mapsto\sum_j q_j\tau_j\) from a diagonal algebra is completely positive: on matrix-valued inputs it sends positive blocks \((Q_j)_j\) to \(\sum_jQ_j\otimes\tau_j\ge0\). Each \(\tau_j\) has own trace one, giving trace preservation. Applying relative-entropy data processing \mbox{\cite{bib-13,bib-14}} to \(\lambda\) and the uniform distribution on the \(r_U\) indices gives \(D_S(h_S\Vert\sigma_{S|U})\le\sum_j\lambda_j\log(r_U\lambda_j)=\log r_U-H_U\le c_U\). The two mixtures in (4.18) are independent of the choice of minimal projections in repeated eigenspaces. \(\square\)

\roomfor{62pt}

\textbf{Example 4.10 (Two sharp failure boundaries for \(D_S(h_S \Vert \sigma_{S|U})\)).} Unlike the bound (4.17) by \(c_U\), two natural strengthening conjectures fail:

\begin{enumerate}
\tightlist
\item
  \emph{(No upper bound by \(c_S\).)} On \(M_2(\mathbb{C}) \otimes M_2(\mathbb{C})\), take the diagonal state \(\Omega = \operatorname{diag}(\frac{1}{100}, \frac{49}{100}, \frac{9}{100}, \frac{41}{100})\). Then \(h_S = \operatorname{diag}(\frac{1}{2}, \frac{1}{2}) = \beta_S\) so \(c_S = 0\), whereas \(h_U = \operatorname{diag}(\frac{1}{10}, \frac{9}{10})\) yields \(\sigma_{S|U} = \operatorname{diag}(\frac{29}{90}, \frac{61}{90}) \ne \beta_S\) and \(D_S(h_S \Vert \sigma_{S|U}) = \frac{1}{2}\log\frac{45^2}{29 \cdot 61} \approx 0.0676 > 0 = c_S\).
\item
  \emph{(Non-monotonicity under enlarging \(U \le U'\).)} On \(\mathbb{C}^2 \otimes \mathbb{C}^3\) with diagonal distribution \(P = \begin{pmatrix}1/3 & 1/6 & 1/6 \\ 0 & 1/6 & 1/6\end{pmatrix}\), take \(U' = \mathbb{C}^3\) and the two-sector subalgebra \(U = \mathbb{C} e_0 \oplus \mathbb{C}(e_1 + e_2) \subseteq U'\). For \(U'\), \(h_{U'} = (\frac{1}{3}, \frac{1}{3}, \frac{1}{3}) = \beta_{U'}\), so \(\sigma_{S|U'} = h_S\) and \(D_S(h_S \Vert \sigma_{S|U'}) = 0\). For the coarser subalgebra \(U\), \(h_U = (\frac{1}{3}, \frac{2}{3})\) is non-uniform and \(\sigma_{S|U} = (\frac{3}{4}, \frac{1}{4}) \ne (\frac{2}{3}, \frac{1}{3}) = h_S\), giving \(D_S(h_S \Vert \sigma_{S|U}) = \frac{8}{3}\log 2 - \frac{5}{3}\log 3 \approx 0.0174 > 0 = D_S(h_S \Vert \sigma_{S|U'})\).
\end{enumerate}

\roomfor{146pt}
\section{5. Displacement, curvature and classical probabilities}\label{displacement-curvature-and-classical-probabilities}

Suppose that a state changes but the weights of the old spectral levels stay fixed. A test of those weights misses any change inside a level and any coherence between levels. How much of the displacement does it miss? We first split the exact divergence, then examine a small displacement at a faithful reference. In the commutative case the same calculation becomes a statement about ordinary probabilities.

\roomfor{100pt}
\subsection{5.1 What changes when a state moves?}\label{what-changes-when-a-state-moves}

\roomfor{62pt}

\textcolor{accent}{\textbf{Definition 5.1 (State displacement, held-behind refinement, and BKM curvature).}} Let \(S\) be a family in any reference state \(\Omega_0\), with own density \(h_0 = h_S(\Omega_0)\). Take the spectral projections \(\{\Pi_a\}\) for all distinct eigenvalues \(\lambda_a \ge 0\) of \(h_0\), including its entire zero eigenspace when present. Write \(g_a = \operatorname{tr}_S(\Pi_a)>0\), \(p_{0,a} = g_a\lambda_a\), and \(K_0 = \log_+ h_0 = \sum_{a:\lambda_a>0}(\log\lambda_a)\Pi_a\). Let \(E_0(A) = \sum_a \frac{\operatorname{tr}_S(\Pi_a A)}{g_a}\Pi_a\) be the spectral-algebra rendering and \(E_1(A) = \sum_a \Pi_a A \Pi_a\) the density pinching onto the commutant \(\{A \in \mathcal{A}_S : [A, h_0] = 0\}\). For any second state \(\Omega_1\) with \(h_1 = h_S(\Omega_1)\) and spectral probabilities \(p_{1,a} = \operatorname{Tr}(\Omega_1 \Pi_a)\), define the following quantities.

\begin{enumerate}
\tightlist
\item
  the \textbf{state displacement} \(D_S(\Omega_1\Vert\Omega_0)=D_S(h_1\Vert h_0)\in[0,+\infty]\), extending Definition 2.3 by setting \(D_S(h_1\Vert h_0)=+\infty\) when \(\operatorname{supp}(h_1)\nleq\operatorname{supp}(h_0)\) (the new support extends outside the old one) and otherwise using \(\operatorname{tr}_S(h_1(\log_+h_1-\log_+h_0))\);
\item
  the \textbf{spectral-weight displacement} \(D_{\mathrm{KL}}(p_1\Vert p_0)=\sum_a p_{1,a}\log(p_{1,a}/p_{0,a})\in[0,+\infty]\), where a zero numerator contributes zero, including \(0\log(0/0)=0\), while a positive numerator with zero denominator contributes \(+\infty\);
\item
  the \textbf{registered cost} \(c_{\mathrm{reg}}(\Omega_1;\Omega_0)=\sum_a p_{1,a}\log(p_{1,a}n_S/g_a)\), with zero summands interpreted by continuity, the \textbf{held-behind cost} \(c_{\mathrm{beh}}(\Omega_1;\Omega_0)=D_S(h_1\Vert E_0(h_1))\), and its two-part refinement into \textbf{within-level cost} \(c_{\mathrm{in}}=D_S(E_1(h_1)\Vert E_0(h_1))\) and \textbf{turning cost} \(c_{\mathrm{tu}}=D_S(h_1\Vert E_1(h_1))\);
\item
  when \(h_0\) is faithful, for any self-adjoint traceless tangent \(f\in\mathcal A_S\) (\(\operatorname{tr}_S(f)=0\)), the \textbf{BKM curvature form}, equal to half the metric described in~\textcolor{accent}{\mbox{\cite[Example 1, Eq. (22)]{bib-43}}},
\end{enumerate}

\[
g_{h_0}(f, f) = \frac{1}{2}\operatorname{tr}_S\big(f \cdot D_{h_0}\log(f)\big) = \frac{1}{2}\sum_{a, b} \varphi(\lambda_a, \lambda_b)\,\operatorname{tr}_S(\Pi_a f \Pi_b f), \tag{5.1}
\]

where \(\varphi(x, y) = \frac{\log x - \log y}{x - y}\) for \(x \ne y\) and \(\varphi(x, x) = 1/x\), together with its \textbf{diagonal Fisher part} \(g_{\mathrm{diag}}(f) = \frac{1}{2}\sum_a \frac{(\operatorname{tr}_S(\Pi_a f))^2}{p_{0,a}}\) and \textbf{held-behind curvature} \(g_{\mathrm{beh}}(f) = g_{h_0}(f, f) - g_{\mathrm{diag}}(f)\).

\roomfor{62pt}

\textcolor{accent}{\textbf{Theorem 5.2 (Exact Pythagorean, slope-pairing, and second-order BKM splits).}} \emph{Let \(\Omega_0,\Omega_1\) be any two states, with own densities \(h_0,h_1\) on \(S\).}

\emph{(a) (Exact finite-order splits.) The four costs \(c_{\mathrm{reg}},c_{\mathrm{beh}},c_{\mathrm{in}},c_{\mathrm{tu}}\) are finite and nonnegative, even when \(h_0\) has a kernel, and}

\[
c_S(\Omega_1) = c_{\mathrm{reg}}(\Omega_1; \Omega_0) + c_{\mathrm{beh}}(\Omega_1; \Omega_0) = c_{\mathrm{reg}}(\Omega_1; \Omega_0) + c_{\mathrm{in}}(\Omega_1; \Omega_0) + c_{\mathrm{tu}}(\Omega_1; \Omega_0), \tag{5.2}
\]

\[
D_S(\Omega_1 \Vert \Omega_0) = D_{\mathrm{KL}}(p_1 \Vert p_0) + c_{\mathrm{beh}}(\Omega_1; \Omega_0). \tag{5.3}
\]

\emph{Equation (5.3) holds in \([0,+\infty]\). Its two divergences are finite exactly when \(\operatorname{supp}(h_1)\le\operatorname{supp}(h_0)\). Under this support condition, the additional finite slope identity is}

\[
D_S(\Omega_1\Vert\Omega_0)=\big(c_S(\Omega_1)-c_S(\Omega_0)\big)-\operatorname{tr}_S\big((h_1-h_0)K_0\big).
\]

\emph{The cost difference and slope pairing can each have either sign. The finite slope expression is not a formula for the infinite divergence when the support condition fails.}

\emph{Moreover, \(c_{\mathrm{tu}} = 0\) iff \([h_1, h_0] = 0\); \(c_{\mathrm{in}} = 0\) iff \(E_1(h_1) \in \operatorname{alg}(h_0)\); \(c_{\mathrm{beh}} = 0\) iff \(h_1 \in \operatorname{alg}(h_0)\); and \(D_S(\Omega_1 \Vert \Omega_0) = 0\) iff \(h_1 = h_0\) (density stationarity).}

\emph{(b) (Second-order BKM curvature expansion.) Assume \(h_0\) is faithful. Let \(t\mapsto\Omega_t\) be a path of states through \(\Omega_0\) whose local density \(h_t=h_S(\Omega_t)\) is differentiable at zero, so \(h_t=h_0+tf+o(t)\) in any matrix norm. No second derivative of the path is required. Its tangent \(f\in\mathcal A_S\) is self-adjoint and traceless. Setting \(f_\perp=f-E_0(f)\),}

\[
\lim_{t \to 0} \frac{D_S(\Omega_t \Vert \Omega_0)}{t^2} = g_{h_0}(f, f) = g_{\mathrm{diag}}(f) + g_{\mathrm{beh}}(f), \qquad \lim_{t \to 0} \frac{c_{\mathrm{beh}}(\Omega_t; \Omega_0)}{t^2} = g_{\mathrm{beh}}(f) = g_{h_0}(f_\perp, f_\perp). \tag{5.4}
\]

\emph{Both \(g_{\mathrm{diag}}(f) \ge 0\) and \(g_{\mathrm{beh}}(f) \ge 0\); \(g_{\mathrm{beh}}(f) = 0\) iff \(f \in \operatorname{alg}(h_0)\); and \(g_{h_0}(f, f) = 0\) iff \(f = 0\).}

\emph{Proof.} (a) The trace-preserving conditional expectations have nested ranges \(\operatorname{alg}(h_0)\subseteq\operatorname{ran}(E_1)\subseteq\mathcal A_S\) and satisfy \(E_0E_1=E_0\). The support argument of Theorem 3.3 gives \(\operatorname{supp}(h_1)\le\operatorname{supp}(E_1(h_1))\le\operatorname{supp}(E_0(h_1))\). All three residual divergences are therefore finite and nonnegative. Applying its trace-pairing argument at the two nested subalgebras yields \(c_{\mathrm{beh}}=c_{\mathrm{in}}+c_{\mathrm{tu}}\) and \(c_S(\Omega_1)=c_{\mathrm{reg}}+c_{\mathrm{beh}}\), since \(E_0(h_1)=\sum_a(p_{1,a}/g_a)\Pi_a\) and \(c_{\mathrm{reg}}=D_S(E_0(h_1)\Vert\beta_S)\). This proves (5.2), including finiteness and nonnegativity of the registered cost.

Let \(q=1-\operatorname{supp}(h_0)\) be the kernel projection. Positivity gives \(\operatorname{tr}_S(h_1q)=0\) exactly when \(\operatorname{supp}(h_1)\le\operatorname{supp}(h_0)\). If this support condition fails, the spectral event \(q\) has \(p_0(q)=0<p_1(q)\), so both divergences in (5.3) are \(+\infty\), while \(c_{\mathrm{beh}}\) stays finite. If it holds, zero-reference-weight events have zero \(p_1\) weight, and trace pairing with the spectral algebra gives

\[
D_S(h_1\Vert h_0)-c_{\mathrm{beh}}=\operatorname{tr}_S\big(h_1(\log_+E_0(h_1)-K_0)\big)=\sum_{a:p_{1,a}>0}p_{1,a}\log\frac{p_{1,a}/g_a}{p_{0,a}/g_a}=D_{\mathrm{KL}}(p_1\Vert p_0).
\]

Thus (5.3) holds in both cases without subtracting infinities. Under the support condition, expanding the two finite cost terms gives \(c_S(\Omega_1)-c_S(\Omega_0)=D_S(h_1\Vert h_0)+\operatorname{tr}_S((h_1-h_0)K_0)\), which is the slope identity. Klein's equality condition gives vanishing of a residual exactly when its two arguments agree. In particular, \(h_1=E_1(h_1)\) is equivalent to \([h_1,h_0]=0\), and \(E_1(h_1)=E_0(h_1)\) is equivalent to \(E_1(h_1)\in\operatorname{alg}(h_0)\). The remaining equality characterisations follow in the same way; infinite displacement cannot vanish.

(b) On the positive-definite cone, the integral identity \(\log X=\int_0^\infty((1+s)^{-1}I-(X+sI)^{-1})\,ds\) gives the Fréchet derivative

\[
D_{h_0}\log(f) = \int_0^\infty (h_0 + s)^{-1} f (h_0 + s)^{-1}\, ds = \sum_{a,b} \varphi(\lambda_a, \lambda_b) \, \Pi_a f \Pi_b,
\]

since \(\int_0^\infty(\lambda_a+s)^{-1}(\lambda_b+s)^{-1}\,ds=\varphi(\lambda_a,\lambda_b)\). The resolvent derivatives converge locally uniformly when eigenvalues are bounded away from zero, so \(F(X)=\operatorname{tr}_S(X(\log X-\log h_0))\) is a smooth function of the finite-dimensional Hermitian variable \(X\) near \(h_0\). Cyclicity and \(\int_0^\infty x(x+s)^{-2}\,ds=1\) give \(\operatorname{tr}_S(XD_X\log(Y))=\operatorname{tr}_S(Y)\). Hence

\[
DF_X[Y]=\operatorname{tr}_S\big(Y(\log X-\log h_0+1)\big),\qquad D^2F_{h_0}[Y,Y]=\operatorname{tr}_S\big(YD_{h_0}\log(Y)\big).
\]

On the trace-one affine space, \(F(h_0)=0\) and \(DF_{h_0}[Y]=0\) for every traceless Hermitian \(Y\). Taylor's theorem for this smooth function therefore gives

\[
F(h_0+Y)=g_{h_0}(Y,Y)+o(\|Y\|^2)\qquad(\operatorname{tr}_S(Y)=0).
\]

Differentiability of the local path supplies \(Y_t=h_t-h_0=tf+o(t)\) and \(\|Y_t\|=O(|t|)\). Substitution gives \(g_{h_0}(Y_t,Y_t)=t^2g_{h_0}(f,f)+o(t^2)\) and \(o(\|Y_t\|^2)=o(t^2)\), including when \(f=0\). This proves the first limit without differentiating the path twice.

Decomposing \(f = E_0(f) + f_\perp\) with \(E_0(f) = \sum_a (\dot{p}_a / g_a)\Pi_a\) (\(\dot{p}_a = \operatorname{tr}_S(\Pi_a f)\)) and \(\operatorname{tr}_S(\Pi_a f_\perp) = 0\), the cross terms between \(E_0(f)\) and \(f_\perp\) vanish in \(g_{h_0}\) because \(\Pi_a E_0(f) \Pi_b = \delta_{ab} (\dot{p}_a / g_a) \Pi_a\) and \(\operatorname{tr}_S(\Pi_a f_\perp \Pi_a) = 0\). On \(E_0(f)\),

\[
g_{h_0}(E_0(f), E_0(f)) = \frac{1}{2}\sum_a \frac{1}{\lambda_a} \Big(\frac{\dot{p}_a}{g_a}\Big)^2 g_a = \frac{1}{2}\sum_a \frac{\dot{p}_a^2}{p_{0,a}} = g_{\mathrm{diag}}(f),
\]

Applying the same Taylor expansion to \(E_0(h_t)=h_0+tE_0(f)+o(t)\) shows that this equals \(\lim_{t\to0}D_S(E_0(h_t)\Vert h_0)/t^2=\lim_{t\to0}D_{\mathrm{KL}}(p_t\Vert p_0)/t^2\). Subtracting from (5.3) gives \(\lim_{t \to 0} c_{\mathrm{beh}}(\Omega_t; \Omega_0)/t^2 = g_{h_0}(f_\perp, f_\perp) = g_{\mathrm{beh}}(f)\). Since \(\varphi(\lambda_a, \lambda_b) > 0\) for all \(a, b\) and \(\operatorname{tr}_S(\Pi_a f \Pi_b f) = \operatorname{tr}_S((\Pi_a f \Pi_b)(\Pi_a f \Pi_b)^*) \ge 0\), \(g_{h_0}(f, f) \ge 0\) with equality iff \(\Pi_a f \Pi_b = 0\) for all \(a, b\), iff \(f = 0\); likewise \(g_{\mathrm{beh}}(f) = 0\) iff \(f_\perp = 0\), iff \(f \in \operatorname{alg}(h_0)\). \(\square\)

The normalisation in (5.1) is the coefficient of \(t^2\) in the Taylor expansion. The conventional BKM metric is the full Hessian \(2g_{h_0}\). Its commuting restriction is the Fisher--Rao metric. Here ``curvature form'' refers to the second variation of the divergence. Within-level variation can contribute even in a commutative algebra. On \(\mathbb C^2\) with \(h_0=(1/2,1/2)\) and \(f=(1,-1)\), the spectral projection is \(1\), so \(E_0(f)=0\) and \(g_{\mathrm{beh}}(f)=2\).

\roomfor{100pt}
\subsection{5.2 The commutative case}\label{the-commutative-case}

What becomes of the entire framework when all distinctions commute? The next theorem provides an exact dictionary establishing that Part I reproduces the classical calculus of finite probability spaces, Markov kernels, canonical correlations, and Fisher--Rao geometry without loss, while every intrinsic flow of Part II vanishes identically.

\roomfor{62pt}

\textcolor{accent}{\textbf{Theorem 5.3 (The calculus on finite probability spaces).}} \emph{Let the stage be the commutative \(^*\)-algebra \(\mathcal{M} = \mathbb{C}^d\) of diagonal \(d \times d\) matrices, so every distinction commutes with every other. Consider two families \(S\) and \(U\) (automatically commuting) corresponding to partitions of \(\{1, \dots, d\}\) into \(n_S\) and \(n_U\) cells, with joint probability distribution \(P(s, u)\) (\(s \in \{1, \dots, n_S\}\), \(u \in \{1, \dots, n_U\}\)) and marginals \(p_S(s) = \sum_u P(s, u)\), \(p_U(u) = \sum_s P(s, u)\).}

\emph{(a) (Local reference states and interfaces.) The own trace \(\operatorname{tr}_S\) is the unweighted sum over the \(n_S\) cells of \(S\), the own blank is the uniform distribution \(\beta_S(s) = 1/n_S\), \(h_S = p_S\), and \(c_S = \log n_S - H(p_S) = D_{\mathrm{KL}}(p_S \Vert \beta_S)\). An interface \(\mathcal{I}_S \subseteq \mathcal{A}_S\) is a coarser partition of the \(n_S\) cells into blocks \(G_a\) of sizes (rooms) \(\mu_a = \lvert G_a\rvert\) and masses \(\bar{p}_a = \sum_{s\in G_a}p_S(s)\); its rendering \(E_I\) replaces \(p_S\) on each block \(G_a\) by its block mean \(\bar{p}_a / \mu_a\); and \(\delta_S(I) = \sum_{a:\bar{p}_a>0} \bar{p}_a (\log \mu_a - H(p_S \mid G_a))\) is the conditional within-block cost. Zero-mass blocks contribute zero; \(n_S\) still counts every admitted cell.}

\emph{(b) (Transition maps as classical Markov kernels.) For every \(f \in \mathcal{A}_U \cong \mathbb{C}^{n_U}\) and \(s \in \operatorname{supp}(p_S)\),}

\[
\big(\Phi_{S \leftarrow U}(f)\big)(s) = \sum_{u=1}^{n_U} P(u \mid s) f(u), \qquad P(u \mid s) = \frac{P(s, u)}{p_S(s)}, \tag{5.5}
\]

\emph{and symmetrically \((\Phi_{U \leftarrow S}(g))(u) = \sum_s P(s \mid u) g(s)\) for \(u \in \operatorname{supp}(p_U)\). Both maps are simultaneously completely positive and completely copositive.}

\emph{(c) (HGR correlations and Gács--Körner common information.) The round-trip operator \(M_{S|U}\) is the reversible bipartite Markov transition matrix \((M_{S|U})_{s, s'} = \sum_{u \in \operatorname{supp}(p_U)} P(u \mid s) P(s' \mid u)\) on \(\operatorname{supp}(p_S)\), self-adjoint in \(L^2(\operatorname{supp}(p_S), p_S)\). The constant function has eigenvalue \(\mu_1=1\). When both marginals have support of size at least two, the remaining eigenvalues \(\mu_2\ge\mu_3\ge\cdots\ge0\) are the squared canonical correlations of the centred variables (the \textbf{principal inertia components}~\textcolor{accent}{\mbox{\cite{bib-36}}}), with zeros appended on the \(S\) side if necessary. In particular, \(\sqrt{\mu_2}\) is the Hirschfeld--Gebelein--Rényi (HGR) maximal correlation \(\rho_{\max}(S, U)\) \mbox{\cite{bib-32,bib-33,bib-34}}.}

\emph{The fixed subalgebra \(\mathcal{F}_{S|U}\) consists precisely of the functions constant on each connected component of the bipartite support graph \(\{(s, u) : P(s, u) > 0\}\). Equivalently, it is the algebra of functions of the Gács--Körner common variable~\textcolor{accent}{\mbox{\cite{bib-35}}}.}

\emph{If either marginal has singleton support, we set maximal correlation to zero. When \(S\) has singleton support, the round trip has only one eigenvalue. The fixed-algebra description holds in all cases.}

\emph{(d) (Pearson's \(\chi^2\)-divergence.) The round-trip correlation invariant equals Pearson's mean-square contingency (\(\chi^2\)-divergence):}

\[
\eta(S : U) = \sum_{\substack{s \in \operatorname{supp}(p_S) \\ u \in \operatorname{supp}(p_U)}} \frac{\big(P(s, u) - p_S(s) p_U(u)\big)^2}{p_S(s) p_U(u)} = \chi^2(P \Vert p_S \otimes p_U). \tag{5.6}
\]

\emph{(e) (Pulled reference state.) The pulled reference state \(\sigma_{S|U}\) is the equal-prior marginal pushforward over the support of \(U\):}

\[
\sigma_{S|U}(s) = \frac{1}{\lvert \operatorname{supp}(p_U)\rvert} \sum_{u \in \operatorname{supp}(p_U)} P(s \mid u). \tag{5.7}
\]

\emph{(f) (KL divergence and Fisher--Rao metric.) For arbitrary \(p_0,p_1\), \(D_S(\Omega_1\Vert\Omega_0)=D_{\mathrm{KL}}(p_1\Vert p_0)\) in \([0,+\infty]\), with infinity exactly when \(p_1(s)>0=p_0(s)\) for some cell \(s\), and \(c_{\mathrm{tu}}=0\) identically. When \(p_0\) is faithful, \(g_{h_0}(f,f)=\frac12\sum_{s=1}^{n_S}f(s)^2/p_0(s)\) is half the classical Fisher--Rao Riemannian metric.}

\emph{(g) (Triviality of intrinsic flows on a commutative stage.) On \(\mathcal M=\mathbb C^d\), for every family \(S\) and every state \(\omega\) (pure or mixed), the cost slope \(K_S\) of Definition 6.1 commutes with every element of the stage, so \(\omega_t=\omega\) for all \(t\in\mathbb R\). In the diagonal density representation this is \(e^{itK_S}\Omega e^{-itK_S}=\Omega\). Every family on a commutative stage is flow-inactive. A fixed boundary can still distinguish two probability distributions when their weights on some boundary event differ.}

\emph{Proof.} (a) Every unital \(^*\)-subalgebra \(\mathcal{A}_S \subseteq \mathbb{C}^d\) consists of vectors constant on the cells of a partition of \(\{1, \dots, d\}\); its minimal projections are the \(n_S\) cell indicators, giving \(\operatorname{tr}_S\), \(\beta_S\), \(h_S = p_S\), and the block-mean rendering \(E_I\).

(b) Because \(\mathcal{A}_S\) and \(\mathcal{A}_U\) commute and are diagonal, \((s_f)(s) = \sum_u P(s, u) f(u)\) and \(h_S^{-1/2}(s) = p_S(s)^{-1/2}\) on \(\operatorname{supp}(p_S)\) (zero off support), giving \((\Phi_{S \leftarrow U}(f))(s) = p_S(s)^{-1} \sum_u P(s, u) f(u) = \sum_u P(u \mid s) f(u)\). On commutative algebras, transpose is the identity map, so complete copositivity and complete positivity coincide.

(c) Composing (5.5) with its reverse yields \((M_{S|U} g)(s) = \sum_{u \in \operatorname{supp}(p_U)} P(u \mid s) \sum_{s'} P(s' \mid u) g(s')\). The KMS inner product reduces to \(\langle g_1, g_2 \rangle_{S, \Omega} = \sum_s p_S(s) \overline{g_1(s)} g_2(s)\), i.e., \(L^2(\operatorname{supp}(p_S), p_S)\). On the mean-zero subspaces with positive dimension, for unit-variance mean-zero functions \(g \in L^2(p_S)\) and \(f \in L^2(p_U)\), \(\langle g, M_{S|U} g \rangle = \|\mathbb{E}[g(S) \mid U]\|_{L^2(p_U)}^2 = \sup_{\|f\|=1, \mathbb{E}[f]=0} |\operatorname{Corr}(g(S), f(U))|^2\), so the largest eigenvalue on the centred subspace is the squared HGR maximal correlation~\textcolor{accent}{\mbox{\cite{bib-34}}}.

\textbf{Singular values.} For the full list write \(Tg=\mathbb{E}[g(S)\mid U]\). On centred functions \(M_{S|U}=T^*T\), whose eigenvalues are the squared singular values of \(T\), including any zero eigenvalues from its kernel. For the nonconstant singular values see~\textcolor{accent}{\mbox{\cite[Theorem 1]{bib-36}}}.

\textbf{Fixed functions.} A function \(g\) satisfies \(M_{S|U} g = g\) iff \(\|g(S) - \mathbb{E}[g(S) \mid U]\|_{L^2}^2 = 0\), iff \(g(s) = f(u)\) whenever \(P(s, u) > 0\), iff \(g\) is constant on every connected component of the bipartite support graph \(\{(s, u) : P(s, u) > 0\}\). The component label is the maximal common variable in the sense of Gács and Körner~\textcolor{accent}{\mbox{\cite{bib-35}}}.

(d) The matrix trace of \(M_{S|U}\) on \(\operatorname{supp}(p_S)\) is

\[
\operatorname{Tr}(M_{S|U}) = \sum_{s \in \operatorname{supp}(p_S)} \sum_{u \in \operatorname{supp}(p_U)} P(u \mid s) P(s \mid u) = \sum_{\substack{s \in \operatorname{supp}(p_S) \\ u \in \operatorname{supp}(p_U)}} \frac{P(s, u)^2}{p_S(s) p_U(u)}.
\]

Subtracting \(1 = \sum_{s, u} p_S(s) p_U(u)\) and expanding \((P(s,u) - p_S(s)p_U(u))^2\) yields (5.6).

(e) Since \(h_U^+(u) = p_U(u)^{-1}\) for \(u \in \operatorname{supp}(p_U)\) and \(0\) otherwise, and \(r_U = \lvert\operatorname{supp}(p_U)\rvert\), \(\sigma_{S|U}(s) = \frac{1}{r_U} \sum_{u \in \operatorname{supp}(p_U)} P(s, u) p_U(u)^{-1} = \frac{1}{r_U} \sum_{u \in \operatorname{supp}(p_U)} P(s \mid u)\).

(f) The own trace sums over cells. Under support containment, evaluating the two logarithms cell by cell gives \(D_S(h_1\Vert h_0)=\sum_{s:p_1(s)>0}p_1(s)\log(p_1(s)/p_0(s))\); if containment fails, both divergences are infinite by definition. All matrices commute, so \(E_1(h_1)=h_1\) and \(c_{\mathrm{tu}}=0\). At faithful \(p_0\), (5.1) reduces cell by cell to \(\frac12\sum_s f(s)^2/p_0(s)\), half the classical Fisher--Rao metric; repeated probability values merely group these cell contributions within the same spectral projection.

(g) Every \(A\in\mathbb C^d\) commutes with \(K_S\), so \(e^{-itK_S}Ae^{itK_S}=A\) and \(\omega_t(A)=\omega(A)\) for every state. The diagonal density also commutes with \(K_S\), giving its displayed matrix trajectory. \(\square\)

{\def\LTcaptype{none} 
\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\linewidth - 4\tabcolsep) * \real{0.1771}}
  >{\raggedright\arraybackslash}p{(\linewidth - 4\tabcolsep) * \real{0.4167}}
  >{\raggedright\arraybackslash}p{(\linewidth - 4\tabcolsep) * \real{0.4062}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Framework object
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Commutative stage (\(\mathcal{M} = \mathbb{C}^d\))
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Noncommutative stage (\(\mathcal{M} = M_d(\mathbb{C})\))
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
Own cost \(c_S\) & \(\log n_S - H(p_S)\) (KL divergence to uniform) & \(\log n_S - H_S\) (Umegaki divergence to \(\beta_S\)) \\
Transition map \(\Phi_{S \leftarrow U}\) & Classical Markov kernel \(P(u \mid s)\) (CP \& co-CP) & Completely copositive KMS-dual map (not CP in general) \\
Round trip \(M_{S\mid U}\) & Reversible two-step walk. The nonconstant eigenvalues are principal inertia components. & KMS-self-adjoint contraction on \(p_S\mathcal A_S p_S\) \\
Fixed algebra \(\mathcal F_{S\mid U}\) & Functions on the connected components of the joint support graph & \(^*\)-algebra anti-isomorphic to the fixed algebra on the other side \\
Correlation \(\eta(S:U)\) & Pearson's \(\chi^2(P\Vert p_S\otimes p_U)\) & \(\operatorname{Tr}(M_{S\mid U})-1\) on the supported algebra \\
Pulled blank \(\sigma_{S\mid U}\) & Uniform-prior average of \(P(s\mid u)\) over the support of \(U\) & \(s_{h_U^+}/r_U\) \\
Displacement curvature \(g_{h_0}\) & Half the Fisher--Rao metric (\(c_{\mathrm{tu}} \equiv 0\)) & Half the BKM metric, \(g_{\mathrm{diag}} + g_{\mathrm{beh}}\) (\(c_{\mathrm{tu}} \ge 0\)) \\
Intrinsic action on states & Every state is fixed, even when the diagonal phases of \(v_t^S\) differ. & For a pure state, motion occurs exactly when \(h_S\) has two distinct positive eigenvalues. \\
\end{longtable}
}

\emph{Table 1. Exact correspondence between commutative and noncommutative finite distinction systems.}

\clearpage

\roomfor{146pt}
\section{Part II --- Intrinsic Flows, Duality, and Structural Limits}\label{part-ii-intrinsic-flows-duality-and-structural-limits}

A family can change the state of a larger system while every test in the acting family keeps the same expectation. What could register the change? We first construct a single action and find its invariants. We then ask what a second family could read.

The gradient, boundary, single-family flow and activity test apply on any finite stage under their stated hypotheses. So do composition accounting and the local joint equation on its faithful domain. On a commutative stage each native solution is stationary. Unless specified otherwise, the remaining results of Part II concern a pure state \(\Omega=\lvert\psi\rangle\langle\psi\rvert\) on \(\mathcal M=M_d(\mathbb C)\), \(d\ge2\).

\roomfor{146pt}
\section{6. Intrinsic flows, records and conditional histories}\label{intrinsic-flows-records-and-conditional-histories}

\roomfor{100pt}
\subsection{6.1 From a cost derivative to a flow}\label{from-a-cost-derivative-to-a-flow}

\roomfor{62pt}

\textcolor{accent}{\textbf{Definition 6.1 (Cost slope, intrinsic flow, flow activity, record, boundary, and receiving side).}} Let \(S\) be a family on any stage \(\mathcal{M}\) of A1 in state \(\omega\), with own density \(h_S = \sum_{\lambda_j > 0} \lambda_j \Pi_j\), support projection \(p_S = \sum_{\lambda_j > 0} \Pi_j\), and kernel projection \(\Pi_0 = 1 - p_S\). On a full matrix stage write \(\omega(A)=\operatorname{Tr}(\Omega A)\).

\begin{enumerate}
\tightlist
\item
  The \textbf{cost slope} of \(S\) is the self-adjoint element
\end{enumerate}

\[
K_S = \sum_{\lambda_j > 0} (\log \lambda_j) \Pi_j \in \mathcal{A}_S, \tag{6.1}
\]

defined as \(\log h_S\) on \(\operatorname{ran}(p_S)\) and \(0\) on \(\operatorname{ran}(\Pi_0)\). 2. The \textbf{intrinsic flow} (or \textbf{act}) of \(S\) is the one-parameter unitary group \(v_t^S = e^{itK_S} \in U(\mathcal{A}_S)\) (\(t \in \mathbb{R}\)), carrying the state along \(\omega_t(A)=\omega((v_t^S)^*A v_t^S)\) for \(A\in\mathcal M\). Equivalently, its intrinsic stage density evolves as \(h_{\mathcal M}(\omega_t)=v_t^S h_{\mathcal M}(\omega)(v_t^S)^*\). On a full matrix stage this is \(\Omega_t = v_t^S \Omega (v_t^S)^*\). 3. Family \(S\) is \textbf{flow-active} in \(\omega\) if \(\omega_t\ne\omega\) as functionals on \(\mathcal M\) for some \(t\in\mathbb R\). This means that a reading of an element of the specified stage changes. For a proper stage, motion of an arbitrary extending density outside its readings is not activity of that stage. Operational reading compares two allowed states on the same fixed boundary. Theorem 6.5 shows that a family obtains identical internal readings along its own act. 4. The \textbf{density record} of \(S\) is the commutant of \(h_S\) inside \(\mathcal{A}_S\): \(\mathcal{R}_S = \{A \in \mathcal{A}_S : A h_S = h_S A\}\). The \textbf{boundary} of \(S\) is the centre of the record, \(\mathcal{B}_S = Z(\mathcal{R}_S) = \operatorname{span}\{z_c \Pi_j\}\). Include \(j=0\) whenever the kernel is nonzero. The nonzero products \(z_c\Pi_j\) are its minimal projections, the \textbf{boundary values} of \(S\). 5. The \textbf{receiving side} of \(S\) is the family \(T\) whose inside is the relative commutant \(\mathcal{A}_T = \mathcal{A}_S'\) in the specified stage \(\mathcal M\). The complementary-factor and receiving-side duality results below use the full matrix ambient stage stated in their hypotheses.

These definitions construct an intrinsic act for each selected family and state. The real group parameter acquires an interpretation as a sequential counter reading only with the counter and registration data studied below. Definition 6.1 does not assert that a particular family or parameter is selected, or that every cost-preserving change is an intrinsic act.

For a pure state on a tensor-product stage with the acting algebra \(M_k\otimes I_m\), the updated vector is \((\rho_S^{it}\otimes I_m)\psi\), where \(\rho_S\) is the reduced density. This is the instantaneous modular flow of~\textcolor{accent}{\mbox{\cite[Definition 4.1]{bib-47}}}. Their convention sets the power to zero on the kernel, whereas \(e^{itK_S}\) acts there as the identity. Both give the same vector since \(p_S\psi=\psi\). This agreement holds at each step when the reduced density is recomputed.

A derivative tells us how cost responds to a small change of state. Turning the derivative into a motion takes another choice. We will distinguish what the derivative fixes, what symmetry allows and what follows once an equation is specified.

\roomfor{62pt}

\textcolor{accent}{\textbf{Theorem 6.2 (The cost differential and its representatives).}} \emph{Let \(h_{\mathcal M}\) be the intrinsic density of the stage state, and suppose \(h_S\) is faithful. Extend restriction linearly by \(\operatorname{tr}_S(h_S(Y)A)=\operatorname{tr}_{\mathcal M}(YA)\) for \(A\in\mathcal A_S\). On the open subset of the trace-one Hermitian affine space in \(\mathcal M\) where \(h_S(Y)\) is positive definite, set \(\widetilde c_S(Y)=\log n_S+\operatorname{tr}_S(h_S(Y)\log h_S(Y))\). For every self-adjoint \(X\in\mathcal M\) with \(\operatorname{tr}_{\mathcal M}(X)=0\),}

\[
\left.\frac{d}{d\varepsilon}\right|_{\varepsilon=0}\widetilde c_S(h_{\mathcal M}+\varepsilon X)
=\operatorname{tr}_{\mathcal M}(XK_S). \tag{6.2}
\]

\emph{On a full matrix stage, \(h_{\mathcal M}=\Omega\) and the own trace is \(\operatorname{Tr}\), recovering the ambient formula. On any differentiable path of stage states, (6.2) gives the cost derivative at its tangent. For every family and state, \(K_S\in\mathcal B_S\).}

\emph{Fix \(\mathcal A_S\subseteq\mathcal M\). At a state with faithful own density, a Hermitian element \(G\in\mathcal M\) represents this affine cost differential in every intrinsic-trace-zero Hermitian direction in \(\mathcal M\) exactly when}

\[
G=K_S+aI\qquad(a\in\mathbb R).
\]

\emph{Every such representative gives the same commutator, even on a stage with several simple blocks.}

\emph{Proof.} Linear restriction gives \(\operatorname{tr}_S(h_S(X))=\operatorname{tr}_{\mathcal M}(X)=0\). Differentiating \(\operatorname{tr}_S(h_S(Y)\log h_S(Y))\) on its positive-definite domain, as in Theorem 5.2(b), yields \(\operatorname{tr}_S(h_S(X)\log h_S)+\operatorname{tr}_S(h_S(X))=\operatorname{tr}_{\mathcal M}(XK_S)\). This also follows by converting intrinsic stage densities to full-matrix representatives with the inverse central trace weight; that conversion preserves the restriction pairing and is linear. Because \(K_S\) is a polynomial in \(h_S\), it commutes with \(\mathcal R_S\) and lies in \(\mathcal B_S\).

\textbf{Uniqueness up to a scalar.} By (6.2) the affine derivative is \(\operatorname{tr}_{\mathcal M}(XK_S)\) for every intrinsic-trace-zero Hermitian \(X\in\mathcal M\). If \(G\in\mathcal M\) represents the same derivative, put \(D=G-K_S\), \(a=\operatorname{tr}_{\mathcal M}(D)/n_{\mathcal M}\) and \(X=D-aI\). Then \(X\in\mathcal M\) is traceless and Hermitian, and the vanishing pairing gives \(0=\operatorname{tr}_{\mathcal M}(XD)=\operatorname{tr}_{\mathcal M}(X^2)\). Faithfulness of the own trace implies \(X=0\). Conversely, a scalar shift pairs to zero with every such direction and cancels from every commutator. Testing all intrinsic directions includes variations of central-block masses. \(\square\)

The derivative used all traceless Hermitian directions. How much can we conclude from symmetry alone?

\roomfor{62pt}

\textcolor{accent}{\textbf{Theorem 6.3 (The boundary fixed by the density stabiliser).}} \emph{The boundary consists exactly of the inside elements fixed by every inside unitary that preserves the own density. This characterisation holds for every finite family algebra, including singular densities and multiple blocks.}

\emph{Let \(F : \{h \in (\mathcal{A}_S)_+ : \operatorname{tr}_S(h) = 1\} \to \mathcal{A}_S\) be a rule that is covariant under internal unitaries: \(F(u h u^*) = u F(h) u^*\) for all \(u \in U(\mathcal{A}_S)\). Then \(F(h) \in \mathcal{B}_S(h)\) for every \(h\), i.e., \(F(h) = \sum_{c,j} f_{c,j} z_c \Pi_j\).}

\emph{If \(F(h)\) is self-adjoint, conjugation by \(e^{itF(h)}\) at \(h=h_S\) leaves \(h_S\) and every element of \(\mathcal{R}_S\) invariant; on a full matrix stage in pure \(\Omega\), it moves \(\Omega\) if and only if the scalars \(f_{c,j}\) are not all equal on the boundary values with \(\operatorname{Tr}(\Omega z_c \Pi_j) > 0\). In particular, for any strictly convex differentiable function \(G\) on \((0, \infty)\), the cost slope \(G'(h_S)\) on support yields the same flow-active families in pure states as \(K_S\); however, if \(f_{c,j}\) differs across blocks at the blank \(\beta_S\), a blank family can move \(\Omega\).}

\emph{Proof.} The inside unitaries preserving \(h\) are exactly \(U(\mathcal R_S)\). Every boundary element is fixed by their conjugations. Conversely, a fixed inside element commutes with all distinctions of \(\mathcal R_S\), since these are stabilising unitaries. Those distinctions generate \(\mathcal R_S\) by Definition 2.1 and its generation argument, so the element commutes with the whole record, in particular with \(h\). It therefore belongs to the record and its centre.

\textbf{Covariant rules.} For every unitary \(u \in U(\mathcal{R}_S)\), \(u h u^* = h\) implies \(u F(h) u^* = F(h)\). Since any finite-dimensional \(^*\)-algebra is spanned by its unitaries (every self-adjoint contraction \(A\) splits as \(\frac{1}{2}(U + U^*)\) with unitary \(U = A + i\sqrt{1 - A^2}\)), \(F(h)\) commutes with \(\mathcal{R}_S\); since \(h \in \mathcal{R}_S\), \(F(h) \in \mathcal{R}_S \cap \mathcal{R}_S' = \mathcal{B}_S\). Invariance of \(h_S\) and \(\mathcal{R}_S\) follows from \(e^{itF(h)} \in U(\mathcal{B}_S)\) and Proposition 2.5(d).

\textbf{Action on a pure state.} In pure \(\Omega = \lvert\psi\rangle\langle\psi\rvert\), \(e^{itF(h)}\psi = \sum_{c,j} e^{itf_{c,j}} z_c \Pi_j \psi\) is a scalar multiple of \(\psi\) for all \(t\) iff all \(f_{c,j}\) with \(z_c \Pi_j \psi \ne 0\) coincide. For strictly convex \(G\), \(G'\) is strictly increasing on \((0,\infty)\), so \(G'(\lambda_j)\) distinguishes distinct positive weights identically to \(\log \lambda_j\). On the algebra \(\operatorname{span}\{1, g\}\) of one distinction with \(\Omega\) assigning weight \(\frac{1}{2}\) to each block \(P_\pm = \frac{1}{2}(1 \pm g)\), \(h_S = \beta_S\), yet \(F(\beta_S) = P_+\) generates \(e^{itP_+}\psi \not\propto \psi\). \(\square\)

Covariance puts the generator in the boundary. To compare the values it assigns to distinct weights, put two factors side by side. Equal products of weights will force equal differences of generators.

\roomfor{62pt}

\textcolor{accent}{\textbf{Theorem 6.4 (Why the logarithm appears on matrix factors).}} \emph{For each integer \(n \ge 2\), let \(F_n\) assign to every faithful density \(h \in M_n(\mathbb{C})_+\) (\(\operatorname{Tr}(h) = 1\)) a self-adjoint matrix \(F_n(h) \in M_n(\mathbb{C})\) such that:}

\emph{(i) \(F_n(u h u^*) = u F_n(h) u^*\) for all \(u \in U(n)\);}

\emph{(ii) for \(r>0\), put \(d_r=\operatorname{diag}(r/(1+r),1/(1+r))\) and \(G(r)=[F_2(d_r)]_{11}-[F_2(d_r)]_{22}\). The real function \(G\) is continuous at \(r=1\);}

\emph{(iii) for all \(n, m \ge 2\) and faithful \(h, h'\), \(F_{nm}(h \otimes h') - F_n(h) \otimes I_m - I_n \otimes F_m(h') \in \mathbb{R} \cdot I_{nm}\).} \emph{Then there exists a unique constant \(\alpha \in \mathbb{R}\) such that \(F_n(h) - \alpha \log h \in \mathbb{R} \cdot I_n\) for every \(n \ge 2\) and every faithful \(h\), so \(e^{itF_n(h)} A e^{-itF_n(h)} = e^{i\alpha t \log h} A e^{-i\alpha t \log h}\) for all \(A\) and \(t\). If moreover \(c_n\) is a real function on faithful \(n \times n\) densities with \(c_n(I_n/n) = 0\) and directional derivative \(\operatorname{Tr}(X F_n(h))\) along all traceless self-adjoint \(X\), then \(c_n(h) = \alpha(\log n + \operatorname{Tr}(h \log h))\).}

\emph{Proof.} By Theorem 6.3, \(F_n(h) = \sum_j \phi(\lambda_j; h) \Pi_j\). If faithful \(h \in M_n(\mathbb{C})_+\) and \(h' \in M_m(\mathbb{C})_+\) have eigenvalues \(\lambda, \lambda'\) and \(\mu, \mu'\) satisfying \(\lambda/\lambda' = \mu/\mu'\), then \(\lambda \mu' = \lambda' \mu\), so the eigenprojections \(\Pi_\lambda \otimes \Pi'_{\mu'}\) and \(\Pi_{\lambda'} \otimes \Pi'_\mu\) belong to a single eigenspace of \(h \otimes h'\), where \(F_{nm}(h \otimes h')\) takes one value. Condition (iii) therefore forces \(\phi(\lambda; h) + \phi(\mu'; h') = \phi(\lambda'; h) + \phi(\mu; h')\), i.e., \(\phi(\lambda; h) - \phi(\lambda'; h) = \phi(\mu; h') - \phi(\mu'; h')\).

\textbf{Reduction to two levels.} Choosing \(h'=d_{\lambda/\lambda'}\) identifies every such gap with the binary function \(G\) of (ii), and covariance at \(d_1=I_2/2\) gives \(G(1)=0\). Evaluating on \(2 \times 2\) densities with eigenvalue ratios \(r\) and \(s\) via their tensor product gives \(G(rs)=G(r)+G(s)\) for all \(r,s>0\), including \(rs=1\) by the same eigenspace argument.

\textbf{Continuity at one.} Put \(g(x)=G(e^x)\). It is additive, and (ii) makes it continuous at zero. Since \(g(x+t)-g(x)=g(t)\), it is continuous everywhere. Additivity first gives \(g(q)=qg(1)\) for rational \(q\); continuity extends this to every real \(x\). Thus \(G(r)=\alpha\log r\) with \(\alpha=g(1)\), unique by any ratio \(r\ne1\). Hence \(\phi(\lambda; h)-\alpha\log\lambda\) is independent of \(\lambda\), proving \(F_n(h)-\alpha\log h\in\mathbb R\cdot I_n\). Integrating the stipulated directional derivative along line segments from \(I_n/n\) to \(h\) gives \(c_n(h)=\alpha(\log n+\operatorname{Tr}(h\log h))\). No continuity of the full matrix-valued rules has been used. \(\square\)

\textbf{Scope of the generator characterisations.} Theorem 6.4 concerns faithful densities in full matrix factors and retains covariance, tensor additivity modulo scalars and one-point binary-gap continuity. Full continuity implies the binary condition, but the converse need not hold for the matrix rule: \(F_n(h)=\alpha\log h+1_{\{h\ne I_n/n\}}I_n\) is discontinuous at the faithful blank while satisfying all three stated conditions and giving the same conjugations as \(\alpha\log h\). Its scalar discontinuity cancels from every spectral gap and tensor defect modulo scalars. The coefficient \(\alpha\) is unique for each admitted rule, not selected across all rules.

On a faithful direct sum \(\bigoplus_c M_{k_c}\), adding \(\gamma\log k_c\) to each block generator is continuous, covariant under algebra isomorphisms, and additive under tensor products. For unequal block sizes these shifts can change relative phases in the ambient state. Theorem 6.2 answers the stronger, different question of representing the differential of the calibrated cost in all intrinsic-trace-zero Hermitian directions of the specified stage. Its tests include changes of central-block masses and exclude every shift except a single global scalar. Faithfulness is required of the own density; the ambient state itself may be pure.

\roomfor{100pt}
\subsubsection{A specified rule and its trajectory}\label{a-specified-rule-and-its-trajectory}

The next question concerns existence and uniqueness for a chosen rule. Even at a singular state, the family that generates the motion has a constant density along it. This will reduce the equation to one with a fixed generator.

\roomfor{62pt}

\textcolor{accent}{\textbf{Theorem 6.5 (A single family generates a global flow).}} \emph{On any stage \(\mathcal M\) of A1, fix \(\mathcal A_S\subseteq\mathcal M\) and any initial state \(\omega_0\). The recomputed single-family equation}

\[
\frac{d}{dt}\omega_t(A)=i\,\omega_t([A,K_S(\omega_t)])\quad(A\in\mathcal M),\qquad \omega_{t=0}=\omega_0,
\]

\emph{has exactly one differentiable state-valued solution on \(\mathbb R\):}

\[
\omega_t(A)=\omega_0\!\left(e^{-itK_S(\omega_0)}A e^{itK_S(\omega_0)}\right).
\]

\emph{Differentiability here means differentiability of every reading, equivalently of the intrinsic density in the finite-dimensional stage. The own density and slope stay constant. Same-family acts compose by addition of their parameters, and both the family's own cost and the intrinsic stage cost are preserved. Every such act on a commutative stage is stationary. The construction depends only on the state on \(\mathcal M\), not on which full-matrix extension represents it. In particular, on a full matrix stage the equation and its unique solution are}

\[
\dot\Omega(t)=i[K_S(\Omega(t)),\Omega(t)],\qquad \Omega(0)=\Omega_0,
\]

\emph{and}

\[
\Omega(t)=e^{itK_S(\Omega_0)}\Omega_0e^{-itK_S(\Omega_0)}.
\]

\emph{These flow conclusions require neither purity nor faithfulness. More generally, for any fixed rule assigning a Hermitian \(F(h)\in\mathcal A_S\) with \([F(h),h]=0\) to each family density, replacing \(K_S(\omega_t)\) by \(F(h_S(\omega_t))\) gives a unique global solution by the same construction; the family density and selected generator stay constant. No continuity of \(F\) is required. The logarithmic rule remains the cost-generated choice. For the full-matrix trajectory, if \(p_S\) is the initial own-density support and a Hermitian extension \(L\) satisfies}

\[
Lp_S=p_SL=K_S(\Omega_0),
\]

\emph{then its exponential gives the same trajectory of \(\Omega_0\). This is equality for that supported state, not for arbitrary operators or other initial states.}

\emph{Proof.} On an arbitrary stage, the exponential belongs to \(\mathcal A_S\subseteq\mathcal M\) and conjugation preserves positivity and normalisation of the functional. Its restriction to \(\mathcal A_S\) has constant own density because the exponential commutes with that density. Differentiating the readings therefore proves the equation with the slope recomputed. For the general rule \(F\), its fixed-initial-generator conjugation likewise keeps the family density constant. For any state-valued solution \(\nu_t\) of the recomputed equation and every \(A\in\mathcal A_S\), the restriction pairing gives

\[
\frac{d}{dt}\nu_t(A)=i\,\operatorname{tr}_S\!\left(h_S(\nu_t)[A,F(h_S(\nu_t))]\right)=0.
\]

The trace vanishes because \(F(h)\) commutes with \(h\).

Thus \(h_S(\nu_t)\) and \(K=F(h_S(\nu_t))\) are constant; this specialises to the logarithmic rule. The equation becomes a fixed linear equation on the finite-dimensional dual of \(\mathcal M\). More explicitly, the product rule gives \(\frac{d}{dt}\nu_t(e^{itK}A e^{-itK})=0\) for every \(A\in\mathcal M\), so \(\nu_t(A)=\nu_0(e^{-itK}A e^{itK})\), proving uniqueness. The intrinsic stage density is conjugated by this unitary, so its spectrum, entropy and cost are unchanged; constancy of \(h_S\) preserves the family cost. Exponential composition proves the parameter-addition law. In a commutative stage every conjugation is the identity. Two extending full-matrix states agreeing on \(\mathcal M\) have the same \(h_S\), and evaluate the same conjugated element of \(\mathcal M\), proving extension independence.

\textbf{Matrix form.} On a full matrix stage the functional equation is the displayed commutator equation by the nondegenerate trace pairing. Equivalently, for any differentiable matrix-state solution \(\Gamma(t)\) and \(A\in\mathcal A_S\), cyclicity gives

\[
\frac{d}{dt}\operatorname{Tr}(\Gamma(t)A)
=i\operatorname{tr}_S\!\left(h_S(t)[A,K_S(\Gamma(t))]\right)=0,
\]

because \(h_S(t)\) commutes with its supported logarithm. Thus every own reading, the own density and its supported logarithm are constant. The equation reduces to the fixed linear commutator equation, with

\[
\|i[K,X]-i[K,Y]\|\le2\|K\|\,\|X-Y\|.
\]

Its uniqueness can also be seen directly: differentiating \(e^{-itK}\Gamma(t)e^{itK}\) gives zero, so this expression equals its initial value. The argument does not presume a constant rank or a derivative of the logarithm across a support change; constancy of the own density follows from the equation itself. Exponential composition and unitary spectral invariance prove the composition and cost claims.

\textbf{Extension on the kernel.} Finally, \(\Omega_0=p_S\Omega_0p_S\) by Proposition 2.5(b). The difference \(B=L-K_S(\Omega_0)\) is confined to \(1-p_S\), so it annihilates \(\Omega_0\) and commutes with \(K_S(\Omega_0)\). Factoring the exponential of their commuting sum proves the extension claim. \(\square\)

At a singular own density, no derivative across a change of support is asserted. For \(h_\varepsilon=\operatorname{diag}(1-\varepsilon,\varepsilon)\) the spectral diameter of \(\log h_\varepsilon\) diverges as \(\varepsilon\downarrow0\), even after scalar shifts, while (6.1) gives \(K=0\) at the limiting sharp density. For \(h=\operatorname{diag}(1,0)\) and faithful nonuniform \(k\), the difference \(\log_+(h\otimes k)-\log_+h\otimes I-I\otimes\log k\) equals \(-(1-h)\otimes\log k\). Restricting the differential tests to a support face would not determine an arbitrary ambient generator: for \(p=\operatorname{diag}(1,0)\), every \(X\) with \(pXp=X\) and \(\operatorname{Tr}X=0\) is zero, whereas the Hermitian matrix \(\bigl(\begin{smallmatrix}0&1\\1&0\end{smallmatrix}\bigr)\) has nonzero commutator with \(p\).

The singular construction retains the zero-extension convention in Definition 6.1. A support-preserving change on the kernel leaves the given state trajectory unchanged: since \(\Omega=p_S\Omega p_S\), Theorem 6.5 gives \(e^{itK}\Omega e^{-itK}=e^{itK_S}\Omega e^{-itK_S}\) for every self-adjoint \(K\) that commutes with \(p_S\) and agrees with \(\log h_S\) on \(\operatorname{ran}(p_S)\). This does not cover a generator coupling support to kernel. The exact zero extension still matters for the action on elements (Remark 6.8) and for the clasp off support (Theorem 7.2). On the support algebra the algebraic action \(A\mapsto h^{it}Ah^{-it}\) is the finite-dimensional modular group~\textcolor{accent}{\mbox{\cite{bib-44}}}. The modular action on elements \mbox{\cite{bib-44,bib-45}} and the update of the current state~\textcolor{accent}{\mbox{\cite{bib-47}}} serve different purposes here.

The uniqueness in Theorem 6.5 concerns solutions of the specified reading equation for a given initial state and family. The same conservation and uniqueness argument works for any supplied family-valued self-adjoint rule commuting with its density. The equation alone therefore selects neither the logarithmic rule nor a family, extent or sequence of acts.

\roomfor{62pt}

\textcolor{accent}{\textbf{Corollary 6.6 (Finite-word confluence for commuting or nested families).}} \emph{On any finite stage and in any state, fix a finite list of native acts, each specified by a family and real extent. Suppose that every two family algebras appearing in the list commute elementwise or one is included in the other. Execute each act with its own density and logarithmic slope recomputed in the state preceding it. Every permutation of the labelled acts gives the same final state. Adjacent acts of one family merge by adding their extents, even inside an arbitrary surrounding word; any finite same-family subdivision has the summed act, and opposite adjacent extents cancel. Consequently, for a menu satisfying the stated pairwise condition, the endpoint depends only on the total extent assigned to each family. No purity or faithfulness premise is required.}

\emph{Proof.} Write \(T_A^s\) for the native state map of a fixed family algebra \(A\). First suppose \(A\) and \(B\) commute. Each acting unitary preserves every reading on the other algebra, so both own densities and slopes remain unchanged. The two unitaries commute, giving \(T_B^tT_A^s=T_A^sT_B^t\).

Next suppose \(A\subseteq B\). For the initial state put \(u=e^{isK_A}\) and \(v=e^{itK_B}\). The \(B\) act preserves the restriction to \(B\) and hence to \(A\), so the \(A\) unitary after that act is still \(u\). Conversely, \(u\in B\) and covariance of the own density gives \(h_B(T_A^s\omega)=u h_B(\omega)u^*\). The same covariance holds for the exact zero-extended logarithm, so the \(B\) unitary after the \(A\) act is \(uvu^*\). The two chronological orders therefore act on the intrinsic stage density by the same total unitary \(uv\). Reverse inclusion is symmetric. This proves pairwise commutation of the recomputed state maps at every input.

Any finite permutation is a sequence of adjacent swaps; applying the pairwise equality at the current state proves the word statement. Theorem 6.5 gives \(T_A^tT_A^s=T_A^{s+t}\) and \(T_A^0=\mathrm{id}\). Applying this inside a prefix and suffix proves merging and cancellation; induction gives arbitrary same-family subdivision. Grouping equal families by the permitted swaps and merging proves the total-extent consequence. \(\square\)

For pure states on tensor factors,~\textcolor{accent}{\mbox{\cite[Eq. (4.3)]{bib-47}}} gives the nested interchange and hence reordering along a chain. A mixed tensor-product state can also be purified, with the acts extended by the identity on the purifying factor. Each reduced input is then the same as for the mixed state. The proof above works directly with the intrinsic density on a finite stage, including proper subalgebras with several simple blocks.

For nested noncommuting algebras, the larger family's density may change by conjugation. The corollary therefore does not replace a word by the exponential of the sum of its \emph{initial} slopes. That stronger frozen-slope formula holds when all acting algebras commute, because then every family restriction remains fixed. The selected families and extents remain inputs in either case. Equality of endpoints does not identify intermediate readings or the full laws of additional recording procedures.

\roomfor{100pt}
\subsection{6.2 Activity, records and recurrence}\label{activity-records-and-recurrence}

If every own reading stays fixed, how can an act be detected? One can test the larger state or ask which observables the act fixes for every input. These questions have different answers when the density has a kernel.

\roomfor{62pt}

\textcolor{accent}{\textbf{Theorem 6.7 (Activity, fixed readings and recurrence).}} \emph{Let \(S\) be a family on \(M_d(\mathbb{C})\) in state \(\Omega\), except that the intrinsic activity criterion in (b) applies to every finite stage.}

\emph{(a) (No flow activity at either end or on the full stage --- any state.) If \(h_S\) has at most one distinct nonzero eigenvalue---in particular at the blank end (\(h_S = \beta_S\)) or the sharp end (\(h_S\) a minimal projection)---or if \(\mathcal{A}_S = M_d(\mathbb{C})\), then \(v_t^S \Omega (v_t^S)^* = \Omega\) for all \(t\), so \(S\) is flow-inactive. Consequently, every flow-active family is strictly limited: \(\mathcal{A}_S \subsetneq M_d(\mathbb{C})\) and \(\mathcal{A}_S' \supsetneq \mathbb{C} \cdot 1\), with \(0 < c_S(\Omega) < \log n_S\).}

\emph{(b) (Flow activity for every finite stage and state; pure-state criterion.) On any stage \(\mathcal M\), \(S\) is flow-active if and only if \([h_{\mathcal M},h_S]\ne0\). On a full matrix stage this is \([\Omega,h_S]\ne0\). When the full-matrix state \(\Omega=\lvert\psi\rangle\langle\psi\rvert\) is pure, these are also equivalent to \(h_S\) having at least two distinct nonzero own weights. The spectral criterion alone does not apply to mixed states: a diagonal mixed cell state with weights \(3/4,1/4\), and its diagonal family, has two distinct positive own weights but stationary flow.}

\emph{(c) (Flow invariance and ergodic mean.) For every state \(\Omega\) and every \(t \in \mathbb{R}\), \(h_S(\Omega_t) = h_S(\Omega)\), so \(\operatorname{Tr}(\Omega_t A) = \operatorname{Tr}(\Omega A)\) for all \(A \in \mathcal{A}_S\), and every element of \(\mathcal{R}_S\) commutes with \(v_t^S\). If \(S\) is flow-active (or more generally whenever \(h_S\) is not a minimal projection), the subalgebra of \(\mathcal{A}_S\) fixed by \(A \mapsto v_t^S A (v_t^S)^*\) for all \(t\) equals \(\mathcal{R}_S\) exactly, and for every \(A \in M_d(\mathbb{C})\),}

\[
\lim_{T \to \infty} \frac{1}{T}\int_0^T v_t^S A (v_t^S)^*\, dt = \sum_j \Pi_j A \Pi_j, \tag{6.3}
\]

\emph{whose restriction to \(\mathcal{A}_S\) is the \(\operatorname{tr}_S\)-orthogonal projection onto \(\mathcal{R}_S\).}

\emph{(d) (Two-weight intrinsic reflection.) If \(h_S\) has exactly two eigenvalues \(\lambda_1 \ne \lambda_2\), both nonzero, on projections \(\Pi_1\) and \(\Pi_2 = 1 - \Pi_1\), then \(g = \Pi_1 - \Pi_2\) is a distinction, and with \(\theta = \log(\lambda_1 / \lambda_2)\),}

\[
v_t^S A (v_t^S)^* = \cos^2\!\Big(\frac{t\theta}{2}\Big) A + \sin^2\!\Big(\frac{t\theta}{2}\Big) g A g + i\sin\!\Big(\frac{t\theta}{2}\Big)\cos\!\Big(\frac{t\theta}{2}\Big)(gA - Ag), \tag{6.4}
\]

\emph{reducing at \(t = \pi/\theta\) to exact conjugation by the distinction \(g\): \(v_{\pi/\theta}^S A (v_{\pi/\theta}^S)^* = g A g\).}

\emph{(e) (Who detects a flow, and finite recurrence.) For any \(B \in M_d(\mathbb{C})\),}

\[
\operatorname{Tr}(\Omega_t B) = \sum_{\lambda_j, \lambda_k > 0} e^{it(\log \lambda_k - \log \lambda_j)} \operatorname{Tr}(\Omega \Pi_j B \Pi_k). \tag{6.5}
\]

\emph{Thus \(\operatorname{Tr}(\Omega_t B)\) is independent of \(t\) whenever \(B \in \mathcal{A}_S\), \(B \in \mathcal{A}_S'\), or \([B, h_S] = 0\); a detecting element must lie outside \(\mathcal A_S\cup\mathcal A_S'\) and fail to commute with \(h_S\). A family containing such an element can strictly contain \(S\). Moreover, for every \(\varepsilon > 0\) there exist arbitrarily large \(t > 0\) such that \(\|\Omega_t - \Omega\| < \varepsilon\).}

\emph{Proof.} (a) If \(h_S\) has a single nonzero eigenvalue \(\lambda\) on \(p_S\), then \(v_t^S = \lambda^{it} p_S + \Pi_0\). By Proposition 2.5(b), \(\Pi_0 \Omega = \Omega \Pi_0 = 0\), so \(v_t^S \Omega (v_t^S)^* = p_S \Omega p_S = \Omega\). If \(\mathcal{A}_S = M_d(\mathbb{C})\), then \(h_S = \Omega\), so \(v_t^S\) commutes with \(\Omega\) and \(\Omega_t = \Omega\). By Theorem 2.2(b), \(\mathcal{A}_S' = \mathbb{C} \cdot 1\) implies \(\mathcal{A}_S = M_d(\mathbb{C})\). Proposition 2.5(c) then yields \(0 < c_S < \log n_S\) for every flow-active family.

(b) On any finite stage the intrinsic density evolves as \(e^{itK_S}h_{\mathcal M}e^{-itK_S}\). Its stationarity is equivalent to \([K_S,h_{\mathcal M}]=0\), by differentiating at zero and, conversely, commuting with the exponential. Positivity and \(\omega(1-p_S)=0\) give \(h_{\mathcal M}=p_Sh_{\mathcal M}p_S\), by the same zero-mass argument as Proposition 2.5(b). On this supported corner the logarithm is injective on the distinct positive eigenvalues of \(h_S\), so commuting with \(K_S\) is equivalent to commuting with \(h_S\). Kernel collisions in the zero-extended logarithm do not alter this equivalence for the supported state. This proves the general criterion.

For a pure state, \(\psi = \sum_{\lambda_j > 0} \Pi_j \psi\) with all displayed summands nonzero and pairwise orthogonal, and \(v_t^S \psi = \sum_{\lambda_j > 0} \lambda_j^{it} \Pi_j \psi\). Hence \(\Omega_t = \Omega\) for all \(t\) iff \(v_t^S \psi \propto \psi\) for all \(t\), iff all \(\lambda_j^{it}\) coincide for all \(t\), iff there is only one nonzero \(\lambda_j\). The stated mixed counterexample commutes with its own density.

(c) Since \(v_t^S \in U(\mathcal{A}_S)\) commutes with \(h_S\), Proposition 2.5(d) gives \(h_S(\Omega_t) = v_t^S h_S (v_t^S)^* = h_S\). Writing \(\kappa_j = \log \lambda_j\) (\(\lambda_j > 0\)) and \(\kappa_0 = 0\), we have \(v_t^S A (v_t^S)^* = \sum_{j,k} e^{it(\kappa_j - \kappa_k)} \Pi_j A \Pi_k\). Because \(\log \lambda_j = 0 \iff \lambda_j = 1\) (which occurs only when \(h_S\) is a minimal projection, impossible for a flow-active family by (a)), all \(\kappa_j\) (including \(\kappa_0 = 0\) if \(\Pi_0 \ne 0\)) are pairwise distinct. Distinct characters \(t \mapsto e^{it(\kappa_j - \kappa_k)}\) are linearly independent and have zero asymptotic mean whenever \(\kappa_j \ne \kappa_k\), yielding both the fixed-algebra equality \(\{A \in \mathcal{A}_S : [A, v_t^S] = 0\;\forall t\} = \mathcal{R}_S\) and (6.3).

(d) Write \(K_S = \frac{1}{2}(\log \lambda_1 + \log \lambda_2) 1 + \frac{\theta}{2} g\); since \(g^2 = 1\), \(v_t^S = e^{\frac{it}{2}(\log \lambda_1 + \log \lambda_2)}(\cos\frac{t\theta}{2} \cdot 1 + i\sin\frac{t\theta}{2}\, g)\), and expanding \(v_t^S A (v_t^S)^*\) gives (6.4).

(e) Equation (6.5) follows directly from \(\operatorname{Tr}(\Omega_t B) = \operatorname{Tr}(\Omega (v_t^S)^* B v_t^S)\) and \(\Pi_0 \Omega = \Omega \Pi_0 = 0\). For example, take \(\mathcal A_S\) to be the diagonal subalgebra of a cell \(M_2(\mathbb{C})\) and \(\psi=(\sqrt{3}\lvert 0\rangle+\lvert 1\rangle)/2\). The containing algebra \(M_2(\mathbb{C})\) evaluates \(\sigma_x\) with expectation \((\sqrt{3}/2)\cos(t\log 3)\), even though every expectation in \(S\) is fixed.

\textbf{Return times.} For recurrence, let \(m\) be the number of distinct positive eigenvalues \(\lambda_1, \dots, \lambda_m\). Fix any integer \(N \ge 1\) and consider the \(N^m + 1\) points \(\big(\frac{k \log \lambda_1}{2\pi}, \dots, \frac{k \log \lambda_m}{2\pi}\big) \bmod 1\) (\(k = 0, 1, \dots, N^m\)) in the \(m\)-torus \([0,1)^m\) partitioned into \(N^m\) subcubes of side \(1/N\). By the pigeonhole principle (Dirichlet's approximation theorem), two indices \(0 \le k_1 < k_2 \le N^m\) fall in the same subcube, so \(t = k_2 - k_1 \ge 1\) satisfies \(\lvert e^{it\log \lambda_j} - 1\rvert \le 2\pi / N\) for all \(j\). Choosing \(N\) sufficiently large (and iterating with arbitrarily large base steps \(t_0\)) yields arbitrarily large \(t\) with \(\|\Omega_t - \Omega\| < \varepsilon\). \(\square\)

\roomfor{62pt}

\textcolor{accent}{\textbf{Remark 6.8 (When a positive level and the kernel have the same slope).}} The following examples explain the non-sharp hypothesis in Theorem 6.7(c) and lead to a blockwise eigenvalue separation criterion for general spectral generators. For a sharp cell density \(h_S = \lvert 0\rangle\langle 0\rvert\), the eigenvalue \(\lambda_1 = 1\) gives \(\log \lambda_1 = 0\), colliding with the kernel convention \(\kappa_0 = 0\): thus \(K_S = 0\) and the flow fixes all of \(M_2(\mathbb{C})\) (including \(\sigma_x\)), whereas the density record \(\mathcal{R}_S\) is strictly smaller (only diagonal matrices).

Similarly, for the strictly convex polynomial cost \(G(x) = \frac{1}{2}x^2 - \frac{2}{5}x\) on \(h_S = \operatorname{diag}(\frac{3}{5}, \frac{2}{5}, 0) \in M_3(\mathbb{C})\), the zero-extended slope \(F(h_S) = \operatorname{diag}(\frac{1}{5}, 0, 0)\) collides \(G'(\frac{2}{5}) = 0\) with the kernel value \(0\), so \(E_{23} + E_{32}\) is fixed by \(e^{itF(h_S)}\) despite lying outside \(\mathcal{R}_S\).

For a scalar functional calculus \(F=f(h_S)\), equality inside \(\mathcal A_S\) holds exactly when \(f\) separates the distinct eigenvalues occurring together in each simple block, including zero in any block where it occurs. Indeed, a matrix unit between eigenvectors \(i,j\) in that block is fixed precisely when \(f(\lambda_i)=f(\lambda_j)\) and belongs to the record precisely when \(\lambda_i=\lambda_j\). Distinct central blocks have no connecting matrix units in \(\mathcal A_S\). Thus on \(\mathbb C^2\) with \(h=(1,0)\) and \(K=0\), the fixed algebra and the record both equal \(\mathbb C^2\).

\roomfor{62pt}

\textcolor{accent}{\textbf{Proposition 6.9 (Restriction along finite sequences of native acts).}} Fix a unital \(^*\)-subalgebra \(J\subseteq\mathcal M\) and states \(\omega,\nu\) on the same finite stage with \(\omega|_J=\nu|_J\). Compare two finite sequences as follows. Both execute the same ordered list of pairs \((\mathcal A_{S_j},t_j)\) with \(\mathcal A_{S_j}\subseteq J\) and \(t_j\in\mathbb R\). Before, between or after these acts, either sequence may also execute any finite number of native acts with acting algebras in the relative commutant \(J'\cap\mathcal M\). Each act uses the own density of its family in the current state of its own sequence.

After each matching prefix of the listed acts, the resulting states agree on every test in \(J\). Each interposed act leaves this restriction fixed. The common restriction at every such prefix can therefore be computed on \(J\) alone from \(\omega|_J\) and the listed pairs.

\emph{Proof.} If two current states agree on \(J\), they agree on each \(\mathcal A_{S_j}\subseteq J\). Uniqueness of the own density on this acting algebra gives the same \(h_{S_j}\) in both states, with the same own trace when calculated inside \(J\). Definition 6.1 then gives the same native unitary \(v=e^{it_j K_{S_j}}\in J\), including for a singular density. For \(A\in J\) we have \(v^*Av\in J\). The two states assign it the same expectation, which by Theorem 6.5 is their reading of \(A\) after the act. This is also the update obtained by starting with the restricted state on \(J\). An interposed act has its unitary in \(J'\cap\mathcal M\), so its conjugation fixes every \(A\in J\) in either sequence. Induction on the number of listed acts gives the assertion at every prefix, including the empty one. \(\square\)

The position in this comparison counts the listed acts. Two sequences may have different numbers and extents of intervening acts. Equality of the restrictions compares the probabilities of tests at corresponding prefixes. A joint record of several such readings requires a procedure that retains them.

\roomfor{62pt}

\textcolor{accent}{\textbf{Corollary 6.10 (Binary activity uses the actual state weights).}} On any finite stage \(\mathcal M\), let \(g\) be a distinction, \(S=\{g\}\), \(\mu=\omega(g)\) and \(h_{\mathcal M}\) the intrinsic stage density. Then

\[
h_S=\frac{I+\mu g}{2},\qquad
S\text{ is flow-active}\ \Longleftrightarrow\
\mu\ne0\ \text{and}\ [h_{\mathcal M},g]\ne0.
\]

When active, \(0<|\mu|<1\), and the positive extent

\[
\tau=\frac{\pi}{\left|\log[(1+\mu)/(1-\mu)]\right|}
\]

gives \(h_{\mathcal M}(\tau)=g h_{\mathcal M}g\).

\emph{Proof.} The two minimal projections \(P_\pm=(I\pm g)/2\) in the binary algebra each have own trace one. Their probabilities are \((1\pm\mu)/2\), giving the displayed own density and \([h_{\mathcal M},h_S]=(\mu/2)[h_{\mathcal M},g]\). The equivalence follows from Theorem 6.7(b). If \(|\mu|=1\), positivity gives \(h_{\mathcal M}=P_\pm h_{\mathcal M}P_\pm\) for the occupied alternative, hence \([h_{\mathcal M},g]=0\). In the active case the two positive own weights are unequal. Writing \(K_S=\tfrac12\log[(1-\mu^2)/4]I+\tfrac12\log[(1+\mu)/(1-\mu)]g\) and expanding its exponential in the binary algebra gives a scalar phase times \(g\) at the stated positive extent. \(\square\)

Thus a permitted noncommuting test need not generate an active native act. For the maximally correlated pure state on two cells in §1.1, every local nontrivial binary test has equal own weights, so its flow is inactive despite its noncommutation with the complete state. On two three-level factors in \(3^{-1/2}\sum_{j=0}^2|jj\rangle\), a projection of local rank one has weight \(1/3\) and fails to commute with the complete state. Its binary family is active, although the full local algebra has tracial own density and is itself inactive. The family, its actual weights and the complete stage state enter the activity question separately. The commutator on a proper stage uses \(h_{\mathcal M}\), not an arbitrary ambient extension of its state.

\roomfor{100pt}
\subsection{6.3 Purity, duality and registration}\label{purity-duality-and-registration}

Theorem 6.11 characterises purity on a full matrix stage by the absence of correlations with the added factor in every extension. Call this property \emph{extension closure}. The theorem also identifies the action of the two slopes on the pure vector and, for a one-block family, gives a \(^*\)-anti-isomorphism between the two support corners.

\roomfor{62pt}

\textcolor{accent}{\textbf{Theorem 6.11 (Extension closure and the receiving side).}}

\emph{(a) Call a state \textbf{extension-closed} when every extension factors as in (ii). For any state \(\rho\) on \(M_d(\mathbb{C})\) the following are equivalent.}

\emph{(i) \(\rho\) is pure (rank one).}

\emph{(ii) (Universal extension closure.) For every integer \(r \ge 1\) and every state \(\tilde{\rho}\) on \(M_d(\mathbb{C}) \otimes M_r(\mathbb{C})\) restricting to \(\rho\) (\(\operatorname{Tr}(\tilde{\rho}(A \otimes I_r)) = \operatorname{Tr}(\rho A)\)), \(\tilde{\rho}\) factorises: \(\operatorname{Tr}(\tilde{\rho}(A \otimes B)) = \operatorname{Tr}(\rho A)\operatorname{Tr}(\tilde{\rho}(I_d \otimes B))\) for all \(A, B\).}

\emph{(iii) Every family \(S\) and its receiving side \(T\) have identical nonzero own weights with identical multiplicities.}

\emph{(iv) The own cost of the full stage is \(c_{\mathcal{M}}(\rho) = \log d\).}

\emph{(v) For some (equivalently every) one-block family \(S\) of size \(k\) with receiving side \(T\) of size \(m = d/k\), \(c_S + c_T + I(S : T) = \log k + \log m\) (whence \(c_S = \log k - \frac{1}{2}I(S:T)\) by (iii)).}

\emph{Moreover, if \(\rho\) is not pure, there exists an extension \(\tilde{\rho}\) with \(r = d\) having \(I(\mathcal{M} : M_d) = 2 H(\rho) > 0\).}

\emph{(b) (Receiving-side Schmidt duality.) Let \(\Omega = \lvert\psi\rangle\langle\psi\rvert\) be pure, \(S\) any family with frame (2.1), and \(T\) its receiving side (\(\mathcal{A}_T = \mathcal{A}_S'\)). On each block \(c\), write the Schmidt decomposition \(z_c \psi = \sum_i \sqrt{\lambda_{c,i}}\, a_{c,i} \otimes b_{c,i}\) (\(\lambda_{c,i} > 0\), \(\{a_{c,i}\}\) and \(\{b_{c,i}\}\) orthonormal). Then:}

\begin{enumerate}
\tightlist
\item
  \emph{\(S\) and \(T\) have identical nonzero own weights \(\{\lambda_{c,i}\}\) with identical multiplicities, and \(S\) is flow-active iff \(T\) is flow-active.}
\item
  \emph{\(K_S \psi = K_T \psi\), and consequently \(v_t^S \psi = v_t^T \psi\) and \(v_t^S \Omega (v_t^S)^* = v_t^T \Omega (v_t^T)^*\) for every \(t \in \mathbb{R}\): the intrinsic flows of a family and its receiving side move the global state identically.}
\item
  \emph{For boundary values \(P \in \mathcal{B}_S\) and \(Q \in \mathcal{B}_T\), \(P\psi = Q\psi\) when both belong to the same block \(c\) and same own weight \(\lambda\), and \(\langle P\psi, Q\psi \rangle = 0\) otherwise.}
\item
  \emph{The attention of \(T\) on \(S\) is \(\mathcal{A}(S \mid T) = \big\{\sum_c p_c A_c p_c + \mu(1 - \sum_c p_c) : A_c \in \mathcal{A}_S,\, \mu \in \mathbb{C}\big\}\) where \(p_c = z_c p_S\). For a one-block family \(S\), \(T\) is far from \(S\) iff \(h_S\) is a minimal projection; in particular the receiving side of a flow-active one-block family is never far from it.}
\end{enumerate}

\emph{(c) (Pairwise maps for a pure state and its receiving side.) For any one-block family \(S\) and its receiving side \(T\) in pure \(\Omega = \lvert\psi\rangle\langle\psi\rvert\):}

\begin{enumerate}
\tightlist
\item
  \emph{The round-trip operator is the identity on support: \(M_{S|T}(A) = p_S A p_S\) for all \(A \in \mathcal{A}_S\), so \(\mathcal{F}_{S|T} = p_S \mathcal{A}_S p_S\) and \(\eta(S : T) = r_S^2 - 1\).}
\item
  \emph{\(\Phi_{T \leftarrow S} : p_S \mathcal{A}_S p_S \to p_T \mathcal{A}_T p_T\) is a \(^*\)-anti-isomorphism intertwining the intrinsic flows with reversed parameter sign:}
\end{enumerate}

\[
\Phi_{T \leftarrow S}\big(v_t^S A (v_t^S)^*\big) = v_{-t}^T \, \Phi_{T \leftarrow S}(A) \, (v_{-t}^T)^* \qquad (A \in p_S \mathcal{A}_S p_S,\; t \in \mathbb{R}). \tag{6.6}
\]

\Needspace{6\baselineskip}

\begin{enumerate}
\setcounter{enumi}{2}
\tightlist
\item
  \emph{The pulled reference state is the uniform support blank \(\sigma_{S|T}=p_S/r_S\). The first inequality in (4.17) is an equality,}
\end{enumerate}

\[
D_S(h_S\Vert\sigma_{S|T})=\log r_S-H_S=\log r_T-H_T.
\]

\emph{The second inequality is an equality exactly when \(h_T\) is faithful.}

\emph{Proof.} (a) (i) \(\implies\) (ii): if \(\rho = \lvert\psi\rangle\langle\psi\rvert\), then for every unit vector \(\phi \perp \psi\), \(\operatorname{Tr}(\tilde{\rho}(\lvert\phi\rangle\langle\phi\rvert \otimes I_r)) = 0\), forcing \(\tilde{\rho} = \lvert\psi\rangle\langle\psi\rvert \otimes \sigma\) for a state \(\sigma\) on \(M_r(\mathbb{C})\).

(ii) \(\implies\) (i) and final remark: given spectral decomposition \(\rho = \sum_j q_j \lvert e_j\rangle\langle e_j\rvert\) (\(q_j > 0\)), the purification \(\tilde{\rho} = \lvert\Psi\rangle\langle\Psi\rvert\) with \(\Psi = \sum_j \sqrt{q_j}\, e_j \otimes f_j \in \mathbb{C}^d \otimes \mathbb{C}^d\) restricts to \(\rho\) and has mutual information \(2 H(\rho)\), which vanishes iff \(\rho\) has rank one.

(i) \(\implies\) (iii) is (b)(1) below; (iii) \(\implies\) (i) takes \(S = \mathcal{M}\), whose receiving side \(\mathbb{C} \cdot 1\) has the single weight \(1\). (i) \(\iff\) (iv) follows from \(c_{\mathcal{M}}(\rho) = \log d - H(\rho)\). (i) \(\iff\) (v) follows from \(c_S + c_T + I(S : T) = (\log k - H_S) + (\log m - H_T) + (H_S + H_T - H(\rho)) = \log k + \log m - H(\rho)\); when \(\rho\) is pure, (iii) gives \(H_S = H_T\), so \(I(S:T) = 2H_S\) and \(c_S = \log k - \frac{1}{2}I(S:T)\).

(b) In the frame (2.1), \(z_c \Omega z_c = \lvert z_c \psi\rangle\langle z_c \psi\rvert\), so partial tracing over the outside gives \(z_c h_S = \sum_i \lambda_{c,i} \lvert a_{c,i}\rangle\langle a_{c,i}\rvert \otimes I_{m_c}\) and partial tracing over the inside gives \(z_c h_T = \sum_i \lambda_{c,i} I_{k_c} \otimes \lvert b_{c,i}\rangle\langle b_{c,i}\rvert\). This gives (1) immediately (with Theorem 6.7(b) for equivalence of flow activity).

Both \(K_S \psi\) and \(K_T \psi\) equal \(\sum_{c,i} (\log \lambda_{c,i}) \sqrt{\lambda_{c,i}}\, a_{c,i} \otimes b_{c,i}\); because \(K_S\) and \(K_T\) commute, \(K_S^n \psi = K_T^n \psi\) for every \(n \ge 0\), whence \(v_t^S \psi = v_t^T \psi\), proving (2). For complementary tensor factors this is the identity of~\textcolor{accent}{\mbox{\cite[Eq. (4.2)]{bib-47}}}.

For (3), the boundary value for \((c, \lambda)\) projects \(\psi\) onto \(\sum_{i : \lambda_{c,i} = \lambda} \sqrt{\lambda}\, a_{c,i} \otimes b_{c,i}\) from either side, so matching pairs yield equal vectors and distinct pairs are orthogonal.

For (4), the slice of \(S\) by \(I_{k_c} \otimes \lvert b_{c,i}\rangle\langle b_{c,j}\rvert \in \mathcal{A}_T\) on block \(c\) is \(\sqrt{\lambda_{c,i} \lambda_{c,j}} \lvert a_{c,j}\rangle\langle a_{c,i}\rvert \otimes I_{m_c}\), spanning all of \(p_c \mathcal{A}_S p_c\), while slices orthogonal to \(\operatorname{span}\{b_{c,i}\}\) vanish; adjoining \(1\) gives \(\mathcal{A}(S \mid T)\). For one block, \(p_S \mathcal{A}_S p_S + \mathbb{C}(1 - p_S) = \operatorname{alg}(h_S)\) iff \(p_S\) is minimal.

(c) Write \(\psi=\sum_{i=1}^{r}\sqrt{\lambda_i}\,a_i\otimes b_i\) on \(\mathbb C^k\otimes\mathbb C^m\), where \(r=r_S=r_T\). Let \(P,Q\) project onto the spans of the \(a_i,b_i\), respectively. The embedded projections \(p_S=P\otimes I_m\) and \(p_T=I_k\otimes Q\) have ambient ranks \(rm\) and \(kr\). Define \(V:Q\mathbb C^m\to P\mathbb C^k\) by \(Vb_i=a_i\) and extend it by zero on \((1-Q)\mathbb C^m\). Direct evaluation of the slice gives

\[
\begin{aligned}
s'_{A\otimes I_m}
 &= I_k\otimes\sum_{i,j=1}^{r}\sqrt{\lambda_i\lambda_j}\,
       \langle a_i,Aa_j\rangle\,|b_j\rangle\langle b_i|,\\
\Phi_{T\leftarrow S}(A\otimes I_m)
 &= h_T^{-1/2}s'_{A\otimes I_m}h_T^{-1/2}
 = I_k\otimes(V^*AV)^{\mathsf T}.
\end{aligned}
\]

Take the transpose in an orthonormal basis extending \((b_i)_{i=1}^r\). The reverse map is \(\Phi_{S\leftarrow T}(I_k\otimes B)=(VB^{\mathsf T}V^*)\otimes I_m\). Consequently

\[
M_{S\mid T}(A\otimes I_m)=(PAP)\otimes I_m,\qquad
\mathcal F_{S\mid T}=p_S\mathcal A_Sp_S,\qquad \eta(S:T)=r^2-1.
\]

On the two support corners the maps are inverse \(^*\)-anti-isomorphisms. Conjugation by \(v_t^S\) multiplies the \((i,j)\) entry by \(\lambda_i^{it}\lambda_j^{-it}\). Transposition places it in entry \((j,i)\), where conjugation by \(v_{-t}^T\) gives exactly that factor. This proves (6.6). Finally \(h_T^+=I_k\otimes\sum_{i=1}^r\lambda_i^{-1}|b_i\rangle\langle b_i|\) gives \(s_{h_T^+}=P\otimes I_m=p_S\). Thus \(\sigma_{S\mid T}=p_S/r\) and \(D_S(h_S\Vert\sigma_{S\mid T})=\log r-H_S\). Schmidt matching gives \(r_S=r_T\) and \(H_S=H_T\). The remaining gap to \(c_T\) is \(\log(n_T/r_T)\), which vanishes exactly for \(r_T=n_T\). For two cells in \(|00\rangle\), (4.17) reads \(0=0<\log2\). \(\square\)

The equivalences in (a) quantify over all extensions or all families where specified. Equal slopes on the occupied subspace of a single pair do not characterise purity. For example, the mixed state \(p|00\rangle\langle00|+(1-p)|11\rangle\langle11|\) (\(0<p<1\)) satisfies \((K_S-K_T)\operatorname{supp}(\rho)=0\) for its two cells. A one-sided identity round trip also admits mixed examples. For \(\rho=|\Phi^+\rangle\langle\Phi^+|_{AB}\otimes I_D/2\) with \(S=A\), \(T=BD\), the normalised map sends \(X\) to \(X^{\mathsf T}\otimes I_D\). Its reverse sends \(Y\otimes Z\) to \(Y^{\mathsf T}\operatorname{Tr}(Z)/2\). Thus the round trip on \(S\) is the identity, while its forward image is a proper subalgebra of \(T\). In the same mixed example \(H_S=\log 2\) and \(I(S:T)=2\log 2\), so \(c_S=0=\log 2-\frac{1}{2}I(S:T)\): the last identity in (a)(v) is a consequence of purity and not a criterion for it.

\roomfor{62pt}

\textcolor{accent}{\textbf{Definition 6.12 (Fixed-interface registration and operational reading).}} Fix a unital \(^*\)-subalgebra \(J\subseteq\mathcal M\) as the test algebra and two admissible states or normalised conditioning alternatives \(\omega_0,\omega_1\). They \textbf{register on \(J\)}, written \(\operatorname{Reg}_J(\omega_0,\omega_1)\), when their restrictions to this same algebra differ. For a family \(S\) and reference state \(\tau\), taking \(J=\mathcal B_S(\tau)\) defines the family to be an \textbf{operational reader for these alternatives on its fixed boundary}. The reference state fixes the boundary test algebra for both alternatives. Unequal probabilities express statistical distinguishability; perfect single-trial boundary registration requires disjoint outcome supports.

The alternatives may arise by conditioning on positive-probability events within one joint state, as in Proposition 6.18. If interface statistics are used for least-cost reconstruction, Theorem 3.3 gives the unique lift and the exact condition for its agreement with a given density on the selected family algebra.

\roomfor{62pt}

\textcolor{accent}{\textbf{Proposition 6.13 (Binary interface test, boundary test, and independence of flow activity).}} On any fixed unital \(^*\)-subalgebra \(J\subseteq\mathcal M\), registration occurs exactly when the two own densities on \(J\) differ, and exactly when some nontrivial projection \(P\in J\) has \(\omega_0(P)\ne\omega_1(P)\). The scalar algebra registers no two normalised states. On the boundary \(J=\mathcal B_S(\tau)\), let \(P_1,\ldots,P_m\) be its minimal projections: registration occurs exactly when \(\omega_0(P_j)\ne\omega_1(P_j)\) for some \(j\). A family can register two admissible states while having trivial flow. For the intrinsic orbit of any family \(S\) in \(\omega\), every pair \(\omega_s,\omega_t\) agrees on its entire inside and hence on \(\mathcal B_S(\omega)\), including when \(S\) is flow-active.

\emph{Proof.} Equality of own densities is equivalent to equality of all restriction pairings. If a reading differs, at least one of the Hermitian real and imaginary parts of the test has unequal readings. Both parts belong to \(J\) by adjoint closure. Denote a separating part by \(A\). In its spectral decomposition \(A=\sum_j a_j Q_j\), some projection \(Q_j\) must have different expectations. It is neither \(0\) nor \(1\), since normalised states agree on both. Conversely, such a projection witnesses unequal restrictions. On the scalar algebra all readings are fixed by normalisation. For a boundary, every element is a linear combination of its minimal projections, proving the atomic criterion. A noncommutative interface need not have a single jointly measurable table of all its projection tests.

On the commutative two-point stage use the full family and the states \((1,0)\) and \((0,1)\). Its boundary is the full algebra for any reference, so the first point registers the alternatives perfectly. Every unitary in this commutative algebra fixes all states by conjugation. The ambient swap normalises the algebra and interchanges the point states. The assertion about an intrinsic orbit follows from the constant family restriction in Theorem 6.5. For instance, in \(M_2\) the diagonal family in \(\psi=\sqrt{2/3}\,|0\rangle+\sqrt{1/3}\,|1\rangle\) moves the relative phase. Its receiving side is the same diagonal family, and the probabilities \(2/3,1/3\) stay fixed on both sides. \(\square\)

\roomfor{62pt}

\textcolor{accent}{\textbf{Corollary 6.14 (Algebraic conditions for a native act to register).}} Fix a state \(\omega\), an acting family \(S\), an extent \(t\) and a unital \(^*\)-subalgebra \(J\subseteq\mathcal M\) as test algebra. Write \(\omega_t\) for the state after this act. If \(\operatorname{Reg}_J(\omega,\omega_t)\), then

\[
\mathcal A_S\not\subseteq J'\cap\mathcal M,\qquad J\not\subseteq\mathcal A_S.
\]

In fact there is a nontrivial projection \(P\in J\) with \(\omega_t(P)\ne\omega(P)\). Every such projection lies outside \(\mathcal A_S\) and satisfies \([P,h_S(\omega)]\ne0\).

\emph{Proof.} Proposition 6.13 supplies a projection whose reading changes. The acting family's own restriction is constant by Theorem 6.5, so \(P\notin\mathcal A_S\). If \(P\) commuted with \(h_S(\omega)\), it would commute with every spectral function of this density, in particular \(v_t^S\). Then \((v_t^S)^*P v_t^S=P\) and its reading would be constant. Since \(h_S(\omega)\in\mathcal A_S\) fails to commute with \(P\in J\), the first inclusion is impossible. The projection outside \(\mathcal A_S\) rules out the second. \(\square\)

The algebraic conditions alone allow a stationary response. In \(M_2(\mathbb C)\) choose the diagonal algebra for \(\mathcal A_S\) and take \(J\) generated by the matrix exchanging the two basis vectors. Both conditions hold. At the maximally mixed state, every unitary preserves the state and hence every reading on \(J\), for every extent.

\roomfor{100pt}
\subsection{6.4 Conditioning, counting and registration}\label{conditioning-counting-and-registration}

Hold the joint state fixed and change the question asked of \(C\). If the question moves along the intrinsic flow of \(C\), how does the answer affect predictions on the receiving side \(T\)? In a pure state a single operator on \(T\) governs all these conditional histories.

\roomfor{62pt}

\textcolor{accent}{\textbf{Theorem 6.15 (Evolution of a conditional state).}} \emph{On a full matrix stage let \(\Omega = \lvert\psi\rangle\langle\psi\rvert\) be pure, \(C\) a family and \(T\) its receiving side (\(\mathcal{A}_T = \mathcal{A}_C'\)). For \(B \in \mathcal{A}_C\) write \(B_t = v_t^C B (v_t^C)^*\), and call \(B\) \textbf{admissible for conditioning} if \(B\ge0\) and \(\operatorname{Tr}(\Omega B)>0\). For each such \(B\) define the \textbf{conditional state} on \(\mathcal{A}_T\) by \(\omega_B(A) = \operatorname{Tr}(\Omega A B) / \operatorname{Tr}(\Omega B)\) and the \textbf{conditional history} \(t \mapsto \omega_{B_t}\).}

\emph{For all \(A \in \mathcal{A}_T\), \(B \in \mathcal{A}_C\), and \(s, t \in \mathbb{R}\), with \(A_t = v_t^T A (v_t^T)^*\),}

\[
\operatorname{Tr}(\Omega A_s B_t) = \operatorname{Tr}(\Omega A_{s+t} B) = \operatorname{Tr}(\Omega A B_{s+t}), \qquad s'_{B_t} = v_{-t}^T s'_B (v_{-t}^T)^*, \tag{6.7}
\]

\emph{and whenever \(B \ge 0\) with \(\operatorname{Tr}(\Omega B) > 0\),}

\[
\omega_{B_t}(A) = \omega_B\big(e^{itK_T} A e^{-itK_T}\big) \qquad (A \in \mathcal{A}_T,\; t \in \mathbb{R}), \tag{6.8}
\]

\emph{where \(K_T\) is independent of \(B\) and \(t\). The densities may have zero eigenvalues. The history is constant for every admissible \(B\) iff no block of \(C\) carries two distinct positive own weights (for one-block \(C\), iff \(C\) is flow-inactive). Every \(A\in\mathcal R_T\) has constant reading along every such history.}

\emph{Proof.} By Theorem 6.11(b)(2), \(v_r^C \psi = v_r^T \psi\) for all \(r \in \mathbb{R}\). Since \(A_s \in \mathcal{A}_T\) commutes with \(v_t^C\) and \(B \in \mathcal{A}_C\) commutes with \(v_t^T\),

\[
\operatorname{Tr}(\Omega A_s B_t) = \langle v_{-t}^C \psi, A_s B v_{-t}^C \psi \rangle = \langle v_{-t}^T \psi, A_s B v_{-t}^T \psi \rangle = \langle \psi, (v_t^T A_s v_{-t}^T) B \psi \rangle = \operatorname{Tr}(\Omega A_{s+t} B).
\]

Exchanging sides gives the other equality in (6.7). Taking \(s=0\) and testing against all \(A\in\mathcal A_T\) gives \(s'_{B_t}=v_{-t}^T s'_B(v_{-t}^T)^*\) by nondegeneracy of the trace pairing. The weight of \(B_t\) equals that of \(B\), so division gives (6.8) for admissible \(B\).

\textbf{When is the history constant?} Suppose each occupied block has only one distinct positive own weight \(\lambda_c\). On \(p_C\) the unitary acts by the scalar \(\lambda_c^{it}\) in each such block. Thus \(p_C B_t p_C=p_C Bp_C\) for every \(B\in\mathcal A_C\). Since \(p_C\psi=\psi\) and \(A\) commutes with \(p_C\), all admissible histories are constant. Conversely, choose two Schmidt terms in the same block with distinct weights \(\lambda_i,\lambda_j\). Take the local projections onto \((a_i+a_j)/\sqrt2\) and \((b_i+b_j)/\sqrt2\) as \(B\) and \(A\), respectively, with their multiplicity identities and zero elsewhere. Then

\[
\operatorname{Tr}(\Omega A B_t)
=\tfrac14\big(\lambda_i+\lambda_j+2\sqrt{\lambda_i\lambda_j}\cos(t\log(\lambda_i/\lambda_j))\big).
\]

This varies with \(t\), and \(B\) has positive weight \((\lambda_i+\lambda_j)/2\). For \(A\in\mathcal R_T\) the identity \(A_t=A\) gives constancy along every history. \(\square\)

\roomfor{62pt}

\textcolor{accent}{\textbf{Proposition 6.16 (Scale and orientation of the parameter).}} \emph{On a full matrix stage in any state, replacing \(\log\) by \(\kappa\log\) for \(\kappa>0\) multiplies \(c_S\) and \(K_S\) by \(\kappa\). With \(t'=t/\kappa\) the product \(t'K_S'=tK_S\) is unchanged. Entrywise complex conjugation \(A \mapsto \overline{A}\) in any orthonormal basis of the ambient Hilbert space carries distinctions, families, states, densities, costs, and slopes covariantly while reversing every flow parameter \(t \mapsto -t\) and flipping the sign of every exchange rate.}

\emph{Proof.} Cost and slope are linear in the chosen logarithm. For base \(b>1\) the factor is \(\kappa=1/\log b\). In an orthonormal basis entrywise conjugation preserves products and adjoints. It sends a state to the complex-linear functional defined by \(\bar\omega(\bar A)=\overline{\omega(A)}\) on the conjugated stage, and spectral calculus carries the supported logarithm to its conjugate. The identity \(\overline{e^{itK}}=e^{-it\overline K}\) reverses the parameter and hence the sign of the derivative of each real cost. \(\square\)

\textbf{Why orthonormality matters.} For \(P=\operatorname{diag}(1,0)\) and \(S=\left(\begin{smallmatrix}1&i\\0&1\end{smallmatrix}\right)\), conjugating entries in the basis of columns of \(S\) gives

\[
S\overline{(S^{-1}PS)}S^{-1}=\begin{pmatrix}1&-2i\\0&0\end{pmatrix}.
\]

The result is idempotent but fails the adjoint test in Definition 2.1.

\roomfor{100pt}
\subsubsection{Keeping the same tests available}\label{keeping-the-same-tests-available}

A test may be available at the start while its later translates leave the interface. To ask what can be read throughout the motion, we have to intersect all the translated interfaces.

\roomfor{62pt}

\textcolor{accent}{\textbf{Theorem 6.17 (Initial access and access throughout a history).}} Let \(C\) have receiving side \(T\) on a full matrix stage in a pure state, with \(B_t\) and \(\omega_{B_t}\) as in Theorem 6.15.

\textbf{(a) At the start.} \emph{Let \(\mathcal{I}_C \subseteq \mathcal{A}_C\) be a structured interface of \(C\) with rendering \(E_I\). Every \(B \in \mathcal{I}_C\) is rendering-invariant (\(E_I(B) = B\)). There exists a positive \(B \in \mathcal{I}_C\) with \(\operatorname{Tr}(\Omega B) > 0\) whose conditional history \(t \mapsto \omega_{B_t}\) on \(T\) is nonconstant if and only if \(p_C \mathcal{I}_C p_C \not\subseteq \mathcal{R}_C\) (equivalently, some \(X \in \mathcal{I}_C\) satisfies \([p_C X p_C, h_C] \ne 0\); when \(h_C\) is faithful, simply \(\mathcal{I}_C \not\subseteq \mathcal{R}_C\)). Every \(B\in\mathcal R_C\), including every boundary projection, satisfies \(B_t=B\). If \(B\) is admissible for conditioning, then \(\omega_{B_t}=\omega_B\) for all \(t\). A kernel projection is fixed but has zero probability and defines no conditional state.}

\textbf{(b) Throughout the motion.} \emph{Define}

\[
\mathcal I_C^\infty
=\{X\in\mathcal A_C : v_t^C X(v_t^C)^*\in\mathcal I_C \text{ for every }t\in\mathbb R\}
=\bigcap_{t\in\mathbb R}\operatorname{Ad}_{v_t^C}(\mathcal I_C).
\]

\emph{This is the largest flow-invariant unital \(^*\)-subalgebra contained in \(\mathcal I_C\). There exists an admissible positive \(B\) whose entire orbit remains in \(\mathcal I_C\) and whose history on \(T\) is nonconstant if and only if \(p_C\mathcal I_C^\infty p_C\not\subseteq\mathcal R_C\). Every such history has identical restrictions at all parameter values to the receiving-side record \(\mathcal R_T\) and to its boundary \(\mathcal B_T(\Omega)\).}

\emph{Proof.} \textbf{Initial access.} Because \(E_I\) projects onto \(\mathcal{I}_C\), \(E_I(B) = B\) for every \(B \in \mathcal{I}_C\). Since \((1 - p_C)\Omega = \Omega(1 - p_C) = 0\) (Proposition 2.5(b)) and \(v_t^C\) commutes with \(p_C\), every \(B \in \mathcal{I}_C\) and \(A \in \mathcal{A}_T\) satisfy

\[
\operatorname{Tr}(\Omega A B_t) = \operatorname{Tr}\big(\Omega A (p_C B_t p_C)\big) = \operatorname{Tr}\big(\Omega A \, v_t^C (p_C B p_C) (v_t^C)^*\big).
\]

If \(p_C \mathcal{I}_C p_C \subseteq \mathcal{R}_C\), then every \(p_C B p_C\) commutes with \(h_C\) and hence with \(v_t^C\), making \(\operatorname{Tr}(\Omega A B_t) = \operatorname{Tr}(\Omega A B)\) and \(\omega_{B_t} = \omega_B\) constant for all \(t\).

Conversely, suppose some \(X \in \mathcal{I}_C\) satisfies \([p_C X p_C, h_C] \ne 0\). Splitting \(X\) into self-adjoint and skew-adjoint parts gives a self-adjoint \(H \in \mathcal{I}_C\) with \([p_C H p_C, h_C] \ne 0\), and shifting by \(c > \|H\|\) gives \(B = H + c \cdot 1 \in (\mathcal{I}_C)_+\) with \(\operatorname{Tr}(\Omega B) > 0\) and \([p_C B p_C, h_C] \ne 0\). Because \(\log\) is strictly injective on the positive eigenvalues of \(p_C h_C p_C\), \([p_C B p_C, K_C] \ne 0\), so \(p_C B_t p_C \ne p_C B p_C\) for small \(t \ne 0\). By Theorem 6.11(b)(4), in pure \(\Omega\) the slices of \(\mathcal{A}_T\) span all of \(p_C \mathcal{A}_C p_C\), so some \(A \in \mathcal{A}_T\) separates \(p_C B_t p_C\) from \(p_C B p_C\), yielding \(\omega_{B_t}(A) \ne \omega_B(A)\).

\textbf{Persistent access.} An intersection of unital \(^*\)-subalgebras is a unital \(^*\)-subalgebra. Translating the flow parameter leaves this intersection invariant, and every invariant subalgebra contained in \(\mathcal I_C\) lies in the intersection. An initial event has its entire orbit in the interface exactly when it belongs to \(\mathcal I_C^\infty\). Apply (a) to this subalgebra. For every \(A\in\mathcal R_T\), (6.8) gives \(\omega_{B_s}(A)=\omega_B(A)=\omega_{B_t}(A)\), which proves the assertion on the receiving boundary as well. \(\square\)

For a concrete separation of the two access conditions, take \(\psi=\sqrt{2/3}\,|00\rangle+\sqrt{1/3}\,|11\rangle\), let \(C\) be the first cell, and set \(\mathcal I_C=\operatorname{span}\{1,\sigma_x\}\). At \(t=\pi/(2\log 2)\), the event \(B=(1+\sigma_x)/2\) moves to \((1-\sigma_y)/2\), whose interface rendering is \(1/2\). The original interface and its rotation at this parameter value intersect in the scalars. Thus (a) gives a nonconstant history on the full receiving cell, while (b) rules out any nonconstant history accessible throughout this fixed conditioning interface. Distinguishing conditional states on the full receiving algebra requires a specified test outside \(\mathcal B_T(\Omega)\). Its receiving density boundary registers no parameter change.

\roomfor{62pt}

\textcolor{accent}{\textbf{Proposition 6.18 (A fixed boundary can distinguish two spectral events).}} \emph{For a pure state on a full matrix stage, let \(C\) have receiving side \(T\). Suppose \(a,b\) are two distinct positive eigenvalues of \(h_C\). The spectral events \(P_a,P_b\) on \(C\) have positive probabilities. The single, fixed receiving-boundary test \(Q_a=\mathbf 1_{\{a\}}(h_T)\in\mathcal B_T(\Omega)\) distinguishes their conditional states perfectly:}

\[
\omega_{P_a}(Q_a)=1,\qquad \omega_{P_b}(Q_a)=0 .
\]

\emph{Thus the receiving family is an operational reader for two outcomes within the same joint state. Each individual conditional history in this comparison is stationary.}

\emph{Proof.} The matching spectral projections in Theorem 6.11(b)(3) give \(Q_a\psi=P_a\psi\) after summing over the central blocks. The commuting families and \(P_aP_b=0\) therefore give \(\operatorname{Tr}(\Omega Q_aP_a)=\operatorname{Tr}(\Omega P_a)>0\) and \(\operatorname{Tr}(\Omega Q_aP_b)=0\). The probability of \(P_b\) is positive by Proposition 2.5(b). Dividing proves the two readings on one boundary. Both \(P_a\) and \(P_b\) commute with \(h_C\), so Theorem 6.17(a) gives stationarity. On two cells in \(\sqrt{2/3}\,|00\rangle+\sqrt{1/3}\,|11\rangle\), these are the events \(|0\rangle\langle0|\) and \(|1\rangle\langle1|\) on the first cell, read by the single \(|0\rangle\langle0|\) test on the second. \(\square\)

\roomfor{100pt}
\subsubsection{From a periodic motion to a readable counter}\label{from-a-periodic-motion-to-a-readable-counter}

A clock face can return to its first value even if nobody else can read it. First ask whether the family can cycle through \(N\) orthogonal tests. Then ask whether a receiver can identify which test occurred. Finally reverse the conditioning and ask what the receiver's report certifies.

\roomfor{62pt}

\textcolor{accent}{\textbf{Definition 6.19 (A finite counter).}} On a full matrix stage in any state, a \textbf{counter} of \(C\) with \(N\ge2\) values and tick \(\tau>0\) consists of nonzero mutually orthogonal projections \(q_0,\ldots,q_{N-1}\in p_C\mathcal A_Cp_C\) such that \(v_\tau^C q_l(v_\tau^C)^*=q_{l+1}\), with indices modulo \(N\). In block \(c\) write \(z_ch_C=\widehat h_c\otimes I_{m_c}\). A minimal projection supported there is \(|\theta\rangle\langle\theta|\otimes I_{m_c}\), extended by zero elsewhere. We use local vectors and weights within each block.

\roomfor{62pt}

\textcolor{accent}{\textbf{Theorem 6.20 (Exact counters and their period).}} \emph{On a full matrix stage in any state, let \(C\) be a family. Every counter of \(C\) satisfies \(0<\operatorname{Tr}(\Omega q_l)=\operatorname{Tr}(\Omega q_0)\le 1/N\), \(N\le \operatorname{tr}_C(p_C)\) and \(v_{N\tau}^C q_l(v_{N\tau}^C)^*=q_l\). In a pure state its conditional readings on the receiving side \(T\) obey \(\omega_{q_{l+1}}(A)=\omega_{q_l}(A_\tau)\).}

\emph{A counter with \(N\) values and tick \(\tau\) exists if and only if some block has \(N\) positive own weights \(\lambda_{(j)}\) satisfying}

\[
\tau\log\lambda_{(j)}\equiv\tau\log\lambda_{(0)}-2\pi j/N
\pmod {2\pi}\qquad(0\le j<N).
\]

\emph{In particular, weights \(\lambda e^{-j\delta}\) with \(\delta>0\) give a Fourier counter with tick \(2\pi/(N\delta)\) and local vectors \(\theta_l=N^{-1/2}\sum_j e^{-2\pi i jl/N}a_j\), where the \(a_j\) are corresponding orthonormal eigenvectors.}

\emph{Proof.} \textbf{Probability and period.} Since \(q_l\) is nonzero and supported on \(p_C\), its probability \(\operatorname{tr}_C(h_C q_l)\) is positive. The act fixes this probability and cycles the projections. Summing their probabilities gives at most one. Their own traces are positive integers summing to at most \(\operatorname{tr}_C(p_C)\). Iteration gives recurrence, and (6.8) gives the conditional identity for a pure state.

\textbf{Exact counters.} Write \(\zeta=e^{2\pi i/N}\) and work on the positive local support in the chosen block. Put \(V=\widehat h_c^{\,i\tau}\) there. Under the phase condition, the Fourier vectors in the statement are orthonormal and satisfy \(V\theta_l=\lambda_{(0)}^{i\tau}\theta_{l+1}\). Their local projections tensored with \(I_{m_c}\) give the asserted counter.

Conversely choose a block in which \(q_0\) is nonzero and write its local counter projections as \(Q_l\). The unitary \(V^N\) leaves \(\operatorname{ran} Q_0\) invariant. Choose a unit eigenvector \(x\) there with eigenvalue \(z^N\), where \(|z|=1\). The vectors \(x_l=V^lx\) are orthonormal since \(x_l\in\operatorname{ran}Q_l\). On their span \(V\) acts by a cyclic shift with final multiplier \(z^N\). Its eigenvalues there are \(z\zeta^{-j}\), \(0\le j<N\). Each comes from a positive eigenvalue of \(\widehat h_c\), proving necessity. \(\square\)

For equally spaced logarithmic weights this is the finite Fourier clock of Peres~\textcolor{accent}{\mbox{\cite{bib-65}}}, as described by Woods, Silva and Oppenheim in~\textcolor{accent}{\mbox{\cite[§III, (5)--(7)]{bib-66}}} and their Appendix B. The common additive constant in the logarithms contributes only a scalar phase. The criterion above also asks when an arbitrary given density admits such a cycle in a single block. Only the phases at the chosen tick need to form the required cycle.

\roomfor{62pt}

\textcolor{accent}{\textbf{Proposition 6.21 (Approximate counters).}} \emph{On a full matrix stage in any state fix \(C\) and \(N\ge2\). Suppose one block has positive own weights \(\lambda_0,\ldots,\lambda_{N-1}\) for which the \(N-1\) differences \(\log(\lambda_j/\lambda_0)\), \(1\le j<N\), are linearly independent over \(\mathbb Q\). For every \(\varepsilon>0\) there are arbitrarily large \(\tau>0\) and mutually orthogonal projections \(q_l\in p_C\mathcal A_C p_C\), minimal in \(\mathcal A_C\), with}

\[
\|v_\tau^C q_l(v_\tau^C)^*-q_{l+1}\|<\varepsilon
\qquad(0\le l<N).
\]

\emph{Proof.} We use the continuous Kronecker--Weyl theorem~\textcolor{accent}{\mbox{\cite[Theorem 2.7]{bib-67}}} for the logarithmic differences and give the short averaging argument here. For each nonzero integer vector \(n\) the mean of \(\exp(it\sum_{j=1}^{N-1} n_j\log(\lambda_j/\lambda_0))\) over \([T,T+L]\) tends to zero as \(L\to\infty\), since the frequency is nonzero. Uniform approximation by trigonometric polynomials shows that the orbit averages of continuous functions converge to their normalised torus integrals. Applying this to a nonnegative continuous function supported in a prescribed open ball and positive at its centre proves the needed form of Kronecker's theorem for every lower cutoff \(T\).

For \(0<\eta<\varepsilon/2\) choose \(\tau\) so that each \(\tau\log(\lambda_j/\lambda_0)\) differs from \(-2\pi j/N\) modulo \(2\pi\) by less than \(\eta\). With \(V=\widehat h_c^{\,i\tau}\) on support, the Fourier vectors of Theorem 6.20 satisfy \(\|V\theta_l-\lambda_0^{i\tau}\theta_{l+1}\|\le\eta\). The two local projections differ in operator norm by at most \(2\eta\), by expanding their difference into two rank-one terms. Tensoring with the identity preserves this norm. \(\square\)

\roomfor{62pt}

\textcolor{accent}{\textbf{Proposition 6.22 (Registration of the listed values).}} \emph{Fix a counter of \(C\) on a full matrix stage in any state. With receiver algebra \(\mathcal A_T=\mathcal A_C'\), mutually orthogonal projections \(q'_j\in\mathcal A_T\) register the listed values perfectly when}

\[
\operatorname{Tr}(\Omega q_l q'_j)=\delta_{lj}\operatorname{Tr}(\Omega q_l)
\qquad(0\le l,j<N).
\]

\emph{Since every listed value has positive weight, division by \(\omega(q_l)\) gives \(\omega_{q_l}(q'_j)=\delta_{lj}\). Thus the receiver identifies the label with certainty given that a listed value occurred. With \(Q=\sum_l q_l\), the event \(1-Q\) is outside this list. Proposition 6.23 determines what a receiver label implies in the original joint state.}

\emph{For a pure state on the full matrix stage, one-block \(C\) and counter values minimal in \(\mathcal A_C\), write \(q_l=|\theta_l\rangle\langle\theta_l|\otimes I_m\) and \(h_C=\widehat h\otimes I_m\). Registering projections exist iff \(\langle\theta_l,\widehat h\theta_j\rangle=0\) for \(l\ne j\). They may then be chosen to form a counter of \(T\) with the same tick in reverse order.}

\emph{Proof.} Put \(V=\widehat h^{\,i\tau}\) on the positive support. Write \(\psi=\sum_i\sqrt{\lambda_i}\,a_i\otimes b_i\) and \(\chi_l=\sum_i\sqrt{\lambda_i}\langle\theta_l,a_i\rangle b_i\). Then

\[
q_l\psi=\theta_l\otimes\chi_l,\qquad
\|\chi_l\|^2=\operatorname{Tr}(\Omega q_l),\qquad
\langle\chi_j,\chi_l\rangle=\langle\theta_l,\widehat h\theta_j\rangle.
\]

For a receiving projection \(I_k\otimes R\), the joint probability with \(q_l\) is \(\|R\chi_l\|^2\). Orthogonal registering projections therefore exist exactly when the \(\chi_l\) are mutually orthogonal. In that case take \(R_l=|\chi_l\rangle\langle\chi_l|/\|\chi_l\|^2\). The vectors lie in the receiving support. Since \(\theta_{l+1}\) is \(V\theta_l\) up to phase, conjugating its coefficients in the formula for \(\chi_{l+1}\) gives \(v_\tau^T(I_k\otimes R_{l+1})(v_\tau^T)^*=I_k\otimes R_l\). \(\square\)

\textbf{Where can a counter be read?} In the pure setting of Theorem 6.15, the listed values belong to one orbit. All their conditional states agree on the receiver record by (6.8). A projection identifying one label with certainty would have to give one on that value and zero on every other. For \(N\ge2\) it must therefore lie outside the record and hence outside its centre. The stationary spectral alternatives in Proposition 6.18 are different.

A receiving projection can identify its label with certainty among the listed alternatives. Can its occurrence by itself certify that the corresponding source value occurred? It suffices to study one label.

\roomfor{62pt}

\textcolor{accent}{\textbf{Proposition 6.23 (A receiver report can occur outside the list).}} \emph{Let \(C\) carry a counter on a full matrix stage in any state, possibly mixed. Allow arbitrary blocks and ranks. Fix one \(i\) and a projection \(q'_i\in\mathcal A_C'\) satisfying \(\omega(q_l q'_i)=\delta_{li}\omega(q_l)\) for every \(l\). Write \(\omega(X)=\operatorname{Tr}(\Omega X)\). Then}

\[
\omega((1-Q)q'_i)=\omega(q'_i)-\omega(q_i)>0,\qquad Q=\sum_l q_l.
\]

\emph{In particular \(Q\ne p_C\). For the commuting source and receiver tests, the two conditional probabilities satisfy}

\[
\mathbb P(q'_i\mid q_i)=1,\qquad
0<\mathbb P(q_i\mid q'_i)=\frac{\omega(q_i)}{\omega(q'_i)}<1.
\]

\emph{Proof.} Put \(P=q_i\) and \(F=q'_i\). The positive weight of \(P\) follows from \(0\ne P\le p_C\), also for mixed states. The commuting projections satisfy \(\omega(PF)=\omega(P)\). If \(\omega(F)=\omega(P)\), the projections \(P(1-F)\) and \((1-P)F\) both have weight zero. Positivity gives \(P\Omega=F\Omega\) and \(\Omega P=\Omega F\). Consequently, for every \(A\in\mathcal A_C\),

\[
\omega(PA)=\omega(FA)=\omega(AF)=\omega(AP).
\]

Nondegeneracy of the own-trace pairing gives \([h_C,P]=0\). The tick would fix \(P\), contradicting its motion to a distinct orthogonal value. Thus \(\omega(F)>\omega(P)\), using only the matching identity. The other identities for this label give \(\omega(QF)=\omega(P)\), so the entire excess occurs on \(1-Q\). Since \(\omega(1-p_C)=0\), this also excludes \(Q=p_C\). Division by the two positive marginal probabilities gives the conditional statements. \(\square\)

For tensor partners, the excluded equality case would make the two projections twin events in the sense of Herbut and Damnjanović~\textcolor{accent}{\mbox{\cite[Eq. (4)--(5) and (8)]{bib-68}}}. Twins imply each other and commute with their respective marginal densities. Such a projection would be fixed by the tick. The argument above uses only the commuting receiver and the trace pairing on the source, and locates the excess probability outside the list.

\roomfor{100pt}
\subsubsection{How many weights are needed?}\label{how-many-weights-are-needed}

The exact cycle uses one weight at each phase. For registration we need more. Each phase must admit a vector with the same mean weight, so the ranges of possible means must overlap.

\roomfor{62pt}

\textcolor{accent}{\textbf{Corollary 6.24 (Conditional registration and the size of a counter).}} On a full matrix stage let \(C\) have receiving algebra \(\mathcal A_T=\mathcal A_C'\). Allow any state, arbitrary blocks and counter projections of any rank. Registration always refers to the listed alternatives in Proposition 6.22.

\textbf{(a) A given counter.} Perfect registration requires \(q_l h_C q_j=0\) for all \(l\ne j\). In a pure state this condition also suffices, and the registering projections can be chosen to cycle in reverse. Each report satisfies Proposition 6.23.

\textbf{(b) A given tick and size.} Fix \(N\ge2\), \(\tau>0\) and \(\zeta=e^{2\pi i/N}\). For a block \(c\) and a unit complex number \(w\), let \(I_c(w)\) be the closed interval spanned by the positive eigenvalues \(\lambda\) of \(\widehat h_c\) with \(\lambda^{i\tau}=w\). A singleton gives a point, and an absent phase gives the empty set. For a perfectly registered counter of size \(N\) and tick \(\tau\) to exist, the following condition is necessary and, in a pure state, sufficient. Some block \(c\) and some \(|z|=1\) satisfy

\[
\bigcap_{j=0}^{N-1}I_c(z\zeta^{-j})\ne\varnothing .
\]

\textbf{(c) Minimum size.} If a counter registers perfectly, one block must have at least \(2N-1\) \textbf{distinct} positive eigenvalues of \(\widehat h_c\). For every \(N\ge 2\) and \(\tau>0\) a pure state with a single block of local dimension \(2N-1\) attains the bound.

\emph{Proof.} \textbf{Compression to the counter (a).} For necessity allow a mixed state. Each \(q'_l\) fixes \(q_l\Omega\) by the zero-weight argument in Proposition 6.23 and kills \(q_j\Omega\) for \(j\ne l\). For \(A\in\mathcal A_C\), commutation and cyclicity therefore give

\[
\operatorname{tr}_C(q_j h_C q_l A)=\omega(q_l A q_j)
=\operatorname{Tr}(\Omega q_l q'_l A q_j)=0\qquad(j\ne l).
\]

Nondegeneracy proves necessity.

For sufficiency take \(\Omega=|\psi\rangle\langle\psi|\) and let \(\mathcal H_l=\mathcal A_Cq_l\psi\). This subspace is invariant under \(\mathcal A_C\) and its adjoints, so its projection \(r_l\) lies in \(\mathcal A_T\). For \(A,B\in\mathcal A_C\),

\[
\langle A q_l\psi,Bq_j\psi\rangle
=\operatorname{tr}_C(h_C q_l A^* B q_j)
=\operatorname{tr}_C(q_j h_C q_l A^* B).
\]

With zero off-diagonal compressions the subspaces are pairwise orthogonal. Since \(q_l\psi\in\mathcal H_l\), we have \(r_jq_l\psi=\delta_{jl}q_l\psi\), giving the joint identities. Each \(r_l\) is nonzero, and \(r_l\le p_T\) since \(p_T\psi=\psi\) and \(p_T\) commutes with \(\mathcal A_C\). By Theorem 6.11(b)(2),

\[
v_\tau^T\mathcal H_{l+1}
=\mathcal A_C q_{l+1}v_\tau^C\psi
=\mathcal A_C v_\tau^C q_l\psi=\mathcal H_l.
\]

Thus \(v_\tau^T r_{l+1}(v_\tau^T)^*=r_l\). Relabelling \(r_l\) by \(-l\) gives the receiving counter.

\textbf{Finding the common mean (b).} For necessity the state may again be mixed. In a block with \(q_0\) nonzero, take \(V\) and the cyclic vectors \(x_l\) from the proof of Theorem 6.20. By (a) the off-diagonal entries of \(\widehat h_c\) on their span vanish. Its diagonal entries all equal some \(a>0\) because \(V\) commutes with \(\widehat h_c\). For each \(j\) the cyclic span contains a unit eigenvector of \(V\) with eigenvalue \(z\zeta^{-j}\). Its expectation of \(\widehat h_c\) is \(a\). This puts \(a\) in every interval.

Writing \(P\) for the projection onto this cyclic span, the identity \(P\widehat h_cP=aP\) places \(a\) in the rank-\(N\) numerical range~\textcolor{accent}{\mbox{\cite[Theorem 2.4]{bib-69}}}. Here the span must also contain one direction for each prescribed phase. This extra requirement gives the separate intervals and the count of distinct weights in (c).

Conversely, suppose the state is pure. For a common \(a\) choose a unit vector \(u_j\) in each eigenspace of \(V\) for \(z\zeta^{-j}\) with expectation \(a\) for \(\widehat h_c\). This is possible by taking the squared moduli of its two endpoint coefficients to be the convex weights expressing \(a\) between the endpoints, or a single eigenvector for a singleton. Distinct eigenspaces of \(V\) are orthogonal and invariant under \(\widehat h_c\). Thus the Fourier vectors

\[
x_l=N^{-1/2}\sum_{j=0}^{N-1}\zeta^{-jl}u_j
\]

are orthonormal, satisfy \(Vx_l=z x_{l+1}\) and have \(\langle x_l,\widehat h_c x_s\rangle=a\delta_{ls}\). The projections \(|x_l\rangle\langle x_l|\otimes I_{m_c}\) extended by zero give a perfectly registered counter by (a).

\textbf{Counting the weights (c).} Every phase interval contains \(a\). Yet \(a\) itself can be an eigenvalue in at most one phase class, since each weight determines a single phase. Every other class needs two weights, one strictly below \(a\) and one strictly above it. The block therefore contains at least \(1+2(N-1)\) distinct positive weights. For equality, take a single block with local weights

\[
\lambda_b=Z^{-1}\exp\!\left(\frac{2\pi b}{N\tau}\right),\qquad
-(N-1)\le b\le N-1,
\]

where \(Z\) normalises their sum. Purify this density on a second factor of dimension \(2N-1\). The central weight is \(a=1/Z\). For \(1\le j<N\), the indices \(j-N\) and \(j\) have the same phase and their weights straddle \(a\). Together with the phase of \(a\) these give all \(N\) phases, so (b) applies. \(\square\)

For \(N=2\), three weights \(\lambda_0>\lambda_1>\lambda_2\) with common logarithmic step \(\delta\) attain the bound at \(\tau=\pi/\delta\). Write \(a_i\) for the corresponding orthonormal eigenvectors. Choose a unit vector \(x\) in the span of \(a_0,a_2\) with expectation \(\lambda_1\). The two local projections onto \((x\pm a_1)/\sqrt2\) give the counter values. A Fourier counter built from one eigenvector for each distinct phase as in Theorem 6.20 cannot register perfectly. Its span has unequal weights, whereas perfect registration would make the compression of the density scalar there.

For the weights \(4/7,2/7,1/7\) the outer pair acquires the same phase, and the middle weight the opposite phase, at \(\tau=\pi/\log 2\). Use squared amplitudes \(1/3\) and \(2/3\) on the largest and smallest weights. Their mean is exactly \(2/7\). The other phase has only one possible mean.

\bookfigure{%
\node[platecap,anchor=west] at (3,62) {TWO PHASES AT ONE TICK};
\node[note,anchor=east] at (154,62) {$\tau=\pi/\log 2$};
\draw[wire,->] (43,16)--(152,16);
\foreach \x/\n in {48/1,80/2,144/4}{
  \draw[wire] (\x,14.7)--(\x,17.3);
  \node[note] at (\x,10) {$\n/7$};
}
\node[note] at (96,3) {Possible mean weight};
\node[note,anchor=west] at (4,43) {Outer pair};
\node[note,anchor=west] at (4,27) {Middle weight};
\draw[gridline,dashed] (80,16)--(80,52);
\draw[curve,line width=1.8pt] (48,43)--(144,43);
\foreach \x in {48,144} \fill[accent] (\x,43) circle (1.15mm);
\node[note] at (111,49) {$[1/7,4/7]$};
\foreach \y in {27,43}{
  \fill[white] (80,\y) circle (2mm);
  \fill[brick] (80,\y) circle (1.35mm);
}
\node[lead,text=brick] at (80,55) {$a=2/7$};
\node[note,anchor=west] at (84,27) {$\{2/7\}$};
}{\emph{Figure II.4. Two phases need three distinct weights here. Two different singleton intervals could never intersect. The two chosen vectors use only two of the three dimensions, leaving positive probability outside the counter. In general at most one of the \(N\) intervals can be a singleton, giving \(1+2(N-1)=2N-1\).}}

When the receiver reports a value, how often is that report correct? How often does the counter give any listed value at all? The first question concerns just the trials with that report. The second concerns the whole state.

\Needspace{11\baselineskip}

\roomfor{62pt}

\textcolor{accent}{\textbf{Proposition 6.25 (Two sharp probability bounds).}} \emph{Let the entire family \((q'_i)_{i=0}^{N-1}\) register the listed counter values as in Proposition 6.22. Allow mixed states, arbitrary blocks and arbitrary ranks on a full matrix stage. Use the natural logarithm in the generator. Put \(\delta=2\pi/(N\tau)\) and \(Q=\sum_i q_i\). Then}

\[
\mathbb P(q_i\mid q'_i)\le \frac{N\sinh\delta}{\sinh(N\delta)}<1,
\qquad
\omega(Q)<\frac{N}{\sum_{j=0}^{N-1}e^{j\delta}}.
\]

\emph{For fixed \(N\) and \(\tau\), the first bound is attained for every label at once. The second bound is a supremum over finite stages and is never attained. Both sharpness statements already hold within the pure one-block class.}

\emph{Proof.} Represent \(\mathcal A_C\) by the direct sum of its local matrix factors, each taken once, so ordinary trace in these coordinates is \(\operatorname{tr}_C\). Write \(h=h_C\) and \(V=h^{i\tau}\) on its support. Fix \(i\) and put \(q=q_i\). By the necessity argument in Corollary 6.24(a), \(q_l h q_j=0\) for \(l\ne j\). In each block take a common orthonormal eigenbasis \(x\) of \(q h q\) and \(V^N\) on \(\operatorname{ran}q\). Indeed, \(V^N\) commutes with both \(q\) and \(h\). Write \(a_x=\langle x,hx\rangle>0\).

\textbf{The report probability.} Let \(s=s_{q'_i}\) in (4.1). The slices of \(q'_i\) and \(1-q'_i\) are positive and sum to \(h\), so \(0\le s\le h\) and \(\operatorname{tr}_C s=\omega(q'_i)\). The matching reading gives \(\operatorname{tr}_C((h-s)q)=0\). Thus \((h-s)^{1/2}q=0\) and \(sq=hq\). Since \(qsq=qhq\), the vectors \(s^{1/2}x/\sqrt{a_x}\) are orthonormal. The expectation of \(s\) on each is \(\|sx\|^2/a_x=\|hx\|^2/a_x\). Summing over this orthonormal set gives

\[
\omega(q'_i)\ \ge\ \sum_x\frac{\langle x,h^2x\rangle}{a_x},
\qquad \omega(q)=\sum_x a_x.
\]

Fix \(x\), write \(a=a_x\), and choose \(z\) with \(V^N x=z^N x\). The vectors \((z^{-1}V)^l x\), \(0\le l<N\), form an orthonormal cycle. The compression of \(h\) to their span is \(aI\) by the vanishing off-diagonal terms and \(Vh=hV\). Its Fourier basis consists of unit vectors \(u_j\) in \(N\) distinct phase spaces of \(V\), with squared coefficient \(1/N\) in \(x\). Each has expectation \(a\) for \(h\) by the scalar compression. Since \(h^2\) preserves the phase spaces, \(\langle x,h^2x\rangle\) is the mean of \(\langle u_j,h^2u_j\rangle\).

Put \(p=e^\delta>1\) and \(D=p^N\). In the state \(u_j\), assign each eigenvalue \(\lambda\) of \(h\) the probability \(\|\mathbf 1_{\{\lambda\}}(h)u_j\|^2\). The variable \(y=\lambda/a\) then has mean one. After ordering the phases there is a common \(1\le b<p\) such that in phase \(j\) the possible values are \(bp^j D^k\) for integers \(k\). Indeed, division by \(a\) shifts every logarithm by the same amount. The \(N\) residue classes of \(\log y\) are spaced by \(\delta\) modulo \(N\delta\). Taking their least nonnegative representatives gives \(\log b+j\delta\), \(0\le j<N\). No value lies strictly between \(bp^j/D\) and \(bp^j\). Averaging \((y-bp^j/D)(y-bp^j)\ge0\) gives

\[
\frac{\langle u_j,h^2u_j\rangle}{a^2}
\ge \frac{(D+1)bp^j-b^2p^{2j}}{D}.
\]

Summing the two geometric progressions gives

\[
\frac{D^2-1}{D(p^2-1)}\, b(p+1-b)
\ \ge\ \frac{D^2-1}{D(p^2-1)}\,p
=\frac{\sinh(N\delta)}{\sinh\delta},
\]

since \((b-1)(p-b)\ge0\). Averaging and substituting into the report probability estimate proves the first bound. Strict convexity of \(\sinh\) on the positive axis gives \(\sinh(N\delta)>N\sinh\delta\).

For equality use the weights of Corollary 6.24(c). Take the central vector at index zero and mix each pair \(j-N,j\) to have expectation \(a=1/Z\). Order the phases as in (b) of that corollary. For the resulting Fourier counter vectors \(x_i\), use the receiver vectors \(\sqrt h\,\overline{x_i}/\sqrt a\) in the matching Schmidt basis. They are orthonormal by \(\langle x_i,hx_l\rangle=a\delta_{il}\) and register the listed values by Proposition 6.22. Their report probabilities are \(\langle x_i,h^2x_i\rangle/a\). Here \(b=1\) and each spectral variable takes only endpoints of its interval, giving equality throughout.

\textbf{The probability of a listed value.} Group the basis vectors \(x\) by block and by eigenvalue of \(V^N\). Within one group order the \(m\) compression eigenvalues as \(a_1\ge\cdots\ge a_m\). Use the same root \(z\) for the whole group. The cycles are mutually orthogonal, since vectors at different steps belong to different \(q_l\) and at the same step unitarity preserves orthogonality. Their cross terms for \(h\) also vanish, by \(q_l h q_j=0\) at different steps and diagonalisation of \(qhq\) at equal steps. Fourier transformation therefore gives in each of the \(N\) phases an \(m\)-dimensional compression of \(h\) with eigenvalues \(a_1,\ldots,a_m\).

Select the largest \(m\) positive eigenvalues in each such phase space, counting multiplicities. By the variational principle the \(k\)th is at least \(a_k\). For fixed \(k\) the \(N\) selected logarithms are separated by at least \(\delta\) since their phases are distinct \(N\)th roots of the same number. In increasing order the selected weights are therefore at least \(a_k,a_kp,\ldots,a_kp^{N-1}\). Different groups use disjoint spectral subspaces. This counts \(N\operatorname{rank}q=\operatorname{rank}Q\) weights. Since \(Q\le p_C\) and \(Q\ne p_C\) by Proposition 6.23, some positive weight remains uncounted. Consequently

\[
1>\omega(q)\sum_{j=0}^{N-1}p^j,\qquad \omega(Q)=N\omega(q).
\]

For the supremum, replace the lower index \(j-N\) in each pair by \(j-LN\) for an integer \(L\ge1\). Each pair still has a common phase and straddles the central weight. Normalise by \(Z_L=\sum_{j=0}^{N-1}p^j+\sum_{j=1}^{N-1}p^{j-LN}\) and repeat the construction with expectation \(1/Z_L\). Then \(\omega(Q)=N/Z_L\) increases strictly to the stated supremum as \(L\to\infty\). Each finite \(L\) still uses every lower weight. Setting them to zero would remove the lower endpoints needed for the common expectation. \(\square\)

\textbf{Two values at the minimum size.} In \(\psi=(2|00\rangle+\sqrt2\,|11\rangle+|22\rangle)/\sqrt7\) the local density on either factor is \(h=\operatorname{diag}(4,2,1)/7\). Suppress the identity on the other factor. Take \(\tau=\pi/\log 2\), \(x=(|0\rangle+\sqrt2\,|2\rangle)/\sqrt3\) and \(\theta_\pm=(x\pm|1\rangle)/\sqrt2\). The tick interchanges the source projections onto \(\theta_\pm\). On the second factor the registering projections onto \(\sqrt h\,\overline{\theta_\pm}/\sqrt{2/7}\) give the following joint probabilities. Rows are source outcomes and columns are receiver reports.

\[
\begin{array}{c@{\quad} | @{\quad} c@{\qquad}c@{\qquad}c}
 & q'_+ & q'_- & 1-q'_+-q'_- \\[3pt] \hline
\rule{0pt}{2.6ex} q_+ & 4/14 & 0 & 0 \\[3pt]
q_- & 0 & 4/14 & 0 \\[3pt]
1-Q & 1/14 & 1/14 & 4/14
\end{array}
\]

Read across the first row. Its only positive entry is the matching report. Now read down the first column. The extra \(1/14\) comes from outside the list. Each listed event has probability \(2/7\), and each report has probability \(\langle\theta_\pm,h^2\theta_\pm\rangle/(2/7)=5/14\). Hence \(\mathbb P(q'_\pm\mid q_\pm)=1\) and \(\mathbb P(q_\pm\mid q'_\pm)=4/5\), the maximum at this tick. The listed values together have probability \(4/7\), below the supremum \(2/3\).

\roomfor{62pt}

\textcolor{accent}{\textbf{Example 6.26 (Conditional histories do not factor through boundary renderings).}} Use local coordinates, suppressing the identity on the other cell. On two cells in \(\lvert\psi\rangle = \sqrt{p}\,\lvert 00\rangle + \sqrt{1-p}\,\lvert 11\rangle\) (\(0 < p < 1\), \(p \ne \frac{1}{2}\)), the first cell \(C\) has boundary \(\mathcal{B}_C = \mathcal{R}_C = \operatorname{span}\{\lvert 0\rangle\langle 0\rvert, \lvert 1\rangle\langle 1\rvert\}\). The two locally rank-one projections \(B_\pm = \lvert\pm\rangle\langle\pm\rvert\) (\(\lvert\pm\rangle = (\lvert 0\rangle \pm \lvert 1\rangle)/\sqrt{2}\)) have identical boundary rendering \(E_{\mathcal{B}_C}(B_+) = E_{\mathcal{B}_C}(B_-) = \frac{1}{2} I_2\) and identical reading \(\frac{1}{2}\), yet induce distinct conditional states on the receiving cell \(T\):

\[
\sigma_\pm = \begin{pmatrix} p & \pm\sqrt{p(1-p)} \\ \pm\sqrt{p(1-p)} & 1 - p \end{pmatrix}.
\]

Both conditional states have the same diagonal probabilities \(p,1-p\) on the fixed receiving density boundary. The full receiving cell distinguishes them through the distinction \(\sigma_x\), whose expectations are \(\pm 2\sqrt{p(1-p)}\). Consequently the conditional state on the full cell cannot in general be recovered from the source boundary rendering. The spectral conditioning events in Proposition 6.18 give a different pair of alternatives that can be registered on the receiving boundary itself.

For \(p=2/3\) the two projections, embedded as \(B_\pm\otimes I_2\), are exchanged at \(\tau=\pi/\log 2\). The single log difference is nonzero, as required in Proposition 6.21 for \(N=2\). Each projection has ambient rank two. In fact every projection in \(M_2\otimes I_2\) has even ambient rank. The receiving vectors \(\sqrt{2/3}\,|0\rangle\pm\sqrt{1/3}\,|1\rangle\) have inner product \(1/3\). A test on the full receiving cell can distinguish their statistics, but cannot identify the value with certainty in one trial. The two alternatives agree on the receiving boundary.

\roomfor{100pt}
\subsection{6.5 Which conditional predictions does a record fix?}\label{which-conditional-predictions-does-a-record-fix}

The preceding conditional histories specify a complete state and particular conditioning operators. The following results instead ask which predictions are fixed by incomplete present data. They apply to every finite stage with its intrinsic own trace; neither purity nor a selected dynamics is required. An operator is held fixed while compatible states are compared. Applying the results to native evolutions first requires showing that the generators or pulled-back target operators are fixed by those data.

In finite-dimensional tomography two states agree on the measured data exactly when their difference is orthogonal to the measured operator system (Proposition 2 of~\textcolor{accent}{\mbox{\cite{bib-70}}}). The faces of the state space correspond to support projections~\textcolor{accent}{\mbox{\cite[Corollary 2.10]{bib-71}}}. For a single record we apply the span test on the smallest such face containing its fibre. We then ask which conditional probabilities, with variable positive denominator, can be read from one record or from every attainable record.

\roomfor{62pt}

\textcolor{accent}{\textbf{Proposition 6.27 (Positive support and conditional identification).}} Let \(F_1,\ldots,F_k\in\mathcal M\) be Hermitian and suppose the positive affine fibre

\[
\mathcal F_y=\{h\in\mathcal M_+:\operatorname{tr}_{\mathcal M}h=1,\
\operatorname{tr}_{\mathcal M}(hF_j)=y_j\ (1\le j\le k)\}
\]

is nonempty. Let \(q\in\mathcal M\) be the join of the supports of its members, and put

\[
V_y=\operatorname{span}_{\mathbb R}\{q,qF_1q,\ldots,qF_kq\}
\subseteq\operatorname{Herm}(q\mathcal Mq).
\]

Define \(\ell_y(a_0q+\sum_j a_jqF_jq)=a_0+\sum_j a_jy_j\).

(a) If \(W\in\mathcal M_+\) has zero expectation in every member of the fibre, then every such density is supported in \(\ker W\). In particular, any linear combination of the zero-mean constraints that is positive semidefinite supplies a support certificate. More generally this implication applies after compression to any already certified support.

(b) A fixed Hermitian \(E\in\mathcal M\) has one common expectation throughout \(\mathcal F_y\) if and only if \(qEq\in V_y\). Its value is then \(\ell_y(qEq)\).

(c) Let \(0\le A\le H\le I\) be fixed elements of \(\mathcal M\). If \(qHq=0\), the conditioning event has zero weight throughout the fibre. Otherwise choose \(h_0\in\mathcal F_y\) faithful on \(q\) and put

\[
\alpha=\frac{\operatorname{tr}_{\mathcal M}(h_0A)}
{\operatorname{tr}_{\mathcal M}(h_0H)}.
\]

The conditional probability \(\operatorname{tr}_{\mathcal M}(hA)/\operatorname{tr}_{\mathcal M}(hH)\) equals \(\alpha\) for every \(h\in\mathcal F_y\) with positive denominator if and only if

\[
q(A-\alpha H)q\in V_y,\qquad
\ell_y\bigl(q(A-\alpha H)q\bigr)=0.
\]

In particular, \(q(A-\alpha H)q=0\) is a sufficient support certificate. The conditioning weight need not be constant across the fibre.

(d) Keep \(F_1,\ldots,F_k,A,H\) fixed, assume \(H\ne0\) and let \(y\) range over all attainable records. Put \(V=\operatorname{span}_{\mathbb R}\{I,F_1,\ldots,F_k\}\). One function of the record gives the conditional probability for every state of positive conditioning weight if and only if

\[
A=cH\ \text{for some }c\in[0,1]
\qquad\text{or}\qquad
A\in V\ \text{and}\ H\in V.
\]

The alternatives may overlap. The function need only be defined on records attained with positive weight.

\emph{Proof of (a)--(c).} Work in the intrinsic representation \(\mathcal M\cong\bigoplus_c M_{n_c}(\mathbb C)\) with trace equal to the sum of the ordinary block traces. This preserves positivity, products, support and all state pairings; ambient representation multiplicities do not enter. For (a),

\[
0=\operatorname{tr}_{\mathcal M}(hW)
=\|W^{1/2}h^{1/2}\|_{2,\mathcal M}^2
\]

forces \(W^{1/2}h^{1/2}=0\), proving the support claim. Here \(\|X\|_{2,\mathcal M}^2=\operatorname{tr}_{\mathcal M}(X^*X)\). The same calculation works within a certified corner.

A finite convex combination of feasible densities has support \(q\): repeatedly add a member whose support increases the current join until it equals \(q\). There are at most \(n_{\mathcal M}\) such strict rank increases. A positive average of these members is the required \(h_0\), with \(h_0\ge m q\) for some \(m>0\). Every feasible member is supported on \(q\), so its pairing defines \(\ell_y\) and proves that this functional is independent of the chosen linear representation.

\textbf{Variations inside the support.} The Hermitian directions in the corner that preserve trace and all recorded values are precisely the elements of \(V_y^\perp\) for the real trace inner product. For \(X\ne0\) in this space and \(0<\epsilon<m/\|X\|\), both \(h_0\pm\epsilon X\) dominate \((m-\epsilon\|X\|)q\). Thus both remain feasible and faithful on the same support. Common expectation of \(E\) therefore implies \(\operatorname{tr}_{\mathcal M}(XE)=0\) for every such \(X\), hence \(qEq\in V_y\). The converse follows by evaluating its expansion in \(V_y\). This proves (b).

\textbf{Positive denominators (c).} For the conditional reading, if \(qHq\ne0\), positivity and faithfulness give \(\operatorname{tr}_{\mathcal M}(h_0H)>0\). The stated certificate makes the numerator minus \(\alpha\) times the denominator vanish on the whole fibre. Conversely, the same small feasible perturbations of \(h_0\) have positive denominator. Constancy of the ratio makes \(A-\alpha H\) annihilate their directions. Part (b)'s orthogonality argument puts its compression in \(V_y\), and its expectation at \(h_0\) is zero by the definition of \(\alpha\). When a denominator is zero, positivity of \(0\le A\le H\) forces the numerator to be zero; no ratio is assigned there. \(\square\)

\textbf{Conditioning on all fibres.} Let \(O\) be linear and let \(f,g\) be real linear functionals with \(g>0\) on a nonempty domain \(U\). Suppose that for every \(x\in U\) and \(d\in\ker O\) some nonzero \(t\) has \(x+td\in U\). For normalised states include the trace in \(O\). The ratio \(f/g\) is determined by \(O\) exactly when it is constant on \(U\) or both functionals annihilate \(\ker O\).

\emph{Proof.} Compare \(x\) with \(x+td\) and clear the positive denominators. The result is \(f(d)g(x)=f(x)g(d)\). If \(g(d)\ne0\) for some invisible direction, then \(f(x)/g(x)=f(d)/g(d)\) throughout \(U\). Otherwise \(g\) vanishes on the kernel and the same identity forces \(f\) to vanish there too. Both converses follow by evaluation. \(\square\)

\emph{Proof of (d).} On the real space of Hermitian elements take \(O\) to record the trace and the pairings with the \(F_j\). Its kernel is \(V^\perp\). For a variable \(X\), take the two functionals above to be the trace pairings with \(A\) and \(H\), respectively. Every faithful normalised density has positive pairing with \(H\ne0\). A sufficiently small perturbation in any direction of \(V^\perp\) preserves both faithfulness and the record.

Suppose a single function works. Apply the preceding argument on the faithful densities. In the constant case the common ratio \(c\) belongs to \([0,1]\) by domination. The pairing of \(A-cH\) with every faithful density vanishes. Mixing any density with an arbitrarily small positive fraction of the normalised identity extends this equality to all densities by continuity. Testing on rank-one projections in each intrinsic block gives \(A=cH\). In the other case both effects annihilate \(V^\perp\), so both belong to \(V\). Conversely, proportionality fixes the ratio, and membership in \(V\) determines both pairings from the record. Each argument works for singular densities wherever the denominator is positive. \(\square\)

\emph{Proof of (d) using the uniform state.} The Lean proof compares two midpoints on the same fibre to avoid the continuity step. Write \(f(w)\) and \(g(w)\) for the readings of \(A\) and \(H\) at the state \(w\). At the record of the uniform state \(u\), first ask whether the weight of \(H\) is fixed. If it is, (b) gives \(H\in V\). That weight is positive, so a common ratio fixes the weight of \(A\) as well, giving \(A\in V\).

\Needspace{8\baselineskip}

Otherwise let \(z\) have the same record as \(u\) and a different weight of \(H\). Set \(c=f(u)/g(u)\). Then \(f(z)=c g(z)\), including when \(g(z)=0\) by domination. For any state \(w\) with \(g(w)>0\), the midpoints of \(w\) with \(u\) and with \(z\) have the same record. Equating their ratios and clearing denominators gives

\[
\big(g(z)-g(u)\big)\big(f(w)-c g(w)\big)=0.
\]

The first factor is nonzero. Hence \(f(w)=c g(w)\) whenever \(g(w)>0\). Domination supplies the same linear equality at zero weight. Testing on every rank-one projection in each intrinsic block now gives \(A=cH\). Conversely, proportionality gives the constant answer \(c\), and membership of both operators in \(V\) lets us form the ratio from the record whenever it is defined. \(\square\)

\textbf{One record can suffice.} In the diagonal algebra on three outcomes let \(e_i\) be the coordinate projections. Record only \(F_1=e_1\) and set \(A=e_1\), \(H=e_1+e_2\). At \(p_1=0\) the ratio is zero wherever defined. At \(p_1=1/2\) the distributions \((1/2,0,1/2)\) and \((1/2,1/2,0)\) give ratios \(1\) and \(1/2\). The first record passes (c), while the tests fail (d).

\bookfigure{%
\node[lead,anchor=west] at (10,57) {Conditional probability $p_1/(p_1+p_2)$};
\foreach \y/\lab in {0/0,19/{1/2},38/1}{
  \draw[gridline] (18,13+\y)--(145,13+\y);
  \node[note,anchor=east] at (16,13+\y) {$\lab$};
}
\draw[wire] (18,51)--(18,13)--(145,13);
\foreach \x/\lab in {18/0,81.5/{1/4},145/{1/2}} \node[note] at (\x,8) {$\lab$};
\node[note] at (81.5,3) {Unreported probability $p_2$};
\draw[curve] plot[domain=0:1,samples=90] ({18+127*\x},{13+38/(1+\x)});
\foreach \x/\y in {18/51,145/32} \fill[brick] (\x,\y) circle (1.1mm);
}{\emph{Figure II.5. The observed probability stays fixed at \(p_1=1/2\). The unreported coordinate \(p_2\) varies, with \(p_3=1/2-p_2\). The two marked endpoints give the counterexample in Proposition 6.27.}}

This result identifies a prediction on the full positive affine fibre of the stated linear data. Additional nonlinear assumptions, such as an independently imposed purity restriction, change that set and may invalidate the necessity direction. Support certificates may be applied successively: an operator that becomes positive after a justified compression can exclude further support. A small measured expectation is not an exact zero certificate without an error estimate.

For a projective conditioning event \(C\) followed by an effect \(E\), the Lüders instrument gives \(H=C\) and \(A=CEC\). If \(C\) and \(E\) commute, \(A=CE\). Specifying the conditioning effect alone leaves the instrument undetermined. When several continuations give the event the same positive probability, their conditional predictions agree exactly when their joint-event numerators agree.

\roomfor{62pt}

\textcolor{accent}{\textbf{Proposition 6.28 (Sharp support-relative conditional comparison).}} Fix \(0\ne H\in\mathcal M\) with \(0\le H\le I\) and \(0\le A,B\le H\). Write \(D=A-B\) and use the inverse square root of \(H\) on its support, zero on its kernel. Then

\[
\sup_{h\in\mathcal M_+,\ \operatorname{tr}_{\mathcal M}h=1,\
\operatorname{tr}_{\mathcal M}(hH)>0}
\frac{|\operatorname{tr}_{\mathcal M}(hD)|}{\operatorname{tr}_{\mathcal M}(hH)}
=\|H^{-1/2}D H^{-1/2}\|.
\]

For \(\epsilon\ge0\), the supremum is at most \(\epsilon\) if and only if

\[
-\epsilon H\le D\le\epsilon H.
\]

If \(H\) is a projection, the supremum is simply \(\|D\|\).

\emph{Proof.} Positivity and domination by \(H\) imply that \(A\), \(B\) and \(D\) are supported on \(p=\operatorname{supp}H\), by the zero-mass argument in Proposition 6.27(a). For each state in the supremum set

\[
\sigma=\frac{H^{1/2}hH^{1/2}}{\operatorname{tr}_{\mathcal M}(hH)},\qquad
W=H^{-1/2}D H^{-1/2}.
\]

Then \(\sigma\) is an own-trace-one density on \(p\mathcal Mp\), and the ratio is \(|\operatorname{tr}_{\mathcal M}(\sigma W)|\). Every such density \(\sigma\) is attained by normalising \(H^{-1/2}\sigma H^{-1/2}\) to unit own trace. The supremum of the absolute expectation of a Hermitian element is its operator norm, attained on a minimal projection in an extremal eigenspace of one simple block. Finally, \(\|W\|\le\epsilon\) is equivalent to \(-\epsilon p\le W\le\epsilon p\); conjugation by \(H^{1/2}\) gives the displayed order bounds. For a projection, \(W=D\). \(\square\)

The support-relative certificate uses fixed operators over hypothetical input states. It does not keep a state-dependent native generator fixed while claiming that it remains native after changing the input state. For an absolute error estimate, suppose \(0\le n\le q\), \(0\le n'\le q'\) and \(q,q'\ge q_{\min}>0\). Splitting the difference of the ratios gives

\[
\left|\frac nq-\frac{n'}{q'}\right|
\le\frac{|n-n'|+|q-q'|}{q_{\min}}.
\]

For a common branch projection, Proposition 6.28 instead controls the conditional discrepancy directly by the supported numerator-operator difference, without an unnecessary inverse-probability factor.

\roomfor{62pt}

\textcolor{accent}{\textbf{Proposition 6.29 (Decoding capacity of the complete retained algebra).}} Let \(\mathcal A\cong\bigoplus_c M_{d_c}(\mathbb C)\) be the complete accessible algebra of a record carrier and \(D=\operatorname{tr}_{\mathcal A}I=\sum_c d_c\) its own capacity. For a finite label set of size \(m\), let \(p_j\) be prior probabilities, \(\sigma_j\) positive own-trace-one densities on \(\mathcal A\), and \(E_j\in\mathcal A_+\) a decoding POVM, \(\sum_j E_j=I\). With priors in decreasing order,

\[
P_{\mathrm{guess}}=\sum_j p_j\operatorname{tr}_{\mathcal A}(\sigma_jE_j)
\le\sum_{j=1}^{\min(D,m)}p_{(j)}
\le D\max_j p_j.
\]

The first bound is sharp when arbitrary encodings and decoders on \(\mathcal A\) are admitted. Perfect decoding requires at most \(D\) positive-prior labels. If an \(N\)-symbol history has every next-symbol conditional probability at most \(0<r<1\) at every positive-probability prefix, recovery of that entire history with average error at most \(0\le\delta<1\) requires

\[
D\ge(1-\delta)r^{-N}.
\]

\emph{Proof.} Every eigenvalue of an own-trace-one density is at most one, so \(0\le\sigma_j\le I\). Consequently \(x_j=\operatorname{tr}_{\mathcal A}(\sigma_jE_j)\) obeys \(0\le x_j\le1\) and \(\sum_jx_j\le\sum_j\operatorname{tr}_{\mathcal A}E_j=D\). If \(D\ge m\) the first bound is \(P_{\mathrm{guess}}\le1\). Otherwise sorting the priors gives

\[
\sum_jp_{(j)}x_{(j)}
\le\sum_{j\le D}p_{(j)}x_{(j)}
+p_{(D)}\sum_{j\le D}(1-x_{(j)})
\le\sum_{j\le D}p_{(j)}.
\]

A complete family of \(D\) orthogonal minimal projections exists in \(\mathcal A\). When \(m>D\), encode the \(D\) most probable labels into these projections and use them as their decoder effects, assigning zero effects to the other labels. When \(m\le D\), encode each label on a different projection and assign any unused projection sum to one of their effects. This attains the first bound. Perfect decoding makes \(x_j=1\) for every positive-prior label, so their count is at most \(D\). The probability chain rule, without any independence hypothesis, bounds each history probability by \(r^N\). Substituting into \(1-\delta\le P_{\mathrm{guess}}\le D r^N\) proves the history bound. \(\square\)

The sharp guessing bound also follows from the stronger classical simulation theorem of Frenkel and Weiner~\textcolor{accent}{\mbox{\cite[Theorem 3]{bib-72}}}, with the tables defined in their Definitions 1 and 2. Represent each summand once in \(M_D\). The resulting conditional probability matrix is a convex combination of deterministic tables with at most \(D\) output labels. The weighted probability of a correct answer is linear in the table, and any one table can be correct on at most \(D\) labels. The proof above gives the bound and its attainment directly in the retained algebra.

The capacity counts the whole algebra available to the decoder, including accessible joint correlations and side information. Inaccessible representation multiplicities add no outcomes. Reproducing a label's marginal distribution is a different task: \(E_j=p_jI\) reproduces that marginal on any carrier but recovers a separately specified past label with probability only \(\sum_jp_j^2\). The history bound concerns retained, decodable histories of the stated law. It does not prohibit a fixed finite system from continuing while discarding earlier records, and it does not assign an energy cost to resetting a register.

\roomfor{146pt}
\section{7. Composition, exchange and exclusion}\label{composition-exchange-and-exclusion}

If two families each distinguish two alternatives, must their joint description admit four? On the three words \(00,01,10\) each bit can take either value, yet \(11\) is missing. We will see this missing alternative as a correction to the cost, then ask how two families can change each other's costs.

Composition accounting first applies to arbitrary commuting finite family algebras, including Boolean and multiblock algebras. Compatibility constraints appear as an explicit capacity correction. The more specialised cut structure of commuting one-block constituents is retained for the clasp, receiving-side and normalised-exchange results that use it. Cost exchange and joint-flow existence also apply on proper finite stages.

\roomfor{100pt}
\subsection{7.1 Combining families and their flows}\label{combining-families-and-their-flows}

\roomfor{62pt}

\textcolor{accent}{\textbf{Definition 7.1 (Cuts, clasp, cost exchange, overlap remainder, inward holding, and exchange distinctions).}}

\begin{enumerate}
\tightlist
\item
  A \textbf{cut} of a one-block family \(S\) into \(n \ge 2\) \textbf{constituents} \(S_1, \dots, S_n\) is a collection of pairwise commuting one-block families (\(n_{S_i} = k_i \ge 2\)) whose insides generate \(\mathcal{A}_S\), so \(\mathcal{A}_S \cong \bigotimes_{i=1}^n M_{k_i}(\mathbb{C})\) and \(n_S = \prod_{i=1}^n k_i\). Write \(R_i\) for the composite of all constituents other than \(S_i\), \(M = \sum_{i=1}^n H_i - H_S \ge 0\) for the \textbf{total correlation}, and define the \textbf{composite clasp} \(R \in \mathcal{A}_S\) by
\end{enumerate}

\[
K_S = \sum_{i=1}^n K_i + R. \tag{7.1}
\]

\begin{enumerate}
\setcounter{enumi}{1}
\tightlist
\item
  For any two families \(S\) and \(U\), the \textbf{cost-exchange rate} from \(S\) to \(U\) is
\end{enumerate}

\[
X(U \mid S) = i\,\omega([K_U,K_S])
= i \operatorname{Tr}\big(\Omega [K_U, K_S]\big)\quad\text{on a full matrix stage}. \tag{7.2}
\]

\begin{enumerate}
\setcounter{enumi}{2}
\tightlist
\item
  For three pairwise commuting one-block families \(A, B, C\) with composite \(Q = A \cup B \cup C\), define the \textbf{overlap remainder} \(\Delta \in \mathcal{A}_Q\) by
\end{enumerate}

\[
K_Q = K_{AB} + K_{BC} - K_B + \Delta. \tag{7.3}
\]

\begin{enumerate}
\setcounter{enumi}{3}
\tightlist
\item
  For a cut \(S = (S_1, \dots, S_n)\) with receiving side \(T\) in pure \(\Omega\), constituent \(S_i\) is \textbf{held inward} if \(I(S_i : T) = 0\).
\item
  Given two commuting one-block constituents \(S_1, S_2\) of equal size \(k \ge 2\), an \textbf{exchange distinction} of \((S_1, S_2)\) is a distinction \(g \in \mathcal{A}_{S_1 \cup S_2}\) satisfying \(g \mathcal{A}_{S_1} g = \mathcal{A}_{S_2}\); for \(A \in \mathcal{A}_{S_1}\), \(A' = gAg \in \mathcal{A}_{S_2}\) is its \textbf{counterpart}. It is \textbf{normalised} if \(g \cdot P P' = P P'\) for every minimal projection \(P \in \mathcal{A}_{S_1}\). The pair \((S_1, S_2)\) is \textbf{held apart} by \(g\) in \(\Omega\) if \(\operatorname{Tr}(\Omega g) = -1\).
\end{enumerate}

\roomfor{62pt}

\textcolor{accent}{\textbf{Theorem 7.2 (The cost of combining commuting families).}} \emph{Let \(S_1,\ldots,S_n\) be a nonempty finite list of pairwise commuting families, let \(S\) be their generated joint family, and set \(M=\sum_i H_i-H_S\). For every state,}

\[
M\ge0,\qquad
c_S=\sum_i c_i+M+\log\frac{n_S}{\prod_i n_i},\qquad
n_S\le\prod_i n_i.
\]

\emph{Here \(M=0\) exactly when every joint product reading factors as \(\omega(A_1\cdots A_n)=\prod_i\omega(A_i)\), for all \(A_i\in\mathcal A_{S_i}\). The accounting and \(M\) are independent of the list enumeration. For a pair, multiplication \(\mu:\mathcal A_1\otimes\mathcal A_2\to\mathcal A_S\), \(A\otimes B\mapsto AB\), is a surjective unital star-homomorphism. The state pulled back through \(\mu\) has own density \(\widehat h\) with the given marginal densities, and}

\[
M=D_{\mathcal A_1\otimes\mathcal A_2}
 (\widehat h\Vert h_1\otimes h_2).
\]

\emph{Its support is contained in that of the product, so the divergence is finite. It vanishes exactly when \(\widehat h=h_1\otimes h_2\), equivalently when all original joint readings factorise. If \(\mu\) is injective, the capacity correction vanishes, with no one-block assumption. For any factor cut \(S=(S_1,\ldots,S_n)\) of Definition 7.1, the correction vanishes and we obtain}

\[
c_S = \sum_{i=1}^n c_i + M, \qquad \operatorname{Tr}(\Omega R) = M \ge 0, \tag{7.4}
\]

\emph{with \(M = 0\) iff \(h_S = \bigotimes_i h_i\). When \(h_S\) is faithful, \(\left.\frac{d}{d\varepsilon}\right|_0 M(\Omega + \varepsilon X) = \operatorname{Tr}(X R)\) for every traceless self-adjoint \(X\) in the affine extension defined by the locally faithful marginal \(h_S\) (in particular along every admissible state curve), and \(M = 0\) implies \(R = 0\) (whereas for singular product densities, \(R\) vanishes on \(\operatorname{supp}(h_S)\) yet need not vanish off support: for \(h_S = \lvert 0\rangle\langle 0\rvert \otimes \operatorname{diag}(p, 1-p)\) with \(0 < p < 1\), \(R = -(\lvert 1\rangle\langle 1\rvert) \otimes \log \operatorname{diag}(p, 1-p) \ne 0\)). Moreover, for a binary cut \(S = (S_1, S_2)\), \(0 \le M \le 2\min(H_1, H_2)\), yet \((h_1, h_2, M)\) does not fix the spectrum of \(h_S\).}

\emph{Proof.} \textbf{The tensor product and the joint algebra.} For a commuting pair, multiplication extends linearly to a unital star-homomorphism from the finite tensor algebra onto the generated joint algebra. Multiplicativity uses commutation, and surjectivity follows because its range contains both families. A finite-dimensional star-algebra quotient discards whole simple blocks: write the domain as \(q\mathcal A\oplus(1-q)\mathcal A\), with central projection \(q\), so the restriction of \(\mu\) to \(q\mathcal A\) is an isomorphism onto the joint algebra. Minimal projections map either to zero or to minimal projections; consequently the intrinsic trace on the retained blocks is the joint own trace.

The pulled density is the inverse image of \(h_S\) on those blocks and zero on the discarded blocks. It has the same nonzero own spectrum and entropy as \(h_S\), while its tensor marginal readings are precisely the original family readings. The intrinsic trace on a tensor product is the product of the intrinsic traces, since tensor products of minimal projections are minimal. Positivity gives support containment of the joint density in the tensor product of its marginal supports. On that support, the product logarithm is \(\log h_1\otimes I+I\otimes\log h_2\). Pairing with \(\widehat h\) proves \(D(\widehat h\Vert h_1\otimes h_2)=H_1+H_2-H_S\ge0\). The equality case of relative entropy gives the literal product density; testing elementary tensors identifies this with factorisation of all original joint readings. Also \(n_S=\operatorname{tr}_{\mathcal A}(q)\le n_1n_2\), with equality for an injective multiplication map.

\textbf{From a pair to a list.} For a finite list, each initial join commutes with the next family, because its algebra is generated by commuting elements relative to that family. Iterate the pair entropy inequality and capacity inequality. Telescoping the entropy differences gives \(M\ge0\). A sum of these nonnegative pair terms vanishes exactly when each vanishes. Induction gives factorisation of all constituent product readings; conversely, those product identities extend linearly to each intermediate join, because the constituent products span its algebra, and force every pair term to vanish. The entropy sum and generated joint algebra are unchanged by reordering.

Substituting \(c_i=\log n_i-H_i\) gives the displayed corrected identity. It includes repeated or overlapping commuting algebras; tensor independence is not presumed. For the original factor cuts, \(n_S=\prod_i n_i\), so the correction is zero.

\textbf{The missing word.} For a concrete nonzero correction, declare the admitted Boolean configuration space to be \(\{00,01,10\}\) and give its three words equal weights. The two bit algebras have sizes two and two; they commute and intersect only in scalars, but their join is the three-atom diagonal algebra. Thus \(c_S=0\), whereas \(c_1+c_2+M=\log(4/3)>0\); the correction is \(\log(3/4)\). The two one-events each have probability \(1/3\), but their conjunction has probability zero, so \(M>0\). Commutation and scalar intersection therefore do not imply tensor independence. Here the three-word space is a declared configuration restriction; an unobserved fourth word would not by itself justify that restriction.

\textbf{Factor cuts.} For those cuts, since \(\log n_S = \sum_i \log k_i\), \(c_S - \sum_i c_i = \sum_i H_i - H_S = M = D_S(h_S \Vert \bigotimes_i h_i) \ge 0\), vanishing iff \(h_S = \bigotimes_i h_i\). For every family \(F\), \(\operatorname{Tr}(\Omega K_F) = \operatorname{tr}_F(h_F \log h_F) = -H_F\), giving \(\operatorname{Tr}(\Omega R) = M\).

Faithfulness of \(h_S\) implies faithfulness of every \(h_i\), so Theorem 6.2 yields \(\left.\frac{d}{d\varepsilon}\right|_0 M(\Omega + \varepsilon X) = \operatorname{Tr}(X(K_S - \sum_i K_i)) = \operatorname{Tr}(X R)\). At a faithful product density, \(\log(\bigotimes_i h_i)=\sum_i K_i\) gives \(R=0\).

The bound \(M \le 2\min(H_1, H_2)\) is the Araki--Lieb triangle inequality~\textcolor{accent}{\mbox{\cite{bib-15}}}; on two cells, the maximally correlated basis states \(\Phi_\pm = (\lvert 00\rangle \pm \lvert 11\rangle)/\sqrt{2}\), \(\Psi_\pm = (\lvert 01\rangle \pm \lvert 10\rangle)/\sqrt{2}\) yield identical blank marginals and \(M = \log 2\) for both spectra \((\frac{1}{2}, \frac{1}{2}, 0, 0)\) and \((1-3y, y, y, y)\) with \(H = \log 2\) (\(y \approx 0.06309654\)).

\textbf{The same marginals and mutual information, different activity.} To compare flow activity, purify each mixture on an auxiliary factor. The joint two-cell marginal of the first purification has one distinct positive weight, so the two-cell family is flow-inactive. The joint two-cell marginal of the second has two distinct positive weights, so that family is flow-active by Theorem 6.7(b). Each individual cell is blank in both examples. \(\square\)

\roomfor{100pt}
\subsubsection{Exchange rates and joint evolution}\label{exchange-rates-and-joint-evolution}

First let one family act and measure the cost of another. This gives a rate at one state. To follow several families over time we have to update every slope as the state moves.

\roomfor{62pt}

\textcolor{accent}{\textbf{Theorem 7.3 (The rate of cost exchange).}} \emph{On any finite stage, for faithful \(h_S,h_U\) in a state \(\omega\), \(X(U\mid S)\) is real, \(X(S\mid U)=-X(U\mid S)\), and the derivative of \(c_U\) along the native \(S\)-flow is \(X(U\mid S)\). Whenever \(U\) is outside \(S\) or within \(S\), \(X(U\mid S)=0\) and the recomputed state maps satisfy \(F_U^s\circ F_S^t=F_S^t\circ F_U^s\); each keeps the other family's own weights constant. On a full matrix stage in pure \(\Omega\), the receiving-side identities remain \(X(U\mid S)=X(U\mid T_S)=X(T_U\mid S)=X(T_U\mid T_S)\), so \(X(U\mid S)=0\) also when \(\mathcal A_S'\subseteq\mathcal A_U\).}

\emph{Proof.} Skew-symmetry follows from the commutator, and Hermiticity makes \(i\omega([K_U,K_S])\) real. Theorem 6.2 applied to the intrinsic stage tangent \(i[K_S,h_{\mathcal M}]\) gives

\[
\frac{d}{dt}\Big|_0 c_U
=\operatorname{tr}_{\mathcal M}(i[K_S,h_{\mathcal M}]K_U)
=i\omega([K_U,K_S]).
\]

If \(U\) is outside \(S\), the slopes commute. If \(\mathcal A_U\subseteq\mathcal A_S\), cyclicity gives \(\omega([K_U,K_S])=\operatorname{tr}_S(K_U[K_S,h_S])=0\). The \(U\)-unitary conjugates \(h_S\) while the \(S\)-act fixes \(h_U\), so the recomputed \(S\)-unitary after the \(U\)-step is \(v_s^Uv_t^S(v_s^U)^*\). This proves commutation of the state maps, although their generators evaluated at the initial state need not commute (Example 7.9). In a full-matrix pure state, \(K_S\psi=K_{T_S}\psi\) from Theorem 6.11(b)(2) gives the receiving-side identities. \(\square\)

\roomfor{62pt}

\textcolor{accent}{\textbf{Theorem 7.4 (Local joint flow and ordered sweeps).}} \emph{On any finite stage, for a finite list of \(n\) families \(\mathcal A_{S_j}\subseteq\mathcal M\) with faithful own densities and fixed real coefficients \(a_j\), the joint reading equation}

\[
\frac{d}{dt}\omega_t(A)=i\,\omega_t\!\left([A,\sum_j a_j K_{S_j}(\omega_t)]\right),
\qquad A\in\mathcal M,
\]

\emph{has a unique local state-valued solution with the prescribed initial state. On a sufficiently small interval all participating own densities remain faithful. For any fixed \(t\) in this interval perform \(k\) sweeps, each in the order \(1,\ldots,n\), applying family \(S_j\) with extent \(a_j t/k\) and recomputing its density at each step. As \(k\to\infty\), the endpoint converges in intrinsic stage-density norm to the solution at \(t\). Moreover,}

\[
\sum_j a_jc_{S_j}(\omega_t)=\sum_j a_jc_{S_j}(\omega_0),\qquad
\frac{d}{dt}c_{S_j}(\omega_t)=\sum_l a_l X(S_j\mid S_l).
\]

\emph{The solution and the alternating acts depend only on the initial state on \(\mathcal M\), not on its ambient extension. On a full matrix stage the equation is \(\dot\Omega=i[\sum_j a_jK_{S_j}(\Omega),\Omega]\), and its solution stays pure if initially pure. On a commutative stage every native joint solution is stationary, even without a faithfulness premise. Thus varying a constituent cost requires two across families with noncommuting slopes at some parameter value; in particular, no division changes any constituent cost. Local existence does not assert continuation through a loss of marginal rank or select coefficients or execution.}

\emph{Proof.} \textbf{Local existence.} Write \(h=h_{\mathcal M}\) and \(G(h)=\sum_j a_jK_{S_j}(h)\). Finitely many nondegenerate trace pairings recover the coordinates of \(h\). Hence the reading equation is equivalent to \(\dot h=i[G(h),h]\). On the affine space of trace-one Hermitian elements, the linear restrictions to the participating families are positive definite on an open neighbourhood of the initial density. The logarithm is smooth there, and the commutator field is Hermitian and traceless. Picard--Lindelöf gives a unique local solution in this affine space.

\textbf{Positivity.} To check positivity even when \(h(0)\) is singular, solve \(\dot U=iG(h(t))U\) in \(\mathcal M\) with \(U(0)=1\). Since \(G(h(t))\) is Hermitian,

\[
\frac{d}{dt}(U^*U)=0,\qquad
\frac{d}{dt}(U^*hU)=U^*\big(\dot h-i[G(h),h]\big)U=0.
\]

Thus \(U(t)\) is unitary and \(h(t)=U(t)h(0)U(t)^*\). The solution remains a state and preserves the spectrum of the stage density. Every ambient solution restricts to the same reading equation, so intrinsic uniqueness gives independence from the extension.

\textbf{Convergence of the sweeps.} The ordered sweep is the Lie--Trotter splitting of the state-dependent vector fields~\textcolor{accent}{\mbox{\cite[§1.1, Algorithm 1.1]{bib-73}}}. We work on the neighbourhood where all participating own densities remain faithful. Let \(\Psi_s\) be one ordered sweep with extents \(a_j s\). On a compact neighbourhood of a sufficiently short solution segment within the faithful-marginal domain, each individual act is smooth. The chain rule at \(s=0\) gives

\[
\Psi_s(h)=h+s\,i[G(h),h]+O(s^2),
\qquad \|D_h\Psi_s\|\le 1+L|s|,
\]

uniformly there. The exact step has the same first-order expansion. With \(s=t/k\), the error after \(l\) steps thus satisfies \(e_0=0\) and \(e_{l+1}\le(1+L|s|)e_l+C s^2\). Iteration gives \(e_l\le C e^{L|t|}t^2/k\) for \(l\le k\). For large \(k\) this bound keeps the iterates inside the chosen neighbourhood by induction and proves convergence. Restriction intertwines each single-family act, so it also intertwines each sweep.

\textbf{Conservation.} The cost derivative gives the individual rates and antisymmetry conserves the weighted sum. For a commutative stage every reading has zero derivative wherever the equation holds, including at singular marginals. \(\square\)

\roomfor{100pt}
\subsubsection{A moving conditional state}\label{a-moving-conditional-state}

In the joint equation the state changes and the slopes are recomputed. In (6.8) the original state is fixed. We move the conditioning event and examine the induced readings on the receiving side.

\roomfor{62pt}

\textcolor{accent}{\textbf{Theorem 7.5 (Conditional cost on a cut).}} \emph{On a full matrix stage in pure \(\Omega\), let \(T\) be the receiving side of \(C\). Give \(T\) a cut into \((S_1, \dots, S_n)\), and let \(\omega_t = \omega_{B_t}\) be a conditional history (6.8). Use \(K_i\) for the original slopes and \(K_i^t\) for the slopes at \(\omega_t\).}

\emph{\(c_T(\omega_t) = \sum_i c_i(\omega_t) + M(\omega_t)\) is independent of \(t\), \(\frac{d}{dt}\omega_t(K_i) = i\omega_t([R, K_i])\), and wherever \(h_i(\omega_t)\) is faithful, \(\frac{d}{dt} c_i(\omega_t) = i\omega_t([R, K_i^t])\). If the constituents share nothing in \(\Omega\) (\(M(\Omega) = 0\)), every \(c_i(\omega_t)\) and every inter-constituent sharing is constant in \(t\).}

\emph{Proof.} By (6.7), the density of \(\omega_t\) is \(v_{-t}^T (s'_B/\operatorname{Tr}(\Omega B)) (v_{-t}^T)^*\), keeping \(c_T(\omega_t)\) constant; \(\frac{d}{dt}\omega_t(A) = i\omega_t([K_T, A])\) with \([K_j, A] = 0\) (\(j \ne i\)) for \(A \in \mathcal{A}_{S_i}\) gives \(\frac{d}{dt}\omega_t(K_i) = i\omega_t([R, K_i])\) and, by Theorem 6.2 on \(\mathcal{A}_T\), \(\frac{d}{dt} c_i(\omega_t) = i\omega_t([K_T, K_i^t]) = i\omega_t([R, K_i^t])\) (since \(\omega_t([K_i, K_i^t]) = \operatorname{tr}_i(K_i[K_i^t, h_i^t]) = 0\)). If \(M(\Omega) = 0\), then on \(\operatorname{supp}(h_T)\) (which contains \(\operatorname{supp}(\omega_0)\)), \(e^{itK_T} = \prod_i e^{itK_i}\), a product of local unitaries preserving all local spectra and correlations. \(\square\)

Individual levels can mix under a small perturbation, especially when they coincide. Instead follow a whole group of levels separated from the rest. The estimate below works for every state on the receiving algebra.

\roomfor{62pt}

\textcolor{accent}{\textbf{Theorem 7.6 (Stability of a separated group of levels).}} \emph{Let \(T\) have a cut into \(S_1,\ldots,S_n\) and suppose \(h_T\) and the \(h_i\) are faithful. Set \(H_0=\sum_i K_i\) and \(R=K_T-H_0\). For each nonzero joint spectral projection \(q=\prod_i\Pi^{(i)}_{a_i}\) put \(L(q)=\sum_i\log\lambda^{(i)}_{a_i}\). Take \(\mathcal G\) to contain \textbf{all} such \(q\) with \(L(q)\in[a,b]\), including ties, and no others. Require \(\operatorname{dist}(L(q),[a,b])\ge\gamma>\|R\|\) for \textbf{each omitted joint projection}. Put \(Q=\sum_{q\in\mathcal G}q=\mathbf 1_{[a,b]}(H_0)\). For every state \(\omega\) on \(\mathcal A_T\) and \(t\in\mathbb R\),}

\[
\big\lvert \omega\big(e^{itK_T} Q e^{-itK_T}\big) - \omega(Q) \big\rvert \le \frac{2\|R\|}{\gamma - \|R\|}. \tag{7.5}
\]

\emph{Proof.} The joint projections resolve the identity and satisfy \(H_0q=L(q)q\). If a nonzero projection tied with a selected one were omitted, its distance to the interval would be zero. Summing the entire resolution in the interval gives \(Q=\mathbf 1_{[a,b]}(H_0)\). Put \(r=\|R\|\). When \(r\ge\gamma/3\), the right side of (7.5) is at least one and the two probabilities differ by at most one. It suffices to treat \(r<\gamma/3\), where the perturbed spectral intervals are disjoint. By Weyl's inequality, all eigenvalues of \(K_T = H_0 + R\) lie inside \([a-r, b+r]\) or outside \((a-\gamma+r, b+\gamma-r)\); let \(Q'\) be the spectral projection of \(K_T\) for \([a-r, b+r]\).

\textbf{The two gaps.} Subtract \((a+b)I/2\) from both operators and set \(d=(b-a)/2\). On \(Q\) the unperturbed spectrum lies in \([-d,d]\), while on \(1-Q'\) the perturbed spectrum has absolute value at least \(d+\gamma-r\). In the reverse comparison \(Q'\) gives the interval \([-d-r,d+r]\) and \(1-Q\) gives absolute value at least \(d+\gamma\). Both gaps are therefore \(\gamma-r\). The interval form of the Davis--Kahan \(\sin\Theta\) theorem~\textcolor{accent}{\mbox{\cite{bib-23}}} with constant one gives \(\|Q(1 - Q')\| \le r/(\gamma - r)\) and \(\|Q'(1 - Q)\| \le r/(\gamma - r)\), hence \(\|Q - Q'\| \le r/(\gamma - r)\).

Since \(e^{itK_T}\) commutes with \(Q'\), \(\lvert\omega(e^{itK_T} Q e^{-itK_T}) - \omega(Q)\rvert = \lvert\omega(e^{itK_T}(Q - Q')e^{-itK_T}) - \omega(Q - Q')\rvert \le 2\|Q - Q'\| \le 2r/(\gamma - r)\). \(\square\)

\textbf{Why the gap is imposed on each joint projection.} For \(D=\operatorname{diag}(2/3,1/3)\) take

\[
h_T=D\otimes D+\frac{|01\rangle\langle10|+|10\rangle\langle01|}{90}.
\]

Both marginals are \(D\). The four eigenvalues \(4/9,21/90,19/90,1/9\) are positive, and purification on a four-dimensional factor realises the setting of Theorems 7.5 and 7.6. Here \(H_0=\log(D\otimes D)\) and \(\|R\|=\log(20/19)\). The level \(L=\log(2/9)\) contains both \(|01\rangle\) and \(|10\rangle\). Its distance to either other level is \(\log 2\). At \(t=\pi/\log(21/19)\) the symmetric and antisymmetric combinations acquire opposite phases under \(e^{itK_T}\). Thus conjugation takes \(|01\rangle\langle01|\) to \(|10\rangle\langle10|\). In the vector state \(|01\rangle\) the absolute change is \(1\). Using only the gap to distinct level numbers would give \(2\|R\|/(\log 2-\|R\|)<0.16\) in (7.5). The omitted joint projection at \(L\) has gap zero. The full spectral projection at \(L\) is invariant in this example.

\roomfor{100pt}
\subsubsection{Two clusters with a common constituent}\label{two-clusters-with-a-common-constituent}

The clusters \(AB\) and \(BC\) both contain \(B\). Subtracting its slope once prevents double counting. The remaining operator measures what this overlap calculation leaves out.

\roomfor{62pt}

\textcolor{accent}{\textbf{Theorem 7.7 (Overlapping clusters and the modular commutator).}} \emph{For any state and pairwise commuting one-block families \(A, B, C\) with \(Q = A \cup B \cup C\) and \(\Delta\) given by (7.3):}

\begin{enumerate}
\tightlist
\item
  \emph{\(\operatorname{Tr}(\Omega \Delta) = H_{AB} + H_{BC} - H_Q - H_B = I(A : B \cup C) - I(A : B) \ge 0\), \(c_Q = c_{AB} + c_{BC} - c_B + \operatorname{Tr}(\Omega \Delta)\), and \(\Delta = R_Q - R_{AB} - R_{BC}\).}
\item
  \emph{\(X(AB \mid BC) = i\operatorname{Tr}(\Omega[\Delta, K_{AB}]) = i\operatorname{Tr}(\Omega[K_{BC}, \Delta])\).}
\item
  \emph{If \(I(A : B \cup C) = I(A : B)\) (zero conditional mutual information past \(B\)), then \(X(AB \mid BC) = 0\) and the flow of \(BC\) preserves the own weights of \(AB\) (and vice versa), without assuming faithfulness; when \(h_Q\) is faithful, \(I(A : B \cup C) = I(A : B)\) holds if and only if \(\Delta = 0\). Conversely, if \(h_Q\) is a minimal projection, \(X(AB \mid BC) = 0\) even when \(\operatorname{Tr}(\Omega \Delta) = I(A : C) > 0\).}
\end{enumerate}

\emph{Proof.} The rate \(X(AB \mid BC) = i\operatorname{Tr}(\Omega[K_{AB}, K_{BC}])\) is the modular commutator \(J(A,B,C)\) of Kim, Shi, Kato and Albert~\textcolor{accent}{\mbox{\cite[Eq. (4)]{bib-48}}}; their generators are \(-K_{AB}\) and \(-K_{BC}\), which leaves the commutator unchanged. Its vanishing when \(I(A : B \cup C) = I(A : B)\) is~\textcolor{accent}{\mbox{\cite[Eq. (14)]{bib-48}}}; the argument below also gives the invariance of the own weights.

Nonnegativity of \(\operatorname{Tr}(\Omega \Delta) = H_{AB} + H_{BC} - H_Q - H_B\) is strong subadditivity of entropy~\textcolor{accent}{\mbox{\cite{bib-12}}}. Writing \(K_{BC} = K_Q - K_{AB} + K_B - \Delta\), both \(\operatorname{Tr}(\Omega[K_{AB}, K_Q]) = \operatorname{tr}_Q(K_{AB}[K_Q, h_Q]) = 0\) and \(\operatorname{Tr}(\Omega[K_{AB}, K_B]) = \operatorname{tr}_{AB}(K_B[h_{AB}, K_{AB}]) = 0\), yielding \(X(AB \mid BC) = i\operatorname{Tr}(\Omega[\Delta, K_{AB}])\). Likewise, expanding \([K_{BC},\Delta]\) leaves \([K_{AB},K_{BC}]\) in expectation because the \(K_Q\) and \(K_B\) terms vanish by the same trace calculation.

\textbf{Overlaps with zero conditional information.} If \(I(A : B \cup C) = I(A : B)\), the Hayden--Jozsa--Petz--Winter structure theorem~\textcolor{accent}{\mbox{\cite[Theorem 6]{bib-17}}} decomposes the factor of \(B\) as \(\bigoplus_j (L_j \otimes R_j)\) with \(h_Q = \bigoplus_j p_j (\rho_j \otimes \sigma_j)\) (\(\rho_j\) on \(A \otimes L_j\), \(\sigma_j\) on \(R_j \otimes C\)). Write \(\rho'_j=\operatorname{Tr}_A\rho_j\) on occupied sectors. There \(h_{BC}\) has block \(p_j(\rho'_j\otimes\sigma_j)\).

Positivity implies \(\operatorname{supp}\rho_j\le I_A\otimes\operatorname{supp}\rho'_j\), since the complementary projection has zero expectation. On this product support the three commuting terms of \(K_{BC}\) are the scalar \(\log p_j\), the supported logarithm of \(\rho'_j\) and that of \(\sigma_j\), with identities on the other factors. The scalar cancels under conjugation, and the last term commutes with \(\rho_j\otimes\sigma_j\).

Consequently conjugating \(h_Q\) by \(e^{itK_{BC}}\) gives the same result as conjugating it by \(e^{itG}\), where \(G\in\mathcal A_B\) has block \((\log_+\rho'_j)\otimes I_{R_j}\) when \(p_j>0\) and zero otherwise. This unitary belongs to \(\mathcal A_{AB}\), so it preserves the spectrum of \(h_{AB}\). The same calculation with \(G\) in the commutator gives \(X(AB\mid BC)=i\operatorname{tr}_{AB}(h_{AB}[K_{AB},G])=0\) by cyclicity, without differentiating a singular logarithm. Interchanging \(A\) and \(C\) proves the reverse assertion.

For faithful \(h_Q\), Ruskai's criterion~\textcolor{accent}{\mbox{\cite[Theorem 1]{bib-16}}} equates \(H_{AB} + H_{BC} = H_Q + H_B\) with \(\log h_Q = \log h_{AB} + \log h_{BC} - \log h_B\), i.e., \(\Delta = 0\). If \(h_Q\) is minimal, work in the pure reduced stage \(Q\). There the Schmidt identity \(K_{AB}\psi=K_C\psi\) gives \(X(AB\mid BC)=i\langle\psi,[K_C,K_{BC}]\psi\rangle=0\), since \(C\) lies in \(BC\) and \(h_{BC}\) commutes with \(K_{BC}\) while \(\operatorname{Tr}(\Omega\Delta) = I(A : C)\). \(\square\)

\roomfor{100pt}
\subsection{7.2 When does the cost stay fixed?}\label{when-does-the-cost-stay-fixed}

Does zero scalar cost change (\(\Delta c_S \equiv 0\)) imply that the local density \(h_S\) is stationary (balanced)? Theorem 7.8 resolves this sharply using the BKM curvature split of Section 5: an internal flow within \(S\) always performs identically zero scalar cost change, yet rotates \(h_S\) whenever \([K_U, h_S] \ne 0\), with strictly positive BKM curvature detecting the exact departure from stationarity.

\roomfor{62pt}

\textcolor{accent}{\textbf{Theorem 7.8 (Rotation at fixed cost).}} \emph{Let \(U\) lie within \(S\) (\(\mathcal{A}_U \subseteq \mathcal{A}_S\)) in any state \(\Omega_0\) whose own density \(h_0 = h_S(\Omega_0)\) is faithful (slope \(K_0 = \log h_0\)), and let \(\Omega_t = v_t^U \Omega_0 (v_t^U)^*\) be the intrinsic flow of \(U\), with initial tangent \(\dot{h} = \left.\frac{d}{dt}\right|_{t=0} h_S(\Omega_t) = i[K_U, h_0]\).}

\emph{(a) (Identically zero scalar cost change.) \(c_S(\Omega_t) = c_S(\Omega_0)\) for every \(t \in \mathbb{R}\), and \(g_{\mathrm{diag}}(\dot{h}) = 0\).}

\emph{(b) (Exact BKM curvature formula.) Both the state displacement and the held-behind cost converge at second order to the same commutator BKM curvature:}

\[
\lim_{t \to 0} \frac{D_S(\Omega_t \Vert \Omega_0)}{t^2} = \lim_{t \to 0} \frac{c_{\mathrm{beh}}(\Omega_t; \Omega_0)}{t^2} = g_{h_0}(\dot{h}, \dot{h}) = \frac{1}{2}\operatorname{tr}_S\big(i[K_U, h_0] \cdot i[K_U, K_0]\big) \ge 0. \tag{7.6}
\]

\emph{(c) (Exact stationarity criterion.) The following are equivalent: (i) \(g_{h_0}(\dot{h}, \dot{h}) = 0\); (ii) \([K_U, h_0] = 0\); (iii) \(h_S(\Omega_t) = h_0\) for every \(t \in \mathbb{R}\) (density stationarity).}

\emph{Proof.} Since \(v_t^U = e^{itK_U} \in U(\mathcal{A}_U) \subseteq U(\mathcal{A}_S)\), Proposition 2.5(d) gives \(h_t := h_S(\Omega_t) = v_t^U h_0 (v_t^U)^*\), so \(c_S(\Omega_t) = c_S(\Omega_0)\) for all \(t\), and \(\dot{h} = i[K_U, h_0]\). For every spectral projection \(\Pi_a\) of \(h_0\), \(\operatorname{tr}_S(\Pi_a i[K_U, h_0]) = i \lambda_a \operatorname{tr}_S(\Pi_a K_U - K_U \Pi_a) = 0\), so \(g_{\mathrm{diag}}(\dot{h}) = 0\), and Theorem 5.2(b) equates both second-order limits to \(g_{h_0}(\dot{h}, \dot{h})\).

Differentiating the identity \(\log(e^{itK_U} h_0 e^{-itK_U}) = e^{itK_U} (\log h_0) e^{-itK_U}\) at \(t = 0\) gives \(D_{h_0}\log(i[K_U, h_0]) = i[K_U, K_0]\), whence \(g_{h_0}(\dot{h}, \dot{h}) = \frac{1}{2}\operatorname{tr}_S(i[K_U, h_0] \cdot i[K_U, K_0])\). By Theorem 5.2(b), \(g_{h_0}(\dot{h}, \dot{h}) = 0 \iff \dot{h} = 0 \iff [K_U, h_0] = 0 \iff e^{itK_U} h_0 e^{-itK_U} = h_0\) for all \(t \in \mathbb{R}\). \(\square\)

\roomfor{62pt}

\textcolor{accent}{\textbf{Example 7.9 (Rotation at constant positive cost).}} On two cells \(S = A \cup B\) (\(\mathcal{A}_S = M_2(\mathbb{C}) \otimes M_2(\mathbb{C})\)), take the faithful density

\[
h_0 = \frac{1}{4}\Big(I \otimes I + \frac{3}{10} \sigma_z \otimes I + \frac{2}{5} \sigma_x \otimes \sigma_x\Big),
\]

purified on an auxiliary four-dimensional receiving side so \(\Omega_0\) is pure. Since \(\sigma_z \otimes I\) and \(\sigma_x \otimes \sigma_x\) anticommute and square to \(I\), \(( \frac{3}{10}\sigma_z \otimes I + \frac{2}{5}\sigma_x \otimes \sigma_x)^2 = \frac{1}{4} I\), so \(h_0\) has eigenvalues \(\frac{3}{8}, \frac{3}{8}, \frac{1}{8}, \frac{1}{8}\), and \(U = A\) has marginal \(h_A = \operatorname{diag}(\frac{13}{20}, \frac{7}{20})\) and slope \(K_A = \frac{1}{2}\log(\frac{13}{7}) \sigma_z + \mathrm{const}\cdot I\).

Both \(S\) and \(U\) have faithful marginals and are flow-active in the chosen purification. Along the flow of \(U\), \(c_S(\Omega_t) = c_S(\Omega_0)\) identically, yet \(\dot{h} = i[K_A \otimes I, h_0] = -\frac{1}{10}\log(\frac{13}{7})\, \sigma_y \otimes \sigma_x \ne 0\), and \(K_0 = \frac{1}{2}(\log 3) (\frac{3}{5}\sigma_z \otimes I + \frac{4}{5}\sigma_x \otimes \sigma_x) + \mathrm{const}\cdot I\) gives \(i[K_A \otimes I, K_0] = -\frac{2}{5}(\log 3)\log(\frac{13}{7})\, \sigma_y \otimes \sigma_x\). By (7.6),

\[
g_{h_0}(\dot{h}, \dot{h}) = \frac{1}{2} \cdot 4 \cdot \frac{1}{10}\cdot \frac{2}{5} (\log 3) \Big(\log\frac{13}{7}\Big)^2 = \frac{2 \log 3}{25}\Big(\log\frac{13}{7}\Big)^2 > 0,
\]

proving that vanishing scalar cost change does not imply local balance.

\roomfor{100pt}
\subsection{7.3 Inward holding and recovery}\label{inward-holding-and-recovery}

How can one constituent be independent of the exterior while the whole composite still shares information with it? For a pure full stage this can be tested by compressing each constituent observable to the support of the composite.

\roomfor{62pt}

\textcolor{accent}{\textbf{Theorem 7.10 (Inward holding and the available capacity).}} \emph{Let \(S\) have a cut into \((S_1, \dots, S_n)\) on a full matrix stage in pure \(\Omega\), with receiving side \(T\) and support projection \(p = \operatorname{supp}(h_S)\). Then \(I(S_i : R_i) + I(S_i : T) = 2 H_i\), and the following four conditions are equivalent:}

\emph{(i) \(S_i\) is held inward: \(I(S_i : T) = 0\);}

\emph{(ii) \(\operatorname{Tr}(\Omega A B) = \operatorname{Tr}(\Omega A)\operatorname{Tr}(\Omega B)\) for all \(A \in \mathcal{A}_{S_i}\) and \(B \in \mathcal{A}_T\);}

\emph{(iii) (Compression criterion.) \(p A p = \operatorname{Tr}(\Omega A) \cdot p\) for all \(A \in \mathcal{A}_{S_i}\);}

\emph{(iv) \(I(S_i : R_i) = 2 H_i\).}

\emph{When (i)--(iv) hold, \(\mathcal{A}(S_i \mid R_i) = p_i \mathcal{A}_{S_i} p_i + \mathbb{C}(1 - p_i)\), \(\operatorname{Tr}(\Omega P A) = \operatorname{Tr}(\Omega P)\operatorname{Tr}(\Omega A)\) for every boundary value \(P \in \mathcal{B}_S\) and \(A \in \mathcal{A}_{S_i}\), and \(S_i\) remains held inward under the flows of \(S\), of \(T\), and of any unitary in \(U(\mathcal{A}_T)\). If two distinct constituents \(S_i, S_j\) are both held inward, then \(H_S \le \log(n_S / (k_i k_j))\); in particular, for \(n = 2\), \(h_S\) is a minimal projection and \(S\) shares nothing with \(T\).}

\emph{Proof.} Because \(\Omega\) is pure, Theorem 6.11(b)(1) equates \(H_S = H_T\) and \(H_{S_i \cup T} = H_{R_i}\), so \(I(S_i : R_i) + I(S_i : T) = (H_i + H_{R_i} - H_S) + (H_i + H_T - H_{R_i}) = 2 H_i\), giving (i) \(\iff\) (iv). (i) \(\iff\) (ii) is the zero-mutual-information factorisation criterion. Writing \(\psi = \sum_j \sqrt{\lambda_j}\, a_j \otimes b_j\) across \((S, T)\) gives \(p = \sum_j \lvert a_j\rangle\langle a_j\rvert \otimes I\) and \(\operatorname{Tr}(\Omega(A \otimes \lvert b_j\rangle\langle b_l\rvert)) = \sqrt{\lambda_j \lambda_l}\langle a_j, A a_l\rangle\), which equals \(\operatorname{Tr}(\Omega A) \lambda_j \delta_{jl}\) for all \(j, l\) iff \(p A p = \operatorname{Tr}(\Omega A) p\), proving (ii) \(\iff\) (iii). Condition (iii) is the Knill--Laflamme compression condition~\textcolor{accent}{\mbox{\cite[Theorem 3.2]{bib-49}}} for loss of constituent \(S_i\). For the coordinate maps \(E_j=\langle j|\otimes I\), the products \(E_j^*E_l=|j\rangle\langle l|\otimes I\) span \(\mathcal A_{S_i}\).

For a boundary projection \(P\in\mathcal B_S\), we have \([P,p]=0\) and \(h_S=ph_Sp\). For \(A\in\mathcal A_{S_i}\), condition (iii) gives

\[
\omega(PA)=\operatorname{tr}_S(h_S P pAp)
=\omega(A)\operatorname{tr}_S(h_S P)=\omega(A)\omega(P).
\]

\textbf{Capacity.} If \(S_i\) and \(S_j\) (\(i \ne j\)) are both held inward with remaining constituents \(R_{ij}\), then \(H_i + H_T = H_{S_i \cup T} = H_{R_i} \le H_j + H_{R_{ij}}\) and symmetrically \(H_j + H_T \le H_i + H_{R_{ij}}\); adding yields \(H_S = H_T \le H_{R_{ij}} \le \log(n_S / (k_i k_j))\). Preservation under flows of \(S, T\) and \(U(\mathcal{A}_T)\) follows because \(p\) and \(\operatorname{Tr}(\Omega A)\) (\(A \in \mathcal{A}_{S_i}\)) are unchanged.

\textbf{The remaining constituents.} For \(\mathcal{A}(S_i \mid R_i)\), writing \(\psi = \sum_j \sqrt{\mu_j}\, e_j \otimes f_j\) across \((S_i, R_i \cup T)\), (ii) forces \(\langle f_j, (I \otimes C) f_l\rangle = \delta_{jl}\operatorname{Tr}(\Omega C)\) for all \(C \in \mathcal{A}_T\). Diagonalise \(h_T=\sum_d t_d |d\rangle\langle d|\) on its support. Expand \(f_j=\sum_d\sqrt{t_d}\,u_{jd}\otimes |d\rangle\) with \(u_{jd}\in R_i\). Testing the displayed identity on the matrix units of \(T\) gives \(\langle u_{jd},u_{le}\rangle=\delta_{jl}\delta_{de}\). The operators \(\sum_d|u_{jd}\rangle\langle u_{ld}|\) on \(R_i\) therefore supply, by slicing, nonzero multiples of every matrix unit on \(p_i\). Every slice is supported on \(p_i\), and adjoining \(1\) yields the stated attention algebra. \(\square\)

\textbf{Why purity matters.} Take \(\Omega=I_8/8\) on three cells, with the first two forming \(S\) and the third forming \(T\). Then \(I(S_1:T)=0\) and \(p=I\). A minimal projection \(A\) of the first cell has \(pAp=A\ne I/2\). Thus independence alone does not give the compression identity for a mixed state.

\roomfor{62pt}

\textcolor{accent}{\textbf{Theorem 7.11 (Shared information and repeated registration).}} \emph{In any state, for pairwise commuting one-block families \(A, B, C\), \(I(A : B) + I(A : C) \le 2 H_A\). Hence among mutually commuting one-block families outside \(A\), at most one can share strictly more than \(H_A\) with \(A\).}

\emph{How many families can register the same boundary reading? There is no finite upper bound. On \(n \ge 3\) cells in \(\sqrt{p}\,\lvert 0\dots 0\rangle + \sqrt{1-p}\,\lvert 1\dots 1\rangle\) (\(0 < p < 1\), \(p \ne \frac{1}{2}\)), every cell is flow-active, sharing \(H_{\mathrm{bin}}(p)\) and registering \(J = H_{\mathrm{bin}}(p)\) with every other cell.}

\emph{Proof.} \(I(A : B) + I(A : C) - 2 H_A = H_B + H_C - H_{AB} - H_{AC} \le 0\) by strong subadditivity~\textcolor{accent}{\mbox{\cite{bib-12}}} (applied via purification of \(\Omega_{ABC}\)); for the \(n\)-cell example, every two-cell density is \(pP_{00}+(1-p)P_{11}\), giving \(I=J=H_{\mathrm{bin}}(p)\). Mutual commutation of candidate partners matters. If \(AB\) is in the maximally correlated two-cell state \(\lvert\Phi^+\rangle\langle\Phi^+\rvert\) and \(D\) is an independent cell, the distinct partners \(B\) and \(BD\) each have mutual information \(2\log 2\) with \(A\). \(\square\)

Now give a second factor a fixed pure input and couple the two factors by a unitary. If the second factor learns nothing about the input, what remains observable on the first? The next result treats both recovery of the entire input and recovery of a single observable.

\roomfor{62pt}

\textcolor{accent}{\textbf{Theorem 7.12 (Bypass and recovery of observables).}} \emph{Let \(X\) and \(Z\) be commuting one-block families of sizes \(n \ge 2\) and \(m\), \(R = \lvert\phi\rangle\langle\phi\rvert \in \mathcal{A}_Z\) a minimal projection, and \(W \in U(\mathcal{A}_{X \cup Z})\). Set \(V x = W(x \otimes \phi)\) for \(x \in \mathbb{C}^n\), and for each minimal projection \(P \in \mathcal{A}_X\) let \(\Omega'_P = W \Omega_P W^*\) where \(\Omega_P\) has marginals \(P\) on \(X\) and \(R\) on \(Z\).}

\begin{enumerate}
\tightlist
\item
  \emph{(Bypass duality.) The own density \(h_Z(\Omega'_P)\) is independent of \(P\) if and only if there exists a unitary \(u \in U(\mathcal{A}_X)\) such that \(h_X(\Omega'_P) = u P u^*\) for every minimal projection \(P \in \mathcal{A}_X\) (and then \(h_Z(\Omega'_P)\) is a minimal projection and \(X, Z\) share nothing in \(\Omega'_P\)). The weaker condition that \(h_X(\Omega'_P)\) merely be sharp for every \(P\) does not suffice. When the two factors have equal dimension (\(m=n\)), the swap \(W(x\otimes y)=y\otimes x\) leaves the retained output sharp but sends the input to the receiver.}
\item
  \emph{(Strong intertwining recovery.) Define the noise span \(\mathcal{N} = \{s_B \in \mathcal{A}_X : \langle y, s_B x\rangle = \langle V y, (I \otimes B) V x\rangle,\; B \in \mathcal{A}_Z\}\) and its commutant \(\mathcal{C} = \mathcal{N}' \cap \mathcal{A}_X\). For every \(A \in \mathcal{C}\) there exists \(\pi(A) \in \mathcal{A}_X\) satisfying \(\pi(A) V x = V A x\) for all \(x\) (giving \(\operatorname{Tr}(\Omega'_P \pi(A)) = \operatorname{Tr}(\Omega_P A)\) and \(\pi(A)\pi(A') V = \pi(AA') V\)); conversely, if self-adjoint \(A, \Pi \in \mathcal{A}_X\) satisfy \(\Pi V x = V A x\) for all \(x\), then \(A \in \mathcal{C}\).}
\end{enumerate}

\emph{Proof.} \textbf{Bypass (1).} The relation between a constant complementary output and exact recovery is the zero-error case of the information--disturbance tradeoff~\textcolor{accent}{\mbox{\cite[Theorem 3]{bib-51}}}. Here the input and retained output have the same dimension. The following argument shows that the retained action is unitary and the complementary state is pure.

Expand \(V x = \sum_a E_a x \otimes z_a\) in an orthonormal basis \(\{z_a\}\) of \(\mathbb{C}^m\) (\(\sum_a E_a^* E_a = I_n\)). If \(h_Z(\Omega'_P) = \sigma = \sum_i s_i \lvert z_i\rangle\langle z_i\rvert\) (\(s_i\ge0\), choosing the eigenbasis of \(\sigma\)) is independent of \(P = \lvert x\rangle\langle x\rvert\), polarisation of \(\langle V x, (I \otimes \lvert z_j\rangle\langle z_i\rvert) V x\rangle = \delta_{ij} s_i \|x\|^2\) gives \(E_j^* E_i = \delta_{ij} s_i I_n\). If \(s_i=0\) then \(E_i^*E_i=0\), so discard \(E_i=0\).

For the remaining indices \(\{E_i / \sqrt{s_i}\}\) are isometries on \(\mathbb{C}^n\) with mutually orthogonal ranges, forcing a single positive index (relabel it so that \(s_1=1\)) and unitary \(u = E_1\), so \(V x = u x \otimes z_1\).

Conversely, if \(h_X(\Omega'_P) = u P u^*\) for all \(P\), then \(V x = u x \otimes z(x)\) for unit vectors \(z(x)\); linearity \(V(x + y) = V x + V y\) for independent \(x, y\) forces \(z(x)\) to be constant up to phase, making \(h_Z(\Omega'_P) = \lvert z_1\rangle\langle z_1\rvert\) independent of \(P\).

\textbf{Recovery (2).} In the same basis, \(\mathcal{N} = \operatorname{span}\{E_b^* E_a\}\). The commutant condition is the full-input case of the algebra correction criterion of Bény, Kempf and Kribs~\textcolor{accent}{\mbox{\cite[Theorem 2]{bib-50}}}. We construct the intertwining operators explicitly. If \(A \in \mathcal{C}\), define \(\pi(A)(\sum_a E_a x_a) = \sum_a E_a A x_a\) and \(\pi(A) = 0\) on the orthogonal complement. Because the block matrix \(M = [E_b^* E_a]_{b,a} \ge 0\) commutes with \(I \otimes A^* A\), \(\|\sum_a E_a A x_a\|^2 = \langle x, M (I \otimes A^* A) x\rangle \le \|A\|^2 \langle x, M x\rangle = \|A\|^2 \|\sum_a E_a x_a\|^2\), so \(\pi(A)\) is well-defined and satisfies \(\pi(A) E_a = E_a A\), hence \(\pi(A) V = V A\) and \(\pi(A)\pi(A') V = \pi(AA') V\).

Conversely, if self-adjoint \(A, \Pi\) satisfy \(\Pi E_a = E_a A\) for all \(a\), then \(E_b^* \Pi E_a = E_b^* E_a A\) and (taking adjoints of \(\Pi E_b = E_b A\)) \(E_b^* \Pi = A E_b^*\), whence \(A E_b^* E_a = E_b^* E_a A\), proving \(A \in \mathcal{C}\). \(\square\)

\roomfor{100pt}
\subsection{7.4 Exchange, exclusion and matching}\label{exchange-exclusion-and-matching}

Two equal factors admit many matchings of their minimal tests. Fix a matching before comparing outcomes. The sign of the exchange is then fixed by how it acts on equal pairs. We start with the probability of a coincidence, then ask how many factors can exclude one another at once.

\roomfor{62pt}

\textcolor{accent}{\textbf{Theorem 7.13 (Coincidence and the sharp information bound).}} \emph{Let \(S_1, S_2\) be commuting one-block constituents of equal size \(k \ge 2\) on a full matrix stage in any state \(\Omega\).}

\emph{For any exchange \(g\) of \((S_1, S_2)\) there is a unitary \(v\) implementing \(g(A \otimes I)g = I \otimes v A v^*\). The exchanges sharing these counterparts are \(\pm g\), exactly one of which is normalised (\(g \cdot P P' = P P'\) for all minimal \(P \in \mathcal{A}_{S_1}\)), having rooms \(\frac{k(k+1)}{2}\) (\(+1\)) and \(\frac{k(k-1)}{2}\) (\(-1\)) inside \(\mathcal{A}_{S_1 \cup S_2}\).}

\emph{For normalised \(g\) with \(s = \operatorname{Tr}(\Omega g)\) and coincidence \(\chi(P, Q) = \operatorname{Tr}(\Omega P Q')\) (\(Q' = gQg\)), let \(P,Q\) project onto a common Haar unitary applied to \(e_1\) and \(\sqrt{\tau}\,e_1+\sqrt{1-\tau}\,e_2\), respectively. This gives an invariant law at each fixed overlap \(\operatorname{tr}_1(PQ)=\tau\in[0,1]\), including the endpoints. Its mean is}

\[
\mathbb{E}_{\operatorname{tr}_1(PQ) = \tau}[\chi(P, Q)] = \frac{(1+\tau)(1+s)}{2k(k+1)} + \frac{(1-\tau)(1-s)}{2k(k-1)}. \tag{7.7}
\]

\emph{In particular, \(\chi(P, P) = 0\) for every minimal projection \(P \in \mathcal{A}_{S_1}\) if and only if \(s = -1\) (held apart). In that case \(\chi(P, Q) \le (1 - \tau)\operatorname{Tr}(\Omega P)\), \(h_2 = g h_1 g\) and}

\[
I(S_1 : S_2) \ge \log\frac{2}{1-\operatorname{tr}_1 h_1^2} \ge \log\frac{2k}{k-1}.
\]

\emph{The first information inequality is the antisymmetric two-particle bound of Carlen, Lieb and Reuvers~\textcolor{accent}{\mbox{\cite[Eq. (2.3)]{bib-52}}} in the common swap frame. Write \(\rho\) for the pair density in this frame, \(h\) for its common marginal, \(p=\operatorname{supp}h\), \(r=\operatorname{rank}p\) and \(P_-=(I-g)/2\). Equality in the first bound holds exactly for}

\[
h=p/r,\qquad \rho=\frac{P_-(p\otimes p)}{\binom r2},\qquad r\ge2.
\]

\emph{Equality in the dimension bound holds exactly for the full-support case \(r=k\) of this formula.}

\emph{Proof.} \textbf{Normalisation.} Every \(^*\)-automorphism of \(M_k(\mathbb{C})\) is inner (\(A \mapsto v A v^*\)), so \(g(A \otimes B)g = wBw^* \otimes vAv^*\); comparing \(g \sigma\) (where \(\sigma\) is the plain tensor swap) with \(w \otimes v\) gives \(g = c(w \otimes v)\sigma\), and \(g^2 = 1\) yields \(g = \pm (v^* \otimes v)\sigma\), with \(g_+ = (v^* \otimes v)\sigma\) uniquely satisfying \(g_+(a \otimes va) = a \otimes va\). Conjugating the second factor by \(v^*\) maps \(g_+\) to \(\sigma\), whose \(\pm 1\) eigenspaces are the symmetric and antisymmetric tensors of dimensions \(k(k\pm 1)/2\).

\textbf{Averaging a pair of tests.} In these product coordinates, the Haar average in (7.7) \(X_\tau = \mathbb{E}[P Q']\) commutes with every \(u \otimes u\), hence equals \(c_+ P_+ + c_- P_-\) (\(P_\pm = \frac{1}{2}(1 \pm g)\)); evaluating \(\operatorname{tr}(X_\tau) = 1\) and \(\operatorname{tr}(g X_\tau) = \tau\) gives \(c_\pm = (1 \pm \tau)/(k(k \pm 1))\) and (7.7). Setting \(\tau = 1\) shows \(\chi(P, P) \equiv 0 \iff s = -1\) (since \(\chi \ge 0\) is continuous).

\textbf{Exclusion.} When \(s=-1\), positivity gives \((1+g)\Omega=0\). Use the common swap frame and write \(P=|a\rangle\langle a|\), \(Q=|b\rangle\langle b|\), where \(b=\alpha a+\beta c\), \(c\perp a\) is a unit vector and \(|\alpha|^2=\tau\). For every unit vector \(\xi\) in the support of \(\Omega\), antisymmetry gives \(PP'\xi=0\). Hence

\[
\langle\xi,PQ'\xi\rangle
=|\beta|^2\big\|(\langle a|\otimes\langle c|\otimes I)\xi\big\|^2
\le(1-\tau)\langle\xi,P\xi\rangle.
\]

Averaging over a spectral decomposition of \(\Omega\) proves the estimate for arbitrary mixed states.

\textbf{Information.} Exchange invariance \(g\Omega g=\Omega\) gives \(h_2=g h_1 g\). In the common swap frame write \(\sigma=h\otimes h\) and \(P_-=(I-g)/2\). The probability of \(P_-\) is one under \(\rho\). Under \(\sigma\) it is

\[
q_-=\operatorname{Tr}(P_-\sigma)=\frac{1-\operatorname{Tr}(h^2)}2,
\]

by \(\operatorname{Tr}(g(A\otimes B))=\operatorname{Tr}(AB)\). Support containment \(\operatorname{supp}\rho\le\operatorname{supp}\sigma\) gives \(q_->0\), so \(r\ge2\). Data processing for the binary test gives the bound of~\textcolor{accent}{\mbox{\cite{bib-52}}},

\[
I(S_1:S_2)=D(\rho\Vert\sigma)\ge-\log q_-\ge\log\frac{2k}{k-1},
\]

where the last step uses \(\operatorname{Tr}(h^2)\ge1/k\).

\textbf{When is the bound sharp?} The product \(\sigma\) commutes with \(P_-\). On the antisymmetric part of its support, the logarithm of \(\tau_-=P_-\sigma P_-/q_-\) is \(\log\sigma-(\log q_-)I\). This subspace contains the support of \(\rho\), so

\[
I(S_1:S_2)=-\log q_-+D(\rho\Vert\tau_-).
\]

Equality in the first bound means \(\rho=\tau_-\). Since \(\operatorname{Tr}_2(g(h\otimes h))=h^2\), taking the second partial trace gives

\[
h=\frac{h-h^2}{1-\operatorname{Tr}(h^2)},\qquad
h^2=\operatorname{Tr}(h^2)h.
\]

Every positive eigenvalue of \(h\) is therefore \(1/r\), which gives the stated pair density. Conversely, that density has marginal \(p/r\) and equals \(\tau_-\). The second bound requires \(\operatorname{Tr}(h^2)=1/k\), hence full rank in this family. \(\square\)

This identifies the pair, as in the partial-trace argument following (5.6) in~\textcolor{accent}{\mbox{\cite{bib-52}}}. Such a pair is the two-particle reduction of a Slater determinant on \(r\) occupied modes. Equality alone cannot certify purity of a given parent. For example, at \(k=3\) the two-particle state \(P_-/3\) itself has rank three, marginal \(I/3\) and mutual information \(\log3\). It attains both bounds. We use (2.3) of~\textcolor{accent}{\mbox{\cite{bib-52}}} for the inequality alone.

\roomfor{100pt}
\subsubsection{Several factors}\label{several-factors}

With three or more factors, a test transported along two different routes must have the same counterpart. Coherence imposes that requirement. It lets us use one system of coordinates for all the exchanges.

\roomfor{62pt}

\textcolor{accent}{\textbf{Theorem 7.14 (Occupation bounds and the complete fold).}} \emph{On a full matrix stage in any state let \(S\) have a cut into \(N\ge2\) constituents \(S_1, \dots, S_N\) of size \(k\ge2\), with coherent normalised exchanges \(g_{ij} = g_{ji}\) (\(g_{ij} g_{jl} g_{ij} = g_{il}\) for distinct \(i, j, l\)). Suppose that \(\operatorname{Tr}(\Omega g_{ij})=-1\) for all \(i\ne j\). Then the following conclusions hold.}

\begin{enumerate}
\tightlist
\item
  \emph{Every own weight of every constituent is at most \(1/N\); hence \(N \le k\), \(H_i \ge \log N\), \(c_i \le \log(k/N)\), and \(H_S \le \log\binom{k}{N}\) (so \(c_S \ge N\log k - \log\binom{k}{N}\)).}
\item
  \emph{At saturation \(N=k\) (the \textbf{complete fold}), every constituent reads as its own blank, \(h_S\) is a minimal projection, \(S\) shares nothing outside, and \(c_S=M=k\log k\). In a pure full-stage state every constituent is then held inward.}
\end{enumerate}

\emph{Proof.} Fix coordinates on the first factor and set \(v_1=I\). For \(j>1\) let \(v_j\) implement the counterpart map of \(g_{1j}\) from the first to the \(j\)th factor as in Theorem 7.13. In the coordinates obtained by conjugating factor \(j\) by \(v_j^*\), each \(g_{1j}\) becomes the ordinary swap. For \(i,j>1\) distinct, coherence gives \(g_{ij}=g_{1i}g_{1j}g_{1i}\), the corresponding swap in this same frame.

For a minimal projection \(P\) in the first factor take \(P^{(1)}=P\) and \(P^{(j)}=g_{1j}Pg_{1j}\) for \(j>1\). Thus \(g_{ij} P^{(i)} g_{ij} = P^{(j)}\), so \(P^{(i)} P^{(j)} \Omega = 0\) (\(i \ne j\)). Setting \(Q = \sum_{i=1}^N P^{(i)}\) gives \(\operatorname{Tr}(\Omega Q^2) = \operatorname{Tr}(\Omega Q)\); Cauchy--Schwarz gives \(\operatorname{Tr}(\Omega Q) \le 1\), and invariance under \(g_{1j}\) gives \(N \operatorname{Tr}(\Omega P) \le 1\), proving all own weights \(\le 1/N\) and hence \(N \le k\), \(H_i \ge \log N\).

\textbf{Dimension of the occupied space.} In the common frame every swap acts by \(-1\) on the support, restricting \(\operatorname{supp}(h_S)\) to the antisymmetric subspace \(\Lambda^N(\mathbb{C}^k)\) of dimension \(\binom{k}{N}\). The resulting one-body occupation bound is the finite antisymmetric bound~\textcolor{accent}{\mbox{\cite{bib-53}}}, and \(H_S \le \log\binom{k}{N}\). For \(N = k\), \(\binom{k}{k} = 1\), forcing \(h_S\) minimal and \(h_i=\beta_i\). The one-dimensional support on \(S\) forces a product with the outside, even for a mixed exterior. Thus \(H_S=0\) and \(c_S=M=k\log k\). In a pure full-stage state Theorem 7.10 also gives inward holding. \(\square\)

\roomfor{62pt}

\textcolor{accent}{\textbf{Theorem 7.15 (When invariance forces a complete fold).}} \emph{Let \(S\) have a cut into \(N\) constituents of equal size \(k\) with coherent normalised exchanges as in Theorem 7.14. Assume no sign condition. For a pure full-stage state and \(2\le N\le k\), every unitary \(W\in U(\mathcal A_S)\) commuting with all \(g_{ij}\) fixes \(\Omega\) by conjugation if and only if \(N=k\) and \(\operatorname{Tr}(\Omega g_{ij})=-1\) for all \(i\ne j\).}

\emph{Proof.} At \(N = k\) with \(\operatorname{Tr}(\Omega g_{ij})=-1\) for all distinct indices, \(\Lambda^k(\mathbb{C}^k)\) is one-dimensional and preserved by every \(W\) commuting with all \(g_{ij}\).

\textbf{The converse.} Each collective unitary \(u^{\otimes N}\) commutes with every swap. Invariance of a pure state makes its vector transform by a continuous character, so each occupied Schmidt vector \(\xi_i\) on \(S\) satisfies \(u^{\otimes N}\xi_i=(\det u)^m\xi_i\) for the same integer \(m\). Indeed, a character on the diagonal torus has integer exponents, permutation conjugation makes them equal, and every unitary is diagonalisable. Thus evaluating at \(u = e^{i\theta} I_k\) forces \(N = mk\), so \(2\le N\le k\) forces \(m=1\) and \(N=k\). Testing on diagonal unitaries shows that every nonzero coordinate of \(\xi_i\) uses each basis label exactly once. Permutation matrices then make those coordinates alternate in sign. Hence \(\xi_i\in\Lambda^k(\mathbb C^k)\) and every exchange has expectation \(-1\). \(\square\)

\roomfor{100pt}
\subsubsection{What depends on the matching?}\label{what-depends-on-the-matching}

Three questions remain. Can a common preparation copy two distinct inputs? Can a change of counterparts put a given pure pair in the negative sector? If a pair is already in that sector, can conditioning take it out?

\roomfor{62pt}

\textcolor{accent}{\textbf{Theorem 7.16 (Copying two pure inputs).}} \emph{For two commuting one-block factors \(S_1,S_2\) of the same size \(k\ge2\) on a full matrix stage, fix a normalised exchange \(g\), minimal projections \(P_a,P_b\) on \(S_1\), a common minimal projection \(R\) on \(S_2\), and a common pure state \(E\) on the remaining factor (which may be one-dimensional). Suppose one unitary \(W\in U(\mathcal M)\) sends each input state \(P_x\otimes R\otimes E\) to a state with marginals \(P_x\) and \(P_x'=gP_xg\) on the two constituents, \(x\in\{a,b\}\). Then \(\operatorname{tr}_1(P_a P_b) \in \{0, 1\}\).}

\emph{Proof.} We use the inner-product argument of Wootters and Zurek~\textcolor{accent}{\mbox{\cite{bib-54}}}. Writing \(W(a \otimes r \otimes e) = a \otimes a' \otimes e_a\) and \(W(b \otimes r \otimes e) = b \otimes b' \otimes e_b\), unitarity yields \(\lvert\langle a, b\rangle\rvert = \lvert\langle a, b\rangle\rvert^2 \lvert\langle e_a, e_b\rangle\rvert \le \lvert\langle a, b\rangle\rvert^2\), forcing \(\operatorname{tr}_1(P_a P_b) = \lvert\langle a, b\rangle\rvert^2 \in \{0, 1\}\). \(\square\)

\roomfor{62pt}

\textcolor{accent}{\textbf{Theorem 7.17 (Parity of the marginal spectrum).}} \emph{Let \(S_1,S_2\) be commuting one-block factors of size \(k\ge2\) on a full matrix stage. Suppose \(\Omega\) is pure and \(S_1 \cup S_2\) shares nothing outside it, and fix a reference normalised exchange \(g_0\). Then there exists a unitary \(u \in U(\mathcal{A}_{S_2})\) such that \((u g_0 u^*) \Omega = +\Omega\) always, whereas there exists \(u \in U(\mathcal{A}_{S_2})\) such that \((u g_0 u^*) \Omega = -\Omega\) if and only if every nonzero own weight of \(S_1\) has \textbf{even multiplicity}.}

\emph{Proof.} In the product basis of \(g_0\), \(\psi = \sum_{a,b} M_{ab}\, x_a \otimes x'_b\) where \(h_1=MM^*\) has eigenvalues \(\lambda_j\), \(M\) has singular values \(\sqrt{\lambda_j}\), and \(u g_0 u^* \psi = \pm \psi \iff B^{\mathsf T} = \pm B\) for \(B = M \overline{u}\). Using the singular value decomposition \(M = U D V^*\), setting \(\overline{u} = V U^{\mathsf T}\) makes \(B = U D U^{\mathsf T}\) symmetric (\(+1\)).

For \(B^{\mathsf T} = -B\), a skew-symmetric matrix has its nonzero singular values in equal pairs (since \(B^* B = -\overline{B} B\) commutes with the antiunitary map \(J v = \overline{B} \overline{v} / \sigma\) satisfying \(J^2 = -1\) on each nonzero eigenspace); conversely, pair equal positive singular values and let \(J\) act on each pair by \(\begin{pmatrix}0&1\\-1&0\end{pmatrix}\) and as the identity on the kernel of \(D\). Taking \(\overline u=VJU^{\mathsf T}\) gives \(B=UDJU^{\mathsf T}\) with \(B^{\mathsf T}=-B\). This pairing is the skew-symmetric case of Youla's normal form~\textcolor{accent}{\mbox{\cite[Corollary 2]{bib-55}}}. \(\square\)

\roomfor{62pt}

\textcolor{accent}{\textbf{Theorem 7.18 (Exclusion along a conditional history).}} \emph{On a full matrix stage let \(S_1,S_2\) be commuting one-block factors of size \(k\ge2\). If \(T = S_1 \cup S_2\) is the receiving side of \(C\) in pure \(\Omega\), \(g\) is a normalised exchange of its two constituents, and \(g \Omega = -\Omega\), then \(g p_T = -p_T\), and for every conditioning operator \(B \in (\mathcal{A}_C)_+\) with \(\operatorname{Tr}(\Omega B) > 0\), every \(t \in \mathbb{R}\), and all minimal projections \(P, Q \in \mathcal{A}_{S_1}\), \(\omega_{B_t}(P P') = 0\) and \(\omega_{B_t}(P Q') = \omega_{B_t}(Q P')\).}

\emph{Proof.} Since \(g \Omega = -\Omega\), \(\operatorname{tr}_T(h_T(1+g)) = 0\), so \(g p_T = -p_T\). Because \(\operatorname{supp}(\omega_{B_t}) \le p_T\), \(\omega_{B_t}(A) = \omega_{B_t}(p_T A p_T) = \omega_{B_t}(g A g)\), yielding \(\omega_{B_t}(P Q') = \omega_{B_t}(g P Q' g) = \omega_{B_t}(Q P')\), while normalisation gives \((1 - g) P P' = 0\), whence \(p_T P P' p_T = 0\) and \(\omega_{B_t}(P P') = 0\). \(\square\)

\roomfor{146pt}
\section{8. Limits of selection by symmetry}\label{limits-of-selection-by-symmetry}

Suppose we are handed the state but no preferred family of tests. Can we choose a generator that moves the state, or a way of dividing it into parts, without breaking any symmetry of the data?

The following statements concern deterministic choices equivariant under all ambient unitaries. They identify which generators can move the global state, classify invariant subalgebras of a pure state, and rule out an equivariant tensor cut of a specified one-block family.

\roomfor{100pt}
\subsection{8.1 Generators and invariant families}\label{generators-and-invariant-families}

\roomfor{62pt}

\textcolor{accent}{\textbf{Theorem 8.1 (State-fixing covariant generators, invariant families, and weighted means).}} \emph{Let \(\mathcal{M} = M_d(\mathbb{C})\) with \(d \ge 2\).}

\emph{(a) (A covariant generator fixes its input state.) Let \(L\) assign to every state \(\rho\) on \(M_d(\mathbb{C})\) a self-adjoint matrix \(L(\rho) \in M_d(\mathbb{C})\) satisfying unitary covariance \(L(w \rho w^*) = w L(\rho) w^*\) for all \(w \in U(d)\). Then \(L(\rho) \in \operatorname{alg}(\rho)\) and \(i[L(\rho), \rho] = 0\) for every \(\rho\). For pure \(\Omega = \lvert\psi\rangle\langle\psi\rvert\), \(L(\Omega) = a\Omega + b(1 - \Omega)\) for real scalars \(a, b\).}

\emph{(b) (Classification of symmetry-invariant families.) Let \(\Omega = \lvert\psi\rangle\langle\psi\rvert\) be pure. The unital \(^*\)-subalgebras \(\mathcal{A} \subseteq M_d(\mathbb{C})\) mapped onto themselves by every symmetry unitary \(w \in U(d)\) satisfying \(w \Omega w^* = \Omega\) are precisely the following algebras: (1) \(\mathbb{C} \cdot 1\); (2) \(\operatorname{span}\{1, \Omega\}\); (3) \(\{\Omega\}'\) (all matrices commuting with \(\Omega\)); and (4) \(M_d(\mathbb{C})\) (with (2) and (3) coinciding for \(d = 2\)). None of these families is flow-active in \(\Omega\).}

\emph{(c) (Haar-averaged slopes vanish dynamically.) Let \(\Omega = \lvert\psi\rangle\langle\psi\rvert\) be pure, \(S\) any family, \(K(u)\) the cost slope in \(\Omega\) of the rotated family \(u S u^*\) (\(u \in U(d)\)), and \(a(u)\) any bounded measurable real function depending solely on the own weights of \(u S u^*\) in \(\Omega\). Then \(u \mapsto a(u) K(u)\) is Haar-integrable on \(U(d)\), and its Haar mean}

\[
\overline{K}_a = \int_{U(d)} a(u) K(u)\, du \tag{8.1}
\]

\emph{has the form \(\alpha \Omega + \beta (1 - \Omega)\) (\(\alpha, \beta \in \mathbb{R}\)), so \(i[\overline{K}_a, \Omega] = 0\), and for every family \(R\), \(\int_{U(d)} a(u) \, i\operatorname{Tr}(\Omega[K_R, K(u)])\, du = 0\).}

\emph{Proof.} (a) If \(w \in U(d)\) commutes with \(\rho\), then \(w L(\rho) w^* = L(w \rho w^*) = L(\rho)\). Because the commutant \(\{\rho\}'\) is a finite-dimensional \(^*\)-algebra and hence spanned by its unitaries, \(L(\rho)\) lies in \((\{\rho\}')' = \operatorname{alg}(\rho)\) by Theorem 2.2(b). Thus \([L(\rho), \rho] = 0\). For rank-one \(\Omega\), \(\operatorname{alg}(\Omega) = \operatorname{span}\{\Omega, 1 - \Omega\}\).

(b) Write \(P = \Omega\) and \(Q = 1 - P\); the stabiliser of \(\Omega\) consists of unitaries \(e^{i\theta} P + u\) where \(\theta \in \mathbb{R}\) and \(u \in U(\operatorname{ran}(Q))\). Let \(\mathcal{A}\) be stabiliser-invariant. If some \(A \in \mathcal{A}\) has \(P A Q \ne 0\), averaging \(e^{-i\theta} (e^{i\theta} P + Q) A (e^{-i\theta} P + Q)\) over \(\theta \in [0, 2\pi]\) yields \(P A Q = \lvert\psi\rangle\langle x\rvert \in \mathcal{A}\) for some nonzero \(x \in \operatorname{ran}(Q)\). Conjugating by \(P + u\) (\(u \in U(\operatorname{ran}(Q))\)) and taking spans produces all \(\lvert\psi\rangle\langle y\rvert\) (\(y \in \operatorname{ran}(Q)\)); adjoints and products then generate all of \(M_d(\mathbb{C})\).

\textbf{The diagonal case.} Otherwise every \(A \in \mathcal{A}\) is block-diagonal \(P A P + Q A Q\), and \(\mathcal{B} = Q \mathcal{A} Q\) is a unital \(^*\)-subalgebra of \(M(\operatorname{ran}(Q))\) invariant under all \(u \in U(\operatorname{ran}(Q))\).

If \(\mathcal{B}\) contains a nonscalar matrix, its real or imaginary part gives a nonscalar Hermitian element. Diagonalise it and subtract its conjugate by a permutation exchanging two unequal eigenvalues. After rescaling, \(\mathcal{B}\) contains \(E_{ii}-E_{jj}\). Permutations give every diagonal difference. Conjugation by two-dimensional real rotations and diagonal phase matrices then gives \(E_{ij}+E_{ji}\) and \(i(E_{ij}-E_{ji})\). These matrices and the identity span \(M(\operatorname{ran}(Q))\). Thus \(\mathcal{B}\) is either \(\mathbb{C}Q\) or the entire matrix algebra on \(\operatorname{ran}(Q)\).

In the first case \(\mathcal{A}\) is \(\mathbb{C}\cdot 1\) or \(\operatorname{span}\{1, P\}\). In the second case (\(d \ge 3\)), pick orthogonal unit vectors \(x, y \in \operatorname{ran}(Q)\) so \(A = \alpha P + \lvert x\rangle\langle y\rvert \in \mathcal{A}\). Then \(A^2 = \alpha^2 P \in \mathcal{A}\): if \(\alpha \ne 0\), then \(P \in \mathcal{A}\) and \(Q \mathcal{A} Q \subseteq \mathcal{A}\); if \(\alpha = 0\), then conjugating \(\lvert x\rangle\langle y\rvert \in \mathcal{A}\) by all \(P+u\) gives the off-diagonal matrix units in any fixed basis of \(\operatorname{ran}(Q)\). Their products generate \(M(\operatorname{ran}(Q))\), giving \(Q \in \mathcal{A}\) and \(P = 1 - Q \in \mathcal{A}\). In either case \(\mathcal{A} = \{P\}'\).

For all four algebras, \(h_S\) has a single nonzero eigenvalue (respectively \(1\), \(1\), \(1\), \(1\)), so none is flow-active by Theorem 6.7(a).

(c) By Proposition 2.5(d), \(K(u) = u K'_S(u^* \Omega u) u^*\) where \(\phi = u^* \psi\) is Haar-uniform on the unit sphere \(S^{2d-1} \subset \mathbb{C}^d\). For each block \(c\) of \(\mathcal{A}_S\) in (2.1), write \(z_c \phi = \sqrt{p_c}\,\hat{\phi}_c\) where \(p_c = \|z_c \phi\|^2\) and \(\hat{\phi}_c\) is a Haar-uniform unit vector in \(\mathbb{C}^{k_c} \otimes \mathbb{C}^{m_c}\) independent of \((p_c)\). The nonzero own weights of \(S\) in \(\lvert\phi\rangle\langle\phi\rvert\) are \(\lambda_{c,i} = p_c s_{c,i}\), where \(\{s_{c,i}\}\) are the squared Schmidt coefficients of \(\hat{\phi}_c\).

\textbf{Integrability.} The block masses have Dirichlet parameters \(k_c m_c\), as follows by normalising a vector of independent complex Gaussian coordinates and summing squared moduli in each block. With at least two blocks, their joint density on the simplex is a bounded polynomial. With one block its mass is identically one.

For each block put \(N=\min(k_c,m_c)\) and \(K=\max(k_c,m_c)\). For \(N\ge2\) the unordered positive squared Schmidt coefficients have density proportional to \(\prod_i s_i^{K-N}\prod_{i<j}(s_i-s_j)^2\) on the simplex~\textcolor{accent}{\mbox{\cite[Eq. (3.6)]{bib-56}}}. For \(N=1\) the single coefficient is one. The nonconstant coordinates in these laws have bounded marginal densities, so their absolute logarithms have finite means by \(\int_0^1 |\log x|\,dx=1\). The constant coordinates contribute zero.

Since \(|\log(p_cs_{c,i})|=|\log p_c|+|\log s_{c,i}|\) almost surely and there are finitely many coordinates, \(\int_{U(d)}\|K(u)\|\,du<\infty\). Because \(a(u)\) is bounded, the Bochner integral (8.1) exists.

\textbf{Invariance of the mean.} For any symmetry unitary \(w\) with \(w \Omega w^* = \Omega\), Proposition 2.5(d) gives \(K(wu) = w K(u) w^*\) and identical own weights for \(wu S u^* w^*\) and \(u S u^*\) (so \(a(wu) = a(u)\)). Left-invariance of Haar measure therefore yields \(w \overline{K}_a w^* = \overline{K}_a\) for all stabiliser unitaries \(w\), whence \(\overline{K}_a = \alpha \Omega + \beta (1 - \Omega)\) by the argument of (a). Finally, \(\operatorname{Tr}(\Omega[K_R, \overline{K}_a]) = \operatorname{Tr}([\overline{K}_a, \Omega] K_R) = 0\). \(\square\)

\roomfor{100pt}
\subsection{8.2 Can symmetry select a tensor cut?}\label{can-symmetry-select-a-tensor-cut}

Even after a one-block family \(\mathcal{A}_S\) of composite size \(n = k_1 k_2\) is fixed alongside pure relations \(\Omega\), symmetry still prevents any canonical selection of a tensor cut \((S_1, S_2)\) of \(\mathcal{A}_S\). (That a tensor factorisation is fixed by designated accessible operators, and not by the state, is the standpoint of \mbox{\cite{bib-57,bib-58}}.)

\roomfor{62pt}

\textcolor{accent}{\textbf{Theorem 8.2 (No covariant cut from the state and one algebra).}} \emph{Let \(\Omega = \lvert\psi\rangle\langle\psi\rvert\) be pure on \(M_d(\mathbb{C})\), and let \(S\) be a one-block family of size \(n = k_1 k_2\) with \(k_1, k_2 \ge 2\) and receiving side \(T\).}

\emph{(a) For every unitary \(v \in U(\mathcal{R}_S)\) in the density record of \(S\), there exists a unitary \(v' \in U(\mathcal{A}_T)\) such that \((v v') \Omega (v v')^* = \Omega\) and \((v v') \mathcal{A}_S (v v')^* = \mathcal{A}_S\).}

\emph{(b) No cut \((\mathcal{A}_1, \mathcal{A}_2)\) of \(\mathcal{A}_S\) into commuting factors of sizes \(k_1, k_2\) is carried into itself (even up to swapping the two factors) by every unitary \(v \in U(\mathcal{R}_S)\).}

\emph{(c) Consequently, there exists no rule assigning to every pair \((\Omega, \mathcal{A})\)---a pure state \(\Omega\) and a one-block subalgebra \(\mathcal{A} \cong M_{k_1 k_2}(\mathbb{C}) \otimes I_m\)---a cut \(\operatorname{cut}(\Omega, \mathcal{A})\) into sizes \(k_1, k_2\) satisfying \(\operatorname{cut}(W \Omega W^*, W \mathcal{A} W^*) = W \operatorname{cut}(\Omega, \mathcal{A}) W^*\) for all \(W \in U(d)\).}

\emph{Proof.} (a) Write \(\psi = \sum_j \sqrt{\lambda_j}\, y_j \otimes \tilde{y}_j\) in Schmidt form across \((S, T)\) over its positive Schmidt coefficients, with orthonormal eigenbasis \(\{y_j\}\) of \(h_S\) on its support and orthonormal \(\{\tilde{y}_j\}\) in \(\operatorname{ran}(p_T)\). Since \(v \in U(\mathcal{R}_S)\) preserves each eigenspace of \(h_S\), define \(v' \in U(\mathcal{A}_T)\) to have complex-conjugate matrix entries \(\overline{\langle y_i, v y_j\rangle}\) on \(\operatorname{span}\{\tilde{y}_j\}\) and to act as the identity on its orthogonal complement. Then on each eigenspace \(\sum_j v y_j \otimes v' \tilde{y}_j = \sum_j y_j \otimes \tilde{y}_j\), so \((v v')\psi = \psi\) while \(v v'\) preserves \(\mathcal{A}_S\).

(b) Let \(\mathcal{D} \subseteq U(\mathcal{R}_S)\) be the connected torus of unitaries diagonal in a fixed orthonormal eigenbasis \(\{y_1, \dots, y_n\}\) of \(h_S\). Suppose a cut \((\mathcal{A}_1, \mathcal{A}_2)\) were preserved (as an unordered pair) by every \(v \in \mathcal{D}\). Because \(\mathcal{D}\) is connected and \(v \mapsto v \mathcal{A}_1 v^*\) is continuous with at most two values, \(v \mathcal{A}_1 v^* = \mathcal{A}_1\) and \(v \mathcal{A}_2 v^* = \mathcal{A}_2\) for all \(v \in \mathcal{D}\).

\textbf{The normaliser of a cut.} Any unitary of \(M_{k_1}(\mathbb{C}) \otimes M_{k_2}(\mathbb{C})\) normalising both tensor factors splits as \(v = v_1 \otimes v_2\) with \(v_i \in U(k_i)\) (since automorphisms of \(M_{k_i}\) are inner). The local product unitaries form the image of the compact Lie group \(U(k_1)\times U(k_2)\) under tensor product. Its Lie algebra consists of \(X\otimes I+I\otimes Y\) with \(X,Y\) skew-Hermitian, as follows by differentiating this homomorphism. Choose the unique expression with \(\operatorname{Tr}X=0\). If two such elements in the Lie algebra of \(\mathcal D\) commute, taking the two partial traces of their commutator gives \([X,X']=0\) and \([Y,Y']=0\). Hence the first components are simultaneously diagonalisable, as are the second components.

\textbf{The dimension obstruction.} The real dimension of the Lie algebra of \(\mathcal D\) is at most \((k_1-1)+k_2\). But \(\mathcal D\) is the full diagonal torus of \(U(k_1 k_2)\), of dimension \(k_1 k_2\). The difference \((k_1-1)(k_2-1)>0\) is a contradiction.

(c) Applying covariance to \(W = v v'\) from (a) would force \(\operatorname{cut}(\Omega, \mathcal{A})\) to be fixed by every \(v \in U(\mathcal{R}_S)\), contradicting (b). \(\square\)

\roomfor{62pt}

\textcolor{accent}{\textbf{Example 8.3 (Cut non-uniqueness even for a complete fold with fixed exchange).}} On two cells (\(\mathcal{M} = M_4(\mathbb{C})\)), take the complete fold \(\lvert\psi\rangle = \frac{1}{\sqrt{2}}(\lvert 01\rangle - \lvert 10\rangle)\), the plain normalised exchange \(g = \sigma\), and the diagonal unitary \(U = \operatorname{diag}(-1, 1, 1, 1)\). Then \(U \psi = \psi\) and \(U g U^* = g\), yet the two cuts \((M_2 \otimes I, I \otimes M_2)\) and \((U(M_2 \otimes I)U^*, U(I \otimes M_2)U^*)\) are distinct even as unordered pairs.

Indeed, \(U(\sigma_x \otimes I)U^* = -\sigma_x \otimes \sigma_z\) belongs to the rotated left factor. Its off-diagonal \(2\times 2\) blocks are \(-\sigma_z\), whereas those of \(A\otimes I\) are scalar and those of \(I\otimes B\) are zero. Also \(U(\sigma_z \otimes I)U^* = \sigma_z \otimes I\). Thus even fixing pure \(\Omega\) and a normalised exchange holding \(N = k = 2\) constituents apart does not uniquely determine the cut.

\roomfor{100pt}
\subsection{8.3 Hypotheses and counterexamples}\label{hypotheses-and-counterexamples}

{\def\LTcaptype{none} 
\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\linewidth - 2\tabcolsep) * \real{0.2604}}
  >{\raggedright\arraybackslash}p{(\linewidth - 2\tabcolsep) * \real{0.7396}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Property
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Conclusion and witness
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
Continuity of \(\nu,m,J\) at positive spectral collisions & In Example 4.4 the two separate labels at \(\varepsilon\ne0\) merge at zero. At the collision \(\nu\) increases by \(\tfrac12\log 2\) and each of \(m,J\) decreases by that amount relative to its limit. On the same family \(\eta=2\) throughout. \\
Complete positivity of the transition map & The map is completely copositive for every commuting pair. On two cells in the maximally correlated pure state \(\lvert\Phi^+\rangle\langle\Phi^+\rvert\) it equals transpose, whose Choi matrix has a negative eigenvalue (Theorem 4.6). \\
Pulled-blank discrepancy & Theorem 4.9 bounds the discrepancy by \(\log r_U-H_U\). Example 4.10 exhibits a positive discrepancy at \(c_S=0\) and a strict decrease under enlargement of \(U\). \\
Unitary monotonicity of interface cost at zero retention & For all states and internal unitaries, this holds exactly when room is constant on each component of the Bratteli graph (Theorem 3.6). \\
Retention along a tower & Theorem 3.4 gives the correction term. Equal intermediate room guarantees additivity. Example 3.5 exhibits a nonzero correction. \\
Flow-fixed algebra and density record & For a spectral generator, equality requires separation of distinct eigenvalues within each simple summand. Under the zero-extension convention a sharp density on a cell \(M_2(\mathbb{C})\) gives a zero generator and a proper density record (Remark 6.8). \\
Constant scalar cost and density stationarity & Example 7.9 has constant scalar cost under an internal flow with a strictly positive quadratic coefficient for relative-entropy displacement. \\
Boundary rendering and conditional histories & The two conditioning projections in Example 6.26 have the same boundary rendering and yield different receiving-side conditional states. \\
Covariant choices & The invariant subalgebras of a pure state are flow-inactive (Theorem 8.1). A specified one-block algebra of composite size admits no equivariant choice of a tensor cut of prescribed nontrivial sizes (Theorem 8.2). \\
\end{longtable}
}

\emph{Table 2. Hypotheses and witnesses for selected statements.}

\roomfor{100pt}
\subsection{8.4 What an application must supply}\label{what-an-application-must-supply}

\begin{enumerate}
\tightlist
\item
  \textbf{Dynamics.} A fixed family determines a single-family unitary flow. Once several families and coefficients are supplied, Theorem 7.4 gives a joint equation and local existence on its faithful-density domain. Theorem 8.1(a) applies to a deterministic covariant self-adjoint generator depending on the global state alone. Such a generator commutes with that state. Interactions depending on named families and general open-system evolution require additional hypotheses.
\item
  \textbf{Operational choices.} A state supplies covariant structures such as its spectral algebra and commutant. Theorems 8.1 and 8.2 concern the stronger requirements of flow activity and tensor factorisation. For instance, \(\operatorname{span}\{1,\Omega\}\) is equivariantly specified by a pure \(\Omega\). If a second admissible state \(\sigma\) has support orthogonal to \(\Omega\), the projection \(\Omega\) in this subalgebra has expectations \(1\) and \(0\), respectively. This family is flow-inactive and its boundary distinguishes the two supplied states perfectly. A general application specifies a boundary and the admissible states or interventions to be compared.
\item
  \textbf{Finite counters and retained histories.} A single-family finite-dimensional unitary flow is almost periodic (Theorem 6.7(e)). A counter in the precise sense of Definition 6.19 has at most \(r_C\le d\) mutually orthogonal values and returns exactly after its prescribed cycle. Proposition 6.29 separately bounds decoding of a retained history by the complete accessible capacity, including arbitrary POVMs and a specified average error. Under its conditional probability bound, retaining longer histories requires growing capacity even at fixed nonzero error. Ongoing operation need not retain every past label. Proposition 8.4 below concerns growing counter periods at fixed tick, not indefinite retention within a fixed finite stage.
\item
  \textbf{Domain specialisation.} Parts I and II establish properties of the defined constructions in the A1--A2 setting under each theorem's stated hypotheses, without external interpretation. Commutative applications sit inside Part I via Theorem 5.3, where intrinsic flows vanish; a nontrivial change on such a stage is therefore not supplied by the intrinsic construction of Definition 6.1. Noncommutative applications additionally access Part II's intrinsic flows, duality, and exclusion constraints under their stated hypotheses. An application must state which admissible conditions, distinguished interfaces, interaction families and limiting constructions enter its claims, and whether these are configuration hypotheses, consequences derived from represented relational data, or additional domain postulates. Theorems 8.1 and 8.2 exclude the stated selections from a state or state--algebra pair alone; they do not show that every application requires new postulates. A configuration hypothesis remains an assumption, and a derivation from it does not by itself establish that the configuration describes the actual process.
\end{enumerate}

Deterministic covariant processing of the same inputs cannot evade the obstruction. Composing the processing with the proposed selection would give a selection from the original inputs. Even with extra data, the remaining symmetries must permit the choice (Example 8.3).

Theorem 7.4 gives a local solution once families and coefficients are specified. Applying it to a process requires grounds for those choices. Even when the state is uncertain, a prediction may be fixed. Proposition 6.27 tests this for given compatible states and query operators (§1.1). It leaves the interaction and its timing open. A reading that changes the state requires recomputing the logarithmic generators.

\roomfor{62pt}

\textcolor{accent}{\textbf{Proposition 8.4 (Growing periods at a fixed tick).}} \emph{Fix \(\delta > 0\). For each integer \(k \ge 1\), let \(\mathcal{M}_{2k} = M_2(\mathbb{C})^{\otimes 2k}\) be a full matrix stage of \(2k\) cells in the pure state \(\lvert\Psi_k\rangle = \bigotimes_{j=1}^k \big(\sqrt{p_j}\,\lvert 00\rangle + \sqrt{1-p_j}\,\lvert 11\rangle\big)\) pairing cell \(2j-1\) with cell \(2j\), where \(\log\frac{p_j}{1-p_j} = \delta / 2^{j-1}\). Let \(C_k\) be the odd-indexed family of cells \(\{1, 3, \dots, 2k-1\}\).}

\emph{(a) Every cell is flow-active in \(\mathcal{M}_{2k}\), and \(C_k\) is a one-block family of size \(2^k\) whose \(2^k\) own weights have equally spaced logarithms \(\log \lambda_n = \log \lambda_{\max} - n \delta / 2^{k-1}\) (\(n = 0, \dots, 2^k - 1\)).}

\emph{(b) Choose the computational eigenvectors with compatible phases at every stage, \(a^{(k+1)}_{2n+b}=a^{(k)}_n\otimes|b\rangle\) for \(b=0,1\). By Theorem 6.20, \(C_k\) carries a Fourier counter \(\{q_l^{(k)}\}_{l=0}^{2^k - 1}\) with \(2^k\) pairwise orthogonal values minimal in \(\mathcal A_{C_k}\) and constant tick \(\tau = 2\pi / (2^k \cdot \delta / 2^{k-1}) = \pi / \delta\), independent of \(k\).}

\emph{(c) For this choice, under the natural embedding \(\mathcal M_{2k}\hookrightarrow\mathcal M_{2k+2}\), the refined projections for \(0\le l<2^k\) satisfy \(q_l^{(k+1)} + q_{l+2^k}^{(k+1)} = q_l^{(k)} \otimes I\): each larger stage refines every tick of the previous counter without altering the tick \(\pi/\delta\). For any integer \(L\ge1\), a stage with \(2^k>L\) has no return to its initial counter value during the first \(L\) ticks. Its first return occurs at tick \(2^k\).}

\emph{Proof.} (a) Each cell has positive unequal eigenvalues \(p_j\) and \(1-p_j\) in the pure global state and is flow-active by Theorem 6.7(b). Because the \(k\) pairs are uncorrelated, the own density of \(C_k\) is the tensor product \(\bigotimes_{j=1}^k \operatorname{diag}(p_j, 1-p_j)\). For a binary string \(x_1 \cdots x_k \in \{0,1\}^k\) encoding \(n = \sum_{j=1}^k x_j 2^{k-j} \in \{0, \dots, 2^k - 1\}\), its own weight has logarithm \(\sum_{j=1}^k \log p_j - \sum_{j=1}^k x_j \delta / 2^{j-1} = \log \lambda_{\max} - n \delta / 2^{k-1}\).

(b) Substituting \(N = 2^k\) and log-step \(\delta / 2^{k-1}\) into Theorem 6.20 yields \(\tau = \pi / \delta\).

(c) Setting \(\zeta_{k+1} = e^{2\pi i / 2^{k+1}}\), the \((k+1)\)-st Fourier vector \(\theta_l^{(k+1)} = 2^{-(k+1)/2}\sum_{n', b} \zeta_{k+1}^{-(2n'+b)l} a_{n'} \otimes \lvert b\rangle\) factors identically as \(\theta_{l \bmod 2^k}^{(k)} \otimes \frac{1}{\sqrt{2}}(\lvert 0\rangle + \zeta_{k+1}^{-l}\lvert 1\rangle)\). Replacing \(l\) by \(l + 2^k\) flips \(\zeta_{k+1}^{-l}\) to \(-\zeta_{k+1}^{-l}\), yielding an orthonormal basis of \(\mathbb{C}^2\) on cell \(2k+1\); summing the two local projections and restoring the multiplicity identities gives \(q_l^{(k)}\otimes I\) on the enlarged stage. \(\square\)

\Needspace{5\baselineskip}

\textbf{Why the phases matter.} Rephase the four computational eigenvectors at \(k=2\) by \((1,1,1,-1)\) while keeping the original counter at \(k=1\). The new counter has the same tick. Its zeroth vector \((1,1,1,-1)/2\) has first-bit density \(I/2\), so its projection lies under neither embedded coarse value. Having the right period alone does not give refinement.

\textbf{Period and conditional registration.} The displayed Fourier counter exhausts the support, so Proposition 6.23 excludes perfect registration. In fact, at the specified tick \(\tau\) all \(2^k\) phases are distinct. Their intervals in Corollary 6.24 are disjoint singletons, which excludes any perfectly registered counter with at least two values at this tick.

For \(k\ge2\) put \(M=2^{k-1}\) and consider the tick \(2\tau\). The \(M\) phases now pair the indices \(j\) and \(j+M\) for \(0\le j<M\). Every resulting interval contains \([\lambda_M,\lambda_{M-1}]\). Thus the receiving side can distinguish all \(M\) listed values of a different counter with certainty conditional on their occurrence. Each report still has positive weight outside that list by Proposition 6.23. This is optimal over all ticks on this family, since \(2N-1\le 2M\) implies \(N\le M\). The refinement identity in (c) concerns the original Fourier counters only.

\Needspace{42\baselineskip}

\roomfor{146pt}
\section{Formal verification}\label{formal-verification}

Unpack the \href{https://doi.org/10.5281/zenodo.25186574}{separate software archive}. All paths below start in the extracted \texttt{distinctions-in-relation} folder.

{\def\LTcaptype{none} 
\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\linewidth - 2\tabcolsep) * \real{0.6250}}
  >{\raggedright\arraybackslash}p{(\linewidth - 2\tabcolsep) * \real{0.3750}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
To find
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Open
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
Reading and build instructions & \texttt{README.md} \\
A result by number, kind and title & \texttt{results.csv} \\
Earlier and current result numbers & \texttt{proofs/addresses.tsv} \\
Scope of the proofs and the kernel replay & \texttt{proofs/README.md} \\
Lean statements and their dependencies & \texttt{proofs/Statements.md} \\
Worked examples and numerical checks & \texttt{examples/checks.py} \\
\end{longtable}
}

\textbf{Reproduction.} With Lean and Mathlib 4.36.0, \texttt{make\ lean-check} builds the library and nine supplementary modules. Five audits check named results and axiom dependencies. The only permitted axioms are propositional extensionality, classical choice and quotient soundness. Against a clean base the Lean kernel replays 10,432 logical declarations in 216 modules, including definitions and generated declarations. The index gives 220 theorem types for 79 entries and marks the written arguments.

Run \texttt{make\ check} to include the numerical examples and the comparison of the statement index with the compiled Lean declarations. The checks run independently of the manuscript.

\textbf{Scope.} The proof guide explains the choice of matrix representation and trace for each argument. Three examples illustrate the division between formal and written proofs.

\textbf{Counters.} For Proposition 6.25, Lean verifies the spectral estimate and both probability bounds. The constructions showing attainment or approach to the bounds and the two-value table are worked out in the text.

\textbf{Conditional probabilities.} For Proposition 6.27, \texttt{MatrixReading} proves the support certificate, existence of a density with full support on the fibre, the necessary perturbations and both identification criteria, including for singular states. The text identifies the trace coordinates and the evaluation functional.

\textbf{Exchange and refinement.} For Theorem 7.13, Lean proves the inequality and constructs an attaining pair in each dimension. The written proof gives the exact relative-entropy gap and classifies all attaining pairs. Proposition 8.4 uses compatible phases. A checked example shows how changing one sign can destroy refinement.

\textbf{Other written arguments.} These include Corollary 6.10, Propositions 6.28 and 6.29, the split-level example after Theorem 7.6 and the comparison of ticks following Proposition 8.4.

\textbf{Interpretation.} A1--A2 specify the stage and state. Applications must justify the reference convention, characterisation hypotheses, generator choice and identification of readings with data.

For example, Theorem 3.3 recovers a given density on \(\mathcal A_S\) from its interface readings exactly when \(h_S=E_I(h_S)\). This equality needs a proof from the data or an explicit state-selection assumption. A claim of global reconstruction requires the condition on the full stage.

\clearpage

\roomfor{146pt}
\section{Appendix A: Consolidated Notation and Glossary}\label{appendix-a-consolidated-notation-and-glossary}

\roomfor{100pt}
\subsection{Table A.1: Primary symbols}\label{table-a.1-primary-symbols}

{\def\LTcaptype{none} 
\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\linewidth - 4\tabcolsep) * \real{0.2474}}
  >{\raggedright\arraybackslash}p{(\linewidth - 4\tabcolsep) * \real{0.5464}}
  >{\raggedright\arraybackslash}p{(\linewidth - 4\tabcolsep) * \real{0.2062}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Symbol
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Meaning
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
First defined
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\(\mathcal{M}\), \(M_d(\mathbb{C})\), \(\mathbb{C}^d\) & Finite distinction stage (general / noncommutative / commutative) & Axiom A1 \\
\(g\) & Two-valued distinction (\(g = g^*\), \(g^2 = 1\), \(g \ne \pm 1\)) & Definition 2.1 \\
\(P\), \(P_\pm\) & Binary test (\(P=P^*=P^2\), \(P\ne0,1\)) and signed alternatives \(P_\pm=(1\pm g)/2\) & Definition 2.1 \\
\(\mathcal{A}_S\), \(\mathcal{A}_S'\) & Inside (generated unital \(^*\)-subalgebra) and outside (commutant) of \(S\) & Definition 2.1 \\
\(z_c\), \(k_c\), \(m_c\), \(n_S\) & Central block projections, block sizes, ambient multiplicities, total size \(\sum_c k_c\) & Theorem 2.2, Def. 2.3 \\
\(\operatorname{tr}_S\), \(\beta_S\) & Canonical own trace (\(\operatorname{tr}_S(e) = 1\) on minimal \(e\)) and own blank \(1/n_S\) & Definition 2.3 \\
\(\omega\), \(\Omega\), \(h_S\), \(p_S\), \(r_S\) & Global state, own density (\(\operatorname{tr}_S(h_S A) = \operatorname{Tr}(\Omega A)\)), support \(\operatorname{supp}(h_S)\), support rank \(\operatorname{tr}_S(p_S)\) & Axiom A2, Def. 2.3, 4.5 \\
\(D_S(h \Vert k)\), \(H_S\), \(c_S\) & Own relative entropy, own entropy \(-\operatorname{tr}_S(h_S \log h_S)\), own cost \(\log n_S - H_S\) & Definition 2.3 \\
\(\mathcal{I}_S\), \(\Lambda\), \(G(\mathcal{I}_S \hookrightarrow \mathcal{A}_S)\) & Structured interface subalgebra, Bratteli inclusion matrix, Bratteli inclusion graph & Definition 3.1 \\
\(\mu_a\), \(\mu_{S\mid I}\), \(E_I\) & Room \(\operatorname{tr}_S(e_a^{\min})\), central room operator, \(\operatorname{tr}_S\)-orthogonal rendering onto \(\mathcal{I}_S\) & Definition 3.1 \\
\(C_S(I)\), \(r_{S\mid I}\), \(\delta_S(I)\) & Rendered cost, room discrepancy, interface retention \(D_S(h_S \Vert E_I(h_S))\) & Definition 3.1 \\
\(s_B\), \(s'_A\), \(\mathcal{A}(S \mid U)\) & Slices (\(\operatorname{tr}_S(s_B A) = \operatorname{Tr}(\Omega A B)\)) and attention subalgebra & Definition 4.1 \\
\(B_S\), \(m(S \mid U)\), \(\nu(S \mid U)\), \(J(S : U)\) & Spectral-value algebra, spectral-value info, degree of nearness, table mutual info & Definition 4.1 \\
\(\langle \cdot, \cdot \rangle_{S,\Omega}\) & KMS inner product \(\operatorname{tr}_S(h_S^{1/2} X^* h_S^{1/2} Y)\) on \(p_S \mathcal{A}_S p_S\) & Definition 4.5 \\
\(\Phi_{S \leftarrow U}\), \(\Phi_{U \leftarrow S}\) & Canonical two-blank pairwise transition maps \(h_S^{-1/2} s_B h_S^{-1/2}\) & Definition 4.5 \\
\(M_{S\mid U}\), \(\mathcal{F}_{S\mid U}\), \(\eta(S : U)\) & Round-trip operator \(\Phi_{S \leftarrow U} \circ \Phi_{U \leftarrow S}\), fixed algebra, round-trip correlation \(\operatorname{Tr}(M_{S\mid U}) - 1\) & Definition 4.5 \\
\(\sigma_{S\mid U}\) & Pulled reference state (pulled support blank) \(\frac{1}{r_U} s_{h_U^+}\) & Definition 4.5 \\
\(c_{\mathrm{reg}}\), \(c_{\mathrm{beh}}\), \(c_{\mathrm{in}}\), \(c_{\mathrm{tu}}\) & Registered, held-behind, within-level, and turning cost components & Definition 5.1 \\
\(g_{h_0}\), \(g_{\mathrm{diag}}\), \(g_{\mathrm{beh}}\) & BKM curvature form, diagonal Fisher part, held-behind curvature & Definition 5.1 \\
\(K_S\), \(v_t^S\), \(\Omega_t\) & Cost slope (\(\log h_S\) on \(p_S\), \(0\) on \(1-p_S\)), intrinsic flow \(e^{itK_S}\), moved state \(v_t^S \Omega (v_t^S)^*\) & Definition 6.1 \\
\(\mathcal{R}_S\), \(\mathcal{B}_S\), \(T\) & Density record \(\{h_S\}' \cap \mathcal{A}_S\), boundary \(Z(\mathcal{R}_S)\), receiving side (\(\mathcal{A}_T = \mathcal{A}_S'\)) & Definition 6.1 \\
\(\omega_B\), \(\omega_{B_t}\), \(\{q_l\}\), \(\tau\) & Conditional state and history for positive \(B\) of positive weight, counter projections and tick & Thm. 6.15, Def. 6.19 \\
\(R\), \(M\), \(X(U \mid S)\), \(\Delta\) & Composite clasp \(K_S - \sum_i K_i\), total correlation, cost-exchange rate \(i\omega([K_U, K_S])\), overlap remainder & Definition 7.1 \\
\(g\) (exchange), \(\chi(P, Q)\) & Normalised exchange distinction (\(g P P' = P P'\)), coincidence \(\operatorname{Tr}(\Omega P gQg)\) & Definition 7.1, Thm. 7.13 \\
\end{longtable}
}

\roomfor{100pt}
\subsection{Table A.2: Core conceptual glossary}\label{table-a.2-core-conceptual-glossary}

\begin{itemize}
\tightlist
\item
  \textbf{Attention \(\mathcal{A}(S \mid U)\):} The smallest unital \(^*\)-subalgebra of \(\mathcal{A}_S\) whose \(\operatorname{tr}_S\)-orthogonal rendering preserves all joint expectations \(\operatorname{Tr}(\Omega A B)\) with \(U\) (Proposition 4.2(b)).
\item
  \textbf{Blank end / Sharp end:} The two extremes of local cost: \(c_S = 0\) (\(h_S = \beta_S\), uniform internal baseline) and \(c_S = \log n_S\) (\(h_S\) a minimal projection of \(\mathcal{A}_S\)) (Proposition 2.5(c)).
\item
  \textbf{Extension closure.} On a full matrix stage every extension is a product with the added factor exactly when the state is pure (Theorem 6.11(a)).
\item
  \textbf{Far:} \(U\) is far from \(S\) when \(\mathcal{A}(S \mid U) = \operatorname{alg}(h_S)\), equivalently \(\nu(S \mid U) = 0\) for one-block pairs, equivalently \(\Phi_{S \leftarrow U}(\mathcal{A}_U) \subseteq \operatorname{alg}(h_S)\) (Proposition 4.2, Theorem 4.6(c)).
\item
  \textbf{Held apart and complete fold.} A normalised exchange \(g\) of two equal-size constituents has \(\operatorname{Tr}(\Omega g)=-1\) exactly when coincidence vanishes on every minimal projection. A complete fold consists of \(N=k\) pairwise held-apart constituents of size \(k\) with coherent normalised exchanges (Theorems 7.13 and 7.14).
\item
  \textbf{Held inward.} For a cut of \(S\) in a pure full-stage state, let \(T\) be the receiving side and \(p=\operatorname{supp}h_S\). A constituent \(S_i\) is held inward when \(I(S_i:T)=0\), equivalently \(pAp=\operatorname{Tr}(\Omega A)p\) for every \(A\in\mathcal A_{S_i}\) (Theorem 7.10).
\item
  \textbf{Flow-active family:} A family whose intrinsic act changes a reading on the specified stage. This is equivalent to \([h_{\mathcal M},h_S]\ne0\). On a full matrix stage \(h_{\mathcal M}=\Omega\); for a pure state there, activity is also equivalent to two distinct positive own weights (Theorem 6.7(b)).
\item
  \textbf{Perfect counter registration} means that each listed source value gives its own receiver label with certainty. In the original state every such label also has positive probability outside the list (Propositions 6.22 and 6.23).
\item
  \textbf{Operational reader:} A family registering the difference between two specified admissible conditions on a common fixed boundary (Definition 6.12).
\end{itemize}

The formal companion~\textcolor{accent}{\mbox{\cite{bib-61}}} contains the Lean sources, verification record and reproducible calculations.

\clearpage

\roomfor{146pt}
\section{References}\label{references}

For works with a linked preprint or author's draft, we use its section, result and equation numbers.

\begingroup\small
\renewenvironment{thebibliography}[1]{\begin{enumerate}}{\end{enumerate}}

\endgroup

\clearpage

\roomfor{146pt}
\section{Data availability}\label{data-availability}
\raggedright

The two binary examples and their exact probability tables are in \mbox{\texttt{examples/binary\_data/binary\_data\_checks.json}}. Run \mbox{\texttt{make\ examples}} to regenerate and compare the tables and to check the counter and correlation calculations. These examples use constructed inputs.

\href{https://github.com/Mathematics-of-Relational-Organisation/distinctions-in-relation}{github.com/Mathematics-of-Relational-Organisation/distinctions-in-relation}

The repository preserves the original signed release. The separate software archive contains the Lean proofs, verification record, example data and reproduction instructions. Start with \mbox{\texttt{README.md}}.

\textbf{Formal companion DOI} \href{https://doi.org/10.5281/zenodo.25186574}{10.5281/zenodo.25186574}

\section*{Publication details}

\textbf{Serdar Yaman} · \href{https://orcid.org/0009-0005-8060-5126}{ORCID 0009-0005-8060-5126}

Volume II · Review edition · December 2026 · v1.0.0

\textbf{Manuscript DOI} \href{https://doi.org/10.5281/zenodo.25186545}{10.5281/zenodo.25186545}

\textbf{Citation update · 18 December 2026.} This printing adds twelve references and clarifies attribution. The mathematical results and proofs are unchanged.

\textbf{Authorship and use of AI}

Serdar Yaman developed the framework, chose the research questions and directed the work. He used large language models and AI agents extensively to develop and refine mathematical definitions, theorem statements and proofs, to produce the Lean formalisations and to draft and revise the text. The author takes responsibility for the mathematics, software and interpretations.

\textbf{Rights and permissions}

© 2026 Serdar Yaman. All rights reserved.

Readers may download and read this review edition for personal use. This permission excludes redistribution, republication and sale, including print-on-demand copies. Applicable legal exceptions and independent platform permissions remain unaffected.

Only the original Lean 4 and Python source code is licensed under Apache 2.0. Third-party material retains its own terms.


\begin{thebibliography}{99}
\renewcommand{\labelenumi}{[\arabic{enumi}]}
\setlength{\itemsep}{0.36em}\setlength{\parskip}{0pt}
\raggedright\interlinepenalty=10000


\bibitem{bib-1} J. von Neumann, Zur Algebra der Funktionaloperationen und Theorie der normalen Operatoren. \emph{Mathematische Annalen} \textbf{102}(1), 370--427 (1930). \href{https://doi.org/10.1007/BF01782352}{doi:10.1007/BF01782352}.
\bibitem{bib-2} K. Landsman, \emph{Foundations of Quantum Theory: From Classical Concepts to Operator Algebras}. Fundamental Theories of Physics, vol.~188, Springer, Cham (2017). \href{https://doi.org/10.1007/978-3-319-51777-3}{doi:10.1007/978-3-319-51777-3}.
\bibitem{bib-3} H. Umegaki, Conditional expectation in an operator algebra, I. \emph{Tôhoku Mathematical Journal, Second Series} \textbf{6}(2--3), 177--181 (1954). \href{https://doi.org/10.2748/tmj/1178245177}{doi:10.2748/tmj/1178245177}.
\bibitem{bib-4} H. Umegaki, Conditional expectation in an operator algebra, IV (Entropy and information). \emph{Kōdai Mathematical Seminar Reports} \textbf{14}(2), 59--85 (1962). \href{https://doi.org/10.2996/kmj/1138844604}{doi:10.2996/kmj/1138844604}.
\bibitem{bib-5} M. Takesaki, Conditional expectations in von Neumann algebras. \emph{Journal of Functional Analysis} \textbf{9}(3), 306--321 (1972). \href{https://doi.org/10.1016/0022-1236(72)90004-3}{doi:10.1016/0022-1236(72)90004-3}.
\bibitem{bib-6} O. Bratteli, Inductive limits of finite dimensional \(C^*\)-algebras. \emph{Transactions of the American Mathematical Society} \textbf{171}, 195--234 (1972). \href{https://doi.org/10.1090/S0002-9947-1972-0312282-2}{doi:10.1090/S0002-9947-1972-0312282-2}.
\bibitem{bib-7} C. E. Shannon, A mathematical theory of communication. \emph{Bell System Technical Journal} \textbf{27}(3), 379--423 (1948). \href{https://doi.org/10.1002/j.1538-7305.1948.tb01338.x}{doi:10.1002/j.1538-7305.1948.tb01338.x}. Continued in \textbf{27}(4), 623--656 (1948). \href{https://doi.org/10.1002/j.1538-7305.1948.tb00917.x}{doi:10.1002/j.1538-7305.1948.tb00917.x}.
\bibitem{bib-8} D. K. Faddeev, On the concept of entropy of a finite probabilistic scheme. \emph{Uspekhi Matematicheskikh Nauk} \textbf{11}, no. 1(67), 227--231 (1956), in Russian. \href{https://www.mathnet.ru/eng/rm7756}{Math-Net.Ru}. \href{https://arrowtheory.com/pub/notes/025-faddeev-entropy.html}{English translation by A. Zinovyeva}.
\bibitem{bib-9} J. C. Baez, T. Fritz, and T. Leinster, A characterization of entropy in terms of information loss. \emph{Entropy} \textbf{13}(11), 1945--1957 (2011). \href{https://doi.org/10.3390/e13111945}{doi:10.3390/e13111945}.
\bibitem{bib-10} G. Spencer-Brown, \emph{Laws of Form}. George Allen \& Unwin, London (1969). \href{https://books.google.com/books?id=UzMZAQAAIAAJ}{ISBN 9780045100286}.
\bibitem{bib-11} E. H. Lieb, Convex trace functions and the Wigner--Yanase--Dyson conjecture. \emph{Advances in Mathematics} \textbf{11}(3), 267--288 (1973). \href{https://doi.org/10.1016/0001-8708(73)90011-X}{doi:10.1016/0001-8708(73)90011-X}.
\bibitem{bib-12} E. H. Lieb and M. B. Ruskai, Proof of the strong subadditivity of quantum-mechanical entropy. \emph{Journal of Mathematical Physics} \textbf{14}(12), 1938--1941 (1973). \href{https://doi.org/10.1063/1.1666274}{doi:10.1063/1.1666274}.
\bibitem{bib-13} G. Lindblad, Completely positive maps and entropy inequalities. \emph{Communications in Mathematical Physics} \textbf{40}(2), 147--151 (1975). \href{https://doi.org/10.1007/BF01609396}{doi:10.1007/BF01609396}.
\bibitem{bib-14} A. Uhlmann, Relative entropy and the Wigner--Yanase--Dyson--Lieb concavity in an interpolation theory. \emph{Communications in Mathematical Physics} \textbf{54}(1), 21--32 (1977). \href{https://doi.org/10.1007/BF01609834}{doi:10.1007/BF01609834}.
\bibitem{bib-15} H. Araki and E. H. Lieb, Entropy inequalities. \emph{Communications in Mathematical Physics} \textbf{18}(2), 160--170 (1970). \href{https://doi.org/10.1007/BF01646092}{doi:10.1007/BF01646092}.
\bibitem{bib-16} M. B. Ruskai, Inequalities for quantum entropy: A review with conditions for equality. \emph{Journal of Mathematical Physics} \textbf{43}(9), 4358--4375 (2002). \href{https://doi.org/10.1063/1.1497701}{doi:10.1063/1.1497701}. \href{https://arxiv.org/abs/quant-ph/0205064v2}{arXiv:quant-ph/0205064v2}. Erratum, \emph{Journal of Mathematical Physics} \textbf{46}(1), 019901 (2005). \href{https://doi.org/10.1063/1.1824214}{doi:10.1063/1.1824214}.
\bibitem{bib-17} P. Hayden, R. Jozsa, D. Petz, and A. Winter, Structure of states which satisfy strong subadditivity of quantum entropy with equality. \emph{Communications in Mathematical Physics} \textbf{246}(2), 359--374 (2004). \href{https://doi.org/10.1007/s00220-004-1049-z}{doi:10.1007/s00220-004-1049-z}. \href{https://arxiv.org/abs/quant-ph/0304007v2}{arXiv:quant-ph/0304007v2}.
\bibitem{bib-18} M. A. Nielsen and I. L. Chuang, \emph{Quantum Computation and Quantum Information}, 10th anniversary ed.~Cambridge University Press, Cambridge (2010). \href{https://doi.org/10.1017/CBO9780511976667}{doi:10.1017/CBO9780511976667}.
\bibitem{bib-19} A. S. Holevo, Bounds for the quantity of information transmitted by a quantum communication channel. \emph{Problems of Information Transmission} \textbf{9}(3), 177--183 (1973), English translation. \href{https://www.mathnet.ru/eng/ppi903}{Math-Net.Ru}.
\bibitem{bib-20} I. Csiszár, Information-type measures of difference of probability distributions and indirect observations. \emph{Studia Scientiarum Mathematicarum Hungarica} \textbf{2}, 299--318 (1967). \href{https://ndlsearch.ndl.go.jp/en/books/R100000136-I1572824501190134016}{National Diet Library}.
\bibitem{bib-21} J. Watrous, \emph{The Theory of Quantum Information}. Cambridge University Press, Cambridge (2018). \href{https://doi.org/10.1017/9781316848142}{doi:10.1017/9781316848142}. \href{https://cs.uwaterloo.ca/~watrous/TQI/TQI.pdf}{Author's draft}.
\bibitem{bib-22} K. M. R. Audenaert, A sharp continuity estimate for the von Neumann entropy. \emph{Journal of Physics A: Mathematical and Theoretical} \textbf{40}(28), 8127--8136 (2007). \href{https://doi.org/10.1088/1751-8113/40/28/S18}{doi:10.1088/1751-8113/40/28/S18}. \href{https://arxiv.org/abs/quant-ph/0610146v1}{arXiv:quant-ph/0610146v1}.
\bibitem{bib-23} C. Davis and W. M. Kahan, The rotation of eigenvectors by a perturbation. III. \emph{SIAM Journal on Numerical Analysis} \textbf{7}(1), 1--46 (1970). \href{https://doi.org/10.1137/0707001}{doi:10.1137/0707001}.
\bibitem{bib-24} R. V. Kadison, A generalized Schwarz inequality and algebraic invariants for operator algebras. \emph{Annals of Mathematics} \textbf{56}(3), 494--503 (1952). \href{https://doi.org/10.2307/1969657}{doi:10.2307/1969657}.
\bibitem{bib-25} M.-D. Choi, A Schwarz inequality for positive linear maps on \(C^*\)-algebras. \emph{Illinois Journal of Mathematics} \textbf{18}(4), 565--574 (1974). \href{https://doi.org/10.1215/ijm/1256051007}{doi:10.1215/ijm/1256051007}.
\bibitem{bib-26} L. Accardi and C. Cecchini, Conditional expectations in von Neumann algebras and a theorem of Takesaki. \emph{Journal of Functional Analysis} \textbf{45}(2), 245--273 (1982). \href{https://doi.org/10.1016/0022-1236(82)90022-2}{doi:10.1016/0022-1236(82)90022-2}.
\bibitem{bib-27} D. Petz, Sufficiency of channels over von Neumann algebras. \emph{The Quarterly Journal of Mathematics} \textbf{39}(1), 97--108 (1988). \href{https://doi.org/10.1093/qmath/39.1.97}{doi:10.1093/qmath/39.1.97}.
\bibitem{bib-28} M. S. Leifer and R. W. Spekkens, Towards a formulation of quantum theory as a causally neutral theory of Bayesian inference. \emph{Physical Review A} \textbf{88}(5), 052130 (2013). \href{https://doi.org/10.1103/PhysRevA.88.052130}{doi:10.1103/PhysRevA.88.052130}. \href{https://arxiv.org/abs/1107.5849v4}{arXiv:1107.5849v4}.
\bibitem{bib-29} M. Müller-Lennert, F. Dupuis, O. Szehr, S. Fehr, and M. Tomamichel, On quantum Rényi entropies: A new generalization and some properties. \emph{Journal of Mathematical Physics} \textbf{54}(12), 122203 (2013). \href{https://doi.org/10.1063/1.4838856}{doi:10.1063/1.4838856}. \href{https://arxiv.org/abs/1306.3142v4}{arXiv:1306.3142v4}.
\bibitem{bib-30} K. Temme, M. J. Kastoryano, M. B. Ruskai, M. M. Wolf, and F. Verstraete, The \(\chi^2\)-divergence and mixing times of quantum Markov processes. \emph{Journal of Mathematical Physics} \textbf{51}(12), 122201 (2010). \href{https://doi.org/10.1063/1.3511335}{doi:10.1063/1.3511335}. \href{https://arxiv.org/abs/1005.2358v3}{arXiv:1005.2358v3}.
\bibitem{bib-31} P. Delgosha and S. Beigi, Impossibility of local state transformation via hypercontractivity. \emph{Communications in Mathematical Physics} \textbf{332}(1), 449--476 (2014). \href{https://doi.org/10.1007/s00220-014-2105-y}{doi:10.1007/s00220-014-2105-y}. \href{https://arxiv.org/abs/1307.2747v3}{arXiv:1307.2747v3}.
\bibitem{bib-32} H. O. Hirschfeld, A connection between correlation and contingency. \emph{Proceedings of the Cambridge Philosophical Society} \textbf{31}(4), 520--524 (1935). \href{https://doi.org/10.1017/S0305004100013517}{doi:10.1017/S0305004100013517}.
\bibitem{bib-33} H. Gebelein, Das statistische Problem der Korrelation als Variations- und Eigenwertproblem und sein Zusammenhang mit der Ausgleichsrechnung. \emph{Zeitschrift für Angewandte Mathematik und Mechanik} \textbf{21}(6), 364--379 (1941). \href{https://doi.org/10.1002/zamm.19410210604}{doi:10.1002/zamm.19410210604}.
\bibitem{bib-34} A. Rényi, On measures of dependence. \emph{Acta Mathematica Academiae Scientiarum Hungaricae} \textbf{10}(3--4), 441--451 (1959). \href{https://doi.org/10.1007/BF02024507}{doi:10.1007/BF02024507}.
\bibitem{bib-35} P. Gács and J. Körner, Common information is far less than mutual information. \emph{Problems of Control and Information Theory} \textbf{2}(2), 149--162 (1973). \href{https://cs-web.bu.edu/faculty/gacs/papers/commoninf.pdf}{Author's copy}.
\bibitem{bib-36} F. du Pin Calmon, A. Makhdoumi, M. Médard, M. Varia, M. Christiansen, and K. R. Duffy, Principal inertia components and applications. \emph{IEEE Transactions on Information Theory} \textbf{63}(8), 5011--5038 (2017). \href{https://doi.org/10.1109/TIT.2017.2700857}{doi:10.1109/TIT.2017.2700857}. \href{https://arxiv.org/abs/1704.00820v1}{arXiv:1704.00820v1}.
\bibitem{bib-37} I. Csiszár, \(I\)-divergence geometry of probability distributions and minimization problems. \emph{The Annals of Probability} \textbf{3}(1), 146--158 (1975). \href{https://doi.org/10.1214/aop/1176996454}{doi:10.1214/aop/1176996454}.
\bibitem{bib-38} D. Petz, \emph{Quantum Information Theory and Quantum Statistics}. Theoretical and Mathematical Physics, Springer, Berlin (2008). \href{https://doi.org/10.1007/978-3-540-74636-2}{doi:10.1007/978-3-540-74636-2}.
\bibitem{bib-39} N. N. Čencov, \emph{Statistical Decision Rules and Optimal Inference}. Translations of Mathematical Monographs, vol.~53, American Mathematical Society, Providence, RI (1982). AMS edition (2000), \href{https://doi.org/10.1090/mmono/053}{doi:10.1090/mmono/053}.
\bibitem{bib-40} S.-i. Amari and H. Nagaoka, \emph{Methods of Information Geometry}. Translated by D. Harada. Translations of Mathematical Monographs, vol.~191, American Mathematical Society, Providence, RI, and Oxford University Press, Oxford (2000). Paperback (2007), \href{https://doi.org/10.1090/mmono/191}{doi:10.1090/mmono/191}.
\bibitem{bib-41} E. A. Morozova and N. N. Chentsov, Markov invariant geometry on manifolds of states. \emph{Journal of Soviet Mathematics} \textbf{56}(5), 2648--2669 (1991). \href{https://doi.org/10.1007/BF01095975}{doi:10.1007/BF01095975}.
\bibitem{bib-42} D. Petz, Monotone metrics on matrix spaces. \emph{Linear Algebra and its Applications} \textbf{244}, 81--96 (1996). \href{https://doi.org/10.1016/0024-3795(94)00211-8}{doi:10.1016/0024-3795(94)00211-8}.
\bibitem{bib-43} F. Hiai and M. B. Ruskai, Contraction coefficients for noisy quantum channels. \emph{Journal of Mathematical Physics} \textbf{57}(1), 015211 (2016). \href{https://doi.org/10.1063/1.4936215}{doi:10.1063/1.4936215}. \href{https://arxiv.org/abs/1508.03551v1}{arXiv:1508.03551v1}.
\bibitem{bib-44} M. Takesaki, \emph{Tomita's Theory of Modular Hilbert Algebras and its Applications}. Lecture Notes in Mathematics, vol.~128, Springer, Berlin (1970). \href{https://doi.org/10.1007/BFb0065832}{doi:10.1007/BFb0065832}.
\bibitem{bib-45} A. Connes and C. Rovelli, Von Neumann algebra automorphisms and time-thermodynamics relation in generally covariant quantum theories. \emph{Classical and Quantum Gravity} \textbf{11}(12), 2899--2917 (1994). \href{https://doi.org/10.1088/0264-9381/11/12/007}{doi:10.1088/0264-9381/11/12/007}. The \href{https://arxiv.org/abs/gr-qc/9406019}{preprint} uses ``general covariant quantum theories'' in the title.
\bibitem{bib-46} D. N. Page and W. K. Wootters, Evolution without evolution: Dynamics described by stationary observables. \emph{Physical Review D} \textbf{27}(12), 2885--2892 (1983). \href{https://doi.org/10.1103/PhysRevD.27.2885}{doi:10.1103/PhysRevD.27.2885}.
\bibitem{bib-47} X. Li, T.-C. Lin, J. McGreevy, and B. Shi, Strict area law entanglement versus chirality. \emph{Physical Review Letters} \textbf{134}(18), 180402 (2025). \href{https://doi.org/10.1103/PhysRevLett.134.180402}{doi:10.1103/PhysRevLett.134.180402}. \href{https://arxiv.org/abs/2408.10306v3}{arXiv:2408.10306v3}.
\bibitem{bib-48} I. H. Kim, B. Shi, K. Kato, and V. V. Albert, Modular commutator in gapped quantum many-body systems. \emph{Physical Review B} \textbf{106}(7), 075147 (2022). \href{https://doi.org/10.1103/PhysRevB.106.075147}{doi:10.1103/PhysRevB.106.075147}. \href{https://arxiv.org/abs/2110.10400v1}{arXiv:2110.10400v1}.
\bibitem{bib-49} E. Knill and R. Laflamme, Theory of quantum error-correcting codes. \emph{Physical Review A} \textbf{55}(2), 900--911 (1997). \href{https://doi.org/10.1103/PhysRevA.55.900}{doi:10.1103/PhysRevA.55.900}. \href{https://arxiv.org/abs/quant-ph/9604034v1}{arXiv:quant-ph/9604034v1}.
\bibitem{bib-50} C. Bény, A. Kempf, and D. W. Kribs, Generalization of quantum error correction via the Heisenberg picture. \emph{Physical Review Letters} \textbf{98}(10), 100502 (2007). \href{https://doi.org/10.1103/PhysRevLett.98.100502}{doi:10.1103/PhysRevLett.98.100502}. \href{https://arxiv.org/abs/quant-ph/0608071v2}{arXiv:quant-ph/0608071v2}.
\bibitem{bib-51} D. Kretschmann, D. Schlingemann, and R. F. Werner, The information-disturbance tradeoff and the continuity of Stinespring's representation. \emph{IEEE Transactions on Information Theory} \textbf{54}(4), 1708--1717 (2008). \href{https://doi.org/10.1109/TIT.2008.917696}{doi:10.1109/TIT.2008.917696}. \href{https://arxiv.org/abs/quant-ph/0605009v1}{arXiv:quant-ph/0605009v1}.
\bibitem{bib-52} E. A. Carlen, E. H. Lieb, and R. Reuvers, Entropy and entanglement bounds for reduced density matrices of fermionic states. \emph{Communications in Mathematical Physics} \textbf{344}(3), 655--671 (2016). \href{https://doi.org/10.1007/s00220-016-2651-6}{doi:10.1007/s00220-016-2651-6}. \href{https://arxiv.org/abs/1403.3816v3}{arXiv:1403.3816v3}.
\bibitem{bib-53} A. J. Coleman, Structure of fermion density matrices. \emph{Reviews of Modern Physics} \textbf{35}(3), 668--686 (1963). \href{https://doi.org/10.1103/RevModPhys.35.668}{doi:10.1103/RevModPhys.35.668}.
\bibitem{bib-54} W. K. Wootters and W. H. Zurek, A single quantum cannot be cloned. \emph{Nature} \textbf{299}(5886), 802--803 (1982). \href{https://doi.org/10.1038/299802a0}{doi:10.1038/299802a0}.
\bibitem{bib-55} D. C. Youla, A normal form for a matrix under the unitary congruence group. \emph{Canadian Journal of Mathematics} \textbf{13}, 694--704 (1961). \href{https://doi.org/10.4153/CJM-1961-059-8}{doi:10.4153/CJM-1961-059-8}.
\bibitem{bib-56} K. Życzkowski and H.-J. Sommers, Induced measures in the space of mixed quantum states. \emph{Journal of Physics A: Mathematical and General} \textbf{34}(35), 7111--7125 (2001). \href{https://doi.org/10.1088/0305-4470/34/35/335}{doi:10.1088/0305-4470/34/35/335}. \href{https://arxiv.org/abs/quant-ph/0012101v3}{arXiv:quant-ph/0012101v3}.
\bibitem{bib-57} P. Zanardi, Virtual quantum subsystems. \emph{Physical Review Letters} \textbf{87}(7), 077901 (2001). \href{https://doi.org/10.1103/PhysRevLett.87.077901}{doi:10.1103/PhysRevLett.87.077901}.
\bibitem{bib-58} P. Zanardi, D. A. Lidar, and S. Lloyd, Quantum tensor product structures are observable induced. \emph{Physical Review Letters} \textbf{92}(6), 060402 (2004). \href{https://doi.org/10.1103/PhysRevLett.92.060402}{doi:10.1103/PhysRevLett.92.060402}.
\bibitem{bib-59} M. Kuczma, \emph{An Introduction to the Theory of Functional Equations and Inequalities: Cauchy's Equation and Jensen's Inequality}, 2nd ed., edited by A. Gilányi. Birkhäuser, Basel (2009). \href{https://doi.org/10.1007/978-3-7643-8749-5}{doi:10.1007/978-3-7643-8749-5}. Chapter 14, ``Derivations and automorphisms,'' pp.~391--413. \href{https://doi.org/10.1007/978-3-7643-8749-5_14}{doi:10.1007/978-3-7643-8749-5\_14}.
\bibitem{bib-60} B. Brindza and Gy. Maksa, A note on non-negative information functions. \emph{Acta Academiae Paedagogicae Agriensis, Sectio Mathematicae} \textbf{30}, 31--36 (2003). \href{https://emis.de/ft/38837}{EMIS}.
\bibitem{bib-61} S. Yaman, \emph{Distinctions in Relation --- Lean proofs and verification programs}, version 1.0.0 (2026). Zenodo, \href{https://doi.org/10.5281/zenodo.25186574}{10.5281/zenodo.25186574}. \href{https://github.com/Mathematics-of-Relational-Organisation/distinctions-in-relation}{Source repository}.
\bibitem{bib-62} P. Zanardi, Stabilizing quantum information. \emph{Physical Review A} \textbf{63}(1), 012301 (2001). \href{https://doi.org/10.1103/PhysRevA.63.012301}{doi:10.1103/PhysRevA.63.012301}. \href{https://arxiv.org/abs/quant-ph/9910016v2}{arXiv:quant-ph/9910016v2}.
\bibitem{bib-63} D. Gross, V. Nesme, H. Vogts, and R. F. Werner, Index theory of one dimensional quantum walks and cellular automata. \emph{Communications in Mathematical Physics} \textbf{310}, 419--454 (2012). \href{https://doi.org/10.1007/s00220-012-1423-1}{doi:10.1007/s00220-012-1423-1}. \href{https://arxiv.org/abs/0910.3675v2}{arXiv:0910.3675v2}.
\bibitem{bib-64} Z.-W. Liu, R. Takagi, and S. Lloyd, Diagonal quantum discord. \emph{Journal of Physics A: Mathematical and Theoretical} \textbf{52}, 135301 (2019). \href{https://doi.org/10.1088/1751-8121/ab0774}{doi:10.1088/1751-8121/ab0774}. \href{https://arxiv.org/abs/1708.09076v2}{arXiv:1708.09076v2}.
\bibitem{bib-65} A. Peres, Measurement of time by quantum clocks. \emph{American Journal of Physics} \textbf{48}(7), 552--557 (1980). \href{https://doi.org/10.1119/1.12061}{doi:10.1119/1.12061}.
\bibitem{bib-66} M. P. Woods, R. Silva, and J. Oppenheim, Autonomous quantum machines and finite-sized clocks. \emph{Annales Henri Poincaré} \textbf{20}, 125--218 (2019). \href{https://doi.org/10.1007/s00023-018-0736-9}{doi:10.1007/s00023-018-0736-9}. \href{https://arxiv.org/abs/1607.04591v4}{arXiv:1607.04591v4}.
\bibitem{bib-67} A. Bailleul, Explicit Kronecker--Weyl theorems and applications to prime number races. \emph{Research in Number Theory} \textbf{8}, 43 (2022). \href{https://doi.org/10.1007/s40993-022-00349-2}{doi:10.1007/s40993-022-00349-2}. \href{https://arxiv.org/abs/2007.05763v3}{arXiv:2007.05763v3}.
\bibitem{bib-68} F. Herbut and M. Damnjanović, Mixed-state twin observables. \emph{Journal of Physics A: Mathematical and General} \textbf{33}, 6023--6034 (2000). \href{https://doi.org/10.1088/0305-4470/33/34/308}{doi:10.1088/0305-4470/33/34/308}. \href{https://arxiv.org/abs/quant-ph/0004085v1}{arXiv:quant-ph/0004085v1}.
\bibitem{bib-69} M.-D. Choi, D. W. Kribs, and K. Życzkowski, Higher-rank numerical ranges and compression problems. \emph{Linear Algebra and its Applications} \textbf{418}, 828--839 (2006). \href{https://doi.org/10.1016/j.laa.2006.03.019}{doi:10.1016/j.laa.2006.03.019}. \href{https://arxiv.org/abs/math/0511278v2}{arXiv:math/0511278v2}.
\bibitem{bib-70} T. Heinosaari, L. Mazzarella, and M. M. Wolf, Quantum tomography under prior information. \emph{Communications in Mathematical Physics} \textbf{318}, 355--374 (2013). \href{https://doi.org/10.1007/s00220-013-1671-8}{doi:10.1007/s00220-013-1671-8}. \href{https://arxiv.org/abs/1109.5478v3}{arXiv:1109.5478v3}.
\bibitem{bib-71} S. Weis, Quantum convex support. \emph{Linear Algebra and its Applications} \textbf{435}, 3168--3188 (2011). Correction, \textbf{436}, xvi (2012). \href{https://doi.org/10.1016/j.laa.2011.06.004}{doi:10.1016/j.laa.2011.06.004}. \href{https://arxiv.org/abs/1101.3098v6}{arXiv:1101.3098v6}.
\bibitem{bib-72} P. E. Frenkel and M. Weiner, Classical information storage in an \(n\)-level quantum system. \emph{Communications in Mathematical Physics} \textbf{340}, 563--574 (2015). \href{https://doi.org/10.1007/s00220-015-2463-0}{doi:10.1007/s00220-015-2463-0}. \href{https://arxiv.org/abs/1304.5723v3}{arXiv:1304.5723v3}.
\bibitem{bib-73} S. Blanes, F. Casas, and A. Murua, Splitting methods for differential equations. \emph{Acta Numerica} \textbf{33}, 1--161 (2024). \href{https://doi.org/10.1017/S0962492923000077}{doi:10.1017/S0962492923000077}. \href{https://arxiv.org/abs/2401.01722v3}{arXiv:2401.01722v3}.
\end{thebibliography}
\end{document}